\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={How Long Does Approximate Equilibrium Take?},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\renewcommand\@biblabel[1]{}
\renewenvironment{thebibliography}[1]{\section*{References}\addcontentsline{toc}{section}{References}%
  \list{}{\usecounter{enumiv}\setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}\setlength{\leftmargin}{1.5em}%
  \setlength{\itemindent}{-1.5em}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}%
  \sloppy\clubpenalty4000\widowpenalty4000\sfcode`\.=\@m}{\endlist}
\g@addto@macro\UrlBreaks{\do\_\do\-}
\makeatother
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\makeatletter
\let\hz@origntm\newtheorem
\renewcommand{\newtheorem}{\@ifstar{\hz@origntm*}{\hz@ntm}}
\newcommand{\hz@ntm}[1]{\@ifundefined{#1}{\hz@origntm{#1}}{\hz@skip}}
\newcommand{\hz@skip}{\@ifnextchar[\hz@skipA\hz@skipB}
\def\hz@skipA[#1]#2{}
\def\hz@skipB#1{\@ifnextchar[\hz@skipC{}}
\def\hz@skipC[#1]{}
\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Pbar}{\overline P}
\newcommand{\Hmin}{\underline H}

\newcommand{\NB}{\mathcal N}

\newcommand{\Comp}{\mathcal C}
\newcommand{\Sh}{\Sigma_{\rm hist}}
\newcommand{\Sds}{\Sigma_{\rm ds}}
\newcommand{\Del}{\operatorname{Del}}
\newcommand{\Nh}{N_{\rm hist}}
\newcommand{\Nds}{N_{\rm ds}}
\newcommand{\Tc}{\mathcal T}
\newcommand{\Mlt}{M_{<j}}
\newcommand{\Pgt}{P_{>j}}

\title{How Long Does Approximate Equilibrium Take?\\[0.6ex] \large Polynomial Horizons and Sharp Memory Separations in Recursive Stochastic Games\thanks{This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{The Typical Random Game Has Fewer Nash Equilibria Than the Average} (\href{https://doi.org/10.5281/zenodo.25111642}{doi:10.5281/zenodo.25111642}); \emph{Identifying a Deviator in a Coalition} (\href{https://doi.org/10.5281/zenodo.25134285}{doi:10.5281/zenodo.25134285}); \emph{Continuation Resets in Recursive Stochastic Games} (\href{https://doi.org/10.5281/zenodo.25139020}{doi:10.5281/zenodo.25139020}); \emph{Quantitative Verification of Independently Randomised Teams} (\href{https://doi.org/10.5281/zenodo.25139723}{doi:10.5281/zenodo.25139723}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}); \emph{Curvature Bounds for Unique Equilibrium with Separable Utilities} (\href{https://doi.org/10.5281/zenodo.25142996}{doi:10.5281/zenodo.25142996}); \emph{Uniqueness of Equilibrium with Many Goods and One Highly Curved Good} (\href{https://doi.org/10.5281/zenodo.25167256}{doi:10.5281/zenodo.25167256}); and \emph{Linearizing Heterogeneous-Agent Models in Aggregate Shocks} (\href{https://doi.org/10.5281/zenodo.25167769}{doi:10.5281/zenodo.25167769}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'', ``Matching markets'', ``Stochastic games and verification'', ``General equilibrium'', ``Voting and committee elections'' and ``Heterogeneous agents''.}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.2, 14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent
In a uniform $\varepsilon$-equilibrium no unilateral deviation gains more than $\varepsilon$ in average payoff at any horizon beyond some point. Existence theorems bound neither the horizon nor the memory needed. We study both for three-player recursive games with two actions per player and state, terminal payoffs in $[0,1]$, and public states and actions but unobserved mixing; $\kappa$ is the least positive transition probability. With two live states, for every $\varepsilon$ and initial state a finite public controller with at most $C(\varepsilon\kappa)^{-D}$ modes gives an independent profile tracking its own payoff with regret at most $\varepsilon$ at every horizon $n\ge C(\varepsilon\kappa)^{-D}$; $C$ and $D$ are universal but not computed. On one fixed game the least horizon is of order $\varepsilon^{-3}$ for unrestricted play and $\varepsilon^{-4}$ for date-and-state play; $k$ live states give the exponents $k+1$ and $2^k$. With any number of live states, order $\varepsilon^{-2}$ suffices, with a constant depending only on $\kappa$ and that number, if no set of live states lets play cross forever without absorption, as with one live state; one such game needs it. The unrestricted order $\varepsilon^{-3}$ persists in a two-live-state game where stopping by all three players pays everyone more than its approximate equilibria do in the limit. If at each live state, for some positive weights, no row raises the expected weighted sum of the players' min-max payoffs, order $\varepsilon^{-(\Upsilon+1)}$ suffices, $\Upsilon$ the largest number of states with equal nonzero min-max payoffs strongly connected without absorption; for each $\Upsilon$, some such game needs it. In two-live-state games, crossing probabilities bounded away from zero along discounted equilibria give order $\varepsilon^{-3}$, and for rational data the least regret from a given horizon on is computable to any precision. Whether every two-live-state game has unrestricted order at most $\varepsilon^{-3}$, or some needs more, is open. Y.~O.~Schiffner's earlier theorem contains version~1.3's existence result.
\end{abstract}



\tableofcontents

\section{Introduction}\label{sec:intro}

A recursive stochastic game pays nothing while play is live. When play is absorbed, the realized terminal vector is paid in every later round, and a play that is never absorbed pays zero. A profile is a uniform $\varepsilon$-equilibrium if there is a horizon $N$ such that at every horizon $n\ge N$ no player can raise the expected average of its first $n$ stage payoffs by more than $\varepsilon$ through a unilateral deviation; the deviation may depend on $n$ and on the whole realized history. Existence theorems for such profiles, and for the uniform value in the zero-sum case (\hyperlink{cite.mertensneyman1981}{Mertens and Neyman}, \hyperlink{cite.mertensneyman1981}{1981}; \hyperlink{cite.vieille2000}{Vieille}, \hyperlink{cite.vieille2000}{2000}; \hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}, \hyperlink{cite.solan2000}{2000}; \hyperlink{cite.schiffner2026lean}{Schiffner}, \hyperlink{cite.schiffner2026lean}{2026a}), assert that a suitable $N$ exists. They do not say how large $N$ must be, nor how much memory a profile needs in order to have small regret from $N$ on. This paper studies these two quantities.

We work with three players, two live states (Sections~\ref{ol:sec} and~\ref{wg:sec} and Appendix~\ref{dag:app} allow any finite number of live states, and Section~\ref{mom:sec} and Appendix~\ref{fc:app} work in wider classes), two actions per player at each live state, terminal payoffs in $[0,1]$, and zero payoff before absorption and on plays that are never absorbed. Players see the current state and the realized actions. They do not see the probabilities with which the actions were drawn, and they randomize independently. In each row (a profile of actions at a live state) merge all absorbing outcomes into one absorption event, and let $\kappa$ be the least positive probability, over all rows, of holding at the current live state, crossing to the other live state, or being absorbed (Section~\ref{sec:model}).

\paragraph{The general bound.} Our first result turns the qualitative existence theorem of version~1.3 of this work (\hyperlink{cite.atashbarv13}{Atashbar}, \hyperlink{cite.atashbarv13}{2026a}) into a quantitative one for the same class.
Its proof needs the corresponding statement for games with one live state, which we prove as Theorem~\ref{poly:thm-onelive}.

\begin{mainthm}[polynomial horizons; Theorem~\ref{poly:thm-main}]\label{thm:A}
There are universal constants $C$ and $D$ with the following property. Let $G$ be a recursive game with three players, two live states, two actions per player at each live state, terminal payoffs in $[0,1]^3$ and least positive kernel probability $\kappa$. For every $\varepsilon\in(0,1)$ and each initial live state there is one profile of independent behavioral strategies, given by a finite public controller with at most $C(\varepsilon\kappa)^{-D}$ modes, such that at every horizon $n\ge C(\varepsilon\kappa)^{-D}$ no player gains more than $\varepsilon$ in $n$-round average by any unilateral deviation, which may depend on $n$ and on the full realized history, and the honest $n$-round average of every player is within $\varepsilon/2$ of the profile's own expected terminal payoff.
\end{mainthm}

Theorem~\ref{poly:thm-onelive} is the statement of Theorem~\ref{thm:A} for games with one live state. Version~1.3 used the three-player one-live-state theorem of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) only in its existence form, which gives no rate; the quantitative proof needs a bound of polynomial form for the one-live comparison games that arise in the argument, uniformly in their analytical marks. We prove this bound in Appendix~\ref{poly:app-onelive}. The proof uses Solan's structure theorem for three-player absorbing games and one of his lemmas as published; the new arguments identify his min-max value with the native value of our class, turn his structure theorem into four kinds of exact witness, give a finite public controller with explicit bounds for each, and obtain the polynomial form by a transfer lemma for nearby games and the growth of semialgebraic functions of one variable. No exponent is computed for this uniform one-live-state bound either. Theorem~\ref{ol:thm} below gives, for every game with one live state, the horizon $688\,\kappa^{-3}\varepsilon^{-2}$, uniformly over payoff tables, but for the number of modes of its controller, in one case, no bound uniform over payoff tables is given; so it does not give the bound on the number of modes of Theorem~\ref{poly:thm-onelive}, which is the statement used in the proof of Theorem~\ref{thm:A}. The formal statement, the parameter order and the proof are in Section~\ref{poly:sec-main} and in the appendices. The proof follows the argument of version~1.3 and makes each step quantitative: a finite chart tree with a charged cost is compiled into a finite public controller on a grid of prices; comparison games that end at the first actual crossing, or at analytical marks, locate a dry component of the stage game at a common minimum of the barrier; a folded square is handled directly; for the thin components the profiles of version~1.3 are certified by nine fixed-dimensional witness signatures; a semialgebraic compactness argument converts finiteness of the resulting clocks into polynomial growth in $1/\varepsilon$ and $1/\kappa$; and a lift back to the original game handles mixed absorption without multiplying horizons across absorbing layers. Section~\ref{poly:sec-main} explains why the elapsed charge is fixed last in the order of parameters. Every result of version~1.3 that is used is restated there with its hypotheses; the selector map of version~1.3 (its Appendix~A) is used as proved there.

Theorem~\ref{thm:A} does not identify an optimal or a numerical exponent. It concerns a profile that tracks its own payoff and does not implement a prescribed payoff target. It does not cover signed payoffs, more live states, more actions or more players, and it gives no algorithm whose running time is polynomial in the bit size of $\kappa$: the bound is polynomial in $1/\kappa$, which can be exponential in the number of bits that describe $\kappa$. For one game with rational data, one initial state and one horizon, Appendix~\ref{fc:app} gives a finite procedure that encloses the least regret from that horizon on in intervals of any prescribed width; it has no bound on its running time and does not compute $C$ or $D$.

\paragraph{A sharp separation in one fixed game.} The exponent $D$ of Theorem~\ref{thm:A} is not computed. For one fixed game of the class we determine the least horizon up to constant factors, and we compare two kinds of prescribed play. Let $G_2$ be the deterministic game of Table~\ref{tab:game} (Section~\ref{sec:fixed}); its terminal payoffs lie in $[14,17]$, and $\varepsilon$ is measured in these units. Let $\Nh(\varepsilon)$ be the least $N$ for which some profile of independent behavioral strategies has regret at most $\varepsilon$ at every horizon $n\ge N$, and let $\Nds(\varepsilon)$ be the same quantity when the prescribed mixed actions may depend only on the date and the current state. Deviations may use the full history in both cases.

\begin{mainthm}[one bit against date and state]\label{thm:B}
In the game $G_2$, from each initial live state, $\Nh(\varepsilon)=\Theta(\varepsilon^{-3})$ and $\Nds(\varepsilon)=\Theta(\varepsilon^{-4})$ as $\varepsilon\downarrow0$. The first order is attained by a profile whose public controller records the current state and one bit, which is set when a player other than a designated one makes an actual singleton advance.
\end{mainthm}

Dividing the payoffs by $17$ places $G_2$ in the class of Theorem~\ref{thm:A} with $\kappa=1$, so no bound of the form $C(\varepsilon\kappa)^{-D}$ for that class can have $D<3$ (Remark~\ref{sep:rem-scope}). Theorem~\ref{thm:B} gives no upper bound for the class, and we do not claim that the general bound is cubic; Theorem~\ref{cr:thm} and the sufficient condition of Appendix~\ref{if:app} give horizons of order $\varepsilon^{-3}$ only under conditions that $G_2$ does not satisfy, and Theorem~\ref{qd:thm} does not apply to $G_2$, whose two levels form a closed set of live states (Definition~\ref{qd:def-class}); $G_2$ satisfies the weighted native condition of Section~\ref{wg:sec}, and Theorem~\ref{wg:thm} gives for it the order $\varepsilon^{-3}$ that Theorem~\ref{thm:B} already gives. Theorem~\ref{thm:C} extends Theorem~\ref{thm:B} to games $G_k$ with $k$ live levels. With $\Del(\varepsilon)$ the least expected time to absorption of an ordinary $\varepsilon$-equilibrium, the orders are:
\begin{center}
\begin{tabular}{lcc}
\toprule
Prescribed play & least expected delay $\Del(\varepsilon)$ & least horizon $N(\varepsilon)$\\
\midrule
independent, any public or private history & $\Theta_k(\varepsilon^{-k})$ & $\Theta_k(\varepsilon^{-(k+1)})$\\
fresh draws by date and physical state only & $\Theta_k(\varepsilon^{-(2^k-1)})$ & $\Theta_k(\varepsilon^{-2^k})$\\
\bottomrule
\end{tabular}
\end{center}
For $k=1$ the game has one live state and both rows give the least horizon $\Theta(\varepsilon^{-2})$ and the least delay $\Theta(\varepsilon^{-1})$ (Theorem~\ref{thm:C} with $k=1$; see also Corollary~\ref{ol:cor-sharp}); for $k=2$ this is Theorem~\ref{thm:B}; for $k\ge3$ the games have $k$ live states and lie outside the class of Theorem~\ref{thm:A}. Every $G_k$ satisfies the weighted native condition of Section~\ref{wg:sec} with $\Upsilon(G_k)=k$, so for each $k$ the exponent $\Upsilon+1$ of Theorem~\ref{wg:thm} cannot be lowered for the games that satisfy it with $\Upsilon(G)=k$ (Remark~\ref{wg:rem-sharp}). The step from delay to horizon, one more power of $1/\varepsilon$, is a general argument (Lemma~\ref{sep:lem-decisive}): an actual singleton stop that ends play whatever the others do turns an ordinary delay lower bound into a lower bound on the uniform horizon, without any payoff target.

What the separation does not say should be stated as plainly. The bit is a function of the public history; we do not claim that it must be public, that observation of past actions is indispensable, or that one bit is the least memory that attains the first row. The first row covers every independent profile, including profiles with private seeds and private memory (Lemma~\ref{sep:lem-kuhn}); correlated profiles are covered by neither row. The second row concerns fresh draws whose probabilities depend only on the date and the current state; it says nothing about mixtures of such plans held as private seeds, nor about other hidden memory. The separation is asymptotic and its constants are not computed. At moderate tolerances it goes the other way: in exact computations at tolerances between $1/2$ and $1/4$ a stationary date-and-state profile needs a horizon more than one hundred times shorter than the one-bit profile with the issue probability used in the proof, and in floating-point computations at the tolerances $1/8$, $1/12$ and $1/16$ in the units of Table~\ref{tab:game} the computed stationary profiles keep the shorter horizon, so for the profiles computed the tolerance below which the one-bit construction overtakes stationary play lies below $1/16$ (Remark~\ref{sep:rem-numbers}).

\paragraph{A game in which stopping by all three players is better for everyone.} Section~\ref{cu:sec} changes the terminal payoffs of $G_2$ in two respects and keeps its transitions: in the game $G_2^+$ the player who waits while two players quit receives $16+1/4$ instead of $16$, and the row in which all three players quit pays every player $16+2^{-17}$, more than the payoff $16$ to which the honest payoffs of ordinary $\varepsilon$-equilibria converge. The bound on the sum of the honest payoffs used for $G_2$ then fails, and $G_2^+$ satisfies the condition of Section~\ref{wg:sec} for no choice of weights. Its least horizon is again of order $\varepsilon^{-3}$ (Theorem~\ref{cu:thm}): the upper bound is the one-bit profile of Proposition~\ref{sep:prop-onebit}, and the lower bound holds for every independent profile and uses the regret at the three horizons $N$, $2N$ and a horizon of order $N^{4/3}$ only. This is a second fixed game with the order $\varepsilon^{-3}$; it gives no upper bound for the class.

\paragraph{Fixed games: a condition on the transitions, and persistent crossings.} For fixed games we obtain horizons with explicit exponents in further cases. Call a set of live states \emph{closed} if at each of its states some row is never absorbed, leaves the state with positive probability and crosses only to states of the set (Definition~\ref{qd:def-class}); inside a closed set play can cross from state to state for ever without risk of absorption. Theorem~\ref{qd:thm} (Section~\ref{ol:sec}) shows that every game with three players, two actions per player and state, any finite number $d$ of live states, terminal payoffs in $[0,1]^3$ and no closed set has, for every $\varepsilon\in(0,1)$ and each initial live state, a finite public controller whose profile tracks its own expected payoff and has regret at most $\varepsilon$ at every horizon $n\ge1548\,d^2\kappa^{-(2d+3)}\varepsilon^{-2}$; the constant does not depend on the payoff table. With one live state no set is closed, and Theorem~\ref{ol:thm} gives the horizon $688\,\kappa^{-3}\varepsilon^{-2}$ for every game with one live state, also with rows that are absorbed with probability below one; in one case of its proof we give no bound on the number of modes of the controller that is uniform over payoff tables. Neither theorem is used in the proof of Theorem~\ref{thm:A}. The exponent $2$ cannot be lowered: the game $G_1$ has one live state, and by the case $k=1$ of Theorem~\ref{thm:C}(a) every independent profile of $G_1$ needs a horizon of order $\varepsilon^{-2}$ (Corollary~\ref{ol:cor-sharp}). The games $G_k$ with $k\ge2$, among them $G_2$, have a closed set, and the absence of a closed set is not necessary for a horizon of order $\varepsilon^{-2}$ (Example~\ref{qd:ex-notnec}). For two live states, Theorem~\ref{cr:thm} (Section~\ref{cr:sec}) gives a horizon of order $\varepsilon^{-3}$ for every fixed game of the class of Theorem~\ref{thm:A} that has \emph{persistent crossings}: along some sequence of stationary discounted equilibria with discount factors tending to one, the probability of crossing in one date from each live state to the other stays bounded away from zero. Its profile is an independent profile of the public history that tracks its own expected payoff; it keeps real-valued records, and no controller size is claimed. Its constant depends on the game, through the limit of one such sequence of discounted equilibria and, in one case, the constant of Theorem~\ref{ol:thm} for a game with one live state built from it, and is not computed. The condition is sufficient and is not satisfied by every game of the class; $G_2$ does not satisfy it, so Theorem~\ref{cr:thm} gives no upper bound on the exponent $D$ of Theorem~\ref{thm:A}. The game $G_2^+$ of Section~\ref{cu:sec} has no persistent crossings either.

\paragraph{Fixed games with several live states.} Section~\ref{wg:sec} allows any finite number of live states. Call the \emph{native} of a player at a live state the least payoff to which the other two, randomizing independently, can hold it. If for every live state some positive weighting of the players makes no row raise the weighted sum of the natives, when absorption is paid and the live state reached is valued at its natives (Definition~\ref{wg:def-cond}), then Theorem~\ref{wg:thm} gives, for every small $\varepsilon$, a profile of the public history with regret at most $\varepsilon$ at every horizon $n\ge C_G\varepsilon^{-(\Upsilon+1)}$, whose honest averages are within $\varepsilon$ of the natives; here $\Upsilon=\Upsilon(G)$ is the largest number of states in a strongly connected component of the graph of moves without absorption between states with equal, nonzero natives, and $C_G$ depends on the game and is not computed. The games $G_k$ satisfy the condition with $\Upsilon=k$, so by Theorem~\ref{thm:C}, for each value of $\Upsilon$, the exponent $\Upsilon+1$ cannot be lowered for the games with that value; for an individual game it can be too large (Remark~\ref{wg:rem-sharp}). With two live states $\Upsilon\le2$, so every fixed game of the class of Theorem~\ref{thm:A} that satisfies the condition has a horizon of order at most $\varepsilon^{-3}$ (Corollary~\ref{wg:cor-two}); this is not a bound for the class and gives no upper bound on $D$. Two questions remain open: whether every fixed game of the class has a horizon of order $\varepsilon^{-3}$ for unrestricted play, and whether some fixed game of the class needs a larger order for unrestricted play. By Theorems~\ref{qd:thm}, \ref{wg:thm}, \ref{cr:thm} and~\ref{if:thm}, both questions concern only games of the class that have a closed set of live states, do not satisfy the weighted native condition, and satisfy neither the hypothesis of Theorem~\ref{cr:thm} nor that of Theorem~\ref{if:thm}.

\paragraph{Further results.} Appendix~\ref{dag:app} shows that in a family of reset games on a directed acyclic graph of live states the unrestricted exponents are set by the shortest route of singleton moves to a stop, not by the number of live states. Section~\ref{mom:sec} treats a different benchmark, in which regret must be small and the honest average must also be close to the profile's own eventual payoff: a horizon linear in $1/\varepsilon$ is possible for this benchmark exactly when some exact equilibrium has finite payoff-weighted expected absorption time, and the limit of $\varepsilon N$ is the least such time. This criterion uses payoff tracking and is kept apart from the regret-only horizons above. Appendix~\ref{if:app} gives a sufficient condition, a proper finite interface that satisfies a score condition, under which a game of the class with deterministic rows has a horizon of order at most $\varepsilon^{-3}$, with a profile whose public controller has countably many modes and a constant that depends on the game and on the interface; $G_2$ has no such interface. Appendix~\ref{ex:app} gives a game of the class, with live states $s$ and $t$, and a branch of stationary discounted equilibria along which the probability of joint absorption tends to zero, while every ordinary $10^{-9}$-equilibrium from $s$, in the units of its table, absorbs jointly with probability above $10^{-5}$; this limits one method of proof, keeping the absorption law of a discounted branch on a faster calendar, and it is not a horizon bound, since the game has an exact equilibrium with regret zero at every horizon. Appendix~\ref{fc:app} treats, for one game, one initial live state $u$ and one horizon $N$, the least number $\rho(u;N)$ such that some independent profile has regret at most $\rho(u;N)$ at every horizon $n\ge N$, in a class wider than that of Section~\ref{sec:model} (any finite numbers of players, live states and labels, terminal payoffs in $[-1,1]$): for rational data $\rho(u;N)$ is enclosed in intervals with rational end points of any prescribed width, a lower end point certified by quantifier elimination over finitely many horizons and an upper end point by a finite public controller whose regret is bounded at every horizon $n\ge N$ with the same $N$. The appendix gives no bound on the size of these computations, does not decide whether $\rho(u;N)$ equals a given number, gives no horizon bound, and no other result of the paper rests on it.

\paragraph{Version 1.3 and later work.} Version~1.3 of this work proved the qualitative existence of uniform approximate equilibria in the class of Theorem~\ref{thm:A}. A broader existence theorem, for all finite stochastic games with public states and realized actions, had been made public by Y.~O.~Schiffner shortly before version~1.3 appeared (\hyperlink{cite.schiffner2026lean}{Schiffner}, \hyperlink{cite.schiffner2026lean}{2026a}, \hyperlink{cite.schiffner2026paper}{2026b}). This revision studies what the existence assertion does not quantify. Section~\ref{sec:lit} gives the details and the dates, Section~\ref{sec:changes} lists the changes from version~1.3, which remains available as a separate record, Section~\ref{sec:changes11} lists the additions of version~1.1, and Section~\ref{sec:changes12} those of version~1.2.

\paragraph{Organization.} Section~\ref{sec:model} sets up the model. Section~\ref{sec:results} states the results for the fixed games. Section~\ref{sec:lit} relates them to earlier work. Section~\ref{sec:fixed} proves Theorems~\ref{thm:B} and~\ref{thm:C}. Section~\ref{poly:sec-main} states and proves Theorem~\ref{thm:A}. Section~\ref{ol:sec} gives quadratic horizons for games without a closed set of live states, among them every game with one live state; Section~\ref{cu:sec} gives a fixed game in which the triple stop is better for every player and the least horizon is of order $\varepsilon^{-3}$; Section~\ref{wg:sec} gives the bound from the weighted graph of the natives for any number of live states; and Section~\ref{cr:sec} gives the cubic horizon under persistent crossings. Section~\ref{mom:sec} treats the payoff-weighted criterion, Section~\ref{sec:code} the programs, Section~\ref{sec:limits} the limits of the results, Section~\ref{sec:changes} the changes from version~1.3, Section~\ref{sec:changes11} the changes in version~1.1 and Section~\ref{sec:changes12} those in version~1.2. The appendices contain the reset-DAG extension, the remaining parts of the proof of Theorem~\ref{thm:A}, the proofs of Theorems~\ref{qd:thm}, \ref{ol:thm} and~\ref{cr:thm}, the sufficient condition of a finite interface for games with deterministic rows (Appendix~\ref{if:app}), the example on a branch of discounted equilibria (Appendix~\ref{ex:app}), the proof of the lower bound for the game of Section~\ref{cu:sec} (Appendix~\ref{cu:app}), the proofs of Section~\ref{wg:sec} (Appendix~\ref{wg:app}) and certified intervals for the least regret from a given horizon (Appendix~\ref{fc:app}).

\section{Model}\label{sec:model}

\subsection{Games}\label{sep:sec-games}
A game has three players $i\in\{1,2,3\}$, a finite set of live (nonabsorbing) states, and at each live state $u$ a finite set $A_i(u)$ of \emph{literal actions}, or \emph{labels}, for each player. A \emph{row} at $u$ is an element $a=(a_1,a_2,a_3)$ of $A(u)=A_1(u)\times A_2(u)\times A_3(u)$. A mixed action of player $i$ at $u$ is a probability vector on $A_i(u)$, and a \emph{product} is a triple of mixed actions drawn independently. When row $a$ is played at $u$, play is absorbed with probability $e(u,a)$, and then a terminal payoff vector is drawn from a lottery; otherwise play moves to a live state $w$ with probability $P(w\mid u,a)$. A move to $w=u$ is a \emph{hold} and a move to another live state a \emph{cross}. Since no player acts after absorption, a lottery can be replaced by its mean for every question about expected payoffs; we write $R(u,a)$ for this mean when $e(u,a)>0$. In Theorem~\ref{thm:A} there are two live states, $|A_i(u)|=2$ for all $i$ and $u$, and $R(u,a)\in[0,1]^3$. In the fixed games of Section~\ref{sec:results} the live states are levels $1,\dots,k$, every player has the two labels $W$ (wait) and $Q$ (quit) at every level, all transitions are deterministic, and terminal payoffs lie in $[14,17]$.

The game is \emph{recursive}: every stage payoff before absorption is zero; after absorption with terminal vector $x$, the vector $x$ is paid in every later round; a play that is never absorbed pays zero in every round. The \emph{collapsed kernel} of a row $a$ at $u$ is the vector consisting of the probabilities $P(w\mid u,a)$ of the live states $w$ and the absorption probability $e(u,a)$. We write $\kappa=\kappa(G)$ for the least positive entry of the collapsed kernels of all rows of $G$. With two live states it is the least positive probability of a hold, a cross or an absorption. We write $\kappa_0(G)$ for the least positive absorption probability $e(u,a)$ of a row, and $\kappa_0(G)=1$ if no row can be absorbed; $\kappa(G)\le\kappa_0(G)$.

After each round every player observes the realized row and its realized outcome: the next live state, or absorption and the terminal vector. No player ever observes the mixed actions from which the labels were drawn. A \emph{public history} is a finite sequence of live states and realized rows, ending at a live state.

\subsection{Strategies and controllers}\label{sep:sec-strategies}\label{sec:terms}
A behavioral strategy of player $i$ assigns to every public history ending at a live state $u$ a mixed action on $A_i(u)$. A profile consists of one behavioral strategy for each player, and the three current labels are drawn independently given the public history. We write $\Sh$ for the set of these profiles. Lemma~\ref{sep:lem-kuhn} below shows that private seeds and private memory, held independently by the players, add nothing to $\Sh$ for the questions studied here. Profiles with correlation (a common or correlated seed, a public randomization device) are not considered in this paper. A profile is \emph{date-and-state} if each player's mixed action at date $t$ depends only on $t$ and on the current live state; we write $\Sds\subset\Sh$ for these profiles.

A \emph{finite public controller} consists of a finite set of \emph{modes}, an initial mode for each initial live state, an update rule that maps the current mode, the live state, the realized row and its realized outcome to the next mode, and for each mode and live state a product at that state. It defines a profile in $\Sh$; its \emph{size} is the number of modes. A profile of $\Sh$ can therefore be implemented by publicly observed bookkeeping alone.

Given a fixed profile, called \emph{honest}, the words honest probability, honest payoff and honest play refer to it. A \emph{unilateral deviation} of player $i$ replaces $i$'s strategy by an arbitrary strategy of $i$, which may use the whole public history, the horizon and $i$'s own randomization; the other two players, the \emph{peers}, keep theirs. The words \emph{actual}, \emph{real} and \emph{physical} refer to realized labels, realized moves and true absorption, as opposed to analytical quantities (prices, marks, comparison values) that appear in proofs and are never observed or paid.

\subsection{Payoffs, regret and horizons}\label{sep:sec-payoffs}
Dates are numbered $0,1,2,\dots$; the first $n$ rounds are those played at dates $0,\dots,n-1$. Let $\tau$ be the number of unpaid rounds: if the row played at date $\theta$ leads to absorption, then $\tau=\theta+1$; on a play that is never absorbed, $\tau=\infty$. Let $X_i$ be player $i$'s realized terminal payoff, with $X_i=0$ on a play that is never absorbed. The average of the first $n$ stage payoffs is $X_i(1-\tau/n)^+$. This is the convention of version~1.3: absorption at the end of stage $\theta$ gives the average $((n-\theta-1)^+/n)\,X_i$. From an initial live state $u$ let
\[
\gamma^i_n(u;\sigma)=\E_\sigma\bigl[X_i(1-\tau/n)^+\bigr],\qquad \gamma^i(u;\sigma)=\E_\sigma X_i ;
\]
$\gamma^i$ is the \emph{ordinary} (eventual) payoff. We omit $u$ when it is fixed.

\begin{definition}\label{sep:def-regret}
The \emph{horizon-$n$ regret} of a profile $\sigma$ from $u$ is
\[
R_n(u;\sigma)=\max_i\Bigl(\sup_{\sigma'_i}\gamma^i_n(u;\sigma'_i,\sigma_{-i})-\gamma^i_n(u;\sigma)\Bigr),
\]
where the supremum runs over all strategies of player $i$. The \emph{ordinary regret} $R(u;\sigma)$ is defined in the same way with $\gamma$ in place of $\gamma_n$, and $\sigma$ is an \emph{ordinary $\varepsilon$-equilibrium} from $u$ if $R(u;\sigma)\le\varepsilon$. The profile is a \emph{uniform $\varepsilon$-equilibrium} from $u$ if there is $N$ with $R_n(u;\sigma)\le\varepsilon$ for every $n\ge N$. We write $N(u;\sigma,\varepsilon)$ for the least such $N$ (and $\infty$ if there is none). For a set $\Sigma$ of profiles let
\[
N_\Sigma(u;\varepsilon)=\inf_{\sigma\in\Sigma}N(u;\sigma,\varepsilon),\qquad
\Del_\Sigma(u;\varepsilon)=\inf\bigl\{\E_\sigma\tau:\ \sigma\in\Sigma\ \text{an ordinary $\varepsilon$-equilibrium from $u$}\bigr\},
\]
with $\E_\sigma\tau=\infty$ allowed. We write $\Nh=N_{\Sh}$, $\Nds=N_{\Sds}$, and similarly for $\Del$.
\end{definition}

No payoff target is imposed in these quantities. A uniform $\varepsilon$-equilibrium in the sense of Definition~\ref{sep:def-regret} is a uniform $\varepsilon$-equilibrium in the sense of version~1.3 (its Definition~3). Two elementary facts are used throughout.

\begin{lemma}\label{sep:lem-identity}
For every profile, every player $i$ and every $n\ge1$,
\[
n\bigl(\gamma^i(\sigma)-\gamma^i_n(\sigma)\bigr)=\E_\sigma\bigl[X_i\min(n,\tau)\bigr]\ \ge0 .
\]
Consequently, for every profile $\sigma$ and every $n$,
$R_n(\sigma)\le R(\sigma)+\max_i\E_\sigma[X_i\min(n,\tau)]/n$, and $\gamma^i_n(\sigma)\to\gamma^i(\sigma)$ as $n\to\infty$.
\end{lemma}

\begin{proof}
On every play $X_i-X_i(1-\tau/n)^+=X_i\min(\tau,n)/n$, also when $\tau=\infty$, where both sides vanish. Taking expectations gives the identity; it is nonnegative because $X_i\ge0$. Applied to a deviation it gives $\gamma^i_n(\sigma'_i,\sigma_{-i})\le\gamma^i(\sigma'_i,\sigma_{-i})\le\gamma^i(\sigma)+R(\sigma)$, and applied to $\sigma$ it gives the bound on the honest deficit. The limit follows by dominated convergence.
\end{proof}

In particular every uniform $\varepsilon$-equilibrium is an ordinary $\varepsilon$-equilibrium: for a fixed deviation both $\gamma^i_n(\sigma'_i,\sigma_{-i})$ and $\gamma^i_n(\sigma)$ converge to the ordinary payoffs.

\paragraph{Scale.} Multiplying all terminal payoffs by $c>0$ multiplies every payoff, every regret and every tolerance by $c$, and leaves the kernel unchanged. The fixed games of Section~\ref{sec:results} have terminal payoffs in $[14,17]$; dividing by $17$ places them in $[0,1]$, and a tolerance $\varepsilon$ in the units of the table is the tolerance $\varepsilon/17$ after this normalization. Exponents are not affected, only constants.

\subsection{Private seeds}\label{sep:sec-kuhn}

\begin{lemma}[private seeds]\label{sep:lem-kuhn}
Let each player $i$ draw a private seed $\omega_i$, independently across players, and play a pure strategy $s_i(\omega_i,\cdot)$ of the public history. Then there is a profile $\beta\in\Sh$ such that for every player $j$ and every strategy $\sigma'_j$ of $j$ the profiles $(\sigma'_j,s_{-j})$ and $(\sigma'_j,\beta_{-j})$ induce the same distribution of plays. In particular the horizon-$n$ and ordinary payoffs of all such profiles coincide, and so do $N(\cdot,\varepsilon)$ and the ordinary regrets.
\end{lemma}

\begin{proof}
Every player observes all realized actions and states, so each player has perfect recall and the only private information of a player is its own seed. By Kuhn's theorem (\hyperlink{cite.kuhn1953}{Kuhn}, \hyperlink{cite.kuhn1953}{1953}), in the form of \hyperlink{cite.aumann1964}{Aumann} (\hyperlink{cite.aumann1964}{1964}) for infinite multistage games with perfect recall, every mixed strategy $s_i$ has an outcome-equivalent behavioral strategy $\beta_i$ of the public history; the equivalence holds against every strategy profile of the others. Apply this to the two peers of $j$.
\end{proof}

\begin{remark}\label{sep:rem-kuhn}
Lemma~\ref{sep:lem-kuhn} shows that results for $\Sh$ cover every independent profile, with or without private memory. It does not transfer to $\Sds$: a mixture of pure date-and-state plans has a behavioral representation that in general depends on the player's own past actions, so it need not lie in $\Sds$. No bound in this paper is claimed for such mixtures.
\end{remark}

\section{Results for the fixed games}\label{sec:results}

\subsection{The games \texorpdfstring{$G_k$}{G\_k}}\label{sep:sec-game}
Fix $k\ge1$ and $L=16$. The game $G_k$ has three players, indexed cyclically ($i+3=i$), live levels $1,\dots,k$, and the labels $W$ and $Q$ for every player at every level. Transitions are deterministic:
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item if all three play $W$, play moves to level~$1$ (a \emph{reset});
\item if exactly one player plays $Q$ (a \emph{singleton}), play moves from level $j<k$ to level $j+1$ (a \emph{singleton advance}); at level $k$ it is absorbed with payoff $(L,L,L)$ (a \emph{singleton stop});
\item if exactly the two players $i$ and $i+1$ play $Q$, play is absorbed with payoff $L+1$ to $i$, $L-2$ to $i+1$ and $L$ to the third player $i+2$;
\item if all three play $Q$, play is absorbed with payoff $L-1$ to all.
\end{itemize}
Absorption with two or three $Q$'s is a \emph{joint stop}. All terminal payoffs lie in $[L-2,L+1]=[14,17]$; the payoffs of a singleton stop sum to $3L$, those of a pair stop to $3L-1$ and those of the triple stop to $3L-3$. Live rounds, including the round in which play is absorbed, pay zero, and a play that is never absorbed pays zero. Table~\ref{tab:game} gives all sixteen rows of $G_2$; it is the content of the data file \texttt{two\_state\_game.json} of Section~\ref{sec:code}, in which players are numbered $0,1,2$ and the labels $W,Q$ are written $0,1$.

\begin{table}[ht]
\centering
\caption{The game $G_2$: outcome of each row at each level. ``Live, to $j$'' means that play moves to level $j$; a vector is the terminal payoff of an absorbing row, in the order of players $1,2,3$.}\label{tab:game}
\begin{tabular}{ccc}
\toprule
Labels of players $1,2,3$ & at level 1 & at level 2\\
\midrule
$W\,W\,W$ & live, to $1$ & live, to $1$\\
$W\,W\,Q$ & live, to $2$ & $(16,16,16)$\\
$W\,Q\,W$ & live, to $2$ & $(16,16,16)$\\
$W\,Q\,Q$ & $(16,17,14)$ & $(16,17,14)$\\
$Q\,W\,W$ & live, to $2$ & $(16,16,16)$\\
$Q\,W\,Q$ & $(14,16,17)$ & $(14,16,17)$\\
$Q\,Q\,W$ & $(17,14,16)$ & $(17,14,16)$\\
$Q\,Q\,Q$ & $(15,15,15)$ & $(15,15,15)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statements}\label{kst:sec-statements}

\begin{mainthm}[$k$ live levels]\label{thm:C}
For every $k\ge1$ there are constants $0<c_k<C_k$ and $\varepsilon_k>0$ such that for every $\varepsilon\in(0,\varepsilon_k]$ and each initial level of $G_k$, with $\varepsilon$ measured in the units of the payoffs of $G_k$:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $c_k\varepsilon^{-k}\le\Del_{\rm hist}(\varepsilon)\le C_k\varepsilon^{-k}$ and $c_k\varepsilon^{-(k+1)}\le\Nh(\varepsilon)\le C_k\varepsilon^{-(k+1)}$;
\item $c_k\varepsilon^{-(2^k-1)}\le\Del_{\rm ds}(\varepsilon)\le C_k\varepsilon^{-(2^k-1)}$ and $c_k\varepsilon^{-2^k}\le\Nds(\varepsilon)\le C_k\varepsilon^{-2^k}$.
\end{enumerate}
In both parts the deviations are arbitrary strategies of the full history. The upper bounds in (a) are attained by one profile whose public controller has $2k$ modes (the level and one bit); for every $\varepsilon\in(0,1]$ it has ordinary regret at most $\varepsilon/4$, expected delay at most $k(4/\varepsilon)^k$, and regret at most $\varepsilon$ at every horizon $n\ge\frac{64}{3}k4^k\varepsilon^{-(k+1)}$. The upper bounds in (b) are attained by a profile in which every player uses a fixed probability of $Q$ at each level. The lower bounds in (a) hold for every independent profile, including profiles with private seeds and private memory (Lemma~\ref{sep:lem-kuhn}).
\end{mainthm}

Theorem~\ref{thm:B} is the case $k=2$. For $k=1$ the two rows coincide ($2^1=1+1$). Theorem~\ref{thm:C} is proved in Section~\ref{sec:fixed}; the reset-DAG extension of part~(a) is Theorem~\ref{dag:thm} in Appendix~\ref{dag:app}.

\begin{remark}[scope]\label{sep:rem-scope}
The same game gives both rows. The bit of the first row is a function of the public history. The lower bounds hold against deviations that use the whole realized history. Part~(a) covers every independent profile, including profiles with private seeds and private memory; correlated profiles are not covered. Part~(b) concerns profiles whose mixed actions depend only on the date and the current state; it says nothing about mixtures of such plans held as private seeds (Remark~\ref{sep:rem-kuhn}), nor about other bounded memories. We do not claim that the bit must be public, that observation of past actions is indispensable, or that one bit is the least memory that attains the first row. The rates are proved for this family of games only; Section~\ref{cu:sec} gives one further fixed game, $G_2^+$, whose unrestricted order is also $\varepsilon^{-3}$. For $k=2$ the game bears on the exponent $D$ of Theorem~\ref{thm:A}. After division of the payoffs by $17$, $G_2$ lies in the class of Theorem~\ref{thm:A} with $\kappa=1$ (its kernel is deterministic). For $\varepsilon<17$, the profile that Theorem~\ref{thm:A} gives for the normalized game at tolerance $\varepsilon/17$ is an independent profile with a finite public controller, hence in $\Sh$, and in the units of Table~\ref{tab:game} its regret is at most $\varepsilon$ at every horizon $n\ge C(\varepsilon/17)^{-D}$. So $\Nh(\varepsilon)\le17^DC\varepsilon^{-D}$, and the lower bound $\Nh(\varepsilon)\ge c_2\varepsilon^{-3}$ of part~(a), valid for all small $\varepsilon$, forces $D\ge3$. In the same way $G_1$, with payoffs divided by $17$, lies in the class of Theorem~\ref{poly:thm-onelive} with $\kappa=1$, and part~(a) for $k=1$ forces the exponent of that theorem to satisfy $D_1\ge2$ (Corollary~\ref{ol:cor-sharp}). Theorem~\ref{thm:B} gives no upper bound on $D$, and we do not claim that the general bound is cubic. Theorem~\ref{cr:thm} gives a horizon of order $\varepsilon^{-3}$ only for games with persistent crossings, and neither $G_2$ nor $G_2^+$ has them (Propositions~\ref{cr:prop-G2} and~\ref{cu:prop-outside}(c)); nor does $G_2$ have a proper finite interface in the sense of Appendix~\ref{if:app} (Proposition~\ref{if:prop-g2}), and since its two levels form a closed set of live states, Theorem~\ref{qd:thm} does not apply to it. $G_2$ satisfies the weighted native condition of Section~\ref{wg:sec} with $\Upsilon(G_2)=2$, so Theorem~\ref{wg:thm} gives an upper bound of order $\varepsilon^{-3}$ for $G_2$, with a constant that depends on $G_2$; this is the order of part~(a), and it gives no upper bound on $D$. For $k\ge3$ the games have $k$ live states. The constants $c_k$, $C_k$ (except the explicit upper bounds for the one-bit profile) and $\varepsilon_k$ are not computed. Since $\Sds\subset\Sh$, $\Nh(\varepsilon)\le\Nds(\varepsilon)$ for every $\varepsilon$; the separation is a statement about orders as $\varepsilon\downarrow0$.
\end{remark}

\begin{remark}[the separation is asymptotic]\label{sep:rem-numbers}
For $k=2$ we computed, for some explicit profiles, the least $N$ such that the profile has regret at most $\varepsilon$ at every horizon $n\ge N$: exact regrets in rational arithmetic below a certified cutoff, and the bound of Lemma~\ref{sep:lem-identity} beyond it. These are values for single profiles and say nothing about the least horizon over all profiles. Appendix~\ref{fc:app} shows how the least regret over all profiles from a given horizon on can be enclosed in certified intervals; nothing has been computed with it for the games $G_k$. The one-bit profile of Proposition~\ref{sep:prop-onebit} with $p=\varepsilon/4$ has least $N$ equal to $2992$, $9861$, $23045$ and $44592$ from level~1 (and $2688$, $9152$, $21760$, $42560$ from level~2) at $\varepsilon=1/2,1/3,1/4,1/5$; the values $N\varepsilon^3$ lie between $336$ and $374$. Stationary date-and-state profiles in which all three players quit with probability $r_1$ at level~1 and $r_2$ at level~2 have least $N$ equal to $25$, $64$ and $149$ from level~1 at $\varepsilon=1/2,1/3,1/4$, with $(r_1,r_2)=(1/3,1/3)$, $(1/4,1/4)$, $(1/7,1/4)$; these are profiles of a grid with small certified cutoffs (the smallest at $\varepsilon=1/2$ and $1/4$, the second smallest at $\varepsilon=1/3$), not the profiles with the least $N$: on the same grid $(r_1,r_2)=(1/5,1/3)$ has least $N$ equal to $63$ at $\varepsilon=1/3$, and $(1/6,1/4)$ has least $N$ equal to $125$ at $\varepsilon=1/4$. In floating-point computations, the profile of each family with the smallest certified cutoff on a grid of parameters has least $N$ about $59\,167$, $195\,871$ and $459\,294$ at $\varepsilon=1/8,1/12,1/16$ for the one-bit family ($N\varepsilon^3\approx112$ to $116$), and about $1\,463$, $6\,147$ and $19\,338$ for the stationary family ($N\varepsilon^4\approx0.30$ at $\varepsilon=1/12$ and $1/16$). At each tolerance at which both families were computed ($1/2,1/3,1/4,1/8,1/12,1/16$) the computed stationary profile has the shorter horizon, and stationary profiles with shorter horizons than the selected ones exist. By Theorem~\ref{thm:B} the one-bit construction has the shorter horizon at small enough tolerances; for the profiles computed here this happens only below $1/16$, and we do not estimate where. None of this contradicts Theorem~\ref{thm:B}: at moderate tolerances the unrestricted profiles with the shortest horizons are simply not the one-bit construction, which is designed for the order of growth. The exact values are computed by the program \nolinkurl{check_fixed_game_least_horizons.py} and the floating-point values by \nolinkurl{check_family_horizons_float.py} of Section~\ref{sec:code}; the one-bit values at $\varepsilon=1/2$ and $1/3$ are also recomputed by \nolinkurl{fixed_game_independent_check.py}.
\end{remark}

\subsection{The general bound}\label{sep:sec-general}
Theorem~\ref{thm:A} is stated formally as Theorem~\ref{poly:thm-main} in Section~\ref{poly:sec-main}, together with Theorem~\ref{poly:thm-onelive}, the one-live-state statement on which it depends (Section~\ref{poly:sec-onelive}). Its two conclusions together give a uniform $\varepsilon$-equilibrium whose horizon and controller size are polynomial in $1/\varepsilon$ and $1/\kappa$: by Lemma~\ref{sep:lem-identity}, regret at every large horizon is the same as small ordinary regret together with a small honest deficit $\E[X_i\min(n,\tau)]/n$. The profile is constructed separately for each tolerance and each initial live state. Sections~\ref{ol:sec}, \ref{wg:sec} and~\ref{cr:sec} give horizons with explicit exponents: of order $\varepsilon^{-2}$, with a constant that depends only on the number of live states and on $\kappa$, for every game without a closed set of live states (Theorem~\ref{qd:thm}), in particular for every game with one live state (Theorem~\ref{ol:thm}); of order $\varepsilon^{-(\Upsilon+1)}$, with a constant that depends on the game, for fixed games with any number of live states that satisfy the weighted native condition, where $\Upsilon$ is the largest number of states in a strongly connected component of a graph of states with equal natives (Theorem~\ref{wg:thm}); this exponent cannot be lowered for the games with a given $\Upsilon$, but can be too large for a given game (Remark~\ref{wg:rem-sharp}); and of order $\varepsilon^{-3}$ for the fixed games of the class with persistent crossings (Theorem~\ref{cr:thm}). Section~\ref{cu:sec} gives a second fixed game of the class whose least horizon is of order $\varepsilon^{-3}$.

\section{Relation to earlier work}\label{sec:lit}

\paragraph{Existence.} The uniform value exists in two-player zero-sum stochastic games (\hyperlink{cite.mertensneyman1981}{Mertens and Neyman}, \hyperlink{cite.mertensneyman1981}{1981}). Uniform equilibrium payoffs exist in two-player stochastic games (\hyperlink{cite.vieille2000}{Vieille}, \hyperlink{cite.vieille2000}{2000}), in three-player absorbing games, that is, with one live state (\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}), and in two-player games with two nonabsorbing states (\hyperlink{cite.solan2000}{Solan}, \hyperlink{cite.solan2000}{2000}). Quitting games (\hyperlink{cite.solanvieille2001}{Solan and Vieille}, \hyperlink{cite.solanvieille2001}{2001}; \hyperlink{cite.simon2012}{Simon}, \hyperlink{cite.simon2012}{2012}) and the three-player quitting game of \hyperlink{cite.ftv1997}{Flesch et~al.} (\hyperlink{cite.ftv1997}{1997}), which has no stationary $\varepsilon$-equilibrium for small $\varepsilon$, show that stationary profiles do not suffice in general; see also \hyperlink{cite.ftv1996}{Flesch et~al.} (\hyperlink{cite.ftv1996}{1996}) and \hyperlink{cite.hansenraskin}{Hansen and Raskin} (\hyperlink{cite.hansenraskin}{2019}). \hyperlink{cite.sss2025}{Solan and Vieille} (\hyperlink{cite.sss2025}{2026}) study positive recursive absorbing games with one nonabsorbing state and a nonrectangular absorption structure. \hyperlink{cite.neyman2026}{Neyman} (\hyperlink{cite.neyman2026}{2026}) proves the existence of lim-average equilibria when mixed actions are observable, a different monitoring assumption. \hyperlink{cite.sst2026}{Simon et~al.} (\hyperlink{cite.sst2026}{2026}) study multiplayer stopping games with an exogenous filtration. \hyperlink{cite.cowgill}{Cowgill} (\hyperlink{cite.cowgill}{2026a}) characterizes the failure of existence of uniform equilibrium payoffs in finite stochastic games with public monitoring by finite certificates made of rational piecewise-polynomial prices; this characterization is qualitative. \hyperlink{cite.solanvieille2015}{Solan and Vieille} (\hyperlink{cite.solanvieille2015}{2015}) survey the field.

\paragraph{Version 1.3 and Schiffner's theorem.} After we published version~1.3 of this work (\hyperlink{cite.atashbarv13}{Atashbar}, \hyperlink{cite.atashbarv13}{2026a}) on GitHub and Zenodo on 13 December 2026, US Eastern time (14 December 2026 in UTC), we noticed that on 12 December 2026 Yannik Ole Schiffner had made public a Lean~4 formalization of a proof that every finite stochastic game with public states and realized actions has a uniform equilibrium payoff from every initial state (\hyperlink{cite.schiffner2026lean}{Schiffner}, \hyperlink{cite.schiffner2026lean}{2026a}); the accompanying paper is \hyperlink{cite.schiffner2026paper}{Schiffner} (\hyperlink{cite.schiffner2026paper}{2026b}). His release came before version~1.3. The existence proof of version~1.3 was developed independently and does not use Schiffner's result; this is not a claim of earlier release. Both settings let players see realized actions without seeing the probabilities used to draw them, and in both the players randomize independently without a correlation device. Schiffner's theorem is broader: it allows any finite numbers of players, states and actions and bounded signed stage payoffs, and it subsumes the qualitative existence conclusion of version~1.3 (each absorbing row of a game of version~1.3 can be routed to an absorbing state that pays the row's mean prize in every later round). The statement of the formalized theorem asserts that a suitable horizon exists and does not bound it. This revision studies what the existence assertion does not quantify: the sufficient horizon and memory in the two-live-state class, and sharp separations in fixed games. A note of E.~Gershuni of 12 December 2026, labelled by its author an unformalized proof draft, gives a proof that uniform equilibrium payoffs exist in recursive games with any finite numbers of players and states and terminal payoffs in a bounded nonnegative interval in which no end component properly contains another (\hyperlink{cite.gershuni2026}{Gershuni}, \hyperlink{cite.gershuni2026}{2026a}); it covers part of the class of version~1.3 and is qualitative.

\paragraph{Clocks and memory.} In the zero-sum Big Match, strategies that depend only on the date, or only on a finite memory, guarantee nothing, while the date together with one bit of memory gives $\varepsilon$-optimal strategies (\hyperlink{cite.hin2023}{Hansen et~al.}, \hyperlink{cite.hin2023}{2023}); \hyperlink{cite.hin2021}{Hansen et~al.} (\hyperlink{cite.hin2021}{2021}) treat absorbing games with a clock and two bits of memory, and \hyperlink{cite.hik2016}{Hansen et~al.} (\hyperlink{cite.hik2016}{2016}) give $\varepsilon$-optimal strategies of the Big Match in small space. \hyperlink{cite.hin2025}{Hansen et~al.} (\hyperlink{cite.hin2025}{2025}) show that in two-player zero-sum stochastic games uniform $\varepsilon$-optimal strategies need at most $O(\log n)$ memory states in the first $n$ stages, and that in the Big Match no strategy of player~1 with a finite public memory guarantees more than $\varepsilon$. Theorem~\ref{thm:B} is related to this theme but differs in three ways: it concerns Nash regret at finite horizons rather than a zero-sum guarantee; date-and-state play does attain small regret in $G_2$, and the difference lies in the rate ($\varepsilon^{-4}$ against $\varepsilon^{-3}$); and it is proved for one constructed game. We do not present ``one bit beats the clock'' as a new phenomenon in general. \hyperlink{cite.bit2024}{Bose et~al.} (\hyperlink{cite.bit2024}{2024}) study the complexity of $\varepsilon$-Nash equilibria with bounded memory in partial-information games, and \hyperlink{cite.bht2026}{Brice et~al.} (\hyperlink{cite.bht2026}{2026}) decide the existence of constrained approximate equilibria of concurrent stopping games in exponential time. Earlier papers in the present series study date-and-state profiles in stopping-type games, which under a uniform minorization condition can be compressed to a deadline of at most $C\varepsilon^{-2}$ dates with explicit $C$ (\hyperlink{cite.atashbar2026calendars}{Atashbar}, \hyperlink{cite.atashbar2026calendars}{2026c}); the approximation of every profile of a public recursive game by a finite public controller, without a bound on its size or on its settlement date (\hyperlink{cite.atashbar2026finitememory}{Atashbar}, \hyperlink{cite.atashbar2026finitememory}{2026b}), whose punishment by independent opponents, attribution of a rare history to a deviator, continuations that never absorb and evaluation of finite controllers are used in Appendix~\ref{fc:app}, there for the regret at every horizon from a fixed one; and the numbers of public cues and of private clock states needed for targeted equilibria of quitting games (\hyperlink{cite.atashbar2026publicstate}{Atashbar}, \hyperlink{cite.atashbar2026publicstate}{2026e}, \hyperlink{cite.atashbar2026private}{2026d}). None of them treats the three-player two-live-state class or the separations of Theorems~\ref{thm:B} and~\ref{thm:C}. The attribution of a rare public history to a deviator goes back to \hyperlink{cite.alon2024}{Alon et~al.} (\hyperlink{cite.alon2024}{2024}); the rule with one account per player of \hyperlink{cite.atashbar2026deviator}{Atashbar} (\hyperlink{cite.atashbar2026deviator}{2026f}) also gives the attribution lemma of Appendix~\ref{fc:app}.

\paragraph{Horizon bounds for fixed games.} In an ordinary quitting game there is one live state, each player has one action that keeps play at the live state and finitely many quit actions, and play is absorbed with certainty as soon as some player quits. For these games a note of B.~Cowgill (\hyperlink{cite.cowgill2026calendars}{Cowgill}, \hyperlink{cite.cowgill2026calendars}{2026b}) shows that every payoff that is attainable as a uniform equilibrium payoff of a game with $m$ players and payoffs of range one is attained by profiles that are active on $O(m^2/\varepsilon)$ dates and have regret at most $\varepsilon$ against every unilateral deviation at every horizon $N\ge Cm^2/\varepsilon^2$, with constants that do not depend on the payoff table; for three players such a payoff exists by \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}). The note contains the upper bound of order $\varepsilon^{-2}$ for the game $G_1$, an ordinary quitting game whose lower bound is the case $k=1$ of Theorem~\ref{thm:C}(a). Theorem~\ref{ol:thm} gives, for every game with three players, two labels per player and one live state, a profile that tracks its own expected payoff and has regret at most $\varepsilon$ at every horizon $n\ge688\,\kappa_0^{-3}\varepsilon^{-2}$, where $\kappa_0=\kappa_0(G)$ is the least positive absorption probability of a row (Section~\ref{sep:sec-games}; in an ordinary quitting game $\kappa_0=1$); its constant also does not depend on the payoff table. So on ordinary quitting games with three players, one quit action per player and terminal payoffs in $[0,1]$ both give horizons of order $\varepsilon^{-2}$ with constants that do not depend on the payoff table: the note for every payoff that is attainable as a uniform equilibrium payoff, with any number of players and quit actions, and Theorem~\ref{ol:thm} for a profile that tracks its own payoff, which is not prescribed in advance; the note also bounds the number of active dates of its profiles uniformly over payoff tables, while for the controller of Theorem~\ref{ol:thm} we give no bound on the number of modes that is uniform over payoff tables in the cyclic case (Remark~\ref{ol:rem-uniform}). Theorem~\ref{ol:thm} also covers games with one live state in which several action profiles keep play at the live state and rows that are absorbed with a probability below one, and Theorem~\ref{qd:thm} covers games with several live states and no closed set of live states. A note of E.~Gershuni bounds the number of dates of finite calendars in four-player quitting games under nondegeneracy conditions by a polylogarithmic function of $1/\varepsilon$ (\hyperlink{cite.gershuni2026calendars}{Gershuni}, \hyperlink{cite.gershuni2026calendars}{2026b}); it concerns the length of a calendar, not the horizon of a uniform $\varepsilon$-equilibrium. Absorption paths (\hyperlink{cite.akrs2024}{Ashkenazi-Golan et~al.}, \hyperlink{cite.akrs2024}{2024}) describe the play of a quitting game by the cumulative probability of absorption in past play instead of the number of rounds, so their time parameter does not measure the horizon.

\paragraph{Graph conditions and several live states.} Conditions on the transition structure appear in existence results for recursive absorbing games; for instance \hyperlink{cite.sss2025}{Solan and Vieille} (\hyperlink{cite.sss2025}{2026}) use the connected components of the nonabsorbing action profiles at the single nonabsorbing state. Theorem~\ref{qd:thm} uses a condition on the transitions between live states and bounds the horizon. A note of B.~Cowgill (\hyperlink{cite.cowgill2026departures}{Cowgill}, \hyperlink{cite.cowgill2026departures}{2026d}) treats several live states when every stationary product of rows that are never absorbed is irreducible, together with a condition on departures, and gives a deadline bounded by a polynomial in the inverse tolerance that depends on the game; its hypothesis requires that play without absorption communicates between the live states, while Theorem~\ref{qd:thm} excludes closed sets of live states. For one live state, horizons of order $\varepsilon^{-2}$ for ordinary quitting games are in \hyperlink{cite.cowgill2026calendars}{Cowgill} (\hyperlink{cite.cowgill2026calendars}{2026b}) (see above), and date-and-state profiles of stopping-type games are compressed to a deadline of order $\varepsilon^{-2}$ under a minorization condition in \hyperlink{cite.atashbar2026calendars}{Atashbar} (\hyperlink{cite.atashbar2026calendars}{2026c}). A note of B.~Cowgill (\hyperlink{cite.cowgill2026ceilings}{Cowgill}, \hyperlink{cite.cowgill2026ceilings}{2026e}) characterizes the existence of uniform equilibrium payoffs through continuations on strongly connected sets of states that are capped by the players' min-max levels; Theorem~\ref{wg:thm} bounds the horizon through the strongly connected components of a graph of states with equal natives, under a weighted condition on the natives.

\paragraph{A second fixed game.} The game $G_2$ of Theorem~\ref{thm:C} already needs a horizon of order $\varepsilon^{-3}$. The game $G_2^+$ of Section~\ref{cu:sec} has the transitions of $G_2$ and needs the same order although the triple stop gives every player more than the limit of the ordinary $\varepsilon$-equilibrium payoffs, and its lower bound is obtained from the regrets at three finite horizons.

\paragraph{Discounted equilibria and uniform play.} Stationary discounted equilibria exist in every finite stochastic game (\hyperlink{cite.fink1964}{Fink}, \hyperlink{cite.fink1964}{1964}; \hyperlink{cite.takahashi1964}{Takahashi}, \hyperlink{cite.takahashi1964}{1964}); limits of them as the discount factor tends to one are the starting point of the existence proof of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}), and Theorem~\ref{cr:thm} starts from them in the same way. That limits of discounted equilibria can fail to describe the uniform equilibria of a non-zero-sum stochastic game goes back to \hyperlink{cite.sorin1986}{Sorin} (\hyperlink{cite.sorin1986}{1986}): in his two-player absorbing game the equilibrium payoffs of the discounted and of the finitely repeated games reduce to one payoff vector, and the uniform equilibrium payoffs are disjoint from it. Notes of B.~Cowgill give games with one live state in which profiles built from stationary discounted equilibria are not uniform approximate equilibria (\hyperlink{cite.cowgill2026discounted}{Cowgill}, \hyperlink{cite.cowgill2026discounted}{2026c}). The example of Appendix~\ref{ex:app} has two live states and concerns the absorption law rather than the payoff: along a branch of stationary discounted equilibria joint absorption vanishes, while every ordinary $10^{-9}$-equilibrium from its live state $s$, in the units of its table, absorbs jointly with probability above $10^{-5}$.

\paragraph{Horizons and patience in zero-sum games.} For zero-sum concurrent reachability games, value iteration and strategy iteration need a number of iterations that is doubly exponential in the number of positions for a nontrivial approximation of the value (\hyperlink{cite.him2010}{Hansen et~al.}, \hyperlink{cite.him2010}{2010}), and $\varepsilon$-optimal strategies may need doubly exponential patience (\hyperlink{cite.hkm2009}{Hansen et~al.}, \hyperlink{cite.hkm2009}{2009}; \hyperlink{cite.chij2015}{Chatterjee et~al.}, \hyperlink{cite.chij2015}{2015}); \hyperlink{cite.chij2015}{Chatterjee et~al.} (\hyperlink{cite.chij2015}{2015}) also treat stationary $\varepsilon$-Nash strategies. These bounds grow with the numbers of states and actions. Theorem~\ref{thm:A} fixes these numbers and bounds the horizon in terms of $1/\varepsilon$ and $1/\kappa$ only; it does not extend to more states or actions, and it is not polynomial in the bit size of $\kappa$.

\paragraph{Semialgebraic methods.} The asymptotic theory of stochastic games uses the semialgebraic structure of the discounted value (\hyperlink{cite.bewleykohlberg1976}{Bewley and Kohlberg}, \hyperlink{cite.bewleykohlberg1976}{1976}; \hyperlink{cite.neyman2003}{Neyman}, \hyperlink{cite.neyman2003}{2003}; \hyperlink{cite.bgv2015}{Bolte et~al.}, \hyperlink{cite.bgv2015}{2015}). The proof of Theorem~\ref{thm:A} uses the same kind of structure in a different way: the least clock that certifies a fixed-dimensional witness is a semialgebraic function of the tolerance, and such a function grows at most polynomially (\hyperlink{cite.bcr1998}{Bochnak et~al.}, \hyperlink{cite.bcr1998}{1998}).

\paragraph{Computing the least regret.} Algorithms that compute uniformly $\varepsilon$-optimal strategies of two-player zero-sum stochastic games, and uniform $\varepsilon$-equilibria in some classes of non-zero-sum games, are given by \hyperlink{cite.solanvieille2010}{Solan and Vieille} (\hyperlink{cite.solanvieille2010}{2010}); exact algorithms for the values of zero-sum stochastic games are in \hyperlink{cite.hklmt2011}{Hansen et~al.} (\hyperlink{cite.hklmt2011}{2011}) and \hyperlink{cite.oliubarton2021}{Oliu-Barton} (\hyperlink{cite.oliubarton2021}{2021}). For multiplayer stochastic games, the existence of a Nash equilibrium with a constraint on the payoffs can be undecidable (\hyperlink{cite.ummelswojtczak2011}{Ummels and Wojtczak}, \hyperlink{cite.ummelswojtczak2011}{2011}), and verifying that a given profile is a Nash equilibrium of a finite-horizon game is EXPTIME-complete (\hyperlink{cite.rajasekaranvardi2026}{Rajasekaran and Vardi}, \hyperlink{cite.rajasekaranvardi2026}{2026}). In ordinary quitting games, the least terminal regret over controllers with a bounded number of private states is computable (\hyperlink{cite.cowgill2026computable}{Cowgill}, \hyperlink{cite.cowgill2026computable}{2026g}), and explicit finite families of independent timing laws approximate the least terminal regret of four-player quitting games with an error bound that is uniform in the payoff table (\hyperlink{cite.gershuni2026portfolio}{Gershuni}, \hyperlink{cite.gershuni2026portfolio}{2026c}). A note of B.~Cowgill (\hyperlink{cite.cowgill2026priors}{Cowgill}, \hyperlink{cite.cowgill2026priors}{2026f}) uses the compactness of the space of profiles and finite sets of horizons to express the limiting uniform regret. Appendix~\ref{fc:app} concerns the least regret over all horizons from a given horizon on, in games with any finite numbers of players and live states and signed terminal payoffs: it gives certified intervals of any prescribed width, by real quantifier elimination (\hyperlink{cite.bcr1998}{Bochnak et~al.}, \hyperlink{cite.bcr1998}{1998}) on finite windows of horizons and by finite public controllers at the same horizon; it does not decide equality and gives no bound on the running time.

\section{Proofs for the fixed games}\label{sec:fixed}

Throughout this section $k\ge1$ is fixed, the game is $G_k$, and quantities written with an index $k$ depend only on $k$. Players are indexed modulo $3$. For a profile $\sigma$, called honest, and a live public history $h$, let $p_i(h)$ be the honest probability that player $i$ plays $Q$ at $h$, $m(h)=\max_ip_i(h)$, $Y_i(h)$ the honest conditional ordinary payoff of $i$ from $h$, and $B_i(h)$ the supremum of $i$'s conditional ordinary payoff from $h$ over all strategies of $i$ from $h$ on, the peers following $\sigma$. Put $Z_i(h)=B_i(h)-Y_i(h)\ge0$; at an absorbed history both $B_i$ and $Y_i$ equal the realized terminal payoff. For a history $h$ we write $\Pp(h)$ for the honest probability of reaching it. The \emph{centered} payoff of $i$ is $X_i-L$. Dates and $\tau$ are as in Section~\ref{sep:sec-payoffs}.

\subsection{One date, security and budgets}\label{sep:sec-security}

\begin{lemma}[one date]\label{sep:lem-onedate}
Let $h$ be a live history and let the peers of $i$ play $Q$ independently with probabilities $p_{i+1}$ and $p_{i-1}$. If $i$ plays $W$, every absorption at this date pays $i$ exactly $L$. If $i$ plays $Q$, the expected centered payoff of $i$ from absorption at this date is
\[
\E\bigl[(X_i-L)\one\{\text{absorbed at this date}\}\bigr]=p_{i+1}-2p_{i-1},
\]
and if no peer plays $Q$, play advances one level (at a level $j<k$) or stops with payoff $L$ to $i$ (at level $k$).
\end{lemma}

\begin{proof}
If $i$ plays $W$, an absorption is a singleton stop of a peer ($L$ to all) or a pair stop of the two peers, in which $i$ is the third player and receives $L$. If $i$ plays $Q$: only $i+1$ joins with probability $p_{i+1}(1-p_{i-1})$, and the pair $\{i,i+1\}$ pays $i$ the centered amount $+1$; only $i-1$ joins with probability $p_{i-1}(1-p_{i+1})$, and the pair $\{i-1,i\}$ pays $i$ the centered amount $-2$; both join with probability $p_{i+1}p_{i-1}$, with centered payoff $-1$; a singleton stop has centered payoff $0$. The sum is $p_{i+1}-2p_{i-1}+(-1+2-1)p_{i+1}p_{i-1}=p_{i+1}-2p_{i-1}$.
\end{proof}

\begin{lemma}[security]\label{sep:lem-security}
Let $\delta\in(0,1/2]$, $r_k=\delta$ and $r_j=\delta\rho_j$ for $j<k$, where $\rho_j=\prod_{a>j}r_a$ and $\rho_k=1$. Let $\varsigma^\delta_i$ be the strategy of $i$ that plays $Q$ with probability $r_j$ at every date at which play is at level $j$, with a fresh draw at each date. Against any play of the peers, history dependent and possibly correlated between them, play is absorbed almost surely and $i$'s expected terminal payoff is at least $L-(2k^2+5)\delta$.
\end{lemma}

\begin{proof}
\emph{Blocks.} Fix $j\in\{0,\dots,k-1\}$ and a date at which play is at a level above $j$. If $i$ draws $Q$ at this date and at each later live date, each such date either ends play or moves play by $i$'s singleton one level up, so play ends within $k-j$ dates; conditional on the past, the probability of this run is at least $\prod_{a>j}r_a=\rho_j$, because the levels visited are distinct and above $j$ and the rates are at most one. Cover the dates at which play is above level $j$ greedily by windows of $k-j$ consecutive dates, each opened at the first such date not yet covered. Each window ends play with conditional probability at least $\rho_j$, so the number of windows is dominated by a geometric variable with mean $1/\rho_j$, and the expected number of dates at which play is above level $j$ is at most $(k-j)/\rho_j$. For $j=0$ this shows that play ends almost surely.

\emph{Losses.} Player $i$ receives less than $L$ only in the pair stop $\{i-1,i\}$ ($L-2$) and in the triple stop ($L-1$); in both $i$ plays $Q$ at a date at which a peer plays $Q$. At a date at level $j$, given the past, let $e$ be the probability that exactly one peer plays $Q$. Since $i$'s draw is independent of the peers' current draws, $i$ joins a single peer with probability $r_je$ and a single peer plays $Q$ while $i$ plays $W$ with probability $(1-r_j)e$. Summing over dates, the probability that $i$ ever joins a single peer at level $j$ is $r_j/(1-r_j)\le2r_j$ times the expected number of dates at level $j$ at which a single peer plays $Q$ and $i$ plays $W$. For $j<k$ each such date is followed by a date at level $j+1$, so this number is at most $(k-j)/\rho_j$ and the joining probability is at most $2\delta(k-j)$. For $j=k$ such a date ends play, so it happens at most once and the joining probability is at most $2\delta$. A triple stop needs $i$ to play $Q$ at a date at which both peers play $Q$; that date ends play, so this happens with probability at most $\max_jr_j=\delta$. The expected loss is therefore at most $2\sum_{j<k}2\delta(k-j)+2\cdot2\delta+\delta=(2k(k-1)+5)\delta$.
\end{proof}

\begin{lemma}[budgets]\label{sep:lem-budget}
For every profile and every live history $h$: $B_i(h)\ge L$, $B_i(h)\ge L+p_{i+1}(h)-2p_{i-1}(h)$, and $\sum_jY_j(h)\le3L$. If $\sigma$ is an ordinary $\varepsilon$-equilibrium from $u$, then $L-\varepsilon\le Y_i(u)\le L+2\varepsilon$ for every $i$, the honest probability of a joint stop is at most $3\varepsilon$, and the honest probability that play is never absorbed is at most $\varepsilon/L$.
\end{lemma}

\begin{proof}
Playing $\varsigma^\delta_i$ from $h$ gives at least $L-(2k^2+5)\delta$ for every $\delta$, so $B_i(h)\ge L$. Playing $Q$ at $h$ and then $\varsigma^\delta_i$ gives, by Lemma~\ref{sep:lem-onedate}, $L+p_{i+1}(h)-2p_{i-1}(h)$ from absorption at the date of $h$ (counting a singleton stop as $L$) and at least $L-(2k^2+5)\delta$ times the probability of continuation otherwise; letting $\delta\to0$ gives the second bound. Every terminal payoff vector sums to at most $3L$ and nonabsorption pays zero, so $\sum_jY_j(h)\le3L$. If $\sigma$ is an ordinary $\varepsilon$-equilibrium, $Y_i(u)\ge B_i(u)-\varepsilon\ge L-\varepsilon$, so $Y_i(u)\le3L-2(L-\varepsilon)=L+2\varepsilon$. Finally
$\sum_iY_i(u)=3L-\Pp(\text{pair stop})-3\Pp(\text{triple stop})-3L\,\Pp(\text{never absorbed})\ge3L-3\varepsilon$, which gives the last two bounds.
\end{proof}

\begin{lemma}[good histories]\label{sep:lem-good}
Let $\sigma$ be an ordinary $\varepsilon$-equilibrium from $u$ and $K\ge1$. Call a history \emph{bad} if at it or at one of its prefixes $Z_i>K\varepsilon$ for some player $i$, and \emph{good} otherwise. Then the honest probability of reaching a bad history is at most $3/K$. At every live history $h$ with $Z_i(h)\le K\varepsilon$ for all $i$, in particular at every good history:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $L-K\varepsilon\le Y_i(h)\le L+2K\varepsilon$ for every $i$;
\item $p_{i+1}(h)-2p_{i-1}(h)\le3K\varepsilon$ for every $i$;
\item $m(h)\le4\min_ip_i(h)+9K\varepsilon$;
\item if $m(h)\ge18K\varepsilon$, then $\min_ip_i(h)\ge m(h)/8$ and the probability of at least two $Q$'s at $h$ is at least $m(h)^2/8$.
\end{enumerate}
Moreover $\sum\Pp(h)\,m(h)^2\le24\varepsilon$, the sum running over the good live histories $h$ with $m(h)\ge18K\varepsilon$.
\end{lemma}

\begin{proof}
For a player $i$ let $F_i$ be the first history on the play with $Z_i>K\varepsilon$. Let $i$ follow $\sigma_i$ until $F_i$ and, from $F_i$ on, a strategy whose conditional payoff is within $\eta$ of $B_i(F_i)$ (there are countably many histories, so these choices can be combined). The gain of this deviation is at least $(K\varepsilon-\eta)\Pp(F_i\text{ is reached})$, and it is at most $\varepsilon$; letting $\eta\to0$ gives $\Pp(F_i\text{ is reached})\le1/K$, and the union over $i$ gives $3/K$.
Let $Z_i(h)\le K\varepsilon$ for all $i$. (a) $Y_i(h)\ge B_i(h)-K\varepsilon\ge L-K\varepsilon$ by Lemma~\ref{sep:lem-budget}, and $Y_i(h)\le3L-2(L-K\varepsilon)$. (b) $L+p_{i+1}-2p_{i-1}\le B_i(h)\le Y_i(h)+K\varepsilon\le L+3K\varepsilon$. (c) By (b), $p_{i+1}\le2p_{i-1}+3K\varepsilon$ for every $i$; applying this twice along the cycle gives $p_x\le4p_z+9K\varepsilon$ for any two players $x,z$. (d) If $m\ge18K\varepsilon$, (c) gives $\min_ip_i\ge(m-9K\varepsilon)/4\ge m/8$, and the probability that a player with $p_x=m$ and a second player both play $Q$ is at least $m\cdot m/8$. For the last claim, the events ``a joint stop occurs at $h$'' are disjoint for distinct $h$, so by (d) $\sum\Pp(h)m(h)^2/8\le\Pp(\text{joint stop})\le3\varepsilon$.
\end{proof}

\subsection{Unrestricted play}\label{sep:sec-unrestricted}

\begin{lemma}[delay]\label{sep:lem-delay}
Let $K=128$, $A_0=54K$ and $B_0=3\sqrt{24}$. There are $c>0$ and $\varepsilon_0>0$, depending only on $k$, such that for every $\varepsilon\in(0,\varepsilon_0]$, every initial level and every profile $\sigma\in\Sh$ that is an ordinary $\varepsilon$-equilibrium from that level, with $T=\lfloor c\varepsilon^{-k}\rfloor$,
\[
\Pp_\sigma(\tau\le T)\le1/3\qquad\text{and}\qquad\Pp_\sigma(T<\tau<\infty)\ge1/2 .
\]
In particular $\Del_{\rm hist}(\varepsilon)\ge T/2$.
\end{lemma}

\begin{proof}
Use the good histories of Lemma~\ref{sep:lem-good}; a prefix of a good history is good. For $j=1,\dots,k$ let $V_j$ be the expected number of dates $t\le T-1$ at which play is at level $j$ and the history is good. At a good history $h$ a singleton occurs with probability at most $\sum_ip_i(h)\le3m(h)$. Hence, for any set $\mathcal H$ of good live histories whose expected number of visits is $V$, the expected number of singletons at $\mathcal H$ is at most
\[
3\cdot18K\varepsilon\,V+3\Bigl(\sum_{h\in\mathcal H,\ m(h)\ge18K\varepsilon}\Pp(h)\Bigr)^{1/2}\Bigl(\sum_{h\in\mathcal H,\ m(h)\ge18K\varepsilon}\Pp(h)m(h)^2\Bigr)^{1/2}\le A_0\varepsilon V+B_0\sqrt{\varepsilon V},
\]
by splitting at $m=18K\varepsilon$ and applying the Cauchy--Schwarz inequality and Lemma~\ref{sep:lem-good} to the second part. A visit to level $j\ge2$ at a date $t\ge1$ follows a singleton advance from level $j-1$ at date $t-1$, from a good history if the visit is good; the initial date contributes at most one visit. Hence
\[
V_1\le T,\qquad V_j\le1+A_0\varepsilon V_{j-1}+B_0\sqrt{\varepsilon V_{j-1}}\quad(2\le j\le k).
\]
Put $v_j=\varepsilon^{k-j+1}V_j$. Then $v_1\le c$ and $v_j\le\varepsilon^{k-j+1}+A_0v_{j-1}+B_0\varepsilon^{(k-j+1)/2}\sqrt{v_{j-1}}$. By induction $v_j\le A_0^{j-1}c+\phi_j(\varepsilon)$, where $\phi_j$ depends only on $k$, $c$ and $j$ and tends to zero with $\varepsilon$; the exponent $(k-j+1)/2$ is positive for $j\le k$.

An absorption at a date $t\le T-1$ (that is, $\tau\le T$) is a joint stop, an absorption at a bad history, or a singleton stop at level $k$ from a good history. The first two have probability at most $3\varepsilon$ and $3/K$. The third has probability at most $A_0\varepsilon V_k+B_0\sqrt{\varepsilon V_k}=A_0v_k+B_0\sqrt{v_k}\le A_0^kc+B_0\sqrt{A_0^{k-1}c}+\phi(\varepsilon)$ with $\phi\to0$. Choose $c$ so that $A_0^kc+B_0\sqrt{A_0^{k-1}c}\le1/4$, and then $\varepsilon_0$ so that $3\varepsilon+\phi(\varepsilon)\le1/20$ for $\varepsilon\le\varepsilon_0$. Since $3/128<1/40$, $\Pp(\tau\le T)\le1/3$. Nonabsorption has probability at most $\varepsilon/L$ by Lemma~\ref{sep:lem-budget}, so $\Pp(T<\tau<\infty)\ge2/3-\varepsilon/16\ge1/2$.
\end{proof}

The next lemma turns such a delay bound into a horizon bound with one more power. It uses only the following properties of the game, which hold for $G_k$ with $R_0=k$ (Lemma~\ref{sep:lem-budget}) and for the reset-DAG games of Appendix~\ref{dag:app} with $R_0$ the number of live states:
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item[(P1)] every terminal payoff lies in $[L-2,L+1]=[14,17]$;
\item[(P2)] against any play of the others, a player who plays $Q$ at every date ends play within $R_0$ dates;
\item[(P3)] every absorption is a joint stop or a singleton stop of some player $i$ at a state at which $i$'s $Q$ ends play whatever the others do;
\item[(P4)] in every ordinary $\varepsilon$-equilibrium the honest probability of a joint stop is at most $3\varepsilon$.
\end{itemize}
A set $\Sigma$ of profiles is \emph{closed under continuation} if for every $\sigma\in\Sigma$ and every public history $h$ the continuation of $\sigma$ after $h$, viewed as a profile of the game started at the last state of $h$ at the date of $h$, lies in $\Sigma$. Both $\Sh$ and $\Sds$ are closed under continuation; for $\Sds$ the clock of the continuation is shifted by the date of $h$.

\begin{lemma}[decisive termination]\label{sep:lem-decisive}
Let the game satisfy (P1)--(P4), and let $\Sigma$ be closed under continuation. Suppose there are $\eta_0>0$ and a function $\Tc$ with $\Tc(\eta)\to\infty$ as $\eta\downarrow0$ such that every $\sigma\in\Sigma$ that is an ordinary $\eta$-equilibrium from some live state at some date, $\eta\le\eta_0$, satisfies $\Pp_\sigma(\Tc(\eta)<\tau<\infty)\ge1/2$, with $\tau$ counted from its start. Put $C=40$. Then there is $\varepsilon_1>0$ such that for every $\varepsilon\in(0,\varepsilon_1]$ and every initial live state
\[
N_\Sigma(\varepsilon)\ \ge\ \frac{\Tc(C\varepsilon)}{200\,\varepsilon}.
\]
\end{lemma}

\begin{proof}
Let $\sigma\in\Sigma$ have $R_n(\sigma)\le\varepsilon$ for all $n\ge N$. Then also for all $n\ge N':=\max\{N,N_0\}$ with $N_0=\max\{6R_0,50\}$. We show $N'\ge\Tc(C\varepsilon)/(200\varepsilon)$; this gives the bound for $N$ once $\Tc(C\varepsilon)/(200\varepsilon)>N_0$. Let $\varepsilon\le\varepsilon_1$, where $\varepsilon_1\le1/500$, $C\varepsilon_1\le\eta_0$ and $\Tc(C\varepsilon)\ge\max\{60,\,200\varepsilon N_0+1\}$ for $\varepsilon\le\varepsilon_1$. The constants are chosen in the order $C$, $N_0$, $\varepsilon_1$.

\emph{Step 0 (an early singleton stop).} By Lemma~\ref{sep:lem-identity}, $\sigma$ is an ordinary $\varepsilon$-equilibrium; by (P4) its joint-stop probability is at most $3\varepsilon$. The deviation ``always $Q$'' ends play within $R_0$ dates and pays at least $14$ by (P1) and (P2), so its horizon-$N'$ average is at least $14(1-R_0/N')\ge14\cdot5/6$, and $\gamma^i_{N'}(\sigma)\ge14\cdot5/6-\varepsilon\ge11$ for each $i$. Since $X_i\le17$ and $X_i(1-\tau/N')^+=0$ unless $\tau<N'$, $\Pp(\tau<N')\ge11/17$. Every absorption is a joint stop or a singleton stop, so some player $i$ makes a singleton stop at a date before $N'$ with probability at least $(11/17-3\varepsilon)/3\ge1/5$. Fix this $i$.

\emph{Step 1 (values).} For a public history $h$ and a label $a$ of player $j$ let $S^a_j(h)$ be the expectation of $B_j$ at the next history when $j$ plays $a$ at $h$ and the peers follow $\sigma$. Combining countably many near-optimal continuations gives $B_j(h)=\max_aS^a_j(h)$, so the honest one-date residual
\[
\varrho_j(h)=B_j(h)-\E_h B_j(h')=\sum_a p^a_j(h)\bigl(B_j(h)-S^a_j(h)\bigr)
\]
is nonnegative, where $p^a_j(h)$ is the honest probability of $a$. Thus $B_j$ is a supermartingale and $Y_j$ a martingale under honest play, and $Z_j=B_j-Y_j$ is a nonnegative supermartingale with $Z_j(\text{root})\le\varepsilon$. Telescoping up to any date $T$ and using $\E B_j(h_T)\ge\E Y_j(h_T)=Y_j(\text{root})$ gives $\E\sum_t\varrho_j(h_t)\le Z_j(\text{root})\le\varepsilon$. By the maximal inequality the honest probability that $Z_j$ ever exceeds $C\varepsilon$ is at most $1/C$, and since $\varrho_i(h)\ge p^Q_i(h)(B_i(h)-S^Q_i(h))$, the honest probability that $i$ plays $Q$ at a history with $S^Q_i(h)<B_i(h)-C\varepsilon$ is at most $1/C$.

\emph{Step 2 (trigger).} Call a live history $h$ a \emph{trigger} if its date is before $N'$, $i$'s $Q$ at $h$ ends play whatever the peers do, $Z_j(h)\le C\varepsilon$ for $j=1,2,3$, and $S^Q_i(h)\ge B_i(h)-C\varepsilon$. These are properties of $h$ under the fixed profile; no mixed action is observed, and a trigger is a set of public histories. By Steps~0 and~1 and (P3), the honest probability $\pi$ of reaching a trigger satisfies $\pi\ge1/5-4/C=1/10$. The deviation of $i$ follows $\sigma_i$ until the first trigger and plays $Q$ there; this ends play whatever the peers do.

\emph{Step 3 (one horizon).} Use the horizon $n=2N'$. At a trigger $h$ at date $v<N'$ let $m=2N'-v\in[N'+1,2N']$ be the number of remaining rounds. Over these rounds the deviation receives $S^Q_i(h)\,(m-1)$ in expectation (the round of the trigger is unpaid); honest play receives $\E_h[X_i(m-\tau_h)^+]$, where $\tau_h$ counts the unpaid rounds from $h$; before the trigger the two plays coincide and pay zero. Since $S^Q_i(h)\ge B_i(h)-C\varepsilon\ge Y_i(h)-C\varepsilon$, $Y_i(h)\le17$ and $X_i(m-\tau_h)^+=mX_i-X_i\min(\tau_h,m)$,
\[
\varepsilon\ \ge\ R_{2N'}(\sigma)\ \ge\ \frac1{2N'}\,\E\Bigl[\one_{\rm trig}\bigl(\E_h[X_i\min(\tau_h,m)]-C\varepsilon m-17\bigr)\Bigr],
\]
so $\E\bigl[\one_{\rm trig}\,\E_h[X_i\min(\tau_h,m)]\bigr]\le2(C+1)\varepsilon N'+17$.

\emph{Step 4 (late payment after the trigger).} At a trigger all $Z_j(h)\le C\varepsilon$, so the continuation of $\sigma$ after $h$ is an ordinary $C\varepsilon$-equilibrium from the state and date of $h$, and it lies in $\Sigma$. By hypothesis, with probability at least $1/2$ it is absorbed after more than $\Tc(C\varepsilon)$ rounds from $h$, with $X_i\ge14$. Since $m>N'$, $\E_h[X_i\min(\tau_h,m)]\ge7\min\{\Tc(C\varepsilon),N'\}$. With $\pi\ge1/10$,
\[
0.7\,\min\{\Tc(C\varepsilon),N'\}\ \le\ 82\,\varepsilon N'+17 .
\]
If $N'\le\Tc(C\varepsilon)$, this gives $N'(0.7-82\varepsilon)\le17$, impossible for $N'\ge50$ and $\varepsilon\le1/500$. Hence $N'>\Tc(C\varepsilon)$ and $N'\ge(0.7\,\Tc(C\varepsilon)-17)/(82\varepsilon)\ge\Tc(C\varepsilon)/(200\varepsilon)$, since $\Tc(C\varepsilon)\ge60$.
\end{proof}

\begin{proposition}[one bit]\label{sep:prop-onebit}
Let $\varepsilon\in(0,1]$ and $p=\varepsilon/4$. In the profile $\beta$, player~$1$ (the issuer) plays $Q$ with probability $p$ at every level and players~$2$ and~$3$ play $W$, as long as a public bit $b$ is $0$. The bit is set to $1$ at the first date at which a player other than the issuer makes a singleton advance (a singleton $Q$ that leaves play live); from then on all three players play $W$. Then from every initial level: every deviation has ordinary payoff at most $L+p$; the honest ordinary payoff of every player is $L$; $\E\tau\le kp^{-k}$; and $R_n(\beta)\le p+Lkp^{-k}/n$ for every $n\ge1$. In particular $\beta$ is an ordinary $\varepsilon/4$-equilibrium with $\E\tau\le k(4/\varepsilon)^k$, and $R_n(\beta)\le\varepsilon$ for every $n\ge\frac{64}{3}k4^k\varepsilon^{-(k+1)}$. Its public controller has $2k$ modes.
\end{proposition}

\begin{proof}
\emph{Honest play.} Only the issuer plays $Q$, so every realized move is a reset, a singleton advance of the issuer, or a singleton stop at level $k$ with payoff $L$ to all; no joint stop occurs and the bit stays $0$. From any level, $k$ consecutive dates contain a run of at most $k$ issuer $Q$'s that ends play, which has probability at least $p^k$; hence $\E\tau\le kp^{-k}$, play is absorbed almost surely, and every honest ordinary payoff is $L$.

\emph{Deviations of the issuer.} The peers play $W$ forever (the bit can only be set by them), so the issuer alone moves play; every absorption is a singleton stop with payoff $L$, and nonabsorption pays $0$. The ordinary payoff is at most $L$.

\emph{Deviations of player $i\in\{2,3\}$.} Fix any strategy of $i$, which may use the whole history. Consider the first date at which $i$ plays $Q$. Before it, all absorptions are singleton stops of the issuer ($L$). At this date, the issuer plays $Q$ with probability $p$, independently of $i$'s choice given the history; then a pair stop pays $i$ at most $L+1$. Otherwise $i$'s $Q$ is a singleton: at level $k$ it stops with payoff $L$; at a level $j<k$ it advances play and sets the bit, after which the peers play $W$ forever and $i$ can obtain at most $L$ (by its own singleton stops) or $0$ (by never ending play). Hence $i$'s ordinary payoff is at most $(1-p)L+p(L+1)=L+p$.

\emph{Horizons.} By Lemma~\ref{sep:lem-identity} every deviation's horizon-$n$ average is at most its ordinary payoff, at most $L+p$, and the honest horizon-$n$ average is $L-\E[X_i\min(n,\tau)]/n\ge L-L\,\E\tau/n$. So $R_n(\beta)\le p+Lkp^{-k}/n$, which is at most $\varepsilon$ when $n\ge Lkp^{-k}/(\varepsilon-p)=\frac{64}{3}k4^k\varepsilon^{-(k+1)}$. The modes are the pairs (level, bit), and the bit is updated from realized rows only.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(a)]
Lemma~\ref{sep:lem-delay} gives $\Del_{\rm hist}(\varepsilon)\ge\frac12\lfloor c\varepsilon^{-k}\rfloor$. It also gives the hypothesis of Lemma~\ref{sep:lem-decisive} for $\Sigma=\Sh$, with $\Tc(\eta)=\lfloor c\eta^{-k}\rfloor$ and $\eta_0=\varepsilon_0$, from every initial level; $G_k$ satisfies (P1)--(P4) with $R_0=k$ by its definition and Lemma~\ref{sep:lem-budget}. Hence $\Nh(\varepsilon)\ge\lfloor c(40\varepsilon)^{-k}\rfloor/(200\varepsilon)$ for small $\varepsilon$. The upper bounds are Proposition~\ref{sep:prop-onebit}. By Lemma~\ref{sep:lem-kuhn} the lower bounds apply to every independent profile, also with private seeds.
\end{proof}

\subsection{Date-and-state play}\label{sep:sec-ds}

In this subsection $\sigma\in\Sds$; $p_i(t,j)$ is the probability with which player $i$ plays $Q$ at date $t$ at level $j$, whatever the history. Shifting the clock, we let the initial date be $0$. All histories that reach level $j$ at date $t$ have the same prescriptions from then on, hence the same values $Y_i$, $B_i$ and $Z_i$; we write $Z_i(t,j)$ and so on.

\paragraph{Diagonals.} An \emph{episode} starts at a date $t$ at which play is at level $1$ and runs until the next reset or absorption; its only possible live path visits level $j$ at date $t+j-1$. For the \emph{diagonal} of $t$ and $1\le j\le k$ let $m_j(t)=\max_ip_i(t+j-1,j)$, let $g_j(t)$ be the probability of exactly one $Q$ and $u_j(t)$ the probability of at least two $Q$'s at date $t+j-1$ at level $j$, and let
\[
s(t)=\sum_{j=1}^k\Bigl(\prod_{a<j}g_a(t)\Bigr)u_j(t)+\prod_{j=1}^kg_j(t),
\]
the honest probability that an episode started at $t$ ends with absorption rather than a reset. Note $g_j\le3m_j$ and $s(t)\le g_1(t)+u_1(t)\le3m_1(t)$. Put
\[
\Mlt(t)=\sum_{a<j}m_a(t),\qquad \Pgt(t)=\prod_{a>j}m_a(t)\ \ (P_{>k}=1),\qquad H_j(t)=\Mlt(t)+m_j(t)+\Pgt(t),
\]
and, for a player $i$, $\theta^j_i(t)=\bigl[p_{i+1}-2p_{i-1}\bigr]^+$ evaluated at date $t+j-1$ and level $j$.

\begin{lemma}[window]\label{sep:lem-window}
There are $\rho,c,\varepsilon_0>0$, depending only on $k$, such that for every $\varepsilon\in(0,\varepsilon_0]$ and every $\sigma\in\Sds$ that is an ordinary $\varepsilon$-equilibrium from level~$1$, with $T=\lfloor c\varepsilon^{-(2^k-1)}\rfloor$,
\[
\Pp_\sigma(\tau\le T)<\rho\qquad\text{and}\qquad\Pp_\sigma(T<\tau<\infty)\ge1/2 .
\]
\end{lemma}

\paragraph{Order of the constants.} Let $C_{\rm suf}=(k+1)6^k$ and $C_{\rm att}=C_{\rm suf}+2$. The constants of the proof are fixed in the following order, each depending only on $k$ and on those before it: $K=128$ (Lemma~\ref{sep:lem-good}; then $3/K<0.8$); $\rho=1/40$ (the survival threshold of the window); $b=1/(16C_{\rm att})$ (the budget of the tests, so that $2\rho+C_{\rm att}b\le1/8$); $K_1=13/b$ (the threshold for exceptional dates, $K_1>12/b$); $\Lambda=12/\rho$ (the retention threshold, $3/\Lambda=\rho/4$); $c>0$ (the length of the window), so small that $F\,c\le\rho/4$ for the constant $F=F(k,\Lambda,K_1)$ of Step~7 below; and finally $\varepsilon_0$, so small that $\Lambda\varepsilon_0\le1$, $K_1\varepsilon_0\le1/12$, $(3+5184k^2)\varepsilon_0\le\rho/8$, and $\mu(\varepsilon_0)\le\rho/(100k)$, where $\mu(\varepsilon)=\max\{18K\varepsilon,\sqrt{30\varepsilon}\}$.

\begin{proof}
Let $S_t$ be the honest probability that play is live at date $t$, $q_t$ the honest probability that play is at level $1$ at date $t$, and $J=\min\bigl(\{T\}\cup\{t:S_t<1-\rho\}\bigr)$. Dates $t<J$ form the \emph{window}.

\emph{Step 1 (root rates).} We show by induction that $q_t\ge0.8$ and $m_1(t)\le\mu(\varepsilon)$ for every $t<J$. Let $t<J$ and assume this for all earlier dates. Play is live at a level $\ell\ge2$ at date $t$ only after singleton advances at the dates $t-\ell+1,\dots,t-1$, the first from level $1$; so the probability of this is at most $\sum_{s=t-k+1}^{t-1}3m_1(s)\le3(k-1)\mu$, and $q_t\ge S_t-3(k-1)\mu\ge1-\rho-3(k-1)\mu\ge0.8$. If $Z_i(t,1)>K\varepsilon$ for some $i$, every history at level $1$ at date $t$ would be bad in the sense of Lemma~\ref{sep:lem-good}, and the bad probability would be at least $q_t\ge0.8>3/K$; so $Z_i(t,1)\le K\varepsilon$ for all $i$ and (a)--(d) of Lemma~\ref{sep:lem-good} hold at $(t,1)$. If $m_1(t)\ge18K\varepsilon$, then $u_1(t)\ge m_1(t)^2/8$ by (d), and $q_tu_1(t)\le3\varepsilon$ by Lemma~\ref{sep:lem-budget}; so $m_1(t)^2\le24\varepsilon/q_t\le30\varepsilon$. Hence $m_1(t)\le\mu$. The same bound on nonroot levels shows that the probability of absorption at a single window date is at most $3\mu+3(k-1)\mu$; therefore $S_J\ge1-\rho-3k\mu$.

\emph{Step 2 (episodes).} Every absorption belongs to exactly one episode, the one started at the last date before it at which play was at level $1$, and the probability that the episode started at $t$ ends with absorption is $q_ts(t)$. Episodes started at dates $t<J$ end with absorption before date $J$, or at a date $\ge J$; the latter requires a start at one of the last $k-1$ dates of the window. Hence
\[
\sum_{t<J}q_ts(t)\le(1-S_J)+\sum_{t=J-k+1}^{J-1}3m_1(t)\le\rho+6k\mu,\qquad\text{so}\qquad\sum_{t<J}s(t)\le\frac{\rho+6k\mu}{0.8}\le2\rho .
\]

\emph{Step 3 (retention).} Call the diagonal of $t<J$ \emph{retained} if $\prod_jg_j(t)>0$ and $u_j(t)\le\Lambda\varepsilon\prod_{a\ge j}g_a(t)$ for every $j$. A diagonal with $\prod_jg_j(t)=0$ completes no singleton route. If the second condition fails at a row $j_t$, then $q_t\prod_ag_a(t)\le q_t\bigl(\prod_{a<j_t}g_a(t)\bigr)u_{j_t}(t)/(\Lambda\varepsilon)$. The right-hand numerators are the probabilities of the disjoint events ``the episode started at $t$ ends with a joint stop at row $j_t$'', so their sum is at most $3\varepsilon$. Hence the singleton-stop probability of the diagonals that are not retained is at most $3/\Lambda$.

\emph{Step 4 (passive suffix).} Let $t$ be retained, $1\le j<k$, and consider a play at level $j+1$ at date $t+j$ on the diagonal of $t$, in which player $i$ plays $W$ until the next reset or absorption while the peers follow $\sigma$. Then play is absorbed before a reset with probability at most $C_{\rm suf}\Pgt(t)$. Indeed, absorption before a reset needs singleton advances of peers at rows $j+1,\dots,a-1$, each with probability at most $2m_b(t)$, and then at row $a$ either a pair stop of the two peers, with probability at most $u_a(t)\le\Lambda\varepsilon\prod_{b\ge a}g_b(t)\le3^{k}\prod_{b\ge a}m_b(t)$ (as $\Lambda\varepsilon\le1$), or, if $a=k$, a singleton stop of a peer, with probability at most $2m_k(t)$. Summing over $a$ gives at most $(k6^k+2^k)\Pgt(t)\le C_{\rm suf}\Pgt(t)$. The peers' draws at each date and level are those of $\sigma$ whatever the history, since $\sigma\in\Sds$.

\emph{Step 5 (repeated physical tests).} Fix a player $i$, a level $j$ and a residue $r\in\{0,\dots,k-1\}$. Let $\mathcal R$ be a set of retained dates $t<J$ with $t\equiv r\pmod k$, and let $\pi_t\in[0,1/8]$ for $t\in\mathcal R$, such that, for $t\in\mathcal R$, the difference $p_{i+1}-2p_{i-1}$ at date $t+j-1$ and level $j$ is at least $12\Mlt(t)$ (so it equals $\theta^j_i(t)$), and $\sum_{t\in\mathcal R}\pi_tH_j(t)\le b$. We show
\[
\sum_{t\in\mathcal R}\pi_t\,\theta^j_i(t)\le12\varepsilon .
\]
Consider the following strategy of $i$. At each $t\in\mathcal R$, if play is at level $1$, with probability $\pi_t$ (drawn by $i$) $i$ makes an \emph{attempt}: it plays $Q$ at the dates $t,\dots,t+j-1$ as long as play stays on the diagonal of $t$, and afterwards plays $W$ until the next reset or absorption. At all other dates before $J+2k$, $i$ plays $W$. From date $J+2k$ on, $i$ plays $\varsigma^\delta_i$ of Lemma~\ref{sep:lem-security}. (Every attempt and its passive part end within $2k$ dates.)

\emph{Accounting.} By Lemma~\ref{sep:lem-onedate}, an absorption at a date at which $i$ plays $W$ pays $i$ exactly $L$. Play is absorbed almost surely (from date $J+2k$ on by Lemma~\ref{sep:lem-security}). Hence $i$'s ordinary payoff is $L$ plus the expected centered payoff of absorptions at the dates at which $i$ plays $Q$ in an attempt, plus at least $-(2k^2+5)\delta$ for the final phase.

\emph{One attempt.} At rows $a<j$ the attempt is stopped jointly if a peer plays $Q$, with probability at most $2m_a(t)$ and centered payoff at least $-2$; otherwise it advances. At row $j$, the expected centered payoff of absorption is $p_{i+1}-2p_{i-1}=\theta^j_i(t)$ by Lemma~\ref{sep:lem-onedate}; if no peer plays $Q$ there, play advances (and $i$ turns passive) or stops with payoff $L$. As $\theta\le1$ and row $j$ is reached with probability at least $1-2\Mlt$, the expected centered payoff of an attempt is at least $(1-2\Mlt)\theta-4\Mlt\ge\theta-6\Mlt\ge\theta/2$.

\emph{Occupancy.} We show that under this strategy play is at level $1$ at each $t\in\mathcal R$ with probability at least $1/2$. An episode in which $i$ plays $W$ throughout is \emph{passive}. A passive episode started at date $s$ ends with absorption with probability at most $s(s)$, whatever happened before: couple it with an honest episode started at $s$ that uses the same peer draws, which have the same law at each date and level. Until the honest $i$ first plays $Q$ the two paths agree. At that date the honest episode either ends with absorption (a peer joins, or the row is $k$) or advances by $i$'s singleton, while the passive one resets if no peer plays $Q$. So absorption of the passive episode implies absorption of the honest one. An attempt at $s$, together with its passive part, ends with absorption with probability at most $2\Mlt(s)+2m_j(s)+C_{\rm suf}P_{>j}(s)\le C_{\rm att}H_j(s)$ by Step~4 (for $j=k$, $i$'s $Q$ at row $k$ ends play, and $P_{>k}=1$). Hence the probability of absorption before $t$ is at most $\sum_{s<J}s(s)+C_{\rm att}\sum_{s\in\mathcal R}\pi_sH_j(s)\le2\rho+C_{\rm att}b\le1/8$. If play is live at a level $\ell\ge2$ at $t$, it left level $1$ at date $t-\ell+1\in(t-k,t)$ by a singleton; no attempt starts at that date, since attempts start only at dates $\equiv r\pmod k$, and an earlier attempt that is still running cannot be at level $1$; so the singleton was a peer's, with probability at most $2m_1(t-\ell+1)\le2\mu$. Hence play is at level $1$ at $t$ with probability at least $1-1/8-2(k-1)\mu\ge1/2$.

\emph{Conclusion of Step 5.} The ordinary payoff of this strategy is at least $L+\sum_{t\in\mathcal R}\pi_t\cdot\frac12\cdot\frac{\theta^j_i(t)}2-(2k^2+5)\delta$. The honest payoff is at most $L+2\varepsilon$ by Lemma~\ref{sep:lem-budget}, and the regret is at most $\varepsilon$. Letting $\delta\to0$ gives $\sum_t\pi_t\theta^j_i(t)\le12\varepsilon$. The whole strategy is a unilateral strategy of $i$ that uses only the realized history and $i$'s own draws; it never uses an unobserved mixed action of a peer.

\emph{Step 6 (filtering).} For $i$, $j$, $r$ as in Step~5, call a retained date $t<J$ with $t\equiv r\pmod k$ \emph{exceptional} if $\theta^j_i(t)>12\Mlt(t)+K_1\varepsilon H_j(t)$. Then $\theta^j_i(t)>0$, so the condition of Step~5 holds at every exceptional date. If $\frac18\sum_{\rm exc}H_j(t)\ge b$, choose $\pi_t\in[0,1/8]$ on the exceptional dates with $\sum\pi_tH_j(t)=b$; Step~5 gives $12\varepsilon\ge\sum\pi_t\theta^j_i(t)>K_1\varepsilon b>12\varepsilon$, a contradiction. Hence $\frac18\sum_{\rm exc}H_j<b$, and Step~5 with $\pi_t=1/8$ on all exceptional dates gives $\sum_{\rm exc}\theta^j_i(t)\le96\varepsilon$.

Call row $j$ of a retained diagonal \emph{balanced} if $\min_ip_i\ge m_j(t)/8$ at date $t+j-1$ and level $j$, and \emph{unbalanced} otherwise. Since $p_{i+1}\le2p_{i-1}+\theta^j_i$ for every $i$, applying this twice along the cycle gives $m_j\le4\min_ip_i+3\max_i\theta^j_i$; at an unbalanced row some player $i$ has $\theta^j_i(t)\ge m_j(t)/6$. Discard the retained diagonals that have an unbalanced row $j$ at which such a player $i$ is exceptional. On such a diagonal the singleton-stop probability is at most $g_j(t)\le3m_j(t)\le18\theta^j_i(t)$; summing over the exceptional dates of each of the $3k\cdot k$ triples $(i,j,r)$, the discarded singleton-stop probability is at most $18\cdot96\varepsilon\cdot3k^2=5184k^2\varepsilon$.

\emph{Step 7 (exponents).} On a remaining diagonal every row satisfies
\[
m_j(t)\le156\,\Mlt(t)+C_1\varepsilon\,\Pgt(t),\qquad C_1=\max\{12K_1,\,8\cdot3^k\Lambda\}.
\]
At a balanced row, $u_j\ge m_j\cdot m_j/8$ (the player with $p=m_j$ and any other), and retention gives $u_j\le\Lambda\varepsilon\prod_{a\ge j}g_a\le\Lambda\varepsilon3^km_j\Pgt$; so $m_j\le8\cdot3^k\Lambda\varepsilon\Pgt$. At an unbalanced row the player $i$ with $\theta^j_i\ge m_j/6$ is not exceptional, so $m_j/6\le12\Mlt+K_1\varepsilon(\Mlt+m_j+\Pgt)$; with $K_1\varepsilon\le1/12$ this gives $m_j/12\le13\Mlt+K_1\varepsilon\Pgt$. By induction on $j$, $m_j(t)\le E_j\varepsilon\Pgt(t)$ with $E_1=C_1$ and $E_j=156\sum_{a<j}E_a+C_1$: for $a<j$, $m_a\le E_a\varepsilon\prod_{b>a}m_b\le E_a\varepsilon\Pgt$ because all $m_b\le1$. Then backward substitution from $m_k\le E_k\varepsilon$ gives $m_j(t)\le F_j\varepsilon^{2^{k-j}}$ with $F_j=E_j\prod_{a>j}F_a$, because $1+\sum_{a>j}2^{k-a}=2^{k-j}$. Hence on every remaining diagonal
\[
\prod_{j=1}^kg_j(t)\le3^k\prod_jm_j(t)\le F\varepsilon^{2^k-1},\qquad F=3^k\prod_jF_j .
\]

\emph{Step 8 (conclusion).} An absorption before date $J$ is a joint stop (probability at most $3\varepsilon$) or a singleton stop that completes the diagonal of some $t<J$. The latter has probability at most $3/\Lambda$ for diagonals that are not retained (Step~3), $5184k^2\varepsilon$ for those discarded in Step~6, and $\sum_{t<J}q_tF\varepsilon^{2^k-1}\le TF\varepsilon^{2^k-1}\le Fc$ for the others. By the order of the constants the total is at most $\rho/4+\rho/4+\rho/8<\rho$. Hence $S_J>1-\rho$, so $J$ is not a date with $S_J<1-\rho$, and $J=T$. Thus $\Pp(\tau\le T)=1-S_T<\rho$, and with Lemma~\ref{sep:lem-budget}, $\Pp(T<\tau<\infty)\ge1-\rho-\varepsilon/16\ge1/2$.
\end{proof}

\begin{lemma}[every initial level]\label{sep:lem-ds-start}
Let $\rho,c,\varepsilon_0$ be as in Lemma~\ref{sep:lem-window}. For every $\varepsilon\in(0,\varepsilon_0/2]$ small enough, every $\sigma\in\Sds$ that is an ordinary $\varepsilon$-equilibrium from some level $j_0$ at some date $t_0$ satisfies $\Pp_\sigma(T'<\tau<\infty)\ge1/2$ with $T'=\lfloor c(2\varepsilon)^{-(2^k-1)}\rfloor$.
\end{lemma}

\begin{proof}
If $j_0=1$ this is Lemma~\ref{sep:lem-window}. Otherwise, the initial history is a single history of probability one, so $Z_i\le K\varepsilon$ there for all $i$ (else the bad probability would be $1>3/K$), and Lemmas~\ref{sep:lem-good} and~\ref{sep:lem-budget} give, as in Step~1 above, $m\le\mu(\varepsilon)$ at the first date. So all three play $W$ at the first date, and play resets to level $1$ at date $t_0+1$, with probability at least $1-3\mu\ge1/2$. The continuation from level $1$ at date $t_0+1$ is the same for all histories that reach it and lies in $\Sds$. It is an ordinary $2\varepsilon$-equilibrium: a gain $g$ for some player there could be obtained by a deviation from the start that follows $\sigma_i$ for one date, so $g\cdot(1-3\mu)\le\varepsilon$. Lemma~\ref{sep:lem-window} with $2\varepsilon$ gives absorption at a date after $t_0+1+T'$ with conditional probability at least $1-\rho-\varepsilon/8$, and so $\Pp(T'<\tau<\infty)\ge(1-3\mu)(1-\rho-\varepsilon/8)\ge1/2$.
\end{proof}

\begin{proposition}[stationary profile]\label{sep:prop-stationary}
Let $\varepsilon\in(0,1]$, $\delta=\varepsilon/(8k)$, and let every player play $Q$ with probability $r_j$ at level $j$, where $r_k=\delta$ and $r_j=\delta\prod_{a>j}r_a$, with fresh draws at every date. This profile $\zeta$ lies in $\Sds$ and, from every initial level: every deviation has ordinary payoff at most $L$; the honest ordinary payoff of every player is at least $L-2k\delta=L-\varepsilon/4$; and $\E\tau\le C'_k\varepsilon^{-(2^k-1)}$ for a constant $C'_k$. Hence $R_n(\zeta)\le\varepsilon/4+17\,\E\tau/n$, which is at most $\varepsilon$ for $n\ge23C'_k\varepsilon^{-2^k}$.
\end{proposition}

\begin{proof}
Note $r_j\le\delta\le1/8$, and $r_j=\delta^{2^{k-j}}$, so $\prod_jr_j=\delta^{2^k-1}$.

\emph{Deviations.} At a date at level $j$ the peers play $Q$ with probabilities $r_j,r_j$. By Lemma~\ref{sep:lem-onedate}, a deviating $Q$ has expected centered payoff $r_j-2r_j=-r_j\le0$ from absorption at that date, and a $W$ has centered payoff $0$ from every absorption. Summing over dates the expected centered contributions of the date of absorption, and counting nonabsorption as centered payoff $-L$, every deviation has ordinary payoff at most $L$.

\emph{Honest payoff.} At a date at level $j$ a fixed player's expected centered payoff from absorption is $r_j\cdot(-r_j)=-r_j^2$. A singleton occurs with probability $G_j=3r_j(1-r_j)^2\ge2r_j$, since $3(7/8)^2>2$. An episode from level $1$ ends with absorption with probability at least $\prod_jG_j$, and its expected centered payoff is $-\sum_j(\prod_{a<j}G_a)r_j^2$ (a singleton stop at level $k$ pays $L$). Episodes from level $1$ are independent and identically distributed, so the expected centered payoff of the whole play, by Wald's identity, is at least
\[
-\frac{\sum_j(\prod_{a<j}G_a)r_j^2}{\prod_aG_a}=-\sum_j\frac{r_j^2}{\prod_{a\ge j}G_a}\ge-\sum_j\frac{r_j^2}{2^{k-j+1}r_j\prod_{a>j}r_a}\ge-\frac{k\delta}2 .
\]
An initial level above $1$ adds a partial episode with expected centered payoff at least $-\sum_jr_j^2\ge-k\delta$. Play is absorbed almost surely, so the honest payoff is at least $L-2k\delta$.

\emph{Delay.} Each episode lasts at most $k$ dates and the number of episodes is dominated by a geometric variable with mean $1/\prod_jG_j\le\prod_j(2r_j)^{-1}$; so $\E\tau\le k(1+2^{-k}\delta^{-(2^k-1)})\le C'_k\varepsilon^{-(2^k-1)}$.

\emph{Horizons.} By Lemma~\ref{sep:lem-identity}, every deviation's horizon-$n$ average is at most $L$ and the honest one is at least $L-\varepsilon/4-17\E\tau/n$.

The proof uses only $\delta\le\varepsilon/(8k)$: a smaller $\delta$, such as the value $\varepsilon/(64k)$ used by the programs of Section~\ref{sec:code}, gives the same conclusions, with the delay bound $k(1+2^{-k}\delta^{-(2^k-1)})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(b)]
Lemmas~\ref{sep:lem-window} and~\ref{sep:lem-ds-start} give $\Del_{\rm ds}(\varepsilon)\ge\frac12\lfloor c(2\varepsilon)^{-(2^k-1)}\rfloor$ from every initial level, and the hypothesis of Lemma~\ref{sep:lem-decisive} for $\Sigma=\Sds$ with $\Tc(\eta)=\lfloor c(2\eta)^{-(2^k-1)}\rfloor$. Hence $\Nds(\varepsilon)\ge\Tc(40\varepsilon)/(200\varepsilon)\ge c'_k\varepsilon^{-2^k}$ for small $\varepsilon$. The upper bounds are Proposition~\ref{sep:prop-stationary}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
This is Theorem~\ref{thm:C} with $k=2$; the profile of Proposition~\ref{sep:prop-onebit} has the four modes (level, bit).
\end{proof}

\makeatletter
\@ifundefined{remark}{\newtheorem{remark}[theorem]{Remark}}{}
\@ifundefined{corollary}{\newtheorem{corollary}[theorem]{Corollary}}{}
\makeatother
\providecommand{\vlab}[1]{\texttt{#1}}
\providecommand{\Defc}{\operatorname{Def}}
\providecommand{\Jl}{J_\lambda}
\providecommand{\qdry}{q_{\rm dry}}
\providecommand{\nst}{\nu_\ast}
\providecommand{\ntr}{\nu_{\rm tr}}
\providecommand{\hst}{h_\star}
\providecommand{\eo}{\varepsilon_\circ}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\vthree}{v1.3}

\section{A polynomial horizon for the two-live class}\label{poly:sec-main}

This section states the general theorem and gives the architecture of its proof. The full arguments are in
Appendices~\ref{poly:app-onelive} to~\ref{poly:app-v13}. We refer to the archived version 1.3 of this work
(\href{https://doi.org/10.5281/zenodo.25175666}{doi:10.5281/zenodo.25175666}) as \vthree{} (\hyperlink{cite.atashbarv13}{Atashbar}, \hyperlink{cite.atashbarv13}{2026a}), and to its
results by their names and by their labels in the archived source, for example Lemma \emph{Comparison envelopes} of
\vthree{} (\vlab{lem:env}). Every result of \vthree{} that the proof uses is stated, with its hypotheses, in
Appendix~\ref{poly:app-v13}; a reader needs \vthree{} only for the proofs that we use unchanged and say so.

\subsection{The class and the statement}\label{poly:sec-statement}

\paragraph{Games.}
The games have three players, two live states $s$ and $t$, and two actions (labels) per player at each live state.
Payoffs before absorption and on plays that are never absorbed are zero; terminal payoffs lie in $[0,1]^3$. A row $a$
at a live state $u$ leads to true absorption with probability $e(u,a)$ and to the live state $w$ with probability
$P(w\mid u,a)$; a move to $w=u$ is a \emph{hold}, a move to the other state a \emph{cross}. The \emph{collapsed kernel}
replaces all absorbing outcomes of a row by one absorbing event whose payoff is the conditional mean of the terminal
payoff; it has three entries per row (hold, cross, absorption), and it determines every expected payoff. We write
$\kappa\in(0,1]$ for the least positive entry of the collapsed kernel over all rows and both states. Players observe
the state and the realized row after each date, never the mixed actions from which labels were drawn, and they
randomize independently. The words \emph{dry}, \emph{wet}, \emph{native} $m_i(u)$, \emph{native box}
$\NB(u)=\prod_i[m_i(u),M]$, \emph{chart}, \emph{comparison game}, \emph{mark}, \emph{bonus}, \emph{envelope},
\emph{honest}, \emph{nominal} and \emph{actual} are used as in \vthree{}, Section~\vlab{sec:terms}, and are recalled in
Appendix~\ref{poly:app-v13}; we put $M=2$ throughout, so that every native lies in $[0,1]$ and every quote in $[0,M]^3$.

\paragraph{Controllers and horizons.}
A \emph{finite public controller} is a finite set of modes, an initial mode, a rule that assigns to each mode and
current live state a product (independent mixed actions of the three players), and a rule that updates the mode as a
function of the current mode, the state, the realized row and the realized next state. Its \emph{size} is the number of
modes. A controller uses only the public history; it never uses a player's mixing probability. For a profile $\sigma$, a
root $u$ and a player $i$, let $\gamma^i(u;\sigma)$ be the expected terminal payoff and $\gamma^i_n(u;\sigma)$ the expected
average of the first $n$ stage payoffs. If absorption occurs at the end of date $\theta$ with terminal vector $X$, the
average of the first $n$ stage payoffs is $((n-\theta-1)^+/n)X$. Here $\theta+1$ is the number $\tau$ of unpaid
rounds of Section~\ref{sep:sec-payoffs} (the first $n$ rounds are played at dates $0,\dots,n-1$), so the deficit below
equals $\E_\sigma[X_i\min(n,\tau)]/n$, the quantity of Lemma~\ref{sep:lem-identity}. We call
\[
 \Defc_i(n;\sigma)=\gamma^i(u;\sigma)-\gamma^i_n(u;\sigma)=\E_\sigma\bigl[X_i\min\{1,(\theta+1)/n\}\bigr]\ \ge0
\]
the \emph{honest deficit} at horizon $n$ (with $X=0$ on plays that are never absorbed). It is nonincreasing in $n$.

\begin{definition}\label{poly:def-good}
Let $\varepsilon>0$ and $N\ge1$. An \emph{$(\varepsilon,N)$-controller} from the root $u$ is a finite public controller of size
at most $N$ whose profile $\sigma$ satisfies, for every player $i$: (a) every unilateral deviation of $i$, by any
behavioral strategy, raises $i$'s terminal payoff from $u$ by at most $\varepsilon$ (ordinary regret at most $\varepsilon$);
and (b) $\Defc_i(n;\sigma)\le\varepsilon$ for every $n\ge N$.
\end{definition}

\begin{lemma}[regret at every horizon from ordinary regret and tracking]\label{poly:lem-uniform}
Let $\sigma$ be an $(\varepsilon,N)$-controller from $u$. Then for every $n\ge N$, every player $i$ and every strategy
$\sigma'_i$, which may depend on $n$ and on the full realized history,
$\gamma^i_n(u;\sigma'_i,\sigma_{-i})\le\gamma^i_n(u;\sigma)+2\varepsilon$, and $|\gamma^i_n(u;\sigma)-\gamma^i(u;\sigma)|\le
\varepsilon$.
\end{lemma}
\begin{proof}
Payoffs are nonnegative, so on every play the $n$-round average is at most the terminal payoff. Hence
$\gamma^i_n(u;\sigma'_i,\sigma_{-i})\le\gamma^i(u;\sigma'_i,\sigma_{-i})\le\gamma^i(u;\sigma)+\varepsilon\le
\gamma^i_n(u;\sigma)+\Defc_i(n;\sigma)+\varepsilon$.
\end{proof}

\noindent Conversely, a profile whose $n$-round averages satisfy the two inequalities of the lemma for all large $n$,
with $\varepsilon$ in place of $2\varepsilon$, has ordinary regret at most $\varepsilon$: as $n\to\infty$ the $n$-round average of
every profile converges to its terminal payoff (dominated convergence).

\begin{theorem}[polynomial horizon]\label{poly:thm-main}
There are universal constants $C,D$ such that the following holds. Let $G$ be a recursive game with three players, two
live states, two actions per player at each live state, zero live and nonabsorption payoffs and terminal payoffs in
$[0,1]^3$; actions actually played and states are public, mixing probabilities are not. Let $\kappa$ be the least
positive probability of HOLD, CROSS or absorption in the collapsed kernel. For each $0<\varepsilon<1$ and each initial
live state there is a single independent profile given by a finite public controller with at most $C(\varepsilon\kappa)^{-D}$
modes such that, at every horizon $n\ge C(\varepsilon\kappa)^{-D}$,
\begin{itemize}
\item[(i)] the honest $n$-round average is within $\varepsilon/2$ of the profile's own expected terminal payoff, and
\item[(ii)] no player gains more than $\varepsilon$ in $n$-round average by any unilateral deviation, which may depend on
  $n$ and on the full realized history.
\end{itemize}
\end{theorem}

\begin{remark}[what is not claimed]\label{poly:rem-scope}
The proof shows that $D$ exists; it gives no value of $D$ and no optimal exponent. It gives no algorithm, and in
particular none that is polynomial in the bit size of $\kappa$: the products prescribed by the controller may have
arbitrary real probabilities, and the polynomial form of the bound comes from compactness arguments over families of
games with a fixed number of real parameters (Appendices~\ref{poly:app-onelive} and~\ref{poly:app-compact}). The
quantities that govern each individual controller (hazards, mixing probabilities and gaps of the selected products) are
not bounded below by powers of $\varepsilon\kappa$ in any explicit way. The profile tracks its own expected payoff; it does
not implement a payoff vector prescribed in advance. Terminal payoffs are nonnegative; signed payoffs are not covered,
and the step from ordinary regret to regret at every horizon (Lemma~\ref{poly:lem-uniform}) uses nonnegativity. The
fixed game $G_2$ of Section~\ref{sec:results}, with its payoffs divided by $17$, lies in the class with $\kappa=1$, and
its lower bound forces $D\ge3$ (Remark~\ref{sep:rem-scope}); no explicit upper bound on $D$ is obtained, and we do not claim
that the general bound is cubic or of any other specific degree. In the same way $G_1$ forces $D_1\ge2$ in
Theorem~\ref{poly:thm-onelive} (Corollary~\ref{ol:cor-sharp}).
\end{remark}

\begin{remark}[physical play]\label{poly:rem-physical}
Comparison games, marks, bonuses, quotes, charts, intended mixtures and counterfactual actions appear only in the
analysis. The controller that is played uses the actual state, the actual realized labels and the nominal probabilities
of its own prescriptions. A mark is never paid in the game: where the analysis attaches a mark to an outcome, the actual
row is executed with its actual outcome and play continues at the actual successor. A comparison profile is never played
in $G$; it is used only to derive inequalities about $G$.
\end{remark}

\subsection{The one-live-state theorem}\label{poly:sec-onelive}
The proof uses, at several places, the same polynomial statement for games with \emph{one} live state. We prove it in
Appendix~\ref{poly:app-onelive}, from Solan's structure theorem for three-player absorbing games~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}).

\begin{theorem}[one live state]\label{poly:thm-onelive}\label{poly:hyp-S1}
There are universal constants $C_1,D_1$ with the following property. Let $\Gamma$ be a recursive game with three
players, \emph{one} live state, two actions per player, zero live and nonabsorption payoffs, terminal payoffs in
$[0,1]^3$, and least positive collapsed-kernel probability (hold or absorption) at least $\kappa$. For every
$0<\varepsilon<1$ there is a finite public controller of independent prescriptions, reading only the state and the actions
actually played, with at most $C_1(\varepsilon\kappa)^{-D_1}$ modes, such that at every horizon
$n\ge C_1(\varepsilon\kappa)^{-D_1}$ the honest $n$-round average is within $\varepsilon$ of the profile's own expected
terminal payoff and every unilateral deviation (which may depend on $n$ and on the full realized history) gains at most
$\varepsilon$.
\end{theorem}

\noindent By the remark after Lemma~\ref{poly:lem-uniform}, the controller of Theorem~\ref{poly:thm-onelive} is an
$(\varepsilon,C_1(\varepsilon\kappa)^{-D_1})$-controller in the sense of Definition~\ref{poly:def-good}.

\paragraph{The proof in outline.}
Solan~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}) proves that every three-player absorbing game has a uniform equilibrium payoff, and the core of his
proof is a structure theorem (his Theorems~4.5 and~4.7): there is a product $x$ such that one of four kinds of profile,
built around $x$, is an approximate equilibrium. We use these two theorems and his Lemma~5.4 as published. In our class we
first show that Solan's min-max value equals the native $m_i$ (Lemma~\ref{poly:lem-solan-minmax}), which makes his
structure theorem apply to the game itself and turns it into four exact witnesses: a dry zero, a wet constant, a mixture
of minimal absorbing perturbations (masks), and a cyclic triple of single perturbations
(Proposition~\ref{poly:prop-structure}). For each witness we write a finite public controller with explicit bounds in the
witness quantities (Lemmas~\ref{poly:lem-chartZ} to~\ref{poly:lem-chartM}); the cyclic controller needs no statistical
test, while the mask controller uses score tapes and hazard tapes; a single perturbing player does not have exactly
zero surplus on a calendar, but its surplus is small enough that the calendar period does not depend on the smallest
mask hazard, which enters only through the size of the perturbations. A transfer lemma for
nearby games and the growth of one-variable semialgebraic functions then give the polynomial bound. The exponent $D_1$
is not explicit, and Solan's theorem gives no lower bound on the witness quantities in terms of $\kappa$. The
game $G_1$ forces $D_1\ge2$; for every game with one live state a horizon $688\,\kappa^{-3}\varepsilon^{-2}$ holds, uniformly
over payoff tables, with a controller for whose number of modes, in one case, no bound uniform over payoff tables is given (Theorem~\ref{ol:thm}).

\paragraph{Where it is used.}
Each of the following games is a one-live game of the class of Theorem~\ref{poly:thm-onelive} after its payoffs, which
lie in $[0,3]$, are divided by $3$ (Lemma~\ref{poly:lem-class}):
\begin{enumerate}
\item the game of the first-entry splice (Lemma~\ref{poly:lem-splice}), which passes from one root to the other;
\item the first-cross comparisons that produce the common quote and align the two barrier values
  (Lemmas~\ref{poly:lem-quote} and~\ref{poly:lem-align});
\item the comparison in which only the retained dry component is kept (Lemma~\ref{poly:lem-crosses});
\item the folded game of the square branch (Proposition~\ref{poly:prop-square}).
\end{enumerate}
In items 2 and 3 the comparison games depend on the game and on the elapsed charge $\lambda$ through their marks; the
theorem is needed in its uniform form, with a clock that depends on $\varepsilon$ and $\kappa$ only.

\subsection{Architecture of the proof}\label{poly:sec-architecture}

The proof turns the existence argument of \vthree{} into a quantitative one. \vthree{} argues by contradiction from a
\emph{gap hypothesis} (approximate equilibrium fails at both roots) and uses limits of profiles at several places. We
replace the gap hypothesis by a \emph{quantitative negation}: no $(\varepsilon_1,N_1)$-controller exists at either root,
for an explicit target $\varepsilon_1$ and an explicit horizon $N_1$. Every limit is replaced by an estimate with explicit
constants, and the only nonconstructive steps are compactness arguments over compact families of one-live games and of
thin comparison games with a fixed number of real parameters. The steps are as follows.

\paragraph{Step 1: wet layers and the lift to the real game.}
A game is \emph{normalized} if each of its rows is either dry (it holds or crosses) or absorbs surely. A general game is
reduced to finitely many normalized games $G_1,\dots,G_{N_L}$ with the same dry rows, in which a wet row absorbs surely and
pays its expected terminal payoff plus its survival-weighted value of the next layer (\vthree{}, Section~\vlab{sec:layers}).
The controller plays the actual wet row, accepts its actual outcome, and starts the next layer's controller at the actual
live successor. Its regret is at most $\eta/\kappa+(1-\kappa)^{N_L}$ when every layer controller has regret at most
$\eta$, and its honest deficit at horizon $n$ is at most $\eta_n/\kappa+(1-\kappa)^{N_L}$ when every layer controller has
deficit at most $\eta_n$ at the same horizon $n$: the horizons are not multiplied across layers
(Proposition~\ref{poly:prop-layers}).

\begin{proposition}[normalized games]\label{poly:prop-normalized}
There are universal constants $C_N,D_N$ such that every normalized game of the class with terminal payoffs in $[0,1]^3$
and least positive kernel entry at least $\kappa$ has, for every $0<\varepsilon'<1$ and each root, an
$(\varepsilon',C_N(\varepsilon'\kappa)^{-D_N})$-controller.
\end{proposition}

\noindent Theorem~\ref{poly:thm-main} follows from Propositions~\ref{poly:prop-normalized} and~\ref{poly:prop-layers}
with layer target $\varepsilon'=\varepsilon\kappa/8$ and depth $N_L=\lceil\kappa^{-1}\log(4/\varepsilon)\rceil$, and
Lemma~\ref{poly:lem-uniform}; the details are at the end of Appendix~\ref{poly:app-order}. The rest of the proof concerns a
normalized game $G$ and a target $\varepsilon'$. We put $\varepsilon_1=\varepsilon'/2$.

\paragraph{Step 2: the negation and the splice.}
If an $(\varepsilon_1,N_1)$-controller exists at one root, the first-entry splice (Lemma~\ref{poly:lem-splice}) gives an
$(\varepsilon',N_1+C_1(\varepsilon_1\kappa)^{-D_1}+1)$-controller at the other root. So it suffices to derive a contradiction
from the negation: \emph{no $(\varepsilon_1,N_1)$-controller exists at either root}.

\paragraph{Step 3: the charged finite-tree bound and the price-grid compiler.}
For an elapsed charge $\lambda>0$ let $\Jl(u,b)$ be the least cost of a finite chart tree rooted at $(u,b)$, where the
cost is the expected total debt, plus the probability of reaching a live leaf, plus $\lambda$ times the expected number of
live dates of the tree. If $\Jl(u,b)\le\rho$ for some $b\in\NB(u)$, then a deterministic cutoff at depth
$\lceil1/\lambda\rceil$, upward rounding of all quotes to a grid of mesh $\Delta$, merging of nodes by (state, depth, grid
quote) and a bounded-memory naming rule give a $(41\rho^{1/4},N_c)$-controller from $u$, with $N_c$ polynomial in
$1/\lambda$ and $1/\rho$ (Proposition~\ref{poly:prop-compiler}). Under the negation, with $\rho=(\varepsilon_1/41)^4$ and
$N_1\ge N_c$, therefore $\Jl>\rho$ at every state and every quote of its native box.

\paragraph{Step 4: the charged barrier.}
Smoothing $\Jl$ by a common positive shift gives functions $H_s,H_t$ with $\hst:=\rho/2\le H_u\le1$, first and second
derivatives bounded by $K=9C_\varphi(12/\rho)^2$, which does not depend on $\lambda$, and, for every chart,
$H_u(b)\le d_*+\lambda+\E_{\rm live}H_w(y)$ (Lemma~\ref{poly:lem-barrier}). Along any comparison profile this gives a mass
inequality over a finite prefix of $n$ dates whose only new term is $\lambda$ times the expected number of live dates
before $n$ (Lemma~\ref{poly:lem-mass}).

\paragraph{Step 5: actual first-cross comparisons and the common quote.}
At each host $u$ the one-live comparison that marks the actual first cross with the minimizer $b_v$ of $H_v$, and adds a
bonus $\xi=\hst/12$ to every true absorption, has a profile with small regret and small live mass at a polynomial horizon
(Theorem~\ref{poly:thm-onelive}, with a common positive floor added only for selecting the profile, and the Never
extraction of Lemma~\ref{poly:lem-never}). The mass inequality then gives a common quote $b\in\NB(s)\cap\NB(t)$ with
$H_w(b)\le\Hmin+\delta_H$ at both states, where $\Hmin=\min(\Hmin_s,\Hmin_t)$ (Lemma~\ref{poly:lem-quote}).

\paragraph{Step 6: the dry components.}
At the common quote, the actual first-cross comparisons with mark $b$ produce a dry crossing stock and the value
alignment $|H_s-H_t|\le\lambda/\qdry$ on a shifted sector of quotes, with $\qdry=\kappa(\nu_c/2)^3$
(Lemma~\ref{poly:lem-align}). Stage equilibria of the frozen game at $b$ have small true hazard; their wide trims are dry
and bound the natives by $\max(0,b_i-\tau/2)$ (Lemma~\ref{poly:lem-stage}); this gives derivative room at the
approximate minimum (Lemma~\ref{poly:lem-room}). A quantitative exposure test excludes minimal wet patterns of size at
least two and gives a strict deficit for single wet labels (Lemma~\ref{poly:lem-exposure}). Hence every dry loose product
is an exact equilibrium of the frozen game, and an index count gives exactly one maximal equilibrium rectangle $\Comp_u$ at
each state (Lemma~\ref{poly:lem-unique}). A comparison that keeps only $\Comp_u$ shows that $\Comp_u$ contains a row with
an actual cross (Lemma~\ref{poly:lem-crosses}).

\paragraph{Step 7: square or thin.}
If one of the rectangles has dimension at least two it contains a dry square with an actual cross; the folded one-live
game and a relay of independent small pulses inside the square give a short controller
(Proposition~\ref{poly:prop-square}), contrary to the negation. Otherwise both rectangles are thin (a vertex or an edge,
\vthree{}, ``Vertices and edges'').

\paragraph{Step 8: thin comparisons, witnesses and the de-retraction.}
In the thin case the comparison game $G'$ keeps exactly $\Comp_s$ and $\Comp_t$, marks every other dry row with $b$ and
adds the bonus $\tau$ to true absorption. Nine semialgebraic witness conditions, each with an explicit physical program,
an algebraic clock and an explicit error allowance, cover the eight leaves of the selector argument of \vthree{}
(Table~\ref{poly:tab-cover}); the conditions for ANCHOR and COVER include mandatory elapsed cutoffs and payoff caps at the
actual state (Lemmas~\ref{poly:lem-anchor} and~\ref{poly:lem-cover}). A transfer lemma for a fixed controller over a
finite prefix, and a semialgebraic growth argument, give a clock $F_{\rm thin}(t)\le C't^{-D'}$ uniform over the compact
family of thin comparisons (Proposition~\ref{poly:prop-compact}). The resulting comparison profile has form (F1), (F2) or
(F3) of \vthree{}; the mass inequality, rerun from the nominated root in form (F2), produces a dry loose product outside
the unique rectangle, a contradiction (Proposition~\ref{poly:prop-deretract}).

\paragraph{Step 9: the parameter order.}
All parameters are explicit powers of $\varepsilon_1$ and $\kappa$, or explicit polynomials in earlier ones, except the
clocks of Theorem~\ref{poly:thm-onelive} and of Proposition~\ref{poly:prop-compact}, which are polynomial. They are chosen
in the following order (Appendix~\ref{poly:app-order} gives the formulas and checks every inequality used):
\begin{enumerate}
\item the layer target $\varepsilon'=\varepsilon\kappa/8$, the depth $N_L$, and $\varepsilon_1=\varepsilon'/2$;
\item the compiler scale $\rho=(\varepsilon_1/41)^4$, the smoothing width $\delta_0=\rho/12$, the barrier floor $\hst=\rho/2$
  and the derivative bound $K$;
\item the bonuses $\tau=\xi=\hst/12$;
\item the sector shift $s=\hst/(24K(M+1))$;
\item the ladder $\nu_1=\tfrac12$, $\nu_{j+1}=s\nu_j^2/(16M)$, $\nst=\nu_5$, and the crossing threshold $\nu_c=s/(12M)$;
\item the exposure rate $p$ and the offset size $\delta_{\rm off}$;
\item the loose tolerance and the trim threshold $\ntr=s\nst^2/(96M)$;
\item the bound $\bar\delta_H$ on the accuracy of the common quote;
\item the module precision $\eo$, the floor $\zeta_f$, the one-live tolerance and clock $n_S$, the thin tolerance and
  clock $N_{\rm th}$, and the folded-game clock; all clocks are uniform over the quotes, because they are bounds over
  compact families of games;
\item the elapsed charge $\lambda$, last;
\item the compiler cutoff $H=\lceil1/\lambda\rceil$, mesh $\Delta$ and naming threshold $B$;
\item the horizon $N_1$ of the negation, which covers the compiler, every controller produced in the proof, and their
  sizes.
\end{enumerate}

\paragraph{Why the elapsed charge is chosen last.}
The charge $\lambda$ enters the proof in two ways. First, every mass inequality over a finite prefix of $n$ dates carries
the term $\lambda n$; the prefixes are the clocks $n_S$ and $N_{\rm th}$ of the comparison profiles, so $\lambda$ must be
small compared with each allowance divided by its clock, and these clocks must be fixed first. They can be fixed first
because they are uniform bounds over compact families of comparison games, and so they do not depend on the common quote,
which itself depends on $\lambda$ through the barrier. Second, the value alignment costs $\lambda/\qdry$ and the exposure
test divides it by a true hazard of order $\nst^3p^3$; so $\lambda$ must be small compared with $\hst\qdry\nst^3p^3$, and
$\qdry$, $\nst$ and $p$ are fixed in items 5 and 6. Conversely nothing chosen before $\lambda$ depends on $\lambda$: the
barrier floor $\hst$ and the derivative bound $K$ depend on $\rho$ only. The compiler's cutoff $H=\lceil1/\lambda\rceil$
and the horizon $N_1$ depend on $\lambda$ and are chosen after it.

\paragraph{Proof of Proposition~\ref{poly:prop-normalized}.}
Assume the negation of Step 2 with the parameters of Step 9. By Step 3 the barrier of Step 4 exists. If a one-live
comparison profile of Step 5 or 6 has Never probability above the square root of its regret, Lemma~\ref{poly:lem-never}
gives an $(\varepsilon_1,4)$-controller at the host, contrary to the negation. Otherwise Steps 5 and 6 apply, and
Lemma~\ref{poly:lem-crosses} shows that both rectangles contain an actual cross. In the square case
Proposition~\ref{poly:prop-square} contradicts the negation; in the thin case Proposition~\ref{poly:prop-deretract} gives
a contradiction. Hence an $(\varepsilon_1,N_1)$-controller exists at some root, and by Step 2 an
$(\varepsilon',N_1+C_1(\varepsilon_1\kappa)^{-D_1}+1)$-controller exists at both roots. Every quantity in Step 9 is at most a
universal constant times a power of $(\varepsilon'\kappa)^{-1}$, so $N_1+C_1(\varepsilon_1\kappa)^{-D_1}+1\le
C_N(\varepsilon'\kappa)^{-D_N}$ for universal $C_N,D_N$. \qed

\section{Quadratic horizons from the transition graph}\label{ol:sec}\label{qd:sec}

This section allows any finite number of live states. A game is as in Section~\ref{sec:model}, with three players, a
finite set $S$ of $d\ge1$ live states, two labels for each player at each live state and terminal payoffs in $[0,1]^3$;
$\kappa=\kappa(G)$ is the least positive entry of the collapsed kernels of all rows. We give a condition on the transitions
alone, with no condition on the payoffs, under which a horizon of order $\varepsilon^{-2}$ suffices, with a constant that
depends on the game only through $d$ and $\kappa$ (Theorem~\ref{qd:thm}). With one live state the condition always holds;
Theorem~\ref{ol:thm} then gives a horizon $C\kappa^{-3}\varepsilon^{-2}$ with an absolute constant $C$, uniform over payoff
tables, and by the game $G_1$ the exponent $2$ cannot be lowered (Corollary~\ref{ol:cor-sharp}).

\subsection{Closed sets of live states}

For a row $a$ at a live state $u$ let
\[
 D(u,a)=e(u,a)+\sum_{w\in S,\,w\ne u}P(w\mid u,a)
\]
be the probability that the row \emph{leaves} $u$, that is, that play is absorbed or crosses to another live state.

\begin{definition}[closed set of live states]\label{qd:def-class}
A nonempty set $K\subseteq S$ of live states is \emph{closed} if at every $u\in K$ there is a row $a$ that is never
absorbed ($e(u,a)=0$), leaves $u$ with positive probability ($D(u,a)>0$), and crosses only to states of $K$:
$P(w\mid u,a)=0$ for every live state $w\notin K\cup\{u\}$. Such a row \emph{keeps} $K$ at $u$.
\end{definition}

So a closed set is a set of live states inside which the players can cross from state to state for ever, without any
risk of absorption. A row that only holds ($D(u,a)=0$) keeps no set. Whether $G$ has a closed set depends only on which
entries of the collapsed kernels are positive. Examples:
\begin{itemize}
\item With one live state no row crosses, so no row keeps a set and no set is closed.
\item Draw an arrow from $u$ to $w\ne u$ whenever some row at $u$ with $e(u,a)=0$ has $P(w\mid u,a)>0$. If these arrows
  form no cycle, no set is closed: every state of a closed set has an arrow to another state of the set, and a walk along
  such arrows in a finite set without a cycle ends.
\item With two live states $s,t$, no set is closed as soon as no row at $s$ with $e(s,a)=0$ crosses to $t$ with positive
  probability, whatever the rows at $t$ are and even if some rows at $s$ only hold: then no row keeps a set at $s$, and $\{t\}$
  is not closed, since a row that keeps $\{t\}$ at $t$ would cross with positive probability, hence to $s$.
\item In $G_k$ with $k\ge2$ (Section~\ref{sep:sec-game}) the set of all levels is closed: at a level $j<k$ a row with a
  singleton advance keeps the set, and at level $k$ the row in which all three players play $W$ keeps it, since it
  crosses to level $1$.
\end{itemize}

\begin{theorem}[quadratic horizon without a closed set]\label{qd:thm}
Let $G$ be a game with three players, $d\ge1$ live states, two labels for each player at each live state and terminal
payoffs in $[0,1]^3$, and let $\kappa$ be the least positive entry of its collapsed kernels. Suppose that no set of live
states of $G$ is closed. Then for every $\varepsilon\in(0,1)$ and each initial live state there is a finite public
controller, reading the live states and the realized rows, whose profile $\sigma\in\Sh$ satisfies, at every horizon
\[
 n\ \ge\ 1548\,d^2\,\kappa^{-(2d+3)}\,\varepsilon^{-2}
\]
and for every player $i$:
\begin{itemize}
\item[(i)] the honest $n$-round average is within $\varepsilon$ of the profile's own expected terminal payoff:
  $0\le\gamma^i(\sigma)-\gamma^i_n(\sigma)\le\varepsilon$;
\item[(ii)] no unilateral deviation of $i$, which may depend on $n$ and on the full realized history, raises $i$'s
  $n$-round average by more than $\varepsilon$.
\end{itemize}
\end{theorem}

The constant depends on the game only through $d$ and $\kappa$; it is uniform over payoff tables and over transition
probabilities with the same $\kappa$, and it is not optimized. The controller counts the crosses up to a number of order
$d\kappa^{-d}\log(3/\varepsilon)$ and, between two crosses, runs the profile of Proposition~\ref{qd:prop-module} for a game
with one live state; we give no bound on its number of modes (Remark~\ref{ol:rem-uniform}). The profile tracks its own
expected payoff; no payoff vector is prescribed in advance. Theorem~\ref{qd:thm} says nothing about games that have a
closed set; these include $G_k$ for $k\ge2$, which need horizons of order $\varepsilon^{-(k+1)}$ (Theorem~\ref{thm:C}).

\subsection{One live state: a bound uniform over payoff tables}\label{qd:sec-one}

We use the notation of Appendix~\ref{poly:app-onelive}: a game of the class $\mathcal C_1(R)$ has one live state, players
$1,2,3$, labels $\{0,1\}$, and each row $a\in\{0,1\}^3$ is absorbed with probability $e(a)\in[0,1]$, paying its mean prize
$r(a)\in[0,R]^3$, and otherwise stays at the live state. Let $\kappa_0\in(0,1]$ be a number with $e(a)\ge\kappa_0$ for every
row with $e(a)>0$. The number $\kappa_0(G)$ of Section~\ref{sep:sec-games}, the least positive $e(a)$ (and $\kappa_0(G)=1$ if every row has $e(a)=0$), is such a number, and $\kappa(G)\le\kappa_0(G)$.

\begin{proposition}[one live state, uniform in the prizes]\label{qd:prop-module}
Let $G\in\mathcal C_1(R)$ and $\kappa_0$ be as above. For every $p\in(0,\kappa_0/8]$ there is a finite public controller of
independent prescriptions, reading only the realized rows, whose profile $\sigma_p$ satisfies, for every player $i$:
\begin{itemize}
\item[(a)] every strategy $s_i$ of $i$, which may use the whole history, has $\gamma^i(s_i,\sigma_{p,-i})\le
  \gamma^i(\sigma_p)+43\,R\,p\,\kappa_0^{-2}$;
\item[(b)] $\E_{\sigma_p}[X_i\tau]\le4R/(\kappa_0p)$, where $X_i\tau=0$ on plays that are never absorbed; hence
  $0\le\gamma^i(\sigma_p)-\gamma^i_n(\sigma_p)\le4R/(\kappa_0pn)$ for every $n\ge1$.
\end{itemize}
The numbers $43$ and $4$ are absolute: they depend neither on the prizes $r(a)$ nor on which rows are absorbed or with which
probabilities, beyond $\kappa_0$. The controller has four modes, except possibly when no two rows that differ in the label
of one player are both never absorbed; then it may be the cyclic profile of Lemma~\ref{qd:lem-cyclic}, with
$n_1+n_2+n_3+3$ modes.
\end{proposition}

The uniformity in the prizes is what the proof of Theorem~\ref{qd:thm} needs: there the prizes of the games with one live
state are continuation values that change with $\varepsilon$.

\begin{theorem}[one live state]\label{ol:thm}
Let $G\in\mathcal C_1(1)$ be a game with one live state, three players, two labels per player, terminal payoffs in
$[0,1]^3$, and rows that are absorbed with any probability in $[0,1]$. Put $C_G=688\,\kappa_0(G)^{-3}$. For every
$\varepsilon\in(0,1)$ there is a finite public controller of independent prescriptions, reading only the actions actually
played, whose profile $\sigma$ satisfies, at every horizon $n\ge C_G\varepsilon^{-2}$, for every player $i$:
\begin{itemize}
\item[(i)] the honest $n$-round average is within $\varepsilon/2$ of the profile's own expected terminal payoff:
  $0\le\gamma^i(\sigma)-\gamma^i_n(\sigma)\le\varepsilon/2$;
\item[(ii)] no unilateral deviation of $i$, which may depend on $n$ and on the full realized history, raises $i$'s
  $n$-round average by more than $\varepsilon$.
\end{itemize}
The constant $C_G$ depends on $G$ only through $\kappa_0(G)$, and $C_G\le688\,\kappa(G)^{-3}$. The controller has at most
four modes, except in the cyclic case of Proposition~\ref{qd:prop-module}, where it has at most
$6+4\kappa_0(G)^{-1}+86\,A_G\,\kappa_0(G)^{-2}\varepsilon^{-1}$ modes, with a number $A_G$ that depends on the game
(Remark~\ref{ol:rem-uniform}).
\end{theorem}

The theorem is Proposition~\ref{qd:prop-module} with $R=1$ and $p=\kappa_0(G)^2\varepsilon/86$
(Appendix~\ref{ol:app-proof}). For terminal payoffs in $[0,R]^3$ it applies to $G/R$ with tolerance $\varepsilon/R$, so
the horizon becomes $C_GR^2\varepsilon^{-2}$.

\begin{remark}[what is uniform]\label{ol:rem-uniform}
The horizon $688\,\kappa_0^{-3}\varepsilon^{-2}$ of Theorem~\ref{ol:thm} is uniform over all games of $\mathcal C_1(1)$
with the same $\kappa_0$: it depends neither on the payoff table nor on the absorption probabilities beyond $\kappa_0$. Two
things are not uniform. First, the number of modes in the cyclic case. The phases of Lemma~\ref{qd:lem-cyclic} have
lengths $n_k\le1+\alpha'_k/((1-\alpha'_k)p\kappa_0)$, where the shares $\alpha'_k\in(0,1)$ come from the cycle equations of
\hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}). When the largest share is below $p$ the shares are scaled up so that the largest is $p$, and then
$n_k\le1+8/(7\kappa_0)$; when some share is at least $p$ they are kept, and $\sum_kn_k\le3+A_G/p$ with
$A_G=\sum_k\alpha_k/((1-\alpha_k)\kappa_0)$, which depends on the payoff table and for which the proof gives no bound in terms of $\kappa_0$. We
claim no bound on the number of modes that is uniform over payoff tables in that case. Second, which case of the proof
applies, and the witness used in it, are obtained by existence arguments (the structure theorem of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) and
compactness of stationary equilibria of discounted games), which give no algorithm. Theorem~\ref{poly:thm-onelive} stays
as it is: its bound $C_1(\varepsilon\kappa)^{-D_1}$ on the number of modes is not given by Theorem~\ref{ol:thm}, and it is
the result for one live state used in the proof of Theorem~\ref{poly:thm-main}. The horizon part of
Theorem~\ref{poly:thm-onelive}, without the bound on the number of modes, holds with $n\ge688\,\kappa^{-3}\varepsilon^{-2}$
by Theorem~\ref{ol:thm}.
\end{remark}

The exponent $2$ cannot be lowered, already for a fixed game with deterministic rows. The required game is the game
$G_1$ of Section~\ref{sep:sec-game} (the game $G_k$ with $k=1$), and the lower bound is the case $k=1$ of
Theorem~\ref{thm:C}(a).

\begin{corollary}[the exponent $2$ is best possible]\label{ol:cor-sharp}
The game $G_1$, with its payoffs divided by $17$, is a game of $\mathcal C_1(1)$ with $\kappa=1$, and it has no closed set
of live states. There are $c_1>0$ and $\varepsilon_1\in(0,1]$ such that for every $\varepsilon\in(0,\varepsilon_1]$,
measured in the units of the payoffs of $G_1$, every independent profile (also with private seeds and private memory) whose
regret is at most $\varepsilon$ at every horizon $n\ge N$, against deviations that may use the full history, has
$N\ge c_1\varepsilon^{-2}$; and the profile of Proposition~\ref{sep:prop-onebit} with $k=1$ has regret at most $\varepsilon$
at every $n\ge\frac{256}{3}\varepsilon^{-2}$. Consequently no exponent smaller than $2$ can replace the exponent $2$ in
Theorem~\ref{ol:thm} or in Theorem~\ref{qd:thm}, and the exponent of Theorem~\ref{poly:thm-onelive} satisfies $D_1\ge2$.
\end{corollary}

\begin{proof}
With one level, the all-$W$ row moves play to level $1$, that is, it stays at the live state with probability one; every
row with at least one $Q$ is absorbed with probability one (a singleton stop, a pair stop or the triple stop). So the
collapsed kernel takes only the values $0$ and $1$, $\kappa=1$, and after division by $17$ the terminal payoffs lie in
$[14/17,1]^3$. A game with one live state has no closed set. The two bounds are Theorem~\ref{thm:C}(a) and
Proposition~\ref{sep:prop-onebit} with $k=1$ (the horizon $\frac{64}{3}k4^k\varepsilon^{-(k+1)}$ at $k=1$); they hold for
every independent profile by Lemma~\ref{sep:lem-kuhn}. The requirement of Theorem~\ref{ol:thm} (regret at most
$\varepsilon$ from $C_G\varepsilon^{-2}$ on, together with tracking) is stronger than the requirement on $N$ in the lower
bound, so a horizon $C\varepsilon^{-2+\eta}$ with $\eta>0$ for $G_1/17$ would give, in the units of $G_1$ (Scale paragraph
of Section~\ref{sep:sec-payoffs}), profiles with $N\le C\,17^{2-\eta}\varepsilon^{-2+\eta}$, which contradicts
$N\ge c_1\varepsilon^{-2}$ for small $\varepsilon$; the same argument applies to Theorem~\ref{qd:thm}, which contains the
game $G_1/17$ with $d=1$. For $D_1$, argue as in Remark~\ref{sep:rem-scope}: a tolerance $\varepsilon$ in the units of
$G_1$ is the tolerance $\varepsilon/17$ after normalization, and the controller of Theorem~\ref{poly:thm-onelive} at that
tolerance is an independent profile with regret at most $\varepsilon$ at every $n\ge C_1(\varepsilon/17)^{-D_1}$; so
$C_1 17^{D_1}\varepsilon^{-D_1}\ge c_1\varepsilon^{-2}$ for all small $\varepsilon$, which forces $D_1\ge2$.
\end{proof}

So Theorem~\ref{qd:thm} is sharp for the class of games without a closed set in the following sense: every game of the class
has a horizon of order $\varepsilon^{-2}$, and one fixed game of the class needs this order. We do not claim that every
game without a closed set needs order $\varepsilon^{-2}$.

\begin{remark}[$G_1$ has no exact equilibrium]\label{ol:rem-noexact}
In $G_1$ no independent profile has ordinary regret $0$; in particular there is no uniform $0$-equilibrium. The infimum of
the ordinary regret over $\Sh$ is $0$: the profile of Proposition~\ref{sep:prop-onebit} with $k=1$ and $\varepsilon=4p$
has ordinary regret at most $p$, for every $p\in(0,1/4]$. So the infimum is not attained.

\emph{Proof.} By Lemma~\ref{sep:lem-kuhn} it suffices to consider $\sigma\in\Sh$. Use the notation of
Section~\ref{sec:fixed}, and suppose that $\sigma\in\Sh$ has ordinary regret $0$. By
Lemma~\ref{sep:lem-budget} with $\varepsilon=0$, a joint stop and nonabsorption both have honest probability $0$. Every
row other than $WWW$ is absorbed, so the only live public history at date $t$ is $h_t=(WWW)^t$; let
$q_t=\Pp(h_t\text{ is reached})$, so $q_0=1$. If $p_1(h_t)=p_2(h_t)=p_3(h_t)=0$ at every date $t$ with $q_t>0$, then
$q_{t+1}=q_t$ at every date and play is never absorbed, which has probability $0$. So there is a date $t$ with $q_t>0$
and a player $j$ with $p_j(h_t)>0$; since a joint stop has probability $0$ and a joint stop at the date $t$ has probability at least
$q_tp_j(h_t)p_l(h_t)$ for each $l\ne j$, the two other players have $p_{j+1}(h_t)=p_{j-1}(h_t)=0$. For every player $l$, $Z_l(h_t)=0$: otherwise the deviation of $l$ that
follows $\sigma_l$ until $h_t$ and from $h_t$ on a strategy whose conditional payoff is within $\eta<Z_l(h_t)$ of
$B_l(h_t)$ gains $q_t(Z_l(h_t)-\eta)>0$. Given $h_t$, play is absorbed almost surely and only by singleton stops, so
$Y_l(h_t)=L$ for every $l$. Let $i=j-1$, so that $j=i+1$. By Lemma~\ref{sep:lem-budget},
$B_i(h_t)\ge L+p_{i+1}(h_t)-2p_{i-1}(h_t)=L+p_j(h_t)>L=Y_i(h_t)$, so $Z_i(h_t)>0$, a contradiction. \qed

For $k=1$, Remark~\ref{mom:rem-fixed}, which says that every exact equilibrium of $G_k$ has $\E[\tau X_i]=\infty$, is
therefore vacuous.
\end{remark}

\subsection{What the condition describes}\label{qd:sec-moves}

A \emph{control} is any rule that chooses, at each date, a probability distribution on the rows at the current live state
as a function of the past states, rows and outcomes; every profile, with or without a unilateral deviation, defines one.
For $j\ge0$ and $u\in S$ define $\varphi_0(u)=1$ and
\begin{equation}\label{qd:eq-depth}
 \varphi_{j+1}(u)=\max_{a:\,D(u,a)>0}\ \sum_{w\ne u}\frac{P(w\mid u,a)}{D(u,a)}\,\varphi_j(w),
\end{equation}
the maximum over the rows $a$ at $u$ with $D(u,a)>0$, and $\varphi_{j+1}(u)=0$ if there is none.

\begin{proposition}[crosses between live states]\label{qd:prop-moves}
\begin{itemize}
\item[(a)] For every control, every public history that ends at a live state $u$, and every $j\ge0$, the conditional
  probability of at least $j$ further crosses is at most $\varphi_j(u)$; and $\varphi_j(u)$ is attained from $u$ by pure rows
  that depend only on the current state and on the number of crosses made so far.
\item[(b)] Let $\mathcal K_0=S$ and let $\mathcal K_{j+1}$ be the set of states $u$ at which some row has $e(u,a)=0$,
  $D(u,a)>0$ and $P(w\mid u,a)=0$ for every $w\notin\mathcal K_j\cup\{u\}$. Then $\mathcal K_j=\{u:\varphi_j(u)=1\}$, the sets
  $\mathcal K_j$ decrease, $\mathcal K_d=\mathcal K_{d+1}$, and $\mathcal K_d$ is the union of all closed sets (empty if
  there is none).
\item[(c)] If $K$ is closed, then from every $u\in K$, playing at each state of $K$ a row that keeps $K$ gives infinitely many crosses
  with probability one. If no set is closed, then $\varphi_d(u)\le1-\kappa^d$ for every $u$, and under every control
  the probability of at least $j$ crosses is at most $(1-\kappa^d)^{\lfloor j/d\rfloor}$; the expected number of crosses
  plus one is at most $d\kappa^{-d}$.
\end{itemize}
\end{proposition}

\begin{remark}[what the condition characterizes]\label{qd:rem-exact}
By Proposition~\ref{qd:prop-moves}, the absence of a closed set is exactly the condition under which, from every
initial live state, the number of crosses has a geometric tail uniformly over all controls: without a closed set the
probability of at least $j$ crosses is at most $(1-\kappa^d)^{\lfloor j/d\rfloor}$ under every control, and with a
closed set $K$, from every state of $K$ the pure stationary profile that plays at each state of $K$ a row that keeps
$K$ gives infinitely many crosses with probability one. The condition says nothing about payoffs, and it is not necessary for a horizon of
order $\varepsilon^{-2}$ (Example~\ref{qd:ex-notnec}).
\end{remark}

\begin{example}[a closed set and regret $0$ at every horizon]\label{qd:ex-notnec}
Let $G$ have two live states $s,t$. At each of them the row in which all three players play label $0$ is absorbed with
probability one with terminal payoff $(1,1,1)$; every other row at $s$ crosses to $t$, and every other row at $t$ crosses
to $s$. The set $\{s,t\}$ is closed. The profile in which every player plays label $0$ at every date is absorbed at date
$0$, so its $n$-round average is $1-1/n$ for every player. Every play has $\tau\ge1$ and terminal payoffs at most $1$, so
no strategy has an $n$-round average above $1-1/n$: the regret is $0$ at every horizon. The honest $n$-round
average is within $1/n$ of the expected terminal payoff $1$, so (i) and (ii) of Theorem~\ref{qd:thm} hold at every
horizon $n\ge\varepsilon^{-1}$.
\end{example}

\begin{remark}[relation to the other results]\label{qd:rem-relation}
For two live states, Theorem~\ref{qd:thm} gives the horizon $6192\,\kappa^{-7}\varepsilon^{-2}$ for every game of the class
of Theorem~\ref{thm:A} that has no closed set. The game $G_2$ has a closed set, so this does not bound the exponent of
Theorem~\ref{thm:A}, and the lower bound $3$ for that exponent (Remark~\ref{sep:rem-scope}) stands. The two open questions of
Section~\ref{sec:intro} concern only games of the class that have a closed set. Theorem~\ref{cr:thm} and
Theorem~\ref{qd:thm} have different hypotheses: a game with persistent crossings and no closed set has a horizon of order
$\varepsilon^{-2}$ by Theorem~\ref{qd:thm}, and a game with persistent crossings and a closed set is covered by
Theorem~\ref{cr:thm} but not by Theorem~\ref{qd:thm}. Theorem~\ref{ol:thm} is used in the proof of Theorem~\ref{cr:thm} (Lemma~\ref{cr:lem-fold}) in
the form stated there: for a fixed game, with rows that are absorbed with any probability, and with tracking of the
profile's own payoff; the same statement with any exponent at most $3$ in place of $2$ would also serve there
(Remark~\ref{cr:rem-scope}). Theorem~\ref{ol:thm} and Theorem~\ref{qd:thm} are not used in the proof of
Theorem~\ref{thm:A}.
\end{remark}

\paragraph{The proofs in outline.} The proofs are in Appendix~\ref{ol:app}. For one live state we use the case analysis of
the fixed-game bound. Call two rows that differ only in the label of one player \emph{neighbours}. Without two neighbouring
rows that are both never absorbed, the structure theorem of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) gives one of four kinds of witness
(Proposition~\ref{poly:prop-structure}); with such a pair, a case analysis at the two rows gives a row played until
absorption, or one player who changes its label with probability $p$, or a limit of stationary equilibria of discounted
games. Two steps make the bounds independent of the payoff table. A stationary product whose absorption probability is
below $p$ is close to a row that is never absorbed, and the small probabilities with which the players leave that row are
multiplied by one common factor, so that the absorption probability becomes of order $p$; the exact indifferences of the
product keep every gain of order $p$ times the absorption probability, because the terms that are linear in the small
probabilities are multiplied by the same factor (Lemma~\ref{qd:lem-dilate}). In the cyclic case the three shares of the
phases are multiplied by a common factor, so that the largest is at least $p$; one prize of each player is then replaced
in the analysis by a number that exceeds it by at most $8pR/7$, and the expected time to absorption is bounded by counting
phases, not by the length of a cycle (Lemma~\ref{qd:lem-cyclic}). For any number of live states the profile is built
backward along the number of crosses: between two crosses the players run the profile of Proposition~\ref{qd:prop-module}
for the game with one live state in which leaving the current state pays the honest continuation value of the profile
already built for one cross more. By Proposition~\ref{qd:prop-moves} the expected number of such stretches is at most
$d\kappa^{-d}$ under every deviation, so their gains, each of order $p$, and, in honest play, their delays, each of order $1/p$, add up
without a factor that grows as $\varepsilon\downarrow0$.

\paragraph{Earlier work.} For ordinary quitting games with $m$ players a note of \hyperlink{cite.cowgill2026calendars}{Cowgill} (\hyperlink{cite.cowgill2026calendars}{2026b}) gives
horizons of order $m^2/\varepsilon^2$ for every payoff that is attainable as a uniform equilibrium payoff, with
profiles active on $O(m^2/\varepsilon)$ dates and constants uniform over payoff tables, and contains the upper bound for
$G_1$ (Section~\ref{sec:lit}). On ordinary quitting games with three players and one quit action per player, the
horizons of the note and of Theorem~\ref{ol:thm} are both of order $\varepsilon^{-2}$, with constants uniform over
payoff tables. The note in addition covers every attainable payoff and any numbers of players and of quit actions,
and it bounds the number of dates at which its profiles are active uniformly over payoff tables, which we do not do
for the number of modes in the cyclic case (Remark~\ref{ol:rem-uniform}). Theorem~\ref{ol:thm} and
Proposition~\ref{qd:prop-module} cover games with three players, two labels and one live state in which several rows
may stay at the live state and rows may be absorbed with any probability, and Theorem~\ref{qd:thm} covers several
live states. The
structure theorem of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) enters through Proposition~\ref{poly:prop-structure}, and stationary equilibria of
discounted games (\hyperlink{cite.fink1964}{Fink}, \hyperlink{cite.fink1964}{1964}) through Lemma~\ref{ol:lem-disc}.
\section{A fixed game in which stopping by all three players is better for everyone}\label{cu:sec}

The game $G_2$ of Section~\ref{sec:results} already needs a horizon of order $\varepsilon^{-3}$ for unrestricted
play (Theorems~\ref{thm:B} and~\ref{thm:C}(a)). In this section we change the terminal payoffs of $G_2$ in two respects and keep its
transitions. In the new game $G_2^+$ the row in which all three players quit pays every player more than $L=16$, which
is the limit of the honest payoffs of every ordinary $\varepsilon$-equilibrium as $\varepsilon\to0$; so the triple stop
is better for everyone. Three things change with respect to $G_2$. First, the proof of the lower bound for $G_2$ uses the
bound $\sum_jY_j(h)\le3L$ of Lemma~\ref{sep:lem-budget}, which holds because every terminal vector of $G_2$ sums to at most
$3L$; in $G_2^+$ this bound is false, and the probability of absorption by two or three quits is controlled instead by the
players' incentives. Second, $G_2^+$ satisfies the condition of Definition~\ref{wg:def-cond} for no choice of weights
(Proposition~\ref{cu:prop-outside}(b)), whereas $G_2$ satisfies it with all weights equal to one (Section~\ref{wg:sec});
so the upper bound of Section~\ref{wg:sec} does not apply to $G_2^+$. Third, the lower bound is obtained from the regret
of a profile at three finite horizons only: no ordinary regret, and hence no limit $n\to\infty$, is used. The least
horizon of $G_2^+$ is again of order $\varepsilon^{-3}$ (Theorem~\ref{cu:thm}), and its upper bound is attained by the
one-bit profile of Proposition~\ref{sep:prop-onebit}.

\begin{definition}[the game $G_2^+$]\label{cu:def-game}
Let $L=16$, $\xi=\frac14$ and $\chi=2^{-17}$. The game $G_2^+$ has three players, indexed cyclically ($i+3=i$), the live
states $s$ and $t$, and the labels $W$ and $Q$ for every player at both states. All transitions are deterministic:
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item if all three play $W$, play stays at $s$ when it is at $s$, and crosses to $s$ when it is at $t$;
\item if exactly one player plays $Q$, play crosses from $s$ to $t$; at $t$ it is absorbed with payoff $(L,L,L)$;
\item if exactly the two players $i$ and $i+1$ play $Q$, play is absorbed, at either state, with payoff $L+1$ to $i$,
  $L-2$ to $i+1$ and $L+\xi$ to the third player $i+2$;
\item if all three play $Q$, play is absorbed, at either state, with payoff $L+\chi$ to every player.
\end{itemize}
\end{definition}

\begin{table}[ht]
\centering
\caption{The game $G_2^+$: outcome of each row at each live state, in the order of players $1,2,3$; $\xi=\frac14$,
$\chi=2^{-17}$. The entries that differ from Table~\ref{tab:game} are, in each pair row, the payoff of the player who plays $W$
($16+\xi$ instead of $16$) and the row $Q\,Q\,Q$.}\label{cu:tab-game}
\begin{tabular}{ccc}
\toprule
Labels of players $1,2,3$ & at $s$ & at $t$\\
\midrule
$W\,W\,W$ & live, to $s$ & live, to $s$\\
$W\,W\,Q$, $W\,Q\,W$, $Q\,W\,W$ & live, to $t$ & $(16,16,16)$\\
$W\,Q\,Q$ & $(16+\xi,17,14)$ & $(16+\xi,17,14)$\\
$Q\,W\,Q$ & $(14,16+\xi,17)$ & $(14,16+\xi,17)$\\
$Q\,Q\,W$ & $(17,14,16+\xi)$ & $(17,14,16+\xi)$\\
$Q\,Q\,Q$ & $(16+\chi,16+\chi,16+\chi)$ & $(16+\chi,16+\chi,16+\chi)$\\
\bottomrule
\end{tabular}
\end{table}

With $s$ as level~$1$ and $t$ as level~$2$, the transitions of $G_2^+$ are exactly those of $G_2$
(Section~\ref{sep:sec-game}), and the terminal payoffs differ in two respects only: the third player of a pair stop
receives $L+\xi$ instead of $L$, and the triple stop pays $L+\chi$ to every player instead of $L-1$. All terminal payoffs
lie in $[14,17]$; dividing them by $17$ places $G_2^+$ in the class of Theorem~\ref{thm:A}, with $\kappa=1$ since all
transitions are deterministic. We measure $\varepsilon$ in the units of Table~\ref{cu:tab-game} and use the words
singleton, pair stop, triple stop and joint stop as in Section~\ref{sep:sec-game}; a \emph{singleton stop} is an
absorption at $t$ by a row with exactly one $Q$. The payoff vector of a pair stop sums to $3L-1+\xi<3L$, and that of
the triple stop to $3L+3\chi>3L$. The value of $\chi$ is small because the proof uses
$\chi<\xi(1-\xi)/(12\cdot64\cdot17)$ (Lemma~\ref{cu:lem-joint}). The inequality $\xi>\chi$ matters: if the third player
of a pair stop received at most $L+\chi$, the profile in which all three players play $Q$ at every date would have regret
$0$ at every horizon, since play is then absorbed at the first date whatever a single player does, and a deviation to
$W$ only replaces the triple stop by a pair stop of the two others.

\begin{theorem}[least horizon of $G_2^+$]\label{cu:thm}
In the game $G_2^+$, from each initial live state $u$, with $\varepsilon$ in the units of Table~\ref{cu:tab-game}:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item for every $\varepsilon\in(0,1]$, the profile $\beta$ of Proposition~\ref{sep:prop-onebit} with $k=2$ and
  $p=\varepsilon/4$ (player~$1$ plays $Q$ with probability $p$ at both states, players~$2$ and~$3$ play $W$, and all
  three play $W$ after the first date at which player~$2$ or~$3$ makes a singleton $Q$ that leaves play live) has
  $R_n(u;\beta)\le p+2Lp^{-2}/n$ for every $n\ge1$, hence regret at most $\varepsilon$ at every horizon
  $n\ge\frac{2048}{3}\varepsilon^{-3}$; at every horizon $n$ its regret in $G_2^+$ equals its regret in $G_2$;
\item there are constants $a\in(0,1]$ and $N_0$ such that for every integer $N\ge N_0$ and every profile $\sigma\in\Sh$,
  with $\eta=aN^{-1/3}$ and $H=\lceil(N+2\eta^{-3})/\eta\rceil$,
  \[
  \max\bigl\{R_N(u;\sigma),\,R_{2N}(u;\sigma),\,R_H(u;\sigma)\bigr\}>\eta ;
  \]
\item with $\varepsilon_0=aN_0^{-1/3}$, for every $\varepsilon\in(0,\varepsilon_0]$,
  \[
  a^3\varepsilon^{-3}\ \le\ \Nh(u;\varepsilon)\ \le\ \bigl\lceil\tfrac{2048}{3}\,\varepsilon^{-3}\bigr\rceil;
  \]
\item for every $\varepsilon>0$, every ordinary $\varepsilon$-equilibrium $\sigma\in\Sh$ from $u$ has
  $L-\varepsilon\le\gamma^i(u;\sigma)\le L+3\varepsilon$ for every player $i$, while the triple stop pays $L+\chi>L$ to
  every player.
\end{enumerate}
The lower bounds in (b) and (c) hold for every independent profile, including profiles with private seeds and private
memory (Lemma~\ref{sep:lem-kuhn}); correlated profiles are not covered. Deviations are arbitrary strategies that may
depend on the horizon and on the whole realized history.
\end{theorem}

The constants $a$ and $N_0$ are defined in the proof (Appendix~\ref{cu:app}) by an explicit chain of choices; they are
not optimized, and we do not evaluate them. Part~(b) is stronger than the lower bound of part~(c): it asserts that small
regret at the three horizons $N$, $2N$ and $H$, with $H$ of order $N^{4/3}$, is already impossible, whereas a profile
with $N(u;\sigma,\varepsilon)\le N$ has small regret at every horizon $n\ge N$. Part~(d) concerns ordinary
$\varepsilon$-equilibria and is used only to describe the game; it is not used in the proof of (b).

\begin{proposition}[$G_2^+$ and the sufficient conditions of the paper]\label{cu:prop-outside}
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item The natives of $G_2^+$ (Lemma~\ref{poly:lem-natives}) are $m_i(s)=m_i(t)=L$ for every player $i$.
\item For no choice of vectors $w_s,w_t$ with positive entries does $G_2^+$ satisfy the condition of
  Definition~\ref{wg:def-cond}: at each live state the triple-stop row violates it.
\item $G_2^+$ does not have persistent crossings (Definition~\ref{cr:def-pc}).
\end{enumerate}
\end{proposition}

So Theorem~\ref{cr:thm} and the theorem of Section~\ref{wg:sec} give no upper bound for $G_2^+$, and its least horizon
says nothing about the sharpness of the exponent $3$ of Theorem~\ref{cr:thm} under persistent crossings. As for $G_2$,
the two live states of $G_2^+$ form a closed set in the sense of Definition~\ref{qd:def-class}: at $s$ each row with
exactly one $Q$ crosses to $t$, at $t$ the row $W\,W\,W$ crosses to $s$, and neither is ever absorbed; so
Theorem~\ref{qd:thm} does not apply either.

\begin{remark}[what Theorem~\ref{cu:thm} does not give]\label{cu:rem-scope}
The order $\varepsilon^{-3}$ is proved for the single game $G_2^+$. It gives no upper bound for the class of
Theorem~\ref{thm:A}, it is not a cubic bound for that class, and it does not bear on the exponent of
Theorem~\ref{thm:A} beyond the lower bound $3$ for that exponent already given by $G_2$ (Remark~\ref{sep:rem-scope}). The two questions
stated in Section~\ref{sec:intro} remain open: whether every fixed game of the class has a horizon of order
$\varepsilon^{-3}$ for unrestricted play, and whether some fixed game of the class needs a larger order. A least
horizon of order $\varepsilon^{-3}$ for a fixed game with two live states is not new here; what $G_2^+$ adds is that
this order persists when the triple stop is better for every player than the limit payoff, outside the condition of
Section~\ref{wg:sec}, and that it is forced by the regret at three finite horizons. The upper bound is attained by the
one-bit profile of Proposition~\ref{sep:prop-onebit}; we do not claim that its memory is the least possible. The constants of parts~(b)
and~(c) are not computed. We do not determine whether $G_2^+$ has a proper finite interface in the sense of Appendix~\ref{if:app}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{cu:thm}(a)]
Under $\beta$ only player~$1$ plays $Q$, so every realized row has at most one $Q$, and the rows with at most one $Q$
have the same outcomes in $G_2^+$ and $G_2$. Let $j$ be a deviating player and $\sigma'_j$ any strategy of $j$. Under
$(\sigma'_j,\beta_{-j})$ every player other than $j$ and player~$1$ plays $W$ at every history, so every realized row has
at most two $Q$'s, and a row with two $Q$'s is a pair stop of $j$ and player~$1$. Rows with at most one $Q$ have the same
outcomes in the two games, and a pair stop pays the same amounts to the two players of the pair in the two games; the
two games differ only in the payoff of the third player of a pair stop and in the triple stop, which cannot occur.
Since the transitions of the two games are the same and $\beta$ and $\sigma'_j$ are functions of the public history (and, for $\sigma'_j$, of $j$'s own randomization),
the joint law of the play and of $(\tau,X_j)$ under $(\sigma'_j,\beta_{-j})$ is the same in $G_2^+$ as in $G_2$, and the
same holds for honest play. Hence $\gamma^j_n(u;\sigma'_j,\beta_{-j})$ and $\gamma^j_n(u;\beta)$ are the same in the two
games for every $n$, every $j$ and every $\sigma'_j$, and so is $R_n(u;\beta)$. Proposition~\ref{sep:prop-onebit} with
$k=2$ gives, for $G_2$, $R_n(u;\beta)\le p+Lkp^{-k}/n=p+2Lp^{-2}/n$ and $R_n(u;\beta)\le\varepsilon$ for every
$n\ge\frac{64}{3}k4^k\varepsilon^{-(k+1)}=\frac{2048}{3}\varepsilon^{-3}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cu:prop-outside}]
(a) This is Lemma~\ref{cu:lem-security}(c) in Appendix~\ref{cu:app}.

(b) By (a), $m(s)=m(t)=(L,L,L)$. The condition of Definition~\ref{wg:def-cond} requires at each live state $u$ a vector
$w_u$ with positive entries such that, for every row $a$ at $u$,
$w_u\cdot\bigl(g(u,a)+\sum_vP(v\mid u,a)m(v)-m(u)\bigr)\le0$, where $g(u,a)$ is the expected terminal payoff vector paid
at the date of $a$ and $P(v\mid u,a)$ the probability of moving to the live state $v$. For the triple-stop row $a=QQQ$ at
$u\in\{s,t\}$ play is absorbed with payoff $(L+\chi)(1,1,1)$, so the bracket equals $(\chi,\chi,\chi)$ and the left side
is $\chi(w_{u,1}+w_{u,2}+w_{u,3})>0$ for every $w_u$ with positive entries. (In $G_2$ the same row gives the bracket
$(-1,-1,-1)$.)

(c) We follow the proof of Proposition~\ref{cr:prop-G2}, in the units of Table~\ref{cu:tab-game}, with one change; as there, $W$ and $Q$ without an index are labels and $W_i$ is a coordinate of the common limit value.
Suppose a sequence as in Definition~\ref{cr:def-pc} exists, and take the limit objects of Lemma~\ref{cr:lem-limit}. If
the limit $x$ is absorbed with positive probability at some state, Lemma~\ref{cr:lem-wet} gives, for every
$\varepsilon\in(0,1)$, a profile of $\Sh$ with regret at most $\varepsilon$ at every horizon $n\ge2T_0/\varepsilon$, where
$T_0$ does not depend on $\varepsilon$; in the units of the table this gives $\Nh(u;\varepsilon)\le34T_0/\varepsilon$
for small $\varepsilon$, contrary to Theorem~\ref{cu:thm}(c). (This is the change: the proof for $G_2$ uses the delay bound
of Theorem~\ref{thm:C}(a) here.) So $x$ is never absorbed. Every row at $t$ other than $W\,W\,W$ is absorbed, so
$x(t)=W\,W\,W$. At $s$ a row with two or three $Q$'s is absorbed, so at most one player, say $i$, has $Q$ in the support of
$x_i(s)$, and the crossing probability from $s$ is $r=x_i(s)(Q)$, which is positive. A player that plays $Q$ at $s$ and
again at $t$ is absorbed within two dates with a terminal payoff of at least $14$, whatever the others do, so the
discounted payoffs are at least $14\beta_n>0$, the case $e^n_s+e^n_t=0$ of Lemma~\ref{cr:lem-dry} does not occur, and
Lemma~\ref{cr:lem-dry}(a) and~(b) give a common limit $W$ and a limit point $M\ge W$ of convex combinations of terminal vectors
of $G_2^+$. Lemma~\ref{cr:lem-limit}(a) for player $i-1$ and the label $Q$ at $s$ (player $i$ plays $Q$ with probability
$r$, player $i+1$ plays $W$) reads $W_{i-1}\ge17r+(1-r)W_{i-1}$: with probability $r$ the pair $\{i-1,i\}$ stops and
player $i-1$ receives $L+1=17$, and otherwise play crosses to $t$. So $W_{i-1}\ge17$ and $M_{i-1}\ge17$. No terminal
payoff of $G_2^+$ exceeds $17$ ($L+\xi$ and $L+\chi$ are smaller), and the only terminal vector whose coordinate $i-1$
equals $17$ is that of the pair stop $\{i-1,i\}$, which gives $14$ to player $i$; so $M$ puts all its weight on that
vector and $M_i=14$. But Lemma~\ref{cr:lem-limit}(a) for player $i$ and the label $Q$ at $t$ against $W\,W\,W$ gives
$W_i\ge16$, and $M_i\ge W_i\ge16$, a contradiction.
\end{proof}

\section{A bound from a weighted graph of the players' own min-max payoffs}\label{wg:sec}

In this section the number of live states is arbitrary. A game is as in Section~\ref{sep:sec-games}, with a finite set
$S$ of live states, three players, two labels for every player at every live state, and terminal payoffs $R(u,a)\in[0,1]^3$;
transitions may hold, cross and absorb with any probabilities. Payoffs, regrets and horizons are those of
Section~\ref{sep:sec-payoffs}. By the paragraph ``Scale'' of Section~\ref{sec:model}, every statement below holds for
any bounded nonnegative terminal payoffs after division by their largest value; the condition and the graph defined below
do not change under this division. For a row $a$ at $u$ we write $g(u,a)=e(u,a)R(u,a)$ for the expected terminal payoff
received from absorption at that date ($g(u,a)=0$ if $e(u,a)=0$).

\paragraph{Natives.} Lemma~\ref{poly:lem-natives} is stated for two live states, but its proof uses neither the number of
live states nor the number of labels. For every game of this section it gives, for each player $i$, the native
$m_i=\lim_kT_i^k0$, the least nonnegative fixed point of $T_i$, and stationary peer products $y^i$ that hold $i$ to
$m_i(w)$ from every live state $w$; and against any two peers who randomize independently, $i$ has a reply worth at least
$(T_i^k0)(w)$ for every $k$. Hence $m_i(u)$ is the least payoff to which the other two players, randomizing
independently, can hold player $i$ from $u$: against every such play $i$ has replies worth arbitrarily close to $m_i(u)$,
and the products $y^i$ hold it to $m_i(u)$. We write $m(u)=(m_1(u),m_2(u),m_3(u))$. The natives are semialgebraic
functions of the game data (Lemma~\ref{poly:lem-natives}); in the examples below they are found by hand.

\begin{definition}[weighted native condition; the graph $\Gamma(G)$]\label{wg:def-cond}
A game $G$ satisfies the \emph{weighted native condition} if for every live state $u$ there is a vector $w_u\in(0,\infty)^3$
with
\begin{equation}\label{wg:eq-cond}
w_u\cdot\Bigl(g(u,a)+\sum_{v\in S}P(v\mid u,a)\,m(v)-m(u)\Bigr)\le0\qquad\text{for every row $a$ at $u$.}
\end{equation}
The weights may differ from state to state. The directed graph $\Gamma(G)$ has as vertices the live states $u$ with
$m(u)\ne0$, and an edge from $u$ to $v$ if $m(u)=m(v)$ (as vectors) and some row $a$ at $u$ with $e(u,a)=0$ has
$P(v\mid u,a)>0$. We write $\Upsilon(G)$ for the largest number of vertices of a strongly connected component of $\Gamma(G)$; a
vertex that lies on no cycle forms a component with one vertex.
\end{definition}

The condition is a condition on the natives, not on the payoff table alone: it says that, for some positive weighting of
the players at $u$, no row gives more than the native vector $m(u)$ in the weighted sum, when absorption is paid and
every live state reached is valued at its native vector. With $w_u=(1,1,1)$ it says that no row raises the sum of the
three natives. The quantity $\Upsilon(G)$ is at most the number of live states $|S|$; it is not the length of a shortest singleton route of Appendix~\ref{dag:app}.

\begin{theorem}[a horizon from the weighted graph]\label{wg:thm}
Let $G$ be a game of this section that satisfies the weighted native condition, and let $\Upsilon=\Upsilon(G)$.
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item If $m(u)=0$ for every live state $u$, then from every live state every play pays $0$ to every player, under every
  profile; every profile has regret $0$ at every horizon.
\item Otherwise there are constants $C_G$ and $\varepsilon_G>0$, depending on $G$, such that for every
  $\varepsilon\in(0,\varepsilon_G]$ and every initial live state $u$ there is a profile $\sigma\in\Sh$ with, for every
  player $i$ and every horizon $n\ge C_G\varepsilon^{-(\Upsilon+1)}$,
  \[
  R_n(u;\sigma)\le\varepsilon,\qquad\bigl|\gamma^i_n(u;\sigma)-m_i(u)\bigr|\le\varepsilon,
  \]
  and with $\E_\sigma[X_i\tau]\le C_G\varepsilon^{-\Upsilon}$, where $X_i\tau=0$ on plays that are never absorbed. Deviations are
  arbitrary strategies of the full history; they may depend on $n$.
\end{enumerate}
In particular $\Nh(u;\varepsilon)\le C_G\varepsilon^{-(\Upsilon+1)}$ for every live state $u$ and every
$\varepsilon\in(0,\varepsilon_G]$.
\end{theorem}

\begin{remark}[the profile and the constants]\label{wg:rem-profile}
The profile is built separately for each tolerance and each initial state. Call an \emph{episode} a maximal stretch of
dates spent in one strongly connected component of $\Gamma(G)$. In the $j$-th episode the players use stationary products
that depend on the component, the current state and a number $p_j=c\,\varepsilon/(j+1)^2$, with $c>0$ depending on $G$;
at states with native $0$ the prescription does not matter, since from such a state every play pays $0$
(Lemma~\ref{wg:lem-zero}). The first player who plays a label that has probability zero under the prescription (the one with the smallest index, if several do so at the same date) is held to
its native: from the next date on the other two play the products $y^i$ of Lemma~\ref{poly:lem-natives} for ever. So the
profile depends on the public history through the current state, an episode counter and the name of the player held to
its native, if any. The episode counter is unbounded: the profile has countably many modes, it is not a finite public
controller, and it is not a date-and-state profile; we claim no bound on a number of modes. The constants $C_G$ and
$\varepsilon_G$ depend on the weights $w_u$, on limits of equilibria of one-date games chosen along subsequences in the
proof (Appendix~\ref{wg:app-block}), on the least positive absorption probability $\kappa_0(G)$ of a row, on the least
distance between two different native vectors, on the number of components of $\Gamma(G)$ and on $\Upsilon$. They are not
computed, and no bound uniform over payoff tables or in $\kappa(G)$ is claimed. The exponent $\Upsilon+1$ is an upper bound for
each game of the class; it is not claimed to be the order of the least horizon of a given game
(Remark~\ref{wg:rem-sharp}). The tracked payoff is the native vector $m(u)$, not a payoff chosen in advance.
\end{remark}

\begin{corollary}[two live states]\label{wg:cor-two}
Every game of the class of Theorem~\ref{thm:A} that satisfies the weighted native condition has
$\Nh(u;\varepsilon)\le C_G\varepsilon^{-3}$ from both live states for $\varepsilon\in(0,\varepsilon_G]$, and
$\Nh(u;\varepsilon)\le C_G\varepsilon^{-2}$ if $\Upsilon(G)=1$, with $C_G,\varepsilon_G$ depending on the game.
\end{corollary}

\begin{proof}
With two live states $\Upsilon(G)\le2$; apply Theorem~\ref{wg:thm}.
\end{proof}

Corollary~\ref{wg:cor-two} is a bound for each fixed game of a subclass, with a constant that depends on the game. It is not
a bound for the class of Theorem~\ref{thm:A}, it gives no information on the exponent $D$ of Theorem~\ref{thm:A}, and we do
not claim that the general bound is cubic. For a fixed game of the class of Theorem~\ref{thm:A} that satisfies neither the
weighted native condition nor one of the other sufficient conditions of this paper (Remark~\ref{wg:rem-relation}), no
horizon of order $\varepsilon^{-3}$ is claimed; whether every such game has one, and whether some such game needs a horizon
of larger order, are open. With one live state $\Upsilon(G)\le1$, and Theorem~\ref{wg:thm} gives the order $\varepsilon^{-2}$ that
Theorem~\ref{ol:thm} gives for every fixed game with one live state, without the condition.

\begin{remark}[in what sense the exponent is sharp]\label{wg:rem-sharp}
For every $k\ge1$ the game $G_k$ of Section~\ref{sep:sec-game} satisfies the weighted native condition with all
weights equal to $1$, and $\Gamma(G_k)$ is one strongly connected component with $k$ vertices, so $\Upsilon(G_k)=k$: every native is $16$ (in the
units of the table), the all-$W$ resets and the singleton advances are never absorbed and keep the native, a singleton stop
pays $(16,16,16)$, and a pair or triple stop lowers the sum of the payoffs by $1$ or $3$. By Theorem~\ref{thm:C}(a),
$\Nh(\varepsilon)\ge c_k\varepsilon^{-(k+1)}$ for small $\varepsilon$, for every independent profile. So for each $k$ the
exponent $\Upsilon+1$ of Theorem~\ref{wg:thm} cannot be lowered for the games that satisfy the condition with
$\Upsilon(G)=k$: it is an upper bound for every such game, and one fixed game among them needs that order. For an
individual game the order can be smaller. The reset-DAG game of Definition~\ref{dag:def} with live states $s_0,s_1,s_2$ of
ranks $1,2,3$, in which a singleton $Q$ of player~$1$ at $s_0$ stops, singletons of players~$2$ and~$3$ at $s_0$ advance
to $s_1$, every singleton at $s_1$ advances to $s_2$ and every singleton at $s_2$ stops, has every native equal to $16$,
satisfies the condition with all weights $1$, and $\Gamma$ is one component with three vertices
($s_0\to s_1\to s_2\to s_0$); Theorem~\ref{wg:thm} gives only $O(\varepsilon^{-4})$, while its shortest singleton route
has length $1$ and Theorem~\ref{dag:thm} gives $\Nh(\varepsilon)=\Theta(\varepsilon^{-2})$; its three states form a
closed set, so Theorem~\ref{qd:thm} does not apply to it. For $\Upsilon=1$ the game $G_1$ already shows that the exponent $2$
cannot be lowered. The next proposition gives a game of the class of Theorem~\ref{thm:A}
with two live states, crossings in both directions and two different native vectors, in which $\Upsilon=1$ and the least
horizon is of order $\varepsilon^{-2}$.
\end{remark}

\begin{definition}[the game $G_{\rm w}$]\label{wg:def-example}
The game $G_{\rm w}$ has live states $s,t$, players $1,2,3$ indexed cyclically and labels $W,Q$. At $s$: if all play $W$,
play stays at $s$; if exactly one player plays $Q$, play is absorbed with $(16,16,16)$; if exactly the players $i$ and
$i+1$ play $Q$, play is absorbed with $17$ to $i$, $14$ to $i+1$ and $16$ to $i+2$; if all three play $Q$, play moves to
$t$ with probability $\frac12$ and is absorbed with $(15,14,13)$ with probability $\frac12$. At $t$ every row moves to
$s$ with probability $\frac12$ and is absorbed with $(14,16,18)$ with probability $\frac12$. Terminal payoffs lie in
$[13,18]$; dividing them by $18$ places the game in the class of Theorem~\ref{thm:A}.
\end{definition}

\begin{proposition}[two live states, $\Upsilon=1$, order $\varepsilon^{-2}$]\label{wg:prop-example}
In the units of the payoffs of $G_{\rm w}$:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $m(s)=(16,16,16)$ and $m(t)=(15,16,17)$; $G_{\rm w}$ satisfies the weighted native condition with all weights equal
  to $1$; $\Gamma(G_{\rm w})$ has the single edge $s\to s$, so $\Upsilon(G_{\rm w})=1$; and no set of live states is closed in
  the sense of Definition~\ref{qd:def-class}.
\item For every $\varepsilon\in(0,1]$ and both initial live states, $\Nh(\varepsilon)\le72\,\varepsilon^{-2}$: the
  stationary profile in which player~$1$ plays $Q$ with probability $\varepsilon/2$ at $s$ and all other labels are $W$
  has ordinary regret at most $\varepsilon/2$ and regret at most $\varepsilon$ at every horizon $n\ge72\,\varepsilon^{-2}$.
\item There are $c>0$ and $\varepsilon_0>0$ such that for every $\varepsilon\in(0,\varepsilon_0]$ and both initial live
  states, every profile $\sigma\in\Sh$ with $R_n(\sigma)\le\varepsilon$ for all $n\ge N$ has $N\ge c\,\varepsilon^{-2}$;
  that is, $\Nh(\varepsilon)\ge c\,\varepsilon^{-2}$. Deviations are arbitrary strategies of the full history, and by
  Lemma~\ref{sep:lem-kuhn} the bound holds for every independent profile, also with private seeds and private memory;
  correlated profiles are not covered.
\end{enumerate}
The constants $c$ and $\varepsilon_0$ are given in the proof; they are not evaluated.
\end{proposition}

The proof is in Appendix~\ref{wg:app-example}. The program \nolinkurl{check_weighted_condition_example.py} of
Section~\ref{sec:code} computes in rational arithmetic the rows of $G_{\rm w}$, the condition and the graph of part~(a)
with the natives taken as inputs, and the exact payoffs of the profile of part~(b) at several horizons. An upper bound of the same order as in part~(b), with a larger
constant, also follows from Theorem~\ref{qd:thm}, since $G_{\rm w}$ has no closed set; part~(c) is proved by the method of
Lemmas~\ref{sep:lem-delay} and~\ref{sep:lem-decisive}, adapted to a game in which play can cross.

\begin{remark}[relation to the other sufficient conditions]\label{wg:rem-relation}
The weighted native condition, the persistent crossings of Theorem~\ref{cr:thm}, the proper interfaces of
Appendix~\ref{if:app} and the absence of a closed set in Theorem~\ref{qd:thm} are different sufficient conditions: by the
examples below, the weighted native condition implies none of the other three, and neither a proper interface nor the
absence of a closed set implies it. The
game $G_2$ satisfies the weighted native condition (Remark~\ref{wg:rem-sharp}) but has neither persistent crossings
(Proposition~\ref{cr:prop-G2}) nor a proper interface (Proposition~\ref{if:prop-g2}), and its two levels form a closed
set; so among these results only Theorem~\ref{wg:thm} gives an upper bound for $G_2$, of the order $\varepsilon^{-3}$ that
Theorem~\ref{thm:B} already gives. The game of Remark~\ref{if:rem-returns} has a proper interface, but its natives are
$0$ at both states (the products in which the other two play $W$ at $s$ and $Q$ at $t$ hold each player to $0$) while the
row in which $A$ and $B$ play $Q$ at $s$ pays $(1,0,0)$, so it satisfies~\eqref{wg:eq-cond} for no weights; its two states
form a closed set. In Example~\ref{if:ex-offplan} the natives are $0$ at $s$ and $(1,1,1)$ at $t$, and the row $QWW$ at
$s$ violates~\eqref{wg:eq-cond} for every weight, while no set of its live states is closed (the only row at $s$
that crosses, $QWW$, leads to $t$, where every row is absorbed). The game $G_2^+$ of Section~\ref{cu:sec} satisfies the condition for no
weights (Proposition~\ref{cu:prop-outside}). Appendix~\ref{if:app} is therefore not replaced by Theorem~\ref{wg:thm}.
\end{remark}

\paragraph{Outline of the proof of Theorem~\ref{wg:thm}.} At a state with native $0$ the condition forces every row to pay
$0$ and to lead only to states with native $0$ (Lemma~\ref{wg:lem-zero}); this gives part~(a). For part~(b) we cut play at
the first move out of a strongly connected component $B$ of $\Gamma(G)$, and value a move to an outside live state $v$ at
the native vector $m(v)$; the natives of the game so cut equal those of $G$ on $B$ (Lemma~\ref{wg:lem-stopped}). Inside
$B$ all states have the same native vector $\bar m$, and the condition reads $w_u\cdot(g-e\bar m)\le0$, where $g$ and $e$ now include
the valued moves out of $B$. Equilibria of one-date games at each state, with internal moves valued at $\bar m-\eta(1,1,1)$, and
their limits as $\eta\to0$, sort the states of $B$ into \emph{routing} states, at which play can be moved inside $B$
without being absorbed or leaving $B$, and \emph{productive} states, at which one label played with probability of order
$p$, or two such labels, or a product that does not depend on $p$, end the cut game with expected payoff $\bar m$ up to an error of order $p$ times the probability of
ending (Lemmas~\ref{wg:lem-local}--\ref{wg:lem-kinds}). A contradiction with the definition of the natives shows that from
every routing state some path of at most $|B|-1$ routing moves, each of probability at least of order $p$, reaches a
productive state, and that the ending probability there is of order $p^2$ only when $B$ has at least two productive states
(Lemma~\ref{wg:lem-route}). So $B$ is left after an expected time of at most order $p^{-|B|}$, and every deviation gains at most of order $p$
(Lemma~\ref{wg:lem-block}). In $G$ the $j$-th episode uses $p=p_j$; the gains add up to order $\varepsilon$, and the number
of episodes has a geometric tail, because moves to a different native vector change a bounded quantity by a fixed amount,
rows that can be absorbed are absorbed with probability at least $\kappa_0(G)$, and the other moves between components
follow an acyclic graph. Lemma~\ref{sep:lem-identity} turns the bound of order $\varepsilon^{-\Upsilon}$ on the expected time into a sufficient
horizon of order $\varepsilon^{-(\Upsilon+1)}$.
\section{A cubic horizon when crossings persist}\label{cr:sec}

Theorem~\ref{thm:A} gives a horizon $C(\varepsilon\kappa)^{-D}$ with an exponent $D$ that is not computed. This section
gives a sufficient condition under which a fixed game of the class has a horizon of order $\varepsilon^{-3}$. The
condition is stated in terms of discounted equilibria; it is not satisfied by every game of the class, and the theorem
of this section gives no upper bound on the exponent $D$ of Theorem~\ref{thm:A}.

\paragraph{Discounted equilibria and crossing probabilities.} Let $G$ be a game of the class of
Theorem~\ref{thm:A}, with live states $s$ and $t$; for a live state $u$ we write $\bar u$ for the other one. A
\emph{stationary profile} is a pair $x=(x(s),x(t))$ of products, $x(u)$ being played at every date at which play is
at $u$, whatever the history. For $\beta\in(0,1)$ the \emph{$\beta$-discounted payoff} of player $i$ under a profile
$\sigma$ from $u$ is $\E_\sigma[\beta^{\tau-1}X_i]$, with $\tau$ and $X_i$ as in Section~\ref{sep:sec-payoffs} (a play
that is never absorbed contributes $0$); up to the factor $1-\beta$ and a shift of one date this is the normalized
discounted sum of the stage payoffs, and neither change affects the equilibria. A stationary profile $x$ is a
\emph{stationary $\beta$-discounted equilibrium} if, from each initial live state, no player can raise its
$\beta$-discounted payoff by any unilateral deviation. Such profiles exist for every $\beta$
(\hyperlink{cite.fink1964}{Fink}, \hyperlink{cite.fink1964}{1964}; \hyperlink{cite.takahashi1964}{Takahashi}, \hyperlink{cite.takahashi1964}{1964}). The \emph{crossing probability} of a product $y$ at $u$ is
\[
 c(u,y)=\sum_{a}y(a)\,P(\bar u\mid u,a),
\]
the probability that a date at $u$ at which $y$ is played moves play to $\bar u$ (not conditioned on survival).

\begin{definition}[persistent crossings]\label{cr:def-pc}
The game $G$ has \emph{persistent crossings} if there are discount factors $\beta_n\to1$ and stationary
$\beta_n$-discounted equilibria $x^n$ of $G$ such that
\[
 \liminf_{n\to\infty}\ \min\bigl\{c(s,x^n(s)),\,c(t,x^n(t))\bigr\}>0 .
\]
\end{definition}

\noindent Both directions are required: along the sequence, the probability of crossing in one date from $s$ to $t$
and the probability of crossing from $t$ to $s$ stay bounded away from zero. Passing to a subsequence, the condition
is equivalent to the existence of such a sequence that converges to a stationary profile whose two crossing
probabilities are positive. Nothing is assumed about the limit of the discounted values, about the products of the
limit (they may be mixed, and they may or may not absorb), or about the natives.

\begin{theorem}[cubic horizon under persistent crossings]\label{cr:thm}
Let $G$ be a game of the class of Theorem~\ref{thm:A} that has persistent crossings. There is a constant $C_G$ such
that for every $\varepsilon\in(0,1)$ and each initial live state there is a profile $\sigma\in\Sh$ (independent
behavioral strategies of the public history) with the following properties at every horizon $n\ge C_G\varepsilon^{-3}$:
\begin{itemize}
\item[(i)] the honest $n$-round average of every player is within $\varepsilon$ of its own expected terminal payoff
  under $\sigma$;
\item[(ii)] no player gains more than $\varepsilon$ in $n$-round average by any unilateral deviation, which may depend
  on $n$ and on the full realized history.
\end{itemize}
The constant $C_G$ depends only on $G$: it is determined by the limit of one fixed sequence as in
Definition~\ref{cr:def-pc} (the limit products and their crossing probabilities, the limit discounted value, the
limit weights with which finitely many rows of $G$ carry the absorption law of the discounted equilibria, and the
absorption and crossing probabilities and mean terminal vectors of these rows against the limit products), and, in
one case, by the constant of Theorem~\ref{ol:thm} for one one-live game built from $G$.
\end{theorem}

The proof is in Appendix~\ref{cr:app}. It passes to the limit of the discounted equilibria. If the limit stationary
profile absorbs with positive probability at some state, it is itself an exact equilibrium of $G$ once every player
who uses an action outside its support is held to its native, and the horizon is at most of order $1/\varepsilon$. Otherwise
the limit absorbs at neither state, the discounted values converge to a common vector $W$, and the limit law of the
terminal payoff of the discounted equilibria is at least $W$ in every coordinate. A classification of the rows that
carry this limit law then leaves three cases: (R) at some state there is a pure action profile that is never
absorbed, crosses with
positive probability and from which no unilateral deviation can be absorbed; play is then reduced to a game with one
live state, and Theorem~\ref{ol:thm} applies; (P) two players at one state are each indifferent to the joint row that
they absorb, and the third receives at least its coordinate of $W$; small independent probabilities of the two actions
then give expected absorption time of order $\varepsilon^{-2}$; (S) the law is carried by rows in which a single
player changes its action. In case (S) the rows are combined into phases by an exact arithmetic of weights, and a
player whose mixed action is part of the background of such a row could gain by choosing its actions after
observing the history. This gain is bounded by a credit of size $\varepsilon/4$ per player: each realized action is
charged its exact expected gain, and the probabilities of the issuing actions shrink as a player's credit is used.
A potential function shows that in honest play the expected number of dates is of order $\varepsilon^{-2}$; the
horizon is this time divided by $\varepsilon$.

\begin{remark}[what the theorem does not give]\label{cr:rem-scope}
\emph{Hypothesis.} Theorem~\ref{cr:thm} holds under persistent crossings only; it is a sufficient condition, not a
selector that applies to every game of the class, and it does not bound the exponent $D$ of Theorem~\ref{thm:A} from
above. Whether every fixed game of the class has a horizon of order $\varepsilon^{-3}$ for unrestricted play, and
whether some fixed game of the class has a larger least horizon for unrestricted play, are open; by
Theorem~\ref{qd:thm} and Corollary~\ref{wg:cor-two}, games without a closed set of live states and games that satisfy
the weighted native condition of Section~\ref{wg:sec} have a horizon of order at most $\varepsilon^{-3}$. Whether the exponent
$3$ is best possible among games with persistent crossings is also open.
\emph{The game $G_2$.} The game $G_2$ of Section~\ref{sec:results} (payoffs divided by $17$) does \emph{not} have
persistent crossings (Proposition~\ref{cr:prop-G2} in Appendix~\ref{cr:app}). So Theorem~\ref{cr:thm} says nothing
about $G_2$; its least horizon $\Theta(\varepsilon^{-3})$ comes from Theorem~\ref{thm:B}, and it does not show that the
exponent of Theorem~\ref{cr:thm} cannot be lowered. The game $G_2^+$ of Section~\ref{cu:sec} does not have persistent
crossings either (Proposition~\ref{cu:prop-outside}(c)), so it does not show this either. The game of Appendix~\ref{ex:app} has a branch of stationary
discounted equilibria along which the crossing probabilities at both states tend to zero.
\emph{When the hypothesis holds.} If every row at $s$ and every row at $t$ crosses with probability at least $\delta>0$,
then every product crosses with probability at least $\delta$ at both states, and every sequence of stationary
discounted equilibria satisfies Definition~\ref{cr:def-pc}.
\emph{Memory and constants.} The profile is a function of the public history. In case (S) it keeps real-valued
records (the remaining weights of the rows of the current phase and the credits of the players), and we do not
bound its number of modes; no finite controller and no controller size is claimed. The constant $C_G$ is not explicit,
and no bound on it in terms of $\kappa$, or uniform over payoff tables, is shown.
\emph{Dependence.} Case (R) uses Theorem~\ref{ol:thm} (fixed game, one live state, rows that absorb with any
probability, payoff tracking, horizon of order $\varepsilon^{-2}$), in Lemma~\ref{cr:lem-fold} only; any horizon of
order at most $\varepsilon^{-3}$ for that theorem would suffice. With Theorem~\ref{poly:thm-onelive} in its place the
same proof gives the exponent $\max\{3,D_1\}$.
\end{remark}

\section{When a linear horizon is possible for regret with payoff tracking}\label{mom:sec}

This section uses a benchmark different from the one of Sections~\ref{sec:results} and~\ref{sec:fixed}: besides small regret, the honest average must be close to the profile's own eventual payoff. The criterion below concerns this joint benchmark only. It does not characterize the regret-only horizons $N_\Sigma(\varepsilon)$, and its quantity $F_*$ (a payoff-weighted time, over exact equilibria) is not the delay $\Del(\varepsilon)$ of Definition~\ref{sep:def-regret} (a plain expected time, over $\varepsilon$-equilibria).

\paragraph{Setting.} In this section $G$ is any finite recursive game with any finite numbers of players, live states and actions, with the monitoring and timing of Section~\ref{sec:model}: stage payoffs are zero before absorption, terminal payoffs are bounded and nonnegative, a play that is never absorbed pays zero, and players observe states and realized actions. The initial live state is fixed. Profiles are in $\Sh$ (independent behavioral strategies of the public history; by Lemma~\ref{sep:lem-kuhn} this includes every profile of independently mixed strategies), and deviations are arbitrary. For a profile $\sigma$ write $U_i=\E_\sigma X_i$ and $A_i(n)=\E_\sigma[X_i(1-\tau/n)^+]$, so that $n(U_i-A_i(n))=\E_\sigma[X_i\min(n,\tau)]$ by Lemma~\ref{sep:lem-identity}.

\begin{definition}\label{mom:def}
Let $N_{\rm own}(\varepsilon)$ be the least integer $N\ge1$ for which some profile $\sigma\in\Sh$ satisfies, for every $n\ge N$: (1) no unilateral deviation raises any player's horizon-$n$ average by more than $\varepsilon$; and (2) every player's honest horizon-$n$ average is within $\varepsilon$ of its own eventual payoff $U_i$ under $\sigma$. For a vector $v$, $N_v(\varepsilon)$ is defined in the same way with (2) replaced by (2$'$): every player's honest horizon-$n$ average is within $\varepsilon$ of $v_i$. Let
\[
F_*=\inf\Bigl\{\max_i\E_\sigma[\tau X_i]:\ \sigma\in\Sh\ \text{an exact ordinary equilibrium}\Bigr\},
\]
and let $F(v)$ be the same infimum over the exact ordinary equilibria with eventual payoff vector $v$; the infimum of the empty set is $+\infty$, and the moments may be infinite. Here $\tau X_i=0$ on plays that are never absorbed.
\end{definition}

\begin{theorem}\label{mom:thm}
In the extended nonnegative reals, $\lim_{\varepsilon\downarrow0}\varepsilon N_{\rm own}(\varepsilon)=F_*$. In particular a horizon $N_{\rm own}(\varepsilon)=O(1/\varepsilon)$ exists if and only if some exact ordinary equilibrium has finite payoff-weighted expected absorption time $\max_i\E[\tau X_i]$. For every vector $v$,
\[
\tfrac12F(v)\le\liminf_{\varepsilon\downarrow0}\varepsilon N_v(\varepsilon)\le\limsup_{\varepsilon\downarrow0}\varepsilon N_v(\varepsilon)\le F(v).
\]
\end{theorem}

Absorption need not be almost sure at an equilibrium with finite $F_*$: only payoff-weighted time enters.

\begin{proof}
\emph{Upper bounds.} Let $\sigma$ be an exact ordinary equilibrium with $M=\max_i\E_\sigma[\tau X_i]<\infty$. For every deviation, the horizon-$n$ average is at most its eventual payoff (Lemma~\ref{sep:lem-identity}), which is at most $U_i$; the honest average falls short of $U_i$ by $\E[X_i\min(n,\tau)]/n\le M/n$. So (1) and (2) hold for $n\ge M/\varepsilon$, $N_{\rm own}(\varepsilon)\le\max\{1,\lceil M/\varepsilon\rceil\}$, and $\limsup\varepsilon N_{\rm own}(\varepsilon)\le M$. Taking the infimum over $\sigma$ gives $\limsup\varepsilon N_{\rm own}\le F_*$; the same argument restricted to equilibria with $U=v$ gives $\limsup\varepsilon N_v\le F(v)$.

\emph{Lower bound.} Let $\varepsilon_j\downarrow0$ and let $\sigma^j$ satisfy (1) and (2) for every $n\ge N_j=N_{\rm own}(\varepsilon_j)$, with $\varepsilon_jN_j\to C<\infty$ (otherwise there is nothing to prove). By Lemma~\ref{sep:lem-identity}, $\sigma^j$ is an ordinary $\varepsilon_j$-equilibrium.

\emph{Tail.} Tracking at $n=N_j$ gives $\E_j[X_i\min(N_j,\tau)]\le\varepsilon_jN_j$. For $1\le q\le N_j$, $X_i\min(N_j,\tau)\ge qX_i\one_{\{\tau\ge q\}}$; for $q>N_j$, $X_i\min(N_j,\tau)\ge N_jX_i\one_{\{\tau\ge N_j\}}\ge N_jX_i\one_{\{\tau\ge q\}}$. Hence
\begin{equation}\label{mom:tail}
\E_j[X_i\one_{\{\tau\ge q\}}]\le\varepsilon_j\max\{1,N_j/q\}\qquad(q\ge1).
\end{equation}
Moreover, for every $q\ge1$, $\tau\one_{\{\tau\le q\}}\le\min(\tau,N_j)+q\one_{\{\tau>N_j\}}$, so $\E_j[X_i\tau\one_{\{\tau\le q\}}]\le\varepsilon_jN_j+q\varepsilon_j$.

\emph{Limit profile.} There are countably many finite public histories and each prescription lies in a compact simplex, so along a subsequence the prescriptions converge at every history; let $\sigma^*$ be the limit. The kernel is fixed, so the laws of finite prefixes of play converge. Splitting at a fixed $q$, the honest eventual payoffs converge: the part with $\tau<q$ is a finite-prefix quantity, and by~\eqref{mom:tail} the part with $\tau\ge q$ is at most $\varepsilon_j\max\{1,N_j/q\}\to C/q$ for $\sigma^j$, and tends to zero as $q\to\infty$ for $\sigma^*$ by boundedness and the convention on nonabsorption. Letting $q\to\infty$ gives $U^j_i\to U^*_i$. For a fixed deviation $\pi$ of player $i$, its eventual payoff is the increasing limit in $q$ of the payoff of absorptions before $q$, each continuous in the opponents' prescriptions; so it is lower semicontinuous, and $U_i(\pi,\sigma^*_{-i})\le\liminf_j U_i(\pi,\sigma^j_{-i})\le\liminf_j(U^j_i+\varepsilon_j)=U^*_i$. Hence $\sigma^*$ is an exact ordinary equilibrium.

\emph{Moment.} For fixed $q$, $\E_{\sigma^*}[X_i\tau\one_{\{\tau\le q\}}]=\lim_j\E_j[X_i\tau\one_{\{\tau\le q\}}]\le C$, and by monotone convergence in $q$, $\E_{\sigma^*}[\tau X_i]\le C$. Thus $F_*\le C$, and $F_*\le\liminf\varepsilon N_{\rm own}(\varepsilon)$; if $F_*=\infty$ the liminf is infinite.

\emph{Prescribed vector.} If $\sigma^j$ satisfies (1) and (2$'$) for $n\ge N_j=N_v(\varepsilon_j)$, letting $n\to\infty$ in (2$'$) gives $|U^j_i-v_i|\le\varepsilon_j$, so $U^j_i-A^j_i(N_j)\le2\varepsilon_j$. The argument above with $2\varepsilon_j$ in place of $\varepsilon_j$ in the tail gives a limit exact equilibrium with $U^*=v$ and $\max_i\E_{\sigma^*}[\tau X_i]\le2C$. Hence $F(v)\le2\liminf\varepsilon N_v(\varepsilon)$.
\end{proof}

\begin{example}[the constants $1$ and $\tfrac12$ are attained]\label{mom:ex}
(a) In a game with no choices, play is absorbed after two unpaid rounds with payoff $(0,\frac12,0)$. Then $v=U=(0,\frac12,0)$, $F_*=F(v)=1$, the second player's honest average is $\frac12(1-2/n)$, and $N_{\rm own}(\varepsilon)=N_v(\varepsilon)=\lceil1/\varepsilon\rceil$ for every $\varepsilon\in(0,\frac12)$ (at $n=1$ every average is $0$, so for $\varepsilon\ge\frac12$ the requirements already hold from $n=1$), so $\varepsilon N_v(\varepsilon)\to F(v)$.

(b) At the first round a focal player~$1$ chooses between a fast option, absorbed after one unpaid round with payoff $(0,1,0)$, and a slow option, absorbed after two unpaid rounds with payoff $(\frac1{10},\frac12,0)$; the other players' actions have no effect. Player~$1$ strictly prefers the slow option, so the unique exact equilibrium payoff is $v=(\frac1{10},\frac12,0)$ and $F(v)=\max\{\frac2{10},1,0\}=1$. If player~$1$ takes the fast option with probability $x$, then for $n\ge2$ the second player's honest average is $\frac12+\frac x2-\frac1n$ and player~$1$'s is $\frac1{10}(1-x)(1-\frac2n)$; player~$1$'s gain from the slow option is $\frac x{10}(1-\frac2n)$. With $x=2\varepsilon$ all requirements of $N_v$ hold at every $n\ge\lceil1/(2\varepsilon)\rceil$, for every $\varepsilon\le\frac12$. Conversely every profile that meets them from some $N$ on has $x/2\le\varepsilon$ (let $n\to\infty$) and $1/N\le\varepsilon+x/2\le2\varepsilon$. Hence $N_v(\varepsilon)=\lceil1/(2\varepsilon)\rceil$ for every $\varepsilon\in(0,\frac12]$, and $\varepsilon N_v(\varepsilon)\to\frac12=\frac12F(v)$. In the same game $N_{\rm own}(\varepsilon)=\lceil1/\varepsilon\rceil$ for every $\varepsilon\in(0,\frac12)$, in line with $F_*=1$: whatever $x$ is, for $n\ge2$ the second player's honest average falls short of its own eventual payoff by exactly $1/n$, and requirement~(1) holds from some $n$ on exactly when $x\le10\varepsilon$.
\end{example}

For a single fixed exact equilibrium the first-order behavior of regret is also determined by moments. This does not give a leading constant for regret-only minimization when the profile may vary with the tolerance.

\begin{proposition}[one fixed profile]\label{mom:prop-fixed}
Let $\sigma$ be an exact ordinary equilibrium with $M_i=\E_\sigma[\tau X_i]<\infty$, let $B_i(n)$ be the supremum of player $i$'s horizon-$n$ average over its deviations against $\sigma_{-i}$, and let $D_i$ be the infimum of $\E_{(\pi,\sigma_{-i})}[\tau X_i]$ over the ordinary best replies $\pi$ of $i$ to $\sigma_{-i}$. Then $n\bigl(B_i(n)-A_i(n)\bigr)\to M_i-D_i$ as $n\to\infty$.
\end{proposition}

\begin{proof}
By Lemma~\ref{sep:lem-identity}, $n(U_i-B_i(n))=\inf_\pi\bigl[n(U_i-U_i(\pi))+\E_\pi[X_i\min(n,\tau)]\bigr]$, where $U_i(\pi)$ is the eventual payoff of $\pi$ against $\sigma_{-i}$. Both terms in the bracket are nonnegative and nondecreasing in $n$ (the first because $\sigma$ is an exact equilibrium), so the left side is nondecreasing; evaluating at ordinary best replies shows that it is at most $D_i$, and $D_i\le M_i<\infty$ because $\sigma_i$ is a best reply. For the reverse inequality let $\ell=\lim_n n(U_i-B_i(n))$ and choose replies $\pi_n$ whose bracket is at most $\ell+1/n$. Then $U_i(\pi_n)\to U_i$, and as in~\eqref{mom:tail}, $\E_{\pi_n}[X_i\one_{\{\tau\ge q\}}]\le(\ell+1)/q$ for $q\le n$. A subsequence of the strategies $\pi_n$ converges at every finite history; as in the proof of Theorem~\ref{mom:thm}, its limit $\pi$ is an ordinary best reply with $\E_\pi[\tau X_i]\le\ell$. Hence $\ell=D_i$, and $n(B_i(n)-A_i(n))=\E_\sigma[X_i\min(n,\tau)]-n(U_i-B_i(n))\to M_i-D_i$.
\end{proof}

\begin{remark}\label{mom:rem-fixed}
In the games $G_k$ every exact equilibrium has $\E[\tau X_i]=\infty$: an exact equilibrium with finite moment would be an ordinary $\varepsilon$-equilibrium for every $\varepsilon$ with bounded expected delay (all terminal payoffs are at least $14$), against $\Del_{\rm hist}(\varepsilon)\to\infty$. So $F_*=\infty$ there and $\varepsilon N_{\rm own}(\varepsilon)\to\infty$, in line with $\Nh(\varepsilon)=\Theta_k(\varepsilon^{-(k+1)})$.
\end{remark}

\section{Programs}\label{sec:code}

The theorems rest on the written proofs. The programs that accompany the paper (Python, standard library only) check, in exact rational arithmetic (except one horizon scan in floating point), the literal table of $G_2$, the explicit profiles built on the games $G_k$, the two examples of Section~\ref{mom:sec}, the game of Appendix~\ref{ex:app}, the games $G_2^+$ of Section~\ref{cu:sec} and $G_{\rm w}$ of Section~\ref{wg:sec}, two examples of Appendix~\ref{fc:app}, sets of elementary identities and inequalities used in the proofs of Theorems~\ref{thm:A}, \ref{qd:thm} and~\ref{cr:thm}, and the cases of Lemma~\ref{if:lem-program} on generated instances. No program is a solver, and no program checks a statement about all games, all profiles or all horizons. In particular the lower bounds of Theorems~\ref{thm:B}, \ref{thm:C} and~\ref{cu:thm} and of Proposition~\ref{wg:prop-example} are proved in the text and are not inferred from any computation, and no program verifies Theorem~\ref{thm:A}, Theorem~\ref{qd:thm}, Theorem~\ref{ol:thm}, Theorem~\ref{cu:thm}(b)--(d), Theorem~\ref{wg:thm}, Proposition~\ref{wg:prop-example}(c), Theorem~\ref{cr:thm}, Theorem~\ref{if:thm}, Proposition~\ref{ex:prop} or Theorem~\ref{fc:thm}. No program carries out the procedure of Appendix~\ref{fc:app}.

\begin{itemize}[itemsep=2pt,topsep=2pt]
\item \nolinkurl{two_state_game.json}: the sixteen rows of Table~\ref{tab:game}, produced by \nolinkurl{fixed_game_horizons.py --export 2}.
\item \nolinkurl{fixed_game_horizons.py}: for $k=1,2,3,4$ and $\varepsilon=1/10,1/100$, checks the row rules of $G_k$; builds the one-bit profile of Proposition~\ref{sep:prop-onebit} and the stationary profile of Proposition~\ref{sep:prop-stationary} (with $\delta=\varepsilon/(64k)$); computes exactly the honest payoffs, $\E\tau$ and $\E[X_i\tau]$; checks at every controller state the one-step inequalities that bound every deviation's eventual payoff by $L+p$ and by $L$, respectively; computes a horizon beyond which these two profiles have regret at most $\varepsilon$; and computes exact finite-horizon best replies at a few small horizons.
\item \nolinkurl{fixed_game_independent_check.py}: a separately written check for $G_2$ that reads the data file, checks its rows against the rules stated in words, recomputes the moments and the horizons of the previous program, and computes the exact regret of the one-bit profile with $\varepsilon=1/2$ at every horizon up to its certified horizon; the least $N$ is $2992$ from level~1 and $2688$ from level~2 (Remark~\ref{sep:rem-numbers}). With the option \nolinkurl{--long} it does the same for $\varepsilon=1/3$ ($9861$ and $9152$).
\item \nolinkurl{payoff_moment_examples.py}: checks the identity of Lemma~\ref{sep:lem-identity} and the closed forms of Example~\ref{mom:ex} at several horizons for $\varepsilon=1/10,1/100,1/1000$.
\item \nolinkurl{polynomial_bound_components.py}: checks elementary steps used in the proof of Theorem~\ref{thm:A} on small finite sets of rational inputs; it does not check the general inequalities and does not find witnesses for a given game.
\item \nolinkurl{check_fixed_game_least_horizons.py}: the exact least $N$ of the one-bit profile with $p=\varepsilon/4$ at $\varepsilon=1/2,1/3,1/4,1/5$ and of stationary date-and-state profiles at $\varepsilon=1/2,1/3,1/4$ (Remark~\ref{sep:rem-numbers}), by exact regrets below a certified cutoff.
\item \nolinkurl{check_family_horizons_float.py}: the least $N$ of the two parametrized families at $\varepsilon=1/8,1/12,1/16$, with the horizon scan in floating point; these values are approximate.
\item \nolinkurl{check_explicit_profile_bounds.py}: the explicit bounds of Propositions~\ref{sep:prop-onebit} and~\ref{sep:prop-stationary} for $k=1,\dots,4$ and a few tolerances.
\item \nolinkurl{check_payoff_tracking_examples.py}: the two examples of Example~\ref{mom:ex}, by exact least horizons over a grid of the only choice in the game.
\item \nolinkurl{check_reset_dag_example.py}: the one-bit construction of Appendix~\ref{dag:app} on one reset-DAG game with three live states.
\item \nolinkurl{check_crossing_identities.py}: for the proof of Theorem~\ref{cr:thm}, evaluates in exact arithmetic, on fixed pseudo-random rational instances, the ledger identities of Lemma~\ref{cr:lem-dry}, the arithmetic of columns of Lemma~\ref{cr:lem-columns} and the record identities of Lemmas~\ref{cr:lem-book} and~\ref{cr:lem-eq}; enumerates the case split of Lemma~\ref{cr:lem-mask}; and checks, on the outcomes given by the rules of Section~\ref{sep:sec-game}
(those of Table~\ref{tab:game}), the facts used in Proposition~\ref{cr:prop-G2}. It does not compute discounted equilibria, and it does not check the credits, the potential argument or any statement about all games.
\item \nolinkurl{check_interface_cases.py}: for Lemma~\ref{if:lem-program}, builds the program of each case on 6400 generated instances with one live state and deterministic rows, in which the rare labels have probabilities that are constant multiples of powers of $n$, at $\eta=10^{-4}$ and $\eta=10^{-5}$; it checks in exact arithmetic that, for the honest product and for every label that is not off-plan, the total variation distance of the law of the leaving row from its limit falls at least by the factor $10/3$ from the first to the second value of $\eta$ (or the label never leaves), that the honest leaving probability falls at most by the factor $200$, and that both labels of an off-plan player hold against the other players' base labels; it also checks the numbers of Example~\ref{if:ex-offplan} and the honest payoff and the product bound of Remark~\ref{if:rem-returns}. It does not check the lemma for all instances, its constants or Theorem~\ref{if:thm}.
\item \nolinkurl{check_discounted_branch_example.py} with the data file \nolinkurl{discounted_branch_game.json}: for the game $H$ of Appendix~\ref{ex:app}, checks the sixteen rows of Table~\ref{ex:tab} against their rules, $\kappa(H)=1/1000$, the range of the terminal payoffs and the natives; the profile in which all players quit; that the equations of the discounted branch hold at $d=0$, the block form and the determinant $-7997/8\,000\,000$ of their Jacobian, and the first-order coefficients; the vectors and every numerical constant used in the proof of Proposition~\ref{ex:prop}(b); the occupation identity and the three inequalities of Lemma~\ref{ex:lem-occ} on the 694 stationary profiles with quit probabilities in $\{0,\frac13,1\}$ under which play is absorbed with probability one; and, by going through the $64$ pure stationary profiles, that exactly three of them are stationary discounted equilibria at each of three discount factors. It does not compute the branch for $d>0$.
\item \nolinkurl{check_graph_condition_examples.py}: for Section~\ref{ol:sec}, computes in exact arithmetic the numbers $\varphi_j$ of~\eqref{qd:eq-depth} and the sets $\mathcal K_j$ of Proposition~\ref{qd:prop-moves}(b) on three small games, two without and one with a closed set; the rescaled shares and modified prizes of Lemma~\ref{qd:lem-cyclic} on one cyclic example; and the decomposition of Step~2 in the proof of Lemma~\ref{qd:lem-dilate} on one product near a dry edge. It checks these examples only and proves no statement about all games.
\item \nolinkurl{check_joint_stop_game.py}: for the game $G_2^+$ of Section~\ref{cu:sec}, checks that the triple stop pays more than $16$ to every player, the identity of Lemma~\ref{cu:lem-onedate} at the vertices of the peers' labels, the numerical inequality in the proof of Lemma~\ref{cu:lem-joint}, the inequality $(1-\xi)u_2-3\chi u_3\ge\nu(u_2+u_3)$ at the vertices of the boxes in which one player's $Q$-probability is at most $1-q_0$ (which suffices, since the difference is multi-affine), and the inequalities of Lemma~\ref{cu:lem-weights} at their breakpoints for four choices of the horizons. It does not check the security bound, the martingale steps, Lemmas~\ref{cu:lem-budget} and~\ref{cu:lem-window}, any lower bound, Theorem~\ref{cu:thm}(a) and~(d) or Proposition~\ref{cu:prop-outside}, and it enumerates no strategies.
\item \nolinkurl{check_weighted_condition_example.py}: for the game $G_{\rm w}$ of Proposition~\ref{wg:prop-example}, with the natives $(16,16,16)$ at $s$ and $(15,16,17)$ at $t$ taken as inputs (the program does not compute them), checks in exact arithmetic the sixteen rows, the weighted native condition with all weights $1$ and its deficits $0,0,1,3$ at $s$ and $0$ at $t$, the graph $\Gamma(G_{\rm w})$ and its components, the identity $16+x-2y$ for the value of $Q$ at $s$, and, for the stationary profile of Proposition~\ref{wg:prop-example}(b) with $p=1/9,1/31,1/100$, the honest payoffs, the best payoff of each player, $\E\tau$, and the exact honest and best horizon-$n$ payoffs at $n=1,2,7,22,64$. It does not check the lower bound of Proposition~\ref{wg:prop-example}(c) or Theorem~\ref{wg:thm}.
\item \nolinkurl{check_signed_cutoff_example.py}: for Example~\ref{fc:ex}, the best average of the deviator by backward induction and the closed forms at every horizon up to $50$, and one instance of the inequality of Step~5 of the proof of Theorem~\ref{fc:thm}. It does not check any statement of Appendix~\ref{fc:app} for other games or horizons.
\end{itemize}
Against the fixed peers of the profiles built on the games $G_k$ and on the reset-DAG game a best reply may depend on the whole history; since the peers' play depends only on the controller state, backward induction over the controller state and the number of rounds left gives the exact best reply over all deviations. Apart from the stationary profiles of the game of Appendix~\ref{ex:app}, the generated instances, and the example games and profiles named in the list above, the programs do not enumerate other profiles, other games or arbitrary date-dependent schedules, and no program supports a lower bound, Theorem~\ref{thm:A}, Theorem~\ref{qd:thm}, Theorem~\ref{ol:thm}, Theorem~\ref{wg:thm}, Theorem~\ref{cr:thm}, Theorem~\ref{if:thm}, Proposition~\ref{ex:prop}(b), Theorem~\ref{fc:thm}, Corollary~\ref{fc:cor}, or any statement about private memory. The least horizons quoted from them concern the explicit profiles only. The saved outputs are part of the published package; the run commands and run times are listed in its \nolinkurl{README.md}.

\section{What is not claimed}\label{sec:limits}

\begin{itemize}[itemsep=2pt,topsep=2pt]
\item Theorem~\ref{thm:A} rests on the one-live-state bound of Theorem~\ref{poly:thm-onelive}, whose proof uses the structure theorem of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) as published; neither of these two uniform theorems gives an explicit exponent (Theorem~\ref{ol:thm} gives a horizon of order $\varepsilon^{-2}$ that is uniform over payoff tables, but in one case no bound on the number of modes that is uniform over payoff tables; see below). Theorem~\ref{thm:A} gives no optimal or numerical exponent $D$ and no explicit constant $C$; it concerns a profile that tracks its own payoff, not the implementation of a prescribed payoff target; it does not cover signed payoffs, more than two live states, more than two actions or more than three players; and it gives no algorithm that runs in time polynomial in the bit size of $\kappa$. The selector map of version~1.3 (its Appendix~A) is used as proved there.
\item The exponents of Theorems~\ref{thm:B} and~\ref{thm:C} are proved for the games $G_k$ only. They give the lower bounds $D\ge3$ for Theorem~\ref{thm:A} and $D_1\ge2$ for Theorem~\ref{poly:thm-onelive} (Remark~\ref{sep:rem-scope} and Corollary~\ref{ol:cor-sharp}) and no upper bound on $D$ or $D_1$; we do not claim that the general bound is cubic.
\item Theorem~\ref{cu:thm} concerns the single game $G_2^+$; it gives no upper bound for the class of Theorem~\ref{thm:A} and is not a cubic bound for that class. The order $\varepsilon^{-3}$ for a fixed game with two live states is already given by $G_2$; $G_2^+$ adds a triple stop that is better for every player than the limit payoff, the failure of the condition of Section~\ref{wg:sec} for all weights, and a lower bound from three finite horizons. The constants $a$ and $N_0$ of Theorem~\ref{cu:thm}(b) are not computed, and correlated profiles are not covered.
\item Theorem~\ref{qd:thm} holds for games without a closed set of live states (Definition~\ref{qd:def-class}). The condition is sufficient, not necessary (Example~\ref{qd:ex-notnec}), and the theorem says nothing about games with a closed set, among them $G_k$ for $k\ge2$. Its constant $1548\,d^2\kappa^{-(2d+3)}$ is not optimized, and we do not claim that its dependence on $d$ and $\kappa$ is needed. Its controller is finite, but we give no bound on its number of modes. For one live state Theorem~\ref{ol:thm} gives the horizon $688\,\kappa^{-3}\varepsilon^{-2}$, uniformly over payoff tables. The number of modes of its controller is bounded in terms of $\kappa_0$ except in the cyclic case when some share is at least $p$, where the proof gives no bound that is uniform over payoff tables (Remark~\ref{ol:rem-uniform}). The case and its witness are found by existence arguments, not by an algorithm. Neither theorem is used in the proof of Theorem~\ref{thm:A}, and Theorem~\ref{poly:thm-onelive} keeps its own bound on the number of modes. The lower bound of Corollary~\ref{ol:cor-sharp} is the case $k=1$ of Theorem~\ref{thm:C}(a) and concerns the game $G_1$: it shows that the exponent $2$ cannot be lowered in general, not that every game without a closed set needs it.
\item Theorem~\ref{wg:thm} holds for games that satisfy the weighted native condition (Definition~\ref{wg:def-cond}), which is a condition on the natives and is sufficient, not necessary. Its exponent $\Upsilon+1$ is an upper bound for every game of this class and, for each value of $\Upsilon(G)$, cannot be lowered for the games with that value ($G_k$, Remark~\ref{wg:rem-sharp}); it is not the order of the least horizon of each game, and for some games it is too large. Its constants depend on the game, through limits of equilibria of one-date games chosen in the proof, the weights, $\kappa_0(G)$, the distances between native vectors and the graph, and are not computed; no bound uniform over payoff tables is claimed. Its profile records an unbounded episode counter and the name of a deviator; it is not a finite public controller and no controller size is claimed. Corollary~\ref{wg:cor-two} gives no bound on the exponent $D$ of Theorem~\ref{thm:A}. The lower bound of Proposition~\ref{wg:prop-example} concerns the game $G_{\rm w}$ only, its constants are given in its proof but not evaluated, and correlated profiles are not covered.
\item Theorem~\ref{cr:thm} holds for games with persistent crossings (Definition~\ref{cr:def-pc}) only; it is a sufficient condition, not a selector that applies to every game of the class. It does not bound the exponent $D$ of Theorem~\ref{thm:A}, the exponent $3$ is not known to be best possible under its hypothesis, and $G_2$ does not satisfy the hypothesis (Proposition~\ref{cr:prop-G2}), nor does $G_2^+$ (Proposition~\ref{cu:prop-outside}(c)). Its profile is an independent profile of the public history that keeps real-valued records; we claim no finite controller and no controller size for it. Its constant depends on the game, through the quantities listed in Theorem~\ref{cr:thm}, and is not computed. One case of its proof uses Theorem~\ref{ol:thm} (Lemma~\ref{cr:lem-fold}); the same statement with any exponent at most $3$ in place of $2$ would serve there. The two questions on unrestricted play that remain open are stated in Section~\ref{sec:intro}.
\item Appendix~\ref{if:app} gives a sufficient condition for games with deterministic rows only; rows with probabilities strictly between $0$ and $1$ are not treated, and the appendix does not select an interface in every game. Its constants depend on the game and on the interface, the public controller of its profile has countably many modes and is not finite, and it gives no lower bound; it does not bound the horizon of Theorem~\ref{thm:A}, and $G_2$ does not satisfy the condition (Proposition~\ref{if:prop-g2}).
\item The example of Appendix~\ref{ex:app} limits one method of proof, keeping the absorption law of a branch of stationary discounted equilibria while playing it on a faster calendar. It is not a lower bound on any horizon: the game has an exact equilibrium with regret zero at every horizon. The branch is one of several stationary discounted equilibria of the game; mixed stationary equilibria other than the branch are not determined. Its constants ($10^{-9}$, $10^{-5}$, $10^{-6}$, $4\cdot10^{-6}$) are not optimized, and the robustness statement of Proposition~\ref{ex:prop}(d) holds around a perturbed game, not around the game $H$ itself.
\item The bit of the one-bit profile is a function of the public history. We do not claim that it must be public, that observation of past actions is indispensable, or that one bit is the least memory that attains the unrestricted order.
\item The unrestricted lower bounds hold for every independent profile, also with private seeds and private memory. The date-and-state lower bounds concern fresh draws whose probabilities depend only on the date and the current state; they say nothing about mixtures of such plans held as private seeds or about other hidden memory. Correlated profiles are not covered by either.
\item The separations are asymptotic, and the constants $c_k$, $C_k$ and $\varepsilon_k$ are not computed. At moderate tolerances the explicit stationary profiles have much shorter horizons than the one-bit profiles (Remark~\ref{sep:rem-numbers}); the tolerance below which the one-bit construction has the shorter horizon is not computed; for the profiles computed it lies below $1/16$.
\item For the reset-DAG games of Appendix~\ref{dag:app} the constants depend on the game, and we do not determine the exponent of date-and-state play.
\item The criterion of Section~\ref{mom:sec} concerns regret together with payoff tracking (or tracking of a prescribed vector, with a factor two between the bounds). It does not characterize the regret-only horizon, and Proposition~\ref{mom:prop-fixed} concerns one fixed profile.
\item Appendix~\ref{fc:app} encloses the least regret from a given horizon in certified intervals of any prescribed width, for rational data; it does not decide whether that number equals a given value, gives no bound on the horizons, the controller sizes or the running time of its procedure, and gives no bound on the least horizon in terms of the tolerance, for signed payoffs or otherwise. Its occupation constant is far from the true occupation in general (Remark~\ref{fc:rem-loose}). None of the lower bounds of the paper rests on it, and it does not extend Theorems~\ref{thm:A}, \ref{thm:B} or~\ref{thm:C} to signed payoffs or larger games.
\end{itemize}

\section{Changes since version 1.3}\label{sec:changes}

Version~1.3 (\hyperlink{cite.atashbarv13}{Atashbar}, \hyperlink{cite.atashbarv13}{2026a}), titled \emph{Approximate Nash Equilibrium Without Observable Mixing: An Existence Theorem for Binary Three-Player Games with Two Live States}, proved the qualitative existence of uniform approximate equilibria in the class of Theorem~\ref{thm:A}. It remains available unchanged at \href{https://doi.org/10.5281/zenodo.25175666}{doi:10.5281/zenodo.25175666}. Its existence result is contained in the broader theorem of \hyperlink{cite.schiffner2026lean}{Schiffner} (\hyperlink{cite.schiffner2026lean}{2026a}) (Section~\ref{sec:lit}). The present version changes the subject of the paper from existence to quantities that the existence assertion does not bound:
\begin{itemize}[itemsep=2pt,topsep=2pt]
\item a new title, abstract and introduction, and a section relating the paper to earlier work, including the dates of Schiffner's release and of version~1.3;
\item Theorem~\ref{thm:A}, a polynomial bound on the horizon and on the size of a finite public controller for the class of version~1.3, with the one-live-state bound of Theorem~\ref{poly:thm-onelive} on which it rests;
 the arguments of version~1.3 that it uses are restated in Section~\ref{poly:sec-main} and its appendices;
\item Theorems~\ref{thm:B} and~\ref{thm:C} with full proofs (Section~\ref{sec:fixed}), the reset-DAG extension (Appendix~\ref{dag:app}) and the payoff-tracking criterion (Section~\ref{mom:sec});
\item new programs (Section~\ref{sec:code}); the programs of version~1.3, which check its qualitative lemmas, remain in its archived record.
\end{itemize}

\section{Changes in version 1.1}\label{sec:changes11}

Version~1.1 adds results on fixed games and updates the sentences of version~1.0 that these results make incomplete. Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C}, Theorem~\ref{poly:thm-onelive} and their proofs are unchanged.
\begin{itemize}[itemsep=2pt,topsep=2pt]
\item Section~\ref{ol:sec} and Appendix~\ref{ol:app}: Theorem~\ref{ol:thm}, a horizon of order $\varepsilon^{-2}$ for each fixed game with one live state, also with rows that are absorbed with probability below one, with a constant that depends on the game; Corollary~\ref{ol:cor-sharp}, which reads the case $k=1$ of Theorem~\ref{thm:C}(a) as the statement that the exponent $2$ cannot be lowered in general and that $D_1\ge2$; and Remark~\ref{ol:rem-noexact}, by which $G_1$ has no exact equilibrium;
\item Section~\ref{cr:sec} and Appendix~\ref{cr:app}: Theorem~\ref{cr:thm}, a horizon of order $\varepsilon^{-3}$ for the fixed games of the class with persistent crossings, and Proposition~\ref{cr:prop-G2}, by which $G_2$ does not have persistent crossings;
\item Appendix~\ref{if:app}: Theorem~\ref{if:thm}, a sufficient condition, a proper finite interface that satisfies a score condition, for horizons of order at most $\varepsilon^{-3}$ in games of the class with deterministic rows, with a profile whose public controller has countably many modes; $G_2$ has no such interface;
\item Appendix~\ref{ex:app}: a game of the class with a branch of stationary discounted equilibria along which joint absorption vanishes, while every ordinary $10^{-9}$-equilibrium from its live state $s$, in the units of its table, absorbs jointly with probability above $10^{-5}$ (Proposition~\ref{ex:prop});
\item three new programs with saved outputs and one data file (Section~\ref{sec:code}): \nolinkurl{check_crossing_identities.py}, \nolinkurl{check_interface_cases.py} and \nolinkurl{check_discounted_branch_example.py} with \nolinkurl{discounted_branch_game.json};
\item new references, on stationary discounted equilibria (\hyperlink{cite.fink1964}{Fink}, \hyperlink{cite.fink1964}{1964}; \hyperlink{cite.takahashi1964}{Takahashi}, \hyperlink{cite.takahashi1964}{1964}), on limits of discounted equilibria and profiles built from them (\hyperlink{cite.sorin1986}{Sorin}, \hyperlink{cite.sorin1986}{1986}; \hyperlink{cite.cowgill2026discounted}{Cowgill}, \hyperlink{cite.cowgill2026discounted}{2026c}), on horizons and calendars for quitting games (\hyperlink{cite.cowgill2026calendars}{Cowgill}, \hyperlink{cite.cowgill2026calendars}{2026b}; \hyperlink{cite.gershuni2026calendars}{Gershuni}, \hyperlink{cite.gershuni2026calendars}{2026b}) and on absorption paths (\hyperlink{cite.akrs2024}{Ashkenazi-Golan et~al.}, \hyperlink{cite.akrs2024}{2024}), discussed in Section~\ref{sec:lit};
\item updated sentences of version~1.0: the introduction said that no exponent is computed for one live state; this now refers to the uniform bound of Theorem~\ref{poly:thm-onelive} only, since Theorem~\ref{ol:thm} gives a horizon of order $\varepsilon^{-2}$ for each fixed game with one live state. The abstract, the introduction, Section~\ref{sep:sec-general}, Remarks~\ref{sep:rem-scope} and~\ref{poly:rem-scope}, the outline of the proof of Theorem~\ref{poly:thm-onelive}, Sections~\ref{sec:code} and~\ref{sec:limits} and the last section now state the new results with their limits, and that $G_2$ satisfies neither the hypothesis of Theorem~\ref{cr:thm} nor the condition of Appendix~\ref{if:app}.
\end{itemize}

\section{Changes in version 1.2}\label{sec:changes12}

Version~1.2 rewrites one section and its appendix, adds two sections and three appendices, and updates the sentences of version~1.1 that these additions make untrue, incomplete or superseded. Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C}, Theorem~\ref{poly:thm-onelive}, Theorem~\ref{cr:thm} and their proofs are unchanged.
\begin{itemize}[itemsep=2pt,topsep=2pt]
\item Section~\ref{ol:sec} and Appendix~\ref{ol:app} are rewritten. Theorem~\ref{qd:thm} gives a horizon $1548\,d^2\kappa^{-(2d+3)}\varepsilon^{-2}$ for every game with any number $d$ of live states that has no closed set of live states (Definition~\ref{qd:def-class}). Proposition~\ref{qd:prop-moves} shows that the absence of a closed set is exactly a uniform geometric bound on the number of crosses, and Example~\ref{qd:ex-notnec} that it is not necessary for a quadratic horizon. Proposition~\ref{qd:prop-module} gives a bound for one live state that is uniform over the prizes. Theorem~\ref{ol:thm} is strengthened: it now has the constant $688\,\kappa_0(G)^{-3}$, uniform over payoff tables, in place of a constant that depended on the game, and its controller has at most four modes except in one case, in which we give no bound on the number of modes that is uniform over payoff tables; Remark~\ref{ol:rem-uniform} states what is uniform and what is not. Corollary~\ref{ol:cor-sharp} now also covers Theorem~\ref{qd:thm}.
\item Section~\ref{cu:sec} and Appendix~\ref{cu:app}: the game $G_2^+$, which has the transitions of $G_2$ and a triple stop that pays every player more than the limit of the ordinary $\varepsilon$-equilibrium payoffs; Theorem~\ref{cu:thm}: its least unrestricted horizon is of order $\varepsilon^{-3}$, the upper bound by the one-bit profile of Proposition~\ref{sep:prop-onebit} and the lower bound, for every independent profile, from the regret at three finite horizons; Proposition~\ref{cu:prop-outside}: its natives, the failure of the condition of Section~\ref{wg:sec} for every choice of weights, and the absence of persistent crossings.
\item Section~\ref{wg:sec} and Appendix~\ref{wg:app}: Theorem~\ref{wg:thm}, a horizon of order $\varepsilon^{-(\Upsilon+1)}$ for fixed games with any finite number of live states that satisfy the weighted native condition, with $\Upsilon$ the largest number of states of a strongly connected component of a graph of states with equal natives; Corollary~\ref{wg:cor-two}, a horizon of order at most $\varepsilon^{-3}$ for the fixed games of the class of Theorem~\ref{thm:A} that satisfy the condition; Remark~\ref{wg:rem-sharp}, by which, for each value of $\Upsilon$, the exponent cannot be lowered for the games with that value ($G_k$) but can be too large for a given game (a reset-DAG game); and Proposition~\ref{wg:prop-example}, a game with two live states and $\Upsilon=1$ whose least horizon is of order $\varepsilon^{-2}$.
\item Appendix~\ref{fc:app}: certified intervals for the least regret attainable from a given horizon, in a class of recursive games with any finite numbers of players, live states and labels and terminal payoffs in $[-1,1]$. Its tools for punishment, attribution, continuations that never absorb and evaluation of finite controllers are those of \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}), the proofs of the punishment and attribution lemmas being cited from that paper; the attribution goes back to \hyperlink{cite.alon2024}{Alon et~al.} (\hyperlink{cite.alon2024}{2024}), and the rule of \hyperlink{cite.atashbar2026deviator}{Atashbar} (\hyperlink{cite.atashbar2026deviator}{2026f}) also gives it.
\item four new programs with saved outputs (Section~\ref{sec:code}): \nolinkurl{check_graph_condition_examples.py}, \nolinkurl{check_joint_stop_game.py}, \nolinkurl{check_weighted_condition_example.py} and \nolinkurl{check_signed_cutoff_example.py};
\item new references, discussed in Section~\ref{sec:lit}: on graph conditions and several live states (\hyperlink{cite.cowgill2026departures}{Cowgill}, \hyperlink{cite.cowgill2026departures}{2026d}, \hyperlink{cite.cowgill2026ceilings}{2026e}), on computing equilibria, values and least regrets (\hyperlink{cite.solanvieille2010}{Solan and Vieille}, \hyperlink{cite.solanvieille2010}{2010}; \hyperlink{cite.hklmt2011}{Hansen et~al.}, \hyperlink{cite.hklmt2011}{2011}; \hyperlink{cite.oliubarton2021}{Oliu-Barton}, \hyperlink{cite.oliubarton2021}{2021}; \hyperlink{cite.ummelswojtczak2011}{Ummels and Wojtczak}, \hyperlink{cite.ummelswojtczak2011}{2011}; \hyperlink{cite.rajasekaranvardi2026}{Rajasekaran and Vardi}, \hyperlink{cite.rajasekaranvardi2026}{2026}; \hyperlink{cite.cowgill2026computable}{Cowgill}, \hyperlink{cite.cowgill2026computable}{2026g}; \hyperlink{cite.gershuni2026portfolio}{Gershuni}, \hyperlink{cite.gershuni2026portfolio}{2026c}; \hyperlink{cite.cowgill2026priors}{Cowgill}, \hyperlink{cite.cowgill2026priors}{2026f}), and on identifying a deviator (\hyperlink{cite.alon2024}{Alon et~al.}, \hyperlink{cite.alon2024}{2024}; \hyperlink{cite.atashbar2026deviator}{Atashbar}, \hyperlink{cite.atashbar2026deviator}{2026f});
\item updated sentences of version~1.1. The abstract and the introduction now state the new results with their limits; the sentence of the introduction that described the constant of Theorem~\ref{ol:thm} as depending on the game, and the corresponding sentences of Section~\ref{sep:sec-general}, of the outline of the proof of Theorem~\ref{poly:thm-onelive}, of Section~\ref{sec:lit} (the comparison with the note of B.~Cowgill on short calendars), of Section~\ref{sec:limits} and of the last section, now describe the uniform constant; the statement of the two open questions now says which games they concern; Remarks~\ref{sep:rem-scope}, \ref{sep:rem-numbers} and~\ref{cr:rem-scope} and Sections~\ref{sec:code} and~\ref{sec:limits} mention the new results where they bear on them.
\end{itemize}

\section*{How this work was carried out}\label{sec:how}
\addcontentsline{toc}{section}{How this work was carried out}

The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the questions of horizon and memory, the theorems, the strategies of their proofs, the constructions of the fixed games and the first version of the proofs and programs were obtained with Astra~6.2. Claude Fable~5.2 carried out separate checks of the proofs, reran and extended the programs and made the corrections that came out of the checks: definitions before first use; proofs written out in full where the first version gave them in outline; the proof of the one-live-state theorem, which the first version had used without proof; conditions, constants and error terms that the checks found missing; and corrected and added citations. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments in separate readings and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.

\paragraph{Status of the claims:}
Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C}, \ref{qd:thm}, \ref{ol:thm}, \ref{cu:thm}, \ref{wg:thm}, \ref{cr:thm}, \ref{if:thm} and~\ref{fc:thm}, Propositions~\ref{qd:prop-module}, \ref{cu:prop-outside}, \ref{wg:prop-example} and~\ref{fc:prop-lower}, Corollary~\ref{fc:cor}, the reset-DAG extension, the results of Section~\ref{mom:sec} and Proposition~\ref{ex:prop} are proved in this paper. The proof of Theorem~\ref{thm:A} uses results of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) as published and results of version~1.3 that are stated in Appendix~\ref{poly:app-v13}, some of them with proofs that are used unchanged from version~1.3. The proofs of Theorems~\ref{qd:thm} and~\ref{ol:thm} use the structure theorem of \hyperlink{cite.solan1999}{Solan} (\hyperlink{cite.solan1999}{1999}) as published, through Proposition~\ref{poly:prop-structure} and Lemma~\ref{poly:lem-chartY}, and one case of the proof of Theorem~\ref{cr:thm} uses Theorem~\ref{ol:thm}. The proofs of Appendix~\ref{fc:app} use tools of \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}); the proofs of its punishment and attribution lemmas are cited from that paper, and those of the other tools are included in the form used. The results have not yet been peer reviewed.

\paragraph{Limits:} The results hold under the assumptions stated with them, and Section~\ref{sec:limits} lists what is not claimed. The rates of Theorems~\ref{thm:B} and~\ref{thm:C} are proved for one family of constructed games and that of Theorem~\ref{cu:thm} for one further game, and the separations they give are asymptotic. Theorem~\ref{qd:thm} holds for games without a closed set of live states, and we give no bound on the number of modes of its controller; for the controller of Theorem~\ref{ol:thm} we give, in one case, no bound on the number of modes that is uniform over payoff tables; Theorem~\ref{wg:thm} holds under the weighted native condition only, its exponent is an upper bound that, for each value of $\Upsilon$, cannot be lowered for the games with that value but can be too large for a given game, and its constants depend on the game; Theorem~\ref{cr:thm} holds under persistent crossings only, and Theorem~\ref{if:thm} for games with deterministic rows that have a proper finite interface satisfying the score condition. Appendix~\ref{fc:app} gives certified intervals of any prescribed width, no decision at equality and no bound on the size of its computations.

\paragraph{Programs and saved outputs:} The programs of Section~\ref{sec:code}, their saved outputs and the data files of Tables~\ref{tab:game} and~\ref{ex:tab} are available at
\url{https://github.com/tatashbar/polynomial-horizons-memory-separations-recursive-games}. They check examples and algebraic steps in exact arithmetic; they are not proofs.

\appendix

\section{Reset-DAG games}\label{dag:app}

The games $G_k$ have a linear order of levels. This appendix shows that for unrestricted play the exponents of Theorem~\ref{thm:C}(a) are set by the shortest route of singleton moves to a stop, not by the number of live states.

\begin{definition}[reset-DAG game]\label{dag:def}
Let $S$ be a finite set of live states with a distinguished \emph{reset root} $s_0\in S$, and let $\operatorname{rk}:S\to\{1,\dots,R\}$, $R=|S|$, be a bijection. For every $s\in S$ and every player $i$ fix a \emph{singleton successor} $\varphi(s,i)\in S\cup\{\dagger\}$ with $\operatorname{rk}\varphi(s,i)>\operatorname{rk}s$ whenever $\varphi(s,i)\neq\dagger$. At a live state $s$ the three players choose $W$ or $Q$ simultaneously. If all play $W$, the next state is $s_0$. If exactly player $i$ plays $Q$, the next state is $\varphi(s,i)$, where $\dagger$ means absorption with payoff $(L,L,L)$. If exactly the pair $\{i,i+1\}$ plays $Q$, play is absorbed with $L+1$ to $i$, $L-2$ to $i+1$ and $L$ to $i+2$; if all three play $Q$, play is absorbed with $L-1$ to all; here $L=16$, as in Section~\ref{sep:sec-game}. Live rounds, the round of absorption and nonabsorption pay zero. A \emph{singleton route} of length $\ell$ is a sequence of live states $s_0=x_0,x_1,\dots,x_{\ell-1}$ and actors $a_1,\dots,a_\ell$ with $\varphi(x_{t-1},a_t)=x_t$ for $t<\ell$ and $\varphi(x_{\ell-1},a_\ell)=\dagger$. Let $d$ be the least length of a singleton route.
\end{definition}

Singleton moves strictly raise the rank, so every sequence of consecutive singleton advances has at most $R-1$ steps and a singleton route exists; hence $1\le d\le R$. The game $G_k$ is the case $S=\{1,\dots,k\}$, $s_0=1$, $\operatorname{rk}j=j$, $\varphi(j,i)=j+1$ for $j<k$ and $\varphi(k,i)=\dagger$, with $d=k$. The constants below depend on the fixed game (through $R$) and are written $O_G$, $\Omega_G$, $\Theta_G$; they are not functions of $d$ alone.

\begin{theorem}[reset-DAG extension]\label{dag:thm}
For a reset-DAG game $G$ with shortest singleton route $d$, from every initial live state, $\Del_{\rm hist}(\varepsilon)=\Theta_G(\varepsilon^{-d})$ and $\Nh(\varepsilon)=\Theta_G(\varepsilon^{-(d+1)})$, with deviations that may use the full realized history.
\end{theorem}

\begin{lemma}[security by rank]\label{dag:lem-security}
Fix $\delta\in(0,1/2]$. Put $r_R=\delta$ and $r_j=\delta\rho_j$ with $\rho_j=\prod_{a>j}r_a$ ($\rho_R=1$). If player $i$ plays $Q$ with probability $r_{\operatorname{rk}s}$ at state $s$, with a fresh draw at each date, then against arbitrary play of the other two players, history dependent and possibly correlated, absorption is almost sure and the expected terminal payoff of $i$ is at least $L-c_R\delta$, where $c_R=4R(R+1)+1$.
\end{lemma}

\begin{proof}
\emph{Blocks.} Let a date be at a state of rank $>j$. If $i$ draws $Q$ at this date and at each following live date, each such date either ends play or moves play by $i$'s singleton to a state of strictly higher rank; so play ends within at most $R$ dates, and the conditional probability of this run is at least the product of the rates at distinct ranks above $j$, hence at least $\rho_j$. Covering the dates at rank $>j$ greedily by windows of $R$ consecutive dates, as in Lemma~\ref{sep:lem-security}, the expected number of dates at rank $>j$ is at most $R/\rho_j$. For $j=0$ this shows that play ends almost surely.

\emph{Losses.} Player $i$ receives less than $L$ only at the pair stop $\{i-1,i\}$ ($L-2$) or the triple stop ($L-1$), and in both $i$ plays $Q$ at a date at which another player plays $Q$. At a date at a rank-$j$ state let $e$ be the conditional probability that exactly one other player plays $Q$. The probability that $i$ joins a single other $Q$ is $r_je$ and the probability of a single other $Q$ while $i$ plays $W$ is $(1-r_j)e$; summing over dates, the probability that $i$ ever joins a single other $Q$ at rank $j$ is $r_j/(1-r_j)$ times the expected number of unjoined single other $Q$'s at rank $j$. Such a $Q$ is a singleton move of that player: it ends play at $(L,L,L)$, which happens at most once, or moves play at the next date to a state of rank $>j$, and different dates give different next dates. Hence the joining probability at rank $j$ is at most $2r_j(1+R/\rho_j)=2\delta(\rho_j+R)\le2\delta(R+1)$. Summing over the $R$ ranks with a loss of at most $2$ per join gives $4R(R+1)\delta$. A triple stop needs $i$ to play $Q$ at a date at which both others play $Q$; that date ends play, so this has probability at most $\delta$ and loss $1$.
\end{proof}

Consequently Lemmas~\ref{sep:lem-onedate}, \ref{sep:lem-budget} and~\ref{sep:lem-good} hold for $G$ with the same proofs, with Lemma~\ref{dag:lem-security} in place of Lemma~\ref{sep:lem-security} (the term $(2k^2+5)\delta$ in the proof of Lemma~\ref{sep:lem-budget} becomes $c_R\delta$, and in Lemma~\ref{sep:lem-onedate} a singleton $Q$ of $i$ at $s$ moves play to $\varphi(s,i)$ or stops with $(L,L,L)$): their proofs use only the terminal payoffs, which are unchanged, and the fact that a singleton $Q$ of $i$ leads to $(L,L,L)$ or to a live state.

\begin{lemma}[delay from every state]\label{dag:lem-delay}
Let $K=128$, $A_0=54K$ and $B_0=3\sqrt{24}$. There are $c,\varepsilon_0>0$, depending only on $G$, such that for every $\varepsilon\in(0,\varepsilon_0]$, every initial live state and every profile in $\Sh$ that is an ordinary $\varepsilon$-equilibrium from it, with $T=\lfloor c\varepsilon^{-d}\rfloor$, $\Pp(\tau\le T)\le1/3$ and $\Pp(T<\tau<\infty)\ge1/2$. In particular $\Del_{\rm hist}(\varepsilon)=\Omega_G(\varepsilon^{-d})$.
\end{lemma}

\begin{proof}
Use the good histories of Lemma~\ref{sep:lem-good}; the bad event has probability at most $3/K$ and joint stops have probability at most $3\varepsilon$.

\emph{Phases.} Call the dates before the first all-$W$ reset the \emph{pre-reset} phase. In this phase every date ends play or is a singleton advance to a state of strictly higher rank, so a play has at most $R$ pre-reset dates. After a reset, index a live history by its \emph{depth} $\ell$, the number of consecutive singleton advances since the last all-$W$ reset; $0\le\ell\le R-1$. Let $V_\ell$ be the expected number of good post-reset visits of depth $\ell$ at dates $t\le T-1$, and $V_{\rm pre}\le R$ the expected number of good pre-reset dates.

\emph{Hazard.} As in the proof of Lemma~\ref{sep:lem-delay}, for any set of good live histories with expected number of visits $V$ the expected number of singletons there is at most $A_0\varepsilon V+B_0\sqrt{\varepsilon V}$. Since a good history has only good prefixes, $V_0\le T$ and $V_\ell\le A_0\varepsilon V_{\ell-1}+B_0\sqrt{\varepsilon V_{\ell-1}}$ for $\ell\ge1$.

\emph{Induction.} For $0\le\ell\le d-1$, $\limsup_{\varepsilon\downarrow0}\sup_\sigma\varepsilon^{d-\ell}V_\ell\le A_0^\ell c$, the supremum running over the profiles of the lemma (the recursion bounds $V_\ell$ by a nondecreasing function of $V_{\ell-1}$ that does not depend on the profile), because $\varepsilon^{d-\ell}B_0\sqrt{\varepsilon V_{\ell-1}}=B_0\varepsilon^{(d-\ell)/2}\sqrt{\varepsilon^{d-\ell+1}V_{\ell-1}}\to0$ for $\ell\le d-1$. For $\ell\ge d$ the same recurrence gives $V_\ell=O_G(1)$, and in fact $\varepsilon V_\ell\to0$.

\emph{Singleton stops.} A post-reset singleton stop at depth $\ell$ completes a singleton route of length $\ell+1$, so $\ell\ge d-1$. The probability of a singleton stop from a good history before date $T$ is therefore at most
\[
\bigl(A_0\varepsilon V_{\rm pre}+B_0\sqrt{\varepsilon V_{\rm pre}}\bigr)+\sum_{\ell=d-1}^{R-1}\bigl(A_0\varepsilon V_\ell+B_0\sqrt{\varepsilon V_\ell}\bigr),
\]
whose $\limsup$ as $\varepsilon\downarrow0$ is at most $A_0^dc+B_0\sqrt{A_0^{d-1}c}$; the pre-reset term and the terms with $\ell\ge d$ tend to zero. Choose $c$ with $A_0^dc+B_0\sqrt{A_0^{d-1}c}\le1/4$ and then $\varepsilon_0$ small. Adding $3/K$ and $3\varepsilon$ gives $\Pp(\tau\le T)\le1/3$, and nonabsorption has probability at most $\varepsilon/L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dag:thm}]
\emph{Lower bounds.} Lemma~\ref{dag:lem-delay} gives the delay bound. The game satisfies the conditions (P1)--(P4) of Lemma~\ref{sep:lem-decisive} with $R_0=R$: the always-$Q$ deviation ends play within $R$ dates because the rank strictly increases under one's own $Q$; a singleton stop of player $i$ occurs only at a state $s$ with $\varphi(s,i)=\dagger$, where $i$'s $Q$ ends play whatever the others do; and the joint-stop budget is that of Lemma~\ref{sep:lem-budget}. Lemma~\ref{dag:lem-delay} holds from every initial live state, which is what Lemma~\ref{sep:lem-decisive} needs, since the continuation after a trigger starts at an arbitrary live state. Hence $\Nh(\varepsilon)\ge\lfloor c(40\varepsilon)^{-d}\rfloor/(200\varepsilon)$ for small $\varepsilon$.

\emph{Upper bounds.} Fix a singleton route $x_0=s_0,\dots,x_{d-1}$ with actors $a_1,\dots,a_d$, and $p=\varepsilon/4$. The controller has one bit $b$, initially $0$, updated from realized actions and states only. While $b=0$: at $x_{t-1}$ the nominee $a_t$ plays $Q$ with probability $p$ and the other two play $W$; at every live state not on the route all play $W$. A $Q$ is \emph{authorized} if it is played by $a_t$ at $x_{t-1}$. If an unauthorized $Q$ is realized as a singleton that does not end play, $b$ is set to $1$; while $b=1$ all play $W$. Honest play: only nominees play $Q$, one at a time, so every realized move is a reset to $s_0$ or an authorized singleton (to the next route state, or a stop at $(L,L,L)$ at $x_{d-1}$). From any state, within $d+1$ dates play ends with probability at least $p^d$; hence $\E\tau\le(d+1)p^{-d}$ and every honest eventual payoff is $L$. Deviations: fix a player $i$ and any strategy of $i$. Consider the first date at which $i$ plays an unauthorized $Q$. Before it, all absorptions are honest singleton stops ($L$). At that date, if a nominee also plays $Q$ (conditional probability at most $p$), play ends at a pair stop worth at most $L+1$ to $i$; if $i$'s singleton ends play, $i$ receives $L$; otherwise $b=1$, the others play $W$ forever, and $i$ can only reach its own singleton stops ($L$) or never end play ($0$). A nominee who plays $W$ instead of $Q$ only causes a reset. Hence every deviation has eventual payoff at most $L+p$, and by Lemma~\ref{sep:lem-identity} the regret at every horizon $n$ is at most $p+L(d+1)p^{-d}/n$, which is at most $\varepsilon$ for $n\ge C_d\varepsilon^{-(d+1)}$; and $\Del_{\rm hist}(\varepsilon)\le(d+1)(4/\varepsilon)^d$.
\end{proof}

This extension concerns unrestricted play. We do not determine the exponent for date-and-state-only play on a general reset-DAG.

\providecommand{\vlab}[1]{\texttt{#1}}
\providecommand{\Defc}{\operatorname{Def}}
\providecommand{\Jl}{J_\lambda}
\providecommand{\qdry}{q_{\rm dry}}
\providecommand{\nst}{\nu_\ast}
\providecommand{\ntr}{\nu_{\rm tr}}
\providecommand{\hst}{h_\star}
\providecommand{\eo}{\varepsilon_\circ}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\vthree}{v1.3}
\providecommand{\Ubar}{\bar U}

\section{The one-live-state theorem}\label{poly:app-onelive}

In this appendix the letters $P$, $T_*$, $\vartheta$, $\delta$, $p$, $q$, $\alpha$ and $c$ are local and have no relation
to the parameters of Appendix~\ref{poly:app-order}. The class $\mathcal C_1(R)$ consists of the games with one live
state, players $1,2,3$, labels $\{0,1\}$, rows $a\in\{0,1\}^3$, absorption probability $e(a)\in[0,1]$, prize vector
$r(a)\in[0,R]^3$ paid on absorption (the conditional mean prize if several absorbing outcomes follow $a$; this changes no
expected payoff), and zero live payoff. Write $g(a)=e(a)r(a)$, extend $e$ and $g$ multilinearly to products $x$ of mixed
labels, and put $u(x)=g(x)/e(x)$ when $e(x)>0$. The number $\kappa(G)$ is the least positive number among all $e(a)$ and
$1-e(a)$; it is the least positive collapsed-kernel entry. Players observe the realized labels, not the mixtures. For a
profile $\sigma$, $\gamma(\sigma)$ is the expected terminal payoff, $\gamma_T(\sigma)$ the expected $T$-round average,
and $\mathrm{tr}_T(\sigma)=\E_\sigma[\one_{\rm abs}\min\{1,(\theta+1)/T\}]$, so that $0\le\gamma^i-\gamma^i_T\le
R\,\mathrm{tr}_T$ (Lemma~\ref{poly:lem-uniform} and its proof). For a player $i$ let $m_i$ be its native
(Lemma~\ref{poly:lem-natives}), here the least fixed point in $[0,R]$ of $z\mapsto\min_y\max_{a_i}[g_i(a_i,y)+(1-e(a_i,y))z]$,
and $y^{(i)}$ a minimizing peer product at $z=m_i$. After a player $j$ is \emph{named}, the other two play $y^{(j)}$ for ever;
by Lemma~\ref{poly:lem-natives}, $j$ then obtains at most $m_j$ from every history, in eventual payoff and in every
$T$-round average.

\subsection{Solan's structure theorem in the binary class}

We use three results of Solan~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}), as published, for absorbing games (games with one live state); their
proofs are not repeated here. In Solan's notation the non-absorbing payoff $h$ is zero in our class, $w(x)=e(x)$, and
$c^i$ is the uniform min-max value of player $i$.

\begin{lemma}[natives are Solan's min-max values]\label{poly:lem-solan-minmax}
In $\mathcal C_1(R)$, $c^i=m_i$ for every player $i$; $c^i$ exists without appeal to Solan's Lemma~4.2, and the auxiliary
game of Solan's existence proof, whose non-absorbing payoff is $\min\{h_i,c^i\}$, coincides with $G$. Consequently
Solan's function $e^i(x)=w(x)u^i(x)+(1-w(x))c^i$ equals $g_i(x)+(1-e(x))m_i$.
\end{lemma}
\begin{proof}
Solan's min-max value (Definition~4.1 of~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999})) asks for a peer profile that holds $i$ to at most $c^i+\varepsilon$
in every long average and in the limit superior, and for a reply to every peer profile that obtains at least $c^i-\varepsilon$
in the same senses. The stationary peers $y^{(i)}$ hold $i$ to $m_i$ in every $T$-round average and in eventual payoff
(Lemma~\ref{poly:lem-natives}; averages are at most eventual payoffs since prizes are nonnegative). Against any peers,
$i$ obtains at least $T_i^k0$ by absorption within $k$ dates (proof of Lemma~\ref{poly:lem-natives}); with
$T_i^k0\ge m_i-\varepsilon/2$ and $T\ge2kR/\varepsilon$ its $T$-round average is at least $m_i-\varepsilon$. So $c^i=m_i$. As
$h\equiv0\le m_i$, $\min\{h_i,c^i\}=h_i$.
\end{proof}

\noindent For a product $x$ with $e(x)=0$, an \emph{absorbing neighbour} (Solan's Definition~4.4) is a choice $b^L$ of
labels for a nonempty set $L$ of players with $e(x_{-L},b^L)>0$ and $e(x_{-L'},b^{L'})=0$ for every nonempty proper
$L'\subset L$; we call it a \emph{mask}. If $i\in L$ then $b_i\notin\supp x_i$, otherwise removing $i$ would keep
positive absorption; so $x_i$ is pure and $b_i$ is its other label. Write $w_L=e(x_{-L},b^L)$ and $u_L=u(x_{-L},b^L)$. If
$\{i\}$ is a mask, no mask $L\ni i$ has $|L|\ge2$, by minimality. Three vectors $(a,b,c)$ in $\R^3$ are
\emph{right-cyclic} if $b_1<a_1<c_1$, $c_2<b_2<a_2$, $a_3<c_3<b_3$, \emph{left-cyclic} if all these inequalities are
reversed, and \emph{positive cyclic} if they are cyclic and
$\det\begin{pmatrix}0&b_1-a_1&c_1-a_1\\a_2-b_2&0&c_2-b_2\\a_3-c_3&b_3-c_3&0\end{pmatrix}>0$ (Solan's Definition~4.6);
exchanging the names of players $2$ and $3$ turns positive left-cyclic vectors into positive right-cyclic ones.

\begin{definition}[witnesses]\label{poly:def-witness1}
A \emph{witness} for $G\in\mathcal C_1(R)$ is one of the following.
\begin{description}
\item[(Z) dry zero.] A product $x$ with $e(x)=0$ and $g_i(a_i,x_{-i})+(1-e(a_i,x_{-i}))m_i\le0$ for all $i,a_i$.
\item[(W) wet constant.] A product $x$ with $e(x)>0$ and $V=u(x)$ such that (W1) $u_i(a_i,x_{-i})=V_i$ whenever
  $a_i\in\supp x_i$ and $e(a_i,x_{-i})>0$, and (W2) $g_i(a_i,x_{-i})+(1-e(a_i,x_{-i}))m_i\le V_i$ for all $i,a_i$.
\item[(M) masks.] A product $x$ with $e(x)=0$, a probability $\nu$ on masks, and $V=\sum_L\nu_Lu_L$, such that (M1)
  $g_i(a_i,x_{-i})+(1-e(a_i,x_{-i}))m_i\le V_i$ for all $i,a_i$, and (M2) $u_{\{i\},i}=V_i$ for every singleton mask $\{i\}$
  with $\nu_{\{i\}}>0$.
\item[(Y) cyclic.] A pure row $x$ with $e(x)=0$ such that each $\{i\}$ is a mask, with $y_i$ the other label of $i$,
  $w_i=e(y_i,x_{-i})>0$ and $u^i=u(y_i,x_{-i})$, such that $(u^1,u^2,u^3)$ is positive cyclic and (Y1) $u^i_i\ge m_i$ for
  all $i$.
\end{description}
\end{definition}

\begin{proposition}[structure]\label{poly:prop-structure}
Every $G\in\mathcal C_1(R)$ has a witness of type (Z), (W), (M) or (Y).
\end{proposition}
\begin{proof}
By Lemma~\ref{poly:lem-solan-minmax}, Theorem~4.5 of~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}) applies to $G$ itself. It gives a product $x$, a
vector $g$ and a probability $\mu$ on the absorbing neighbours of $x$ with (a) $g_i\ge e^i(a_i,x_{-i})$ for all $i,a_i$,
and one of: (i) $e(x)=0$ and $h(x)=0\ge g$; (ii) $e(x)>0$, $u(x)=g$, and $u_i(a_i,x_{-i})=g_i$ for $a_i\in\supp x_i$ with
$e(a_i,x_{-i})>0$; (iii) $e(x)=0$ and, among other conditions, for every $i$ and $a_i\notin\supp x_i$,
$\sum_{b^L:i\in L,b_i=a_i}\mu(b^L)u_i(x_{-L},b^L)=\bigl(\sum_{b^L:i\in L,b_i=a_i}\mu(b^L)\bigr)g_i$.
In case (i), (a) and nonnegativity give $0\ge g_i\ge e^i(a_i,x_{-i})\ge0$: type (Z). In case (ii), $V=g$: (W1) is the last
condition of (ii) and (W2) is (a). In case (iii), if $\{i\}$ is a mask with $\mu_{\{i\}}>0$, the sum for $a_i=b_i$ has the
single term $\{i\}$, so $u_{\{i\},i}=g_i$. Theorem~4.7 of~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}) (three players) gives either (a') a probability
$\nu$ with $\supp\nu\subseteq\supp\mu$, $\sum_L\nu_Lu_{L,i}\ge g_i$ for all $i$, with equality for every $i$ that has a
single absorbing neighbour in $\supp\nu$; then $V=\sum_L\nu_Lu_L\ge g$ gives (M1) by (a), and (M2) holds because
$V_i=g_i=u_{\{i\},i}$: type (M); or (b') for every $i$ a mixture $y_i$ of single absorbing neighbours of $i$ in $\supp\mu$
such that $(u(y_1,x_{-1}),u(y_2,x_{-2}),u(y_3,x_{-3}))$ is positive cyclic. Then each player has a single absorbing
neighbour, so each $x_i$ is pure and $y_i$ is its other label, $x$ is a dry pure row, $u^i_i=g_i$ by the displayed
condition, and (a) at $a_i=x_i$ gives $g_i\ge e^i(x)=m_i$: type (Y).
\end{proof}

\subsection{Four charts}

\begin{lemma}[chart Z]\label{poly:lem-chartZ}
If $x$ is a (Z) witness, the profile that repeats $x$ (one mode) has $\gamma=\gamma_T=0$, and every deviation has
$\gamma_T\le\gamma=0$.
\end{lemma}
\begin{proof}
For $a_{-i}\in\supp x_{-i}$ and every $a_i$, (Z) and nonnegativity give $e(a)r_i(a)=0$, and supported rows are dry.
\end{proof}

\begin{lemma}[chart W]\label{poly:lem-chartW}
If $x$ is a (W) witness, the profile that plays $x$ at every date and names a player whose label is outside its support
has four modes, ordinary regret at most $0$, $\gamma=V$, and $\mathrm{tr}_T\le1/(e(x)T)$.
\end{lemma}
\begin{proof}
Let $i$ deviate and put $Y_t=\mathrm{cash}_t+\one_{\{\text{live, unnamed}\}}V_i+\one_{\{\text{live, }i\text{ named}\}}m_i$. It
is a supermartingale: a supported label adds in expectation $e\,V_i+(1-e)V_i-V_i=0$ by (W1); an unsupported label adds
at most $g_i+(1-e)m_i-V_i\le0$ by (W2); after naming, Lemma~\ref{poly:lem-natives} applies. $Y\ge0$, plays that are never
absorbed pay $0$, and Fatou's lemma bounds the eventual payoff by $V_i$. Honest absorption is geometric with rate $e(x)$ and
conditional prize $u(x)=V$.
\end{proof}

\begin{lemma}[chart Y]\label{poly:lem-chartY}
Let $x,y,w,u$ be a (Y) witness with $(u^1,u^2,u^3)$ right-cyclic. By Lemma~5.4 of~(\hyperlink{cite.solan1999}{Solan}, \hyperlink{cite.solan1999}{1999}) there are
$\alpha_1,\alpha_2,\alpha_3\in(0,1)$ such that the vectors $S^1,S^2,S^3$ defined by $S^1=\alpha_1u^1+(1-\alpha_1)S^2$,
$S^2=\alpha_2u^2+(1-\alpha_2)S^3$, $S^3=\alpha_3u^3+(1-\alpha_3)S^1$ satisfy $S^2_1=u^1_1$, $S^3_2=u^2_2$ and
$S^1_3=u^3_3$. (Solving the recursion, $S^2_1=u^1_1$ reads $u^1_1=(\alpha_2u^2_1+(1-\alpha_2)\alpha_3u^3_1)/(\alpha_2+
(1-\alpha_2)\alpha_3)$, which is the first equation of Solan's system; the other two follow by rotation.) Fix
$p\in(0,1]$. The profile runs phases $k=1,2,3$ in a cycle; phase $k$ lasts $n_k$ dates, at each of which player $k$ plays
$y_k$ with probability $p$, except at the last, where it uses $p'_k\in(0,p]$ with $(1-pw_k)^{n_k-1}(1-p'_kw_k)=1-\alpha_k$;
the others play $x$. A player who plays its $y_j$ outside its own phase is named. Then the ordinary regret is at most $pR$,
$\gamma=S^1$, $\mathrm{tr}_T\le L/(qT)$ with $L=n_1+n_2+n_3\le3+\sum_k\alpha_k/((1-\alpha_k)pw_k)$ and
$q=1-\prod_k(1-\alpha_k)$, and the profile has $L+3$ modes.
\end{lemma}
\begin{proof}
At a date of phase $k$ with remaining hit probability $\rho\in[0,\alpha_k]$ the honest value is $\rho u^k+(1-\rho)S^{k+1}$.
From the three equalities, (i) the active player's value is $u^k_k$ throughout its phase, and (ii) $V_i(t)\ge u^i_i$ for all
$i$ and dates $t$. For (ii) in phase $1$: $V_2$ mixes $u^1_2>u^2_2$ with $S^2_2$, and $S^2_2=\alpha_2u^2_2+(1-\alpha_2)S^3_2=
u^2_2$ by $S^3_2=u^2_2$; $V_3$ is affine in $\rho$, equal to $S^1_3=u^3_3$ at $\rho=\alpha_1$ and to
$S^2_3=\alpha_2u^2_3+(1-\alpha_2)S^3_3\ge u^3_3$ at $\rho=0$, because $u^2_3>u^3_3$ and $S^3_3=\alpha_3u^3_3+(1-\alpha_3)S^1_3
=u^3_3$. Phases $2$ and $3$ follow by rotation, using the right-cyclic inequalities.
Let $i$ deviate, with $Y_t$ as in Lemma~\ref{poly:lem-chartW} and $V_i(t)$ in place of $V_i$. In its own phase both labels of
$i$ add $0$ in expectation: $x_i$ keeps the dry row and the value $u^i_i$, also across the end of the phase, and $y_i$
gives $w_iu^i_i+(1-w_i)u^i_i-u^i_i=0$. In another phase $x_i$ is honest, and $y_i$ names $i$ at once with increment at
most $(1-\pi)[w_iu^i_i+(1-w_i)m_i]+\pi R-V_i(t)\le pR$, where $\pi\le p$ is the active pulse, by (Y1) and (ii). After
naming, Lemma~\ref{poly:lem-natives} applies. So the eventual payoff is at most $V_i(0)+pR$, while the honest payoff is
$V_i(0)=S^1_i$; no player is named in honest play. Each cycle absorbs with probability $q$, and
$n_k-1\le\log(1/(1-\alpha_k))/(pw_k)\le\alpha_k/((1-\alpha_k)pw_k)$.
\end{proof}

\begin{lemma}[chart M]\label{poly:lem-chartM}
Let $(x,\nu)$ be an (M) witness, $\mathcal S=\supp\nu$ ($|\mathcal S|\le7$), $w_{\min}=\min_{L\in\mathcal S}w_L$ and
$\alpha=\min\{x_i(a_i):0<x_i(a_i)<1\}$ ($\alpha=1$ if $x$ is pure). Let $P,T_*\in\mathbb N$, $\delta\in(0,w_{\min}]$ with
$P\delta\le\tfrac12$, and $\vartheta\in(0,R]$. The profile follows a periodic calendar of period $P$ with $k_L$ slots of
mask $L$, $|k_L/P-\nu_L|\le1/P$; in a slot of $L$ each $j\in L$ plays $b_j$ with probability
$\delta_L=(\delta/w_L)^{1/|L|}$, independently, and the others play $x$. Put $p=\max_L\delta_L$, let $V(t)$ be the honest
value at date $t$ of the calendar without tests, and for $j$ and a label $a_j$ supported at $t$ let
$D_j(t,a_j)=g_j(a_j,x^t_{-j})+(1-e(a_j,x^t_{-j}))V_j(t+1)-V_j(t)$ and $e_j(t,a_j)=e(a_j,x^t_{-j})$, where $x^t$ is the
honest product at $t$. Each player $j$ carries a score tape $\tilde S_j(t+1)=\max\{-\vartheta,\tilde S_j(t)+
\lceil D_j(t,a_{j,t})\rceil_{\vartheta/(4T_*)}\}$ (rounded up to the grid $(\vartheta/(4T_*))\mathbb Z$) and a hazard tape
$Z_j(t)=\sum_{s<t}(\delta-e_j(s,a_{j,s}))$. At the end of a live date the controller names a player with an unsupported
label (smallest index), else a player with $\tilde S_j>\vartheta$; at the end of date $T_*-1$, if play is live and nobody is
named, it names the smallest $j$ with $Z_j(T_*)\ge T_*\delta/2$, or player $1$. Put
\begin{gather*}
 c=R\Bigl(\frac7P+P\delta\Bigr),\qquad
 \bar d=\max\Bigl\{2R\delta^{1/2},\,c+R\delta,\,\frac{2R\delta}{\alpha}\Bigr\},\\
 \bar v=\max\Bigl\{5R^2\delta^{3/2},\,2\delta c^2+3R^2\delta^2,\,\frac{4R^2\delta^2}{\alpha^2}\Bigr\},
\end{gather*}
and $P_1=16T_*\bar v/(9\vartheta^2)+e^{-(1/2-1/e)T_*\delta}$, and assume $\bar d\le\vartheta$. Then the ordinary regret is at
most $\vartheta+\bar d+3pR+2c+R(5P_1+e^{-T_*\delta/2}+e^{-T_*\delta})$, $|\gamma-V|\le c+R(3P_1+e^{-T_*\delta})$, and
$\mathrm{tr}_T\le1/(\delta T)+3P_1+e^{-T_*\delta}$. The number of modes is at most a fixed polynomial in $T_*$ and $P$.
\end{lemma}
\begin{proof}
\emph{Hazard.} In a slot of $L$ a row absorbs only if all of $L$ perturb, since proper subsets give dry rows; so the honest
hazard is $\delta_L^{|L|}w_L=\delta$ at every date, and the conditional prize is $u_L$.
\emph{Calendar.} $V(t)=\sum_{k\ge0}\delta(1-\delta)^ku_{f(t+k)}$, where $f(t)$ is the mask of the slot at $t$, is an average
over one period with weights within $\delta$ of $1/P$ each (since $P\delta-P^2\delta^2/2\le1-(1-\delta)^P\le P\delta$), so
$|V(t)-V^P|\le RP\delta$ with $V^P=\sum_Lk_Lu_L/P$, and $|V^P-V|\le7R/P$. So $|V(t)-V|\le c$.
\emph{Increments.} $V(t)-V(t+1)=\delta(u_{f(t)}-V(t+1))$, so $|V(t+1)-V(t)|\le R\delta$. A player with a single supported
label has $D\equiv0$. For $j\in L$ with $|L|\ge2$: $D_j(t,x_j)=V_j(t+1)-V_j(t)$ and $D_j(t,b_j)=(\delta/\delta_L)(u_{L,j}-
V_j(t+1))+V_j(t+1)-V_j(t)$, with $\delta_L\ge\delta^{1/2}$. For $L=\{j\}$: $D_j(t,b_j)=w_L(u_{L,j}-V_j(t+1))+V_j(t+1)-V_j(t)$
and $|u_{L,j}-V_j(t+1)|=|V_j-V_j(t+1)|\le c$ by (M2); so the surplus of a singleton issuer is not zero, but at most
$w_Lc$, and its conditional second moment is at most
$(\delta/w_L)(w_Lc+R\delta)^2+R^2\delta^2\le2\delta c^2+3R^2\delta^2$ because $\delta\le w_L\le1$. For $j\notin L$ with $x_j$ mixed, the hazard given $a_j$ is at most $\delta/x_j(a_j)$. This gives $|D|\le\bar d$
and conditional second moment at most $\bar v$. The Bellman identity for $V$ gives $\sum_{a_j}x^t_j(a_j)D_j(t,a_j)=0$ and
$\sum_{a_j}x^t_j(a_j)e_j(t,a_j)=\delta$.
\emph{Innocent players.} Let $i$ deviate, or nobody, and $j\ne i$. The label of $j$ is drawn from $x^t_j$ independently of
the current draws of the others, so $S_j(t)=\sum_{s<t}D_j(s,a_{j,s})$, stopped at a naming or absorption and at $T_*$, is a
martingale with $\E S_j^2\le T_*\bar v$. The floored and rounded tape exceeds $\vartheta$ only if
$\max_{t\le T_*}|S_j(t)|\ge3\vartheta/4$ (the rounding adds at most $\vartheta/4$ over $T_*$ dates), which has probability at
most $16T_*\bar v/(9\vartheta^2)$ by Doob's $L^2$ inequality. Since $e^{-y}\le1-(1-e^{-1})y$ on $[0,1]$,
$\exp(Z_j(t)-t\delta/e)$ is a supermartingale, so $\Pp(Z_j(T_*)\ge T_*\delta/2)\le e^{-(1/2-1/e)T_*\delta}$. For the
deviator, $\one_{\{\text{live at }t\}}\exp(\sum_{s<t}e_i(s,a_{i,s}))$ is a supermartingale, as $(1-y)e^y\le1$ and $e_i$ is the
true conditional hazard; so $\Pp(\text{live at }T_*,\ Z_i(T_*)<T_*\delta/2)\le e^{-T_*\delta/2}$. Hence an innocent player is
named with probability at most $2P_1+e^{-T_*\delta/2}$ under a deviation, and in honest play a false name or survival to
$T_*$ has probability at most $3P_1+e^{-T_*\delta}$.
\emph{The deviator.} Put $Y_t=\mathrm{cash}_t+\one_{\{\text{live, unnamed}\}}V_i(t)+\one_{\{\text{live, }i\text{ named}\}}m_i+
\one_{\{\text{live, }j\ne i\text{ named}\}}R$. A supported label adds $D_i(t,a_i)$ in expectation; the realized sum of these
up to the naming date is at most $\vartheta+\bar d$, because the tape dominates the unrounded sum and is at most $\vartheta$
before naming. Naming $i$ by its tape or at $T_*$ changes the continuation from $V_i(\cdot)$ to $m_i\le V_i\le V_i(\cdot)+c$
(the first inequality is (M1) at a supported label of $x_i$, whose rows against $x_{-i}$ are dry); this happens once. An
unsupported label names $i$ at once with increment at most $g_i(a_i,x_{-i})+(1-e)m_i+3pR-V_i(t)\le3pR+c$ by (M1), because
$x^t_{-i}$ differs from $x_{-i}$ only by perturbations of total probability at most $3p$. Naming an innocent player costs
at most $R$ times its probability, and the honest payoff is at least $V_i(0)-R(3P_1+e^{-T_*\delta})$, because honest
increments have mean zero until a false name or survival to $T_*$. After $i$ is named, Lemma~\ref{poly:lem-natives}
applies. Fatou's lemma as before gives the regret bound; the honest payoff and the tracking bound follow from the same
process without a deviator and from the constant hazard $\delta$.
\emph{Modes.} The date $t\le T_*$ modulo the calendar, three score tapes on a grid of at most $12T_*+3$ points, three hazard
tapes determined by the counts of at most $14$ label-and-slot types (at most $(T_*+1)^{42}$ values), and four naming modes.
\end{proof}

\begin{remark}[parameters]\label{poly:rem-chartM-param}
Given $\varepsilon\in(0,1]$ and an (M) witness, take $\vartheta=\varepsilon/16$; $X$ with $e^{-(1/2-1/e)X}\le\varepsilon/(256R)$; $P$
with $7R/P\le\varepsilon/64$ and $2X(14R/P)^2\le\vartheta^2\varepsilon/(1024R)$; then $\delta$ small and
$T_*=\lceil X/\delta\rceil$. All terms of Lemma~\ref{poly:lem-chartM} are then at most $\varepsilon/2$ in total, and
$\mathrm{tr}_T\le\varepsilon/(4R)$ for $T\ge8R/(\delta\varepsilon)$. The surplus of a singleton issuer is at most
$w_Lc$, so $P$ does not depend on $w_{\min}$; the mask hazards enter only through the choice of $\delta$, which must satisfy $\delta\le w_{\min}$ and make $3pR$ small, where $p=\max_L(\delta/w_L)^{1/|L|}$. All bounds become explicit algebraic expressions in the witness quantities once each $e^{-y}$ is
replaced by $1/y$ and each logarithm by its algebraic upper bound $\log y\le y$.
\end{remark}

\begin{lemma}[real parameters for chart M]\label{poly:lem-chartM-real}
In Lemma~\ref{poly:lem-chartM} let $P,T_*\ge1$ be real, put $P'=\lceil P\rceil$ and $T_*'=\lceil T_*\rceil$, and assume
$(P+1)\delta\le\frac12$. Let $c^+=R(7/P+(P+1)\delta)$, let $\bar d^+$ and $\bar v^+$ be $\bar d$ and $\bar v$ with $c^+$ in
place of $c$, put
\[
 P_1^+=\frac{16(T_*+1)\bar v^+}{9\vartheta^2}+\frac{1}{(\frac12-\frac1e)T_*\delta},\qquad E^+=\frac{2}{T_*\delta},
\]
and assume $\bar d^+\le\vartheta$. Then the profile of Lemma~\ref{poly:lem-chartM} with the integers $P'$ and $T_*'$ (and
integers $k_L$ with $\sum_Lk_L=P'$ and $|k_L/P'-\nu_L|\le1/P'$, which exist) has ordinary regret at most
$\vartheta+\bar d^++3pR+2c^++R(5P_1^++2E^+)$, satisfies $|\gamma-V|\le c^++R(3P_1^++E^+)$ and
$\mathrm{tr}_T\le1/(\delta T)+3P_1^++E^+$, and has at most $4(T_*+2)(12T_*+15)^3(T_*+2)^{42}$ modes. Each of these
expressions is a semialgebraic function of $(P,T_*,\delta,\vartheta,p,w_{\min},\alpha,R)$.
\end{lemma}
\begin{proof}
Each bound of Lemma~\ref{poly:lem-chartM} is nondecreasing in $P'$ through the term $P'\delta$ and nonincreasing through
$7/P'$; it is nondecreasing in $T_*'$ through $16T_*'\bar v/(9\vartheta^2)$ and the number of modes, and nonincreasing
through every exponential $e^{-yT_*'\delta}$. With $P\le P'\le P+1$, $T_*\le T_*'\le T_*+1$, $e^{-y}\le1/y$ and
$e^{-T_*\delta}\le e^{-T_*\delta/2}\le2/(T_*\delta)$, each bound of Lemma~\ref{poly:lem-chartM} at $(P',T_*')$ is at most the
expression stated; the condition $P'\delta\le\frac12$ holds. The modes are counted as in that lemma, with at most
$T_*'+1\le T_*+2$ dates, score tapes on grids of at most $12T_*'+3\le12T_*+15$ points and hazard tapes with at most
$(T_*'+1)^{42}\le(T_*+2)^{42}$ values. A rounding of $(P'\nu_L)_L$ with sum $P'$ and errors below $1$ exists: round
down, then add $1$ to the largest fractional parts.
\end{proof}

\subsection{From exact witnesses to a polynomial horizon}

\begin{lemma}[transfer in the one-live class]\label{poly:lem-transfer1}
Let $G,G'\in\mathcal C_1(R)$ have the same support pattern (each row dry, sure, or strictly between in both), every
strictly-between $e(a)$ of $G$ at least $t$, and $|e-e'|,|r-r'|\le\eta$ entrywise. For every profile, every $T$ and every
player, $|\gamma_T(G)-\gamma_T(G')|$ and $|\gamma(G)-\gamma(G')|$ are at most $\eta+R\eta/t$.
\end{lemma}
\begin{proof}
Couple the two plays label by label and, on a strictly-between row, couple the absorption events, which differ with
probability at most $\eta$. The expected number of strictly-between rows reached before absorption in $G$ is at most $1/t$,
under every profile. Until the first discrepancy the public histories agree; prizes differ by at most $\eta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{poly:thm-onelive}]
For a support pattern $\pi$ (at most $3^8$ of them) and $t\in(0,1]$ let $\Sigma_\pi(t)$ be the set of games of
$\mathcal C_1(1)$ with pattern $\pi$ and every strictly-between $e(a)$ in $[t,1-t]$; it is compact and semialgebraic. Let
$\mathcal P(G,w,\varepsilon)$ say: $w$ is a witness of one of the four types for $G$ (Definition~\ref{poly:def-witness1}, with
the natives defined by the first-order formula of Lemma~\ref{poly:lem-natives}) together with chart parameters, the
ordinary-regret and tracking bounds of Lemmas~\ref{poly:lem-chartZ} to~\ref{poly:lem-chartM}, written with the algebraic
replacements of Remark~\ref{poly:rem-chartM-param}, are at most $\varepsilon$ at every $T\ge c(w)$, and $c(w)$ is the explicit
expression bounding the horizon and the number of modes (for (M) the parameters $P,T_*$ are real and the bounds are
those of Lemma~\ref{poly:lem-chartM-real}, since the set of integers is not semialgebraic). $\mathcal P$ is
semialgebraic; its constants, such as $\frac12-\frac1e$, are real numbers, which a first-order formula over the reals
may use as parameters. For $G\in\Sigma_\pi(t)$ put
\[
 \varphi(G,t)=\inf\{c(w):\exists G''\in\Sigma_\pi(t/2),\ \|G''-G\|_\infty\le t^2/64,\ \mathcal P(G'',w,t/8)\},
\]
and $F_\pi(t)=\sup\{\varphi(G,t'):t'\in[t,1],\ G\in\Sigma_\pi(t')\}$. By the Tarski--Seidenberg theorem $F_\pi$ is a
semialgebraic function, and it is nonincreasing.
\emph{Validity.} By Lemma~\ref{poly:lem-transfer1} with $\eta=t^2/64$ and strictly-between entries of $G''$ at least $t/2$,
every payoff of every profile changes by at most $t/16$; so the controller of $w$ built for $G''$ has, on $G$, ordinary
regret and tracking error at most $t/8+t/8\le t$ at every $T\ge c(w)$.
\emph{Finiteness.} Fix $t>0$; the set $\Omega_t=\{(G,t'):t'\in[t,1],\ G\in\Sigma_\pi(t')\}$ is compact. For
$(G_0,t_0)\in\Omega_t$, Proposition~\ref{poly:prop-structure} gives an exact witness, and Lemmas~\ref{poly:lem-chartZ}
to~\ref{poly:lem-chartM} with Remark~\ref{poly:rem-chartM-param} give parameters with $\mathcal P(G_0,w,t_0/16)$. For
$(G,t')\in\Omega_t$ with $t'\in[t_0/2,2t_0]$ and $\|G-G_0\|_\infty\le t'^2/64$, we have $G_0\in\Sigma_\pi(t'/2)$ and
$\mathcal P(G_0,w,t'/8)$, so $\varphi(G,t')\le c(w)$. Finitely many such neighbourhoods cover $\Omega_t$, so $F_\pi(t)<\infty$.
\emph{Growth.} By Lemma~\ref{poly:lem-growth} below, $F_\pi(t)\le C_\pi t^{-D_\pi}$ on $(0,1]$.
\emph{Conclusion.} Given $G$ and $\varepsilon$, $G\in\Sigma_\pi(t)$ with $t=\min\{\varepsilon/2,\kappa\}\ge\varepsilon\kappa/2$, so
$\varphi(G,t)\le F_\pi(t)$. Since $\varphi(G,t)$ is an infimum, which need not be attained, choose $w$ and $G''$ in its
definition with $c(w)\le\varphi(G,t)+1\le F_\pi(t)+1\le(C_\pi+1)t^{-D_\pi}$. By \emph{Validity}, the controller of $w$ built
for $G''$ has, on $G$, ordinary regret and tracking error at most $t$ at every $T\ge c(w)$: its honest $T$-round average is
within $t\le\varepsilon/2$ of its eventual payoff, and its regret at horizon $T$ is at most its ordinary regret plus its
tracking error, at most $2t\le\varepsilon$ (Lemma~\ref{poly:lem-uniform}). Take $D_1=\max_\pi D_\pi$ and
$C_1=2^{D_1}\max_\pi(C_\pi+1)$; then $c(w)\le C_1(\varepsilon\kappa)^{-D_1}$, since $t\ge\varepsilon\kappa/2$ and $t\le1$.
\end{proof}

\noindent For games with payoffs in $[0,R]$ we apply the theorem to $G/R$ with tolerance $\varepsilon/R$.

\section{Polynomial horizon: reductions}\label{poly:app-reductions}

Throughout Appendices~\ref{poly:app-reductions} to~\ref{poly:app-order} the notation of
Section~\ref{poly:sec-main} is in force: three players, two live states, binary labels, terminal payoffs in
$[0,1]^3$, $M=2$, and $\kappa$ the least positive entry of the collapsed kernel. A history is denoted by $h$;
$h_0$ is the root. All caps below are exact (Lemma~\ref{poly:lem-natives}), so the cap tolerance $\eta'$ of
\vthree{} is zero everywhere.

\subsection{Natives}

\begin{lemma}[natives and exact stationary caps]\label{poly:lem-natives}
Fix a player $i$ and define on $[0,1]^{\{s,t\}}$
\[
 (T_iz)(u)=\min_{x_{-i}}\max_{a_i}\Bigl[g_i(u,a_i,x_{-i})+\sum_wP(w\mid u,a_i,x_{-i})z(w)\Bigr],
\]
the minimum being over products $x_{-i}$ of the two peers' mixed actions at $u$. Then $m_i=\lim_kT_i^k0$ is the
least nonnegative fixed point of $T_i$. If $y^i(u)$ attains the minimum at $z=m_i$ for each $u$, then against
peers who play $y^i(w)$ at every date at every state $w$, every strategy of $i$ obtains at most $m_i(w)$ from $w$.
The set of pairs (game data, $m_i$) is semialgebraic.
\end{lemma}
\begin{proof}
$T_i$ is monotone and $1$-Lipschitz in the sup norm, so $T_i^k0$ increases to a limit $z_\infty\le1$ with
$T_iz_\infty=z_\infty$; if $z\ge0$ is a fixed point then $T_i^k0\le T_i^kz=z$, so $z_\infty$ is the least one.
\emph{Upper bound.} At $z_\infty$ and $y^i$ every label satisfies $g_i+P_{\rm live}z_\infty\le z_\infty$, so the
absorbed payoff plus $z_\infty(\text{state})\one_{\rm live}$ is a nonnegative supermartingale under every strategy of
$i$ against $y^i$; Never pays $0$; hence $i$ obtains at most $z_\infty(w)$ from $w$, and $m_i\le z_\infty$.
\emph{Lower bound.} Against arbitrary independent peers $\sigma_{-i}$, let $i$ choose at a history at depth $j<k$
a label that maximizes $g_i+P_{\rm live}T_i^{k-j-1}0$ against the actual current peer product. By backward
induction $i$'s payoff from absorption before date $k$ is at least $(T_i^k0)(w)$. So $m_i\ge T_i^k0$ for every $k$.
\emph{Definability.} ``$z=T_iz$, $z\ge0$, and $z\le z'$ for every fixed point $z'\ge0$'' is a first-order formula in
the game data and $z$, with quantifiers over finitely many real variables.
\end{proof}

\noindent ``Holding $i$ to its native at $w$'' means from now on that the peers switch for ever to the stationary
products $y^i$; this is an exact cap.

\begin{lemma}[continuity of natives on a fixed support]\label{poly:lem-native-cont}
Let $\mathcal G,\mathcal G'$ be games with two live states (or one) whose collapsed kernels have the same support,
whose positive collapsed entries in $\mathcal G$ are at least $\kappa$, whose collapsed entries differ by at most
$\delta\le\kappa/6$, and whose terminal vectors lie in $[0,U]^3$ and differ by at most $\eta$. Then
$|m_i^{\mathcal G}(w)-m_i^{\mathcal G'}(w)|\le\eta+12U\delta/\kappa$ for every $i$ and $w$.
\end{lemma}
\begin{proof}
By Lemma~\ref{poly:lem-natives}, $m_i=\min_yv(y)$, where $y$ ranges over stationary peer products and $v(y)$ is the
value of $i$'s Markov decision problem against $y$. This problem has finitely many states and actions and
nonnegative rewards paid only at absorption; its value is attained by a stationary deterministic policy (positive
dynamic programming in finite models, see~(\hyperlink{cite.puterman1994}{Puterman}, \hyperlink{cite.puterman1994}{1994})). For fixed $y$ and a stationary
deterministic policy $\pi$ of $i$, play is a Markov chain on at most two live states whose one-step weights (hold,
cross, absorption, and expected payoff of absorption) are nonnegative combinations, with the coefficients $y(a)$, of
collapsed entries and of entries times prizes. Since the supports agree and positive entries are at least $\kappa$,
each weight of $\mathcal G'$ equals the corresponding weight of $\mathcal G$ times a factor in
$[1-\delta/\kappa,1+\delta/\kappa]$ (prizes held fixed). After discarding closed classes without absorption (which
pay zero, and are the same in both games), the absorption value at a state is $g_s/(e_s+c_s)$ in the one-state
case and, for two transient states,
\[
 V_s=\frac{g_s(e_t+c_t)+c_sg_t}{e_se_t+e_sc_t+c_se_t},
\]
where $e,c,g$ are the absorption, cross and payoff weights. Numerator and denominator are sums of products of at
most two weights, so each changes by a factor in $[1-3\delta/\kappa,1+3\delta/\kappa]$, and $V_s\in[0,U]$ changes by at
most $U\bigl((1+3x)/(1-3x)-1\bigr)\le12Ux$ with $x=\delta/\kappa\le1/6$. Changing the prizes by $\eta$ changes every
value by at most $\eta$. Taking the maximum over the finitely many $\pi$ and the minimum over $y$ preserves the bound.
\end{proof}

\subsection{Wet layers without a product of horizons}

\begin{proposition}[wet layers]\label{poly:prop-layers}
Let $G_0$ be a game of the class of Theorem~\ref{poly:thm-main}, with least positive collapsed entry $\kappa$. Put
$V^0=0$, and for $k=1,\dots,N_L$ let $G_k$ be the normalized game in which every wet row of $G_0$ absorbs surely and
pays $g(u,a)+\sum_wP(w\mid u,a)V^{k-1}(w)$, all dry rows keep their kernels, and $V^k(w)$ is the honest payoff from
$w$ of a chosen $(\eta,N_k)$-controller $\sigma^k_w$ of $G_k$. Then each $G_k$ has terminal payoffs in $[0,1]^3$ and
least positive kernel entry at least $\kappa$, and the layered controller described below is, from each root, a
finite public controller of size at most $1+N_L\max_k2N_k$ with ordinary regret at most $\eta/\kappa+(1-\kappa)^{N_L}$
and honest deficit
\[
 \Defc_i(n)\le\frac{\max_k\Defc^{(k)}(n)}{\kappa}+(1-\kappa)^{N_L}\le\frac{\eta}{\kappa}+(1-\kappa)^{N_L}\qquad(n\ge\max_kN_k),
\]
where $\Defc^{(k)}(n)$ is the largest honest deficit of the controllers $\sigma^k_w$ at horizon $n$.
\end{proposition}
\begin{proof}
\emph{The class.} Inductively $V^{k-1}\in[0,1]^3$, so a wet row of $G_k$ pays at most $e\cdot1+(1-e)\cdot1$; dry
rows keep their collapsed entries, and wet rows have the entry $1$.

\emph{The controller} (\vthree{}, Section~\vlab{sec:layers}). Start layer $N_L$ with $\sigma^{N_L}$ at the root. In
layer $k$, play $\sigma^k$ at the actual states; at the first date at which the realized row is wet in $G_0$, the
actual row is executed with its actual outcome; if play survives at the actual live successor $w$, start layer $k-1$
with $\sigma^{k-1}_w$, freshly initialized. Nothing is paid for the analytical value $V^{k-1}$. After the $N_L$-th
surviving wet row, play $\sigma^1$ again in any fixed way. The modes are (layer, mode of the layer controller)
together with the final phase. In $G_k$ a named cap is the stationary cap of Lemma~\ref{poly:lem-natives} in $G_k$;
in $G_0$ it is played until the first wet row, after which the next layer starts.

\emph{Regret.} Let $\mathrm{err}_k$ be the largest, over players, roots and unilateral deviations, of the deviator's
payoff from layer $k$ \emph{stopped} at the $k$-th surviving wet row (payoff $0$ after the stop) minus its coordinate
of $V^k$; $\mathrm{err}_0=0$. In layer $k$ the deviator's stopped payoff equals its payoff in $G_k$ in which the
continuation $V^{k-1}$ after a surviving wet row is replaced by the stopped continuation, which is at most
$V^{k-1}+\mathrm{err}_{k-1}$; the conditional probability of surviving a reached wet row is at most $1-\kappa$ under
every strategy, and the payoff of the deviation in $G_k$ is at most $V^k+\eta$. Hence
$\mathrm{err}_k\le\eta+(1-\kappa)\mathrm{err}_{k-1}$ and $\mathrm{err}_{N_L}\le\eta/\kappa$. Survival through $N_L$ wet
rows has probability at most $(1-\kappa)^{N_L}$ under every profile, and payoffs are at most $1$; the honest payoff is
at least the honest stopped payoff $V^{N_L}$.

\emph{Deficit.} Let $X$ be the honest terminal payoff, $X^{\rm st}$ the stopped one, and $\tau_j$ the number of dates
of the $j$-th layer spell ($j=1,\dots,N_L$), including the date of its wet row. Then $X\le X^{\rm st}+
\one\{\text{survive }N_L\text{ wet rows}\}$ and $\theta+1\le\sum_j\tau_j$ on absorption within the stopped part. Since
$\min\{1,\sum_ja_j\}\le\sum_j\min\{1,a_j\}$ for $a_j\ge0$,
\[
 \Defc_i(n)\le\sum_j\E\bigl[X^{\rm st}_i\min\{1,\tau_j/n\}\bigr]+(1-\kappa)^{N_L}.
\]
Condition on the history at the start of spell $j$ (probability at most $(1-\kappa)^{j-1}$). At the end of the spell
the conditional expectation of $X^{\rm st}_i$ given the spell is exactly the terminal payoff of the corresponding
outcome in $G_{N_L-j+1}$: the prize of a true absorption, or $g+P_{\rm live}V^{k-1}$ at a wet row (because the next
layer is started afresh and its honest stopped payoff is $V^{k-1}$), or $0$ if the spell never ends. Hence the $j$-th
term equals at most $(1-\kappa)^{j-1}$ times the honest deficit of $\sigma^{N_L-j+1}$ in $G_{N_L-j+1}$ at horizon $n$.
Summing the geometric series gives the bound. No horizon of one layer is multiplied by that of another.
\end{proof}

\subsection{The first-entry splice}

\begin{lemma}[first-entry splice, quantitative]\label{poly:lem-splice}
Let $G$ be normalized, of the class, with least positive kernel entry at least
$\kappa$. If an $(\varepsilon,N)$-controller $\sigma^u$ exists from the root $u$, then an
$(2\varepsilon,N+C_1(\varepsilon\kappa)^{-D_1}+1)$-controller exists from the other root $v$.
\end{lemma}
\begin{proof}
Let $\mathbf v^u\in[0,1]^3$ be the honest payoff of $\sigma^u$. Let $G_v$ be the one-live game at $v$ in which every
move to $u$ ends the game with payoff $\mathbf v^u$; true absorption and holds are as in $G$. It is in the class of
Theorem~\ref{poly:thm-onelive} with the same $\kappa$ (Lemma~\ref{poly:lem-class}). Let $\sigma^v$ be its $(\varepsilon,C_1(\varepsilon\kappa)^{-D_1})$-controller.
Play $\sigma^v$ until the first actual arrival at $u$, then $\sigma^u$ afresh. The ordinary regret is at most
$2\varepsilon$ (\vthree{}, Lemma \emph{first-entry splice}, \vlab{ax:splice}; its proof uses only the two ordinary
regret bounds and the fact that a deviator meets freshly started peers at the arrival). For the deficit, let
$\tau_1$ be the number of dates before the arrival (or until absorption, or all dates) and $\tau_2$ the number after.
By the subadditivity of $\min\{1,\cdot\}$, $\Defc_i(n)\le\E[X_i\min\{1,\tau_1/n\}]+\E[X_i\min\{1,\tau_2/n\}]$. Given the
first spell, the conditional expectation of $X_i$ is the payoff of the corresponding outcome of $G_v$ (an arrival
yields $\mathbf v^u_i$ in expectation), so the first term is the honest deficit of $\sigma^v$ in $G_v$; the second is
at most the honest deficit of $\sigma^u$. Both are at most $\varepsilon$ for $n\ge N+C_1(\varepsilon\kappa)^{-D_1}$. The modes
are those of $\sigma^v$, those of $\sigma^u$, and nothing else.
\end{proof}

\section{Polynomial horizon: the charged tree bound and the compiler}\label{poly:app-compiler}

In this appendix $G$ is normalized. Charts and chart trees are as in \vthree{}, Section~\vlab{sec:terms}: a chart
$(x,b,y)$ at $u$ has a product $x$, a parent $b\in\NB(u)$ and prices $y(a,w)\in\NB(w)$ for every row $a$ and live
$w$ with $P(w\mid u,a)>0$, and satisfies the guard $b_i\ge\E_{x_{-i}}[g_i(u,a)+P_{\rm live}(u,a)y_i]$ for every player
$i$ and every label $a_i$, supported or not; its debt is $d_*=\sum_id_i$, $d_i=b_i-\E_x[g_i+P_{\rm live}y_i]\ge0$.

\begin{definition}\label{poly:def-charged}
For $\lambda>0$ and a finite chart tree $\mathcal T$ rooted at $(u,b)$ put
\[
 C_\lambda(\mathcal T)=\E\sum_{\text{nodes}}d_*(\text{node})+\Pp(\text{live leaf})+\lambda\sum_{\text{nodes}}\Pp(\text{node}),
\]
the trivial tree (one live leaf, no node) having cost $1$. The middle term is the probability of an administrative
stop at a live leaf; the last term is $\lambda$ times the expected number of live dates of the tree. Let
$\Jl(u,b)\in[0,1]$ be the infimum over finite trees.
\end{definition}

\begin{lemma}[price grid and merge]\label{poly:lem-merge}
Let $\mathcal T$ be a finite chart tree rooted at $(u,b)$ with $C_\lambda(\mathcal T)\le c$, let $H\ge1$ be an
integer and $\Delta>0$. There is a finite public controller from $u$ whose modes are triples (state, depth
$\ell\le H$, grid quote), with at most $2(H+1)(M/\Delta+2)^3$ modes, that plays a chart at each healthy mode, stops at
depth $H$, and whose charted cost (debt, plus probability of a live leaf or of depth $H$, plus $\lambda$ times expected
live dates) is at most $c+3(2H+1)\Delta+c/(\lambda H)$.
\end{lemma}
\begin{proof}
\emph{Cutoff.} Make every node at depth $H$ a live leaf. The expected number of nodes is at most $c/\lambda$, so the
added leaf probability is at most $c/(\lambda H)$ (Markov's inequality).
\emph{Rounding.} At depth $\ell$ replace each quote coordinate $b_i$ by
$\tilde b_i=\min\{M,\lceil b_i\rceil_\Delta+2(H-\ell)\Delta\}$, where $\lceil\cdot\rceil_\Delta$ rounds up to the grid
$\Delta\mathbb Z$. Prices only rise, so they stay in the native boxes. At an unclipped parent the parent rises by at
least $2(H-\ell)\Delta$ and each child by at most $\Delta+2(H-\ell-1)\Delta$; the literal score rises by at most
$(2(H-\ell)-1)\Delta$, so the guard still holds. At a clipped parent every literal score is an average of terminal
payoffs ($\le1$) and child prices ($\le M$), hence at most $M$. Honest cash is unchanged, and the total debt
telescopes to the root quote minus honest cash minus the expected quotes at the leaves; the root quote rises by at
most $(2H+1)\Delta$ per coordinate and the leaf quotes do not fall. So the expected total debt rises by at most
$3(2H+1)\Delta$.
\emph{Merge.} Call (state, depth, rounded quote) the key of a node; by the guards, a node's chart is a valid chart with
parent equal to its key quote and children priced at their key quotes. Define, backward from depth $H$, the value of a
key as the least, over the nodes of the rounded tree carrying that key, of their debt, plus $\lambda$, plus the
expected value of their children's keys (a child at depth $H$ or a live leaf counts its probability). Let the
controller at each key play the chart of a minimizing node, stop if the actual child of that node is a live leaf or
lies at depth $H$, and otherwise move to the key of the actual child. By induction
over depth the value of a key is at most the remaining cost of every node carrying it, so the merged controller's cost
from the root is at most that of the rounded tree. Grid quotes take at most $M/\Delta+2$ values per coordinate. The
products at the modes may have arbitrary real probabilities.
\end{proof}

\begin{lemma}[bounded-memory naming]\label{poly:lem-naming}
Let $\sigma$ be a finite public controller and $E$ a set of healthy histories of length at most $L$, none a prefix of
another, of honest probability $f>0$; let $B\ge1$ with $f\le B^{-4}$. For each of the three players and Nature keep
a rounded factor: it starts at $1$; at each reveal of its owner (labels of players $1,2,3$ in this order, then
Nature's outcome, within each date) it is multiplied by the nominal ratio $\pi(xr)/\pi(x)$, where $\pi(x)$ is the
honest conditional probability of $E$ given the revealed prefix $x$, and then replaced by the least element of
$\{(1+1/L)^k:k\in\mathbb Z\}$ that is at least the maximum of the result and $1/L$. All factors are frozen at the first
time one of them is at least $B$, and its owner is named (Nature's hit names player $1$; ties by the fixed order); a
label of honest probability zero names its owner at once; once $\pi=0$ (then $E$ cannot occur) all factors are
frozen. Then (a) on every occurrence of $E$ along a path of
positive nominal probability some factor has reached $B$; (b) under any unilateral deviation of player $i$, the
probability that $E$ occurs and the named player is not $i$ is at most $6e/B$; (c) each factor takes at most
$1+2L\log(LB)$ values before it freezes, so the naming state has at most $4(1+2L\log(LB))^4$ values.
\end{lemma}
\begin{proof}
(a) By induction the rounded factor is at least the unrounded one, and the product of the four unrounded factors on
$E$ is $1/f\ge B^4$ (\vthree{}, Lemma \emph{naming rule on a finite tree}, \vlab{ax:naming-tree}).
(b) Under the deviation the draws of a player $j\ne i$ and of Nature keep their nominal conditional laws, so the
unrounded ratio $r$ at a reveal of $j$ has conditional mean $1$ (\vlab{ax:naming-tree}). The rounded factor satisfies
$\tilde W'\le(1+1/L)(\tilde Wr+1/L)$. With $a_k$ the expectation of the factor stopped at its hitting time of $B$
after $k$ reveals, $a_{k+1}\le(1+1/L)(a_k+1/L)$ and $a_0=1$; by induction $a_k\le(1+1/L)^k(1+k/L)$, so $a_L\le2e$. A
stream reveals at most $L$ times, so by Markov's inequality at the hitting time its probability of reaching $B$ is
at most $2e/B$. The union over the two other players and Nature gives $6e/B$.
(c) Before freezing a factor lies on the geometric grid in $[1/L,B)$, which has at most
$1+\log(LB)/\log(1+1/L)\le1+2L\log(LB)$ points.
\end{proof}

\begin{proposition}[the compiler]\label{poly:prop-compiler}
Let $0<\rho\le1/6$ and $0<\lambda\le1$, and suppose $\Jl(u,b)\le\rho$ for some $b\in\NB(u)$. Put $H=\lceil1/\lambda\rceil$,
$\Delta=\rho/(3(2H+1))$, $L=H+1$ and $B=(6\rho)^{-1/4}$. Then there is a $(41\rho^{1/4},N_c)$-controller from $u$, where
\[
 N_c=\max\bigl\{\lceil3/\lambda\rceil,\ 8(H+2)(M/\Delta+2)^3(1+2L\log(LB))^4+7\bigr\}.
\]
\end{proposition}
\begin{proof}
Take a tree of cost at most $2\rho$ and apply Lemma~\ref{poly:lem-merge}: the merged controller has charted cost at
most $2\rho+\rho+2\rho/(\lambda H)\le5\rho$. Its three parts are nonnegative: the expected debt $\bar d$, $\lambda$
times the expected number of live dates, and the stopping probability $f$, counting stops at a live leaf and at
depth $H$. Hence $\bar d+f\le5\rho$, the expected number of live dates is at most $5\rho/\lambda$, and $f\le5\rho\le6\rho$.
(The parts are bounded only through their sum: merging keeps at each key the node of least total cost.) At a stop the controller names a player by Lemma~\ref{poly:lem-naming} with $E$ the set of stopping histories
($L=H+1$) and holds it to its native at the actual state; after the first unsupported label it executes the row and
holds the owner to its native at the actual successor.

\emph{Deviations.} Apply \vthree{}, Lemma \emph{comparison with pending values} (\vlab{ax:device}), with the pending
value $P_i(h)$ equal to the current quote, approved labels equal to the supported ones, and the stops as cutoffs.
(a) Every label satisfies its guard, so every one-date excess is at most $0$. (b) After an unsupported label the
owner gets at most $\E[g_i+P_{\rm live}m_i]\le\E[g_i+P_{\rm live}y_i]\le P_i(h)$, since prices lie in the native boxes.
(c) At a stop at state $w$ the named player gets at most $m_i(w)$, at most its quote. Payoffs are at most $1$, so a
wrong name costs at most $1$ (the proof of \vlab{ax:device} charges the largest
terminal payoff, not $U$, at a wrongly named cutoff). Hence a deviator's payoff is at most $b_i+6e(6\rho)^{1/4}$.

\emph{Honest play.} Play is absorbed or stopped by depth $H$. Telescoping the honest debts gives honest cash before
the stop at least $b_i-\bar d-Mf=b_i-(\bar d+f)-(M-1)f\ge b_i-10\rho\ge b_i-15\rho$, and the payoff after a stop is
nonnegative. So the regret is at most $15\rho+6e\cdot6^{1/4}\rho^{1/4}\le41\rho^{1/4}$. If absorption occurs at the end
of date $\theta$ before the stop, then $\theta+1$ is at most the number $L_{\rm live}$ of live dates of the tree;
payoffs are at most $1$; so $\Defc_i(n)\le\E L_{\rm live}/n+f\le5\rho/(\lambda n)+5\rho\le7\rho$ for $n\ge3/\lambda$.

\emph{Size.} Modes of Lemma~\ref{poly:lem-merge}, times the naming states of Lemma~\ref{poly:lem-naming}, plus six
cap modes (a named player and a state) and a final mode. The nominal probabilities $\pi$ needed by the naming rule
are functions of the merged mode and of the revealed part of the current date, computed backward on the finite merged
graph.
\end{proof}

\section{Polynomial horizon: the charged barrier and the common quote}\label{poly:app-barrier}

In this appendix $G$ is normalized and the negation of Step~2 of Section~\ref{poly:sec-architecture} is in force,
with the parameters of Appendix~\ref{poly:app-order}; by Proposition~\ref{poly:prop-compiler} this implies
$\Jl(u,b)>\rho$ for both states $u$ and every $b\in\NB(u)$. Fix once and for all a smooth probability density $\varphi$
with compact support in $(0,1)^3$, and let $C_\varphi=\max_{|\alpha|\le2}\|\partial^\alpha\varphi\|_{L^1}\ge1$.

\begin{lemma}[charged barrier]\label{poly:lem-barrier}
Let $0<\rho\le1$ and suppose $\Jl(u,b)>\rho$ for both $u$ and every $b\in\NB(u)$. Put $\delta_0=\rho/12$,
$\hst=\rho/2$ and $K=9C_\varphi\delta_0^{-2}$. There are functions $H_s,H_t$, smooth on neighbourhoods of
$\NB(s),\NB(t)$, such that
\begin{enumerate}
\item $\hst\le H_u\le1$;
\item $\sum_i|\partial_iH_u|\le K$ and $\sum_{i,j}|\partial_{ij}H_u|\le K$; hence $|H_u(b)-H_u(b')|\le K\|b-b'\|_\infty$,
  $\sum_i|\partial_iH_u(b)-\partial_iH_u(b')|\le K\|b-b'\|_\infty$ and $|H_u(b+\Delta)-H_u(b)-\nabla H_u(b)\cdot\Delta|\le
  \tfrac K2\|\Delta\|_\infty^2$ on segments inside the domain; $K$ does not depend on $\lambda$;
\item for every chart $(x,b,y)$ at $u$ with $b\in\NB(u)$ and $y(a,w)\in\NB(w)$,
  \[ H_u(b)\le d_*+\lambda+\E_{\rm live}H_w(y). \]
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Enlargement.} Let $\tilde J(u,b)$ be defined as $\Jl$ with quotes in the enlarged boxes
$\prod_i[m_i(w),M+\delta_0]$. Clipping every quote of such a tree at $M$ keeps the guards (an unclipped parent: child
scores only fall; a clipped parent: every literal score is at most $M$), leaves the stop probability and the live
dates unchanged, and raises the total debt by at most $3\delta_0$ (telescoping; the leaf quotes fall by at most
$3\delta_0$ in total). Hence $\tilde J(u,b)\ge\Jl(u,b\wedge M)-3\delta_0>\rho-3\delta_0$.
\emph{One step.} Attaching to each of the finitely many live children of a chart a tree of cost within $\eta$ of the
infimum gives $\tilde J(u,b)\le d_*+\lambda+\E_{\rm live}\tilde J(w,y)+\eta$ for every $\eta>0$.
\emph{Common shift.} For $z\in(0,\delta_0)^3$, $(x,b+z,y+z)$ is a chart with quotes in the enlarged boxes: the literal
score of $a_i$ rises by $(1-e(u,a_i,x_{-i}))z_i\le z_i$; its debt is $d_*+e(u,x)\sum_iz_i$. Since $\E_{\rm live}$ has
total mass $1-e(u,x)$,
\[
 \tilde J(u,b+z)-\textstyle\sum_iz_i\le d_*+\lambda+\E_{\rm live}\bigl[\tilde J(w,y+z)-\textstyle\sum_iz_i\bigr].
\]
\emph{Smoothing.} Put $\varphi_{\delta_0}(z)=\delta_0^{-3}\varphi(z/\delta_0)$ and
$H_u(b)=\int(\tilde J(u,b+z)-\sum_iz_i)\varphi_{\delta_0}(z)\,dz$; $\tilde J$ is Borel as a decreasing limit of
finite-depth minima (\vthree{}, proof of \vlab{lem:mass}). Integrating the display gives (3). Since
$0\le\tilde J\le1$ and $\sum_iz_i\le3\delta_0$, $H_u>\rho-6\delta_0=\hst$ and $H_u\le1$. After the change of variables
$c=b+z$, $H_u(b)=\int\tilde J(u,c)\varphi_{\delta_0}(c-b)\,dc-\mathrm{const}$, so
$|\partial^\alpha H_u|\le\|\partial^\alpha\varphi_{\delta_0}\|_{L^1}\le C_\varphi\delta_0^{-|\alpha|}$ for $|\alpha|\le2$,
which gives (2) since $\delta_0\le1$. The support of $\varphi$ has positive distance from the boundary of $(0,1)^3$, so
$H_u$ is defined and smooth on a neighbourhood of $\NB(u)$. None of these bounds involves $\lambda$.
\end{proof}

\noindent Write $\Hmin_u=\min_{\NB(u)}H_u$ and $\Hmin=\min(\Hmin_s,\Hmin_t)\ge\hst$.

\begin{lemma}[mass inequality over a finite prefix]\label{poly:lem-mass}
Let $G'$ be a comparison game of $G$ with one or two live states, whose marks lie in $[0,M]^3$ and in $\NB(w)$ for every
actual successor $w$ of the marked outcome, and whose bonuses lie in $[0,\tau]^3$, $\tau\le1/2$. Let $\sigma$ be a profile
of $G'$ from $w_0$ with envelope $B$, sum of regrets $r$, and let $n\ge1$. Let $p_{\rm T}$ be the honest probability of
true absorption before $n$. Then
\[
 H_{w_0}(B(h_0))\le\E\bigl[\one_{\{\text{marked before }n\}}H_{W'}(\bar y)\bigr]+3\tau p_{\rm T}
 +\Pp(\text{live at }n)+r+\lambda\,\E[\min(\theta,n)],
\]
where $\theta$ is the number of live dates before absorption, and on a marked absorption $\bar y$ is the mark and $W'$
the actual successor drawn from the kernel of $G$.
\end{lemma}
\begin{proof}
At a live history $h$ of $G'$ at $w$ with honest product $x$, the chart of $G$ with product $x$, parent $B(h)$, and
child price $B(haw')$ for an unmarked outcome and the mark for a marked one is valid: its prices lie in the native
boxes by \vthree{}, Lemma \emph{Comparison envelopes} (\vlab{lem:env}), and the envelope dominates every literal
score of $G'$, which is at least the literal score of $G$ because bonuses are nonnegative. Its debt is the sum of the
honest local Bellman slacks $D_i(h)$ of $G'$ plus $e(w,x)$ times the sum of the three bonus coordinates, at most
$\sum_iD_i(h)+3\tau e(w,x)$. By Lemma~\ref{poly:lem-barrier}(3) the process
\[
 L_k=\one_{\{\text{live at }k\}}H(B(h_k))+\sum_{j<k}\one_{\{\text{marked at }j\}}H_{W'_j}(\bar y)
 +\sum_{j<k}\one_{\{\text{live at }j\}}\bigl(d_*(h_j)+\lambda\bigr)
\]
is a submartingale under honest play of $G'$ (true absorption contributes $0$; a marked outcome contributes $H$ at the
mark, averaged over the actual successor). Hence $H_{w_0}(B(h_0))\le\E L_n$. The first term of $\E L_n$ is at most
$\Pp(\text{live at }n)$ because $H\le1$; by the regret identity of \vthree{} (\vlab{eq:regret}), whose terms are
nonnegative, $\E\sum_{j<n}\sum_iD_i(h_j)\le r$; $\E\sum_{j<n}\one_{\rm live}e(h_j)=p_{\rm T}$; and
$\E\sum_{j<n}\one_{\{\text{live at }j\}}=\E\min(\theta,n)$.
\end{proof}

\noindent This replaces \vthree{}, Lemma \emph{Mass inequality along a comparison profile} (\vlab{lem:compmass}),
which is an inequality over infinite play without the charge $\lambda$.

\begin{lemma}[Never extraction from one profile]\label{poly:lem-never}
Let $G'$ satisfy the hypotheses of Lemma~\ref{poly:lem-mass} and let $\sigma$ be a profile of $G'$ from $w_0$ with
sum of regrets $r$ and honest Never probability $p_\infty>\sqrt r$. Then there are a nonempty set $S$ of live states
and products $x_w$, $w\in S$, such that every row of $\supp x_w$ is dry and unmarked, its live successors lie in $S$,
and $\varsigma_i(a_i;x_{w,-i})\le\sqrt r$ for every player $i$ and label $a_i$, where
$\varsigma_i(a_i;x_{-i})=\sum_{a_{-i}}x_{-i}(a_{-i})[g_i(w,a)+\sum_{w'}P(w'\mid w,a)m_i(w')]$. The guarded zero profile of
these products in $G$, with exact caps, is an $(\sqrt r,4)$-controller from each root in $S$. In a one-live comparison
at host $u$, $S=\{u\}$ and the rows of $\supp x_u$ hold surely.
\end{lemma}
\begin{proof}
By the regret identity, $\E[\one_{\rm Never}\sum_iB_i(\infty)]\le r$, so
$\Pp(\text{Never},\ \sum_iB_i(\infty)>\sqrt r)\le\sqrt r<p_\infty$. Steps 1 to 3 of the proof of \vthree{}, Lemma
\emph{Never exclusion} (\vlab{lem:never}), apply to one play $\omega$ of the positive-probability event
$\{\text{Never},\ \sum_iB_i(\infty)\le\sqrt r\}$ outside a null set: along $\omega$ the absorption hazards and the hazards
of entering states visited finitely often are summable (L\'evy's conditional Borel--Cantelli lemma),
$B_i(h_n)\to B_i(\infty)$, and $\varsigma_i(a_i;x^n_{-i})\le B_i(h_n)$ by \vlab{lem:env}, where $x^n$ is the honest
product at date $n$. A limit point of the late products along $\omega$ at each state visited infinitely often gives
$x_w$ with the stated support properties and $\varsigma_i\le\sum_jB_j(\infty)\le\sqrt r$. No sequence of profiles and no
positivity of prizes is used. In the guarded zero profile honest play is never absorbed and pays $0$, so its deficit is
$0$. A deviator receives nothing before its first unsupported label; at that date the row is executed and, if play
is live, the exact cap is installed at the actual successor, so its conditional expected payoff is at most
$\varsigma_i\le\sqrt r$. The modes are the healthy mode and three cap modes.
\end{proof}

\begin{lemma}[one-live comparison profiles]\label{poly:lem-oneprofile}
Let $\Gamma'$ be a one-live comparison game of $G$ at host $u$ satisfying the
hypotheses of Lemma~\ref{poly:lem-mass}, let $0<\varepsilon_S<1$, $0<\zeta_f\le1$ and $n_S=C_1(\varepsilon_S\kappa)^{-D_1}$.
There is a profile of $\Gamma'$ from $u$ with sum of regrets $r\le9\varepsilon_S+3\zeta_f$ whose honest probability of
being live at $n_S$ is at most $6\varepsilon_S/\zeta_f+p_\infty$, where $p_\infty$ is its honest Never probability.
\end{lemma}
\begin{proof}
Raise every terminal payoff of $\Gamma'$ (prizes with bonus, and marks) by $\zeta_f$ and divide all payoffs by $3$. The
result is a one-live game of the class of Theorem~\ref{poly:thm-onelive} (Lemma~\ref{poly:lem-class}): payoffs lie in $[0,1]$, the kernel is unchanged,
and its least positive collapsed entry (hold, or absorption, true or marked) is at least $\kappa$. The floor is used
only to select the profile. Let $\sigma$ be the controller of Theorem~\ref{poly:thm-onelive} at tolerance $\varepsilon_S$; in the
unscaled floored game it has ordinary regret at most $3\varepsilon_S$ per player and deficit at most $3\varepsilon_S$ at every
$n\ge n_S$. At $n=2n_S$ the deficit is at least $\tfrac12\zeta_f\Pp(\text{absorbed at a date}\ge n_S)$, because every
absorbed payoff is at least $\zeta_f$; so that probability is at most $6\varepsilon_S/\zeta_f$. Removing the floor
changes every strategy's payoff by an amount in $[0,\zeta_f]$, so each regret in $\Gamma'$ is at most
$3\varepsilon_S+\zeta_f$.
\end{proof}

\begin{lemma}[the one-live games used are in the class]\label{poly:lem-class}
Let $G$ be normalized, of the class, with least positive collapsed-kernel entry at least $\kappa$. Each of the following
one-live games, with every absorbing outcome of a row replaced by one absorbing event paying the conditional mean, has
three players, one live state, two labels per player, zero live payoff, terminal payoffs in $[0,3]^3$ and least positive
collapsed entry at least $\kappa$; after division of all payoffs by $3$ it is in the class of
Theorem~\ref{poly:thm-onelive}: (a) the splice game $G_v$ of Lemma~\ref{poly:lem-splice}; (b) a local first-cross game,
with mark $b_v$ or $b$ in $[0,M]^3$ and bonus $\xi\le\tfrac12$; (c) the comparison of Lemma~\ref{poly:lem-crosses};
(d) the folded game of Proposition~\ref{poly:prop-square}; (e) any of these with all terminal payoffs raised by
$\zeta_f\le1$.
\end{lemma}
\begin{proof}
In each game play at the host either stays (a hold of $G$) or ends: a cross of $G$ ends the game with a mark or with the
value $\mathbf v^u$ in (a) and (b), true absorption ends it with the prize plus a bonus. A row of the one-live game holds
with the hold probability of $G$ and ends with the complementary probability, which is a sum of entries of the collapsed
kernel of $G$; each positive one is at least $\kappa$. In (c) the kept rows hold surely and every other row ends surely,
because $G$ is normalized and a marked row is marked on every live outcome. In (d) the folded hold is the sum of the hold
and cross entries of $G$ at $t$. Prizes plus bonus are at most $3/2$, marks at most $M=2$, values $\mathbf v^u\le1$, and the
floor adds at most $1$. All terminal payoffs are nonnegative: prizes and bonuses are nonnegative, a mark lies in a
native box or in a shifted sector $\Sigma_s\subset\NB(s)\cap\NB(t)$ and so is at least the natives, which are
nonnegative, and $\mathbf v^u\ge0$. The bound $\kappa$ on the least positive collapsed entry depends neither on the
tolerance nor on the marks. Replacing several absorbing outcomes of a row by their conditional mean changes no expected
payoff of any profile, and play ends at absorption, so the public information before absorption is the same.
\emph{Scaling.} Dividing all payoffs of a game $\Gamma$ of the list by $3$ divides every expected payoff, every
$n$-round average, every ordinary regret and every deficit by $3$ and changes neither the kernel nor the public
information. So the controller that Theorem~\ref{poly:thm-onelive} gives for $\Gamma/3$ at tolerance $\varepsilon'$ has
in $\Gamma$ ordinary regret and deficit at most $3\varepsilon'$ at every horizon $n\ge C_1(\varepsilon'\kappa)^{-D_1}$,
with the same number of modes; the games (a) and (d) have payoffs in $[0,1]$ and need no division.
\end{proof}

\begin{lemma}[actual first-cross comparisons and the common quote]\label{poly:lem-quote}
Let $b_s,b_t$ be minimizers of $H_s$ on $\NB(s)$ and of $H_t$ on $\NB(t)$. At each host $u$ consider the one-live
comparison (the \emph{local first-cross game}) in which every move to $v$ is marked $b_v$ and every true absorption
receives the bonus $\xi=\hst/12$, and let $\sigma_u$ be a profile of it from $u$ with sum of regrets at most $r$,
honest probability of being live at $n$ at most $\pi$, and envelope $B$. Put $E_1=r+\pi+\lambda n$. Then
\begin{itemize}
\item[(i)] $|\Hmin_s-\Hmin_t|\le E_1$;
\item[(ii)] the honest probability $p_{\rm T}$ of true absorption before $n$ under $\sigma_u$ is at most $8E_1/(3\hst)$;
\item[(iii)] $b:=b_v\vee B(h_0)$ (coordinatewise maximum, $h_0$ the root of $\sigma_u$) lies in $\NB(s)\cap\NB(t)$ and
  satisfies $H_w(b)\le\Hmin+\delta_H$ for both $w$, where $\delta_H=3E_1+K\bigl((p_{\rm T}+\pi)M+r\bigr)$.
\end{itemize}
\end{lemma}
\begin{proof}
Lemma~\ref{poly:lem-mass} with the only mark $b_v$, $H_v(b_v)=\Hmin_v$ and $H_u(B(h_0))\ge\Hmin_u$ (\vlab{lem:env})
gives $\Hmin_u\le p_{\rm C}\Hmin_v+3\xi p_{\rm T}+E_1$, where $p_{\rm C}$ is the probability of a cross before $n$ and
$p_{\rm C}+p_{\rm T}\le1$. As $3\xi=\hst/4\le\Hmin_v/4$, $\Hmin_u\le\Hmin_v+E_1-\tfrac34\hst p_{\rm T}$. The same at the
other host gives (i), and then (ii). For (iii): the honest payoff $F(h_0)$ satisfies
$b_v-(p_{\rm T}+\pi)M\le F(h_0)\le b_v+(p_{\rm T}+\pi)M$ coordinatewise (a cross pays $b_v$, a true absorption at most
$1+\xi\le M$, and $1-p_{\rm C}\le p_{\rm T}+\pi$), and $F(h_0)\le B(h_0)\le F(h_0)+r$. So $\|b-b_v\|_\infty\le
(p_{\rm T}+\pi)M+r$ and $\|b-B(h_0)\|_\infty\le(p_{\rm T}+\pi)M$. Moreover $b\ge b_v\ge m(v)$, $b\ge B(h_0)\ge m(u)$ and $b\le M$,
and the boxes are convex. By Lemma~\ref{poly:lem-barrier}(2), $H_v(b)\le\Hmin_v+K((p_{\rm T}+\pi)M+r)\le\Hmin+E_1+
K((p_{\rm T}+\pi)M+r)$ and $H_u(b)\le H_u(B(h_0))+K(p_{\rm T}+\pi)M\le\Hmin_v+E_1+K(p_{\rm T}+\pi)M\le\Hmin+3E_1+K(p_{\rm T}+\pi)M$.
\end{proof}

\noindent The profiles $\sigma_u$ are provided by Lemma~\ref{poly:lem-oneprofile} with $n=n_S$ and
$\pi=6\varepsilon_S/\zeta_f+p_\infty$; if $p_\infty>\sqrt r$, Lemma~\ref{poly:lem-never} gives an $(\sqrt r,4)$-controller at
the host, contrary to the negation (Appendix~\ref{poly:app-order} ensures $\sqrt r\le\varepsilon_1$). So $p_\infty\le\sqrt r$.

\section{Polynomial horizon: the dry components at the common quote}\label{poly:app-components}

\paragraph{Standing assumptions.}
In this appendix $G$ is normalized, $M=2$, the barrier $H_s,H_t$ of Lemma~\ref{poly:lem-barrier} is fixed with
floor $\hst$ and constant $K$, $\tau=\xi=\hst/12$, and $b\in\NB(s)\cap\NB(t)$ is a common quote with
$H_w(b)\le\Hmin+\delta_H$ for both $w$. The \emph{frozen game} at host $u$ with bonus $\tau'\ge0$ and own-label offsets
$o_i(a_i)\ge0$ is the normal-form game on the labels at $u$ with payoffs
\[
 \varphi^{\tau',o}_i(a)=g_i(u,a)+\tau'e(u,a)+(1-e(u,a))b_i+o_i(a_i);
\]
we write $\varphi^{\tau'}$ when $o=0$ and $\varphi^0$ for the plain frozen game. Since $G$ is normalized, $e(u,a)\in\{0,1\}$
for every row. For $0<s\le1/4$ the \emph{shifted point} $b^s$ has $b^s_i=b_i+s$ if $b_i\le M-\tfrac12$ and $b^s_i=b_i-s$
otherwise, and the \emph{shifted sector} is $\Sigma_s=\{b'':|b''_i-b^s_i|\le s/2\ \forall i\}$. Every native is at most
$1$, so $\Sigma_s\subset\NB(s)\cap\NB(t)$ (a lower coordinate lies in $[b_i+s/2,b_i+3s/2]\subset[m_i,M]$, an upper one is at
least $3/2-3s/2>1$).

A product $z$ at $u$ is \emph{dry} if every row of its support rectangle is dry, and \emph{$\gamma$-loose} if
$\varphi^0_i(a_i,z_{-i})\le b_i+\gamma$ for every player $i$ and label $a_i$. For a label $\alpha$ of $i$ against
$z_{-i}$ write $e_\alpha=e(u,\alpha,z_{-i})$ and, if $e_\alpha>0$, $R_{\alpha,i}=g_i(u,\alpha,z_{-i})/e_\alpha$ (the
conditional receipt); then $\varphi^0_i(\alpha,z_{-i})=b_i-e_\alpha(b_i-R_{\alpha,i})$. The \emph{ladder} is
$\nu_1=\tfrac12$, $\nu_{j+1}=s\nu_j^2/(16M)$ for $j\le4$, and $\nst=\nu_5$. A \emph{wide trim} of a product $x$ at level
$j\le4$ is defined when no label of any player has $x$-probability in $[\nu_{j+1},\nu_j)$: it deletes every label of
probability below $\nu_{j+1}$, making that player pure on its other label. Each player has at most one label of
probability below $\tfrac12$, so three numbers meet at most three of the four intervals $[\nu_{j+1},\nu_j)$, $j=1,\dots,4$,
and a wide trim exists at some level. It moves each player by total variation at most $\nu_{j+1}$, and every retained
label has probability at least $\nu_j$. A product all of whose support labels have probability at least $\nu_j$ is its
own wide trim at level $j$.

\begin{lemma}[dry crossing stock and value alignment]\label{poly:lem-align}
At each host $u$ let $\sigma_u$ be a profile of the one-live comparison in which every move to the other state $v$ is
marked $b$ and every true absorption receives the bonus $\xi$, with sum of regrets $r$, honest probability of being live
at $n$ at most $\pi$, and put $E=r+\pi+\lambda n+\delta_H$ and $p_E=4E/(3\hst)$. Let $\beta_1,\beta_2,\nu_c\in(0,1)$,
$\gamma_0=\beta_1M+\beta_2$, and assume $\eta_h:=p_E+\pi+(p_E+\pi)/\beta_1+r/\beta_2\le\tfrac12$, $2p_E<\nu_c^3/8$ and
$s>2(\gamma_0+3M\nu_c)$. Then $|H_s(b'')-H_t(b'')|\le\lambda/\qdry$ for every $b''\in\Sigma_s$, where
$\qdry=\kappa(\nu_c/2)^3$.
\end{lemma}
\begin{proof}
\emph{Mass.} Lemma~\ref{poly:lem-mass} at host $u$, with $H_u(B(h_0))\ge\Hmin$ (\vlab{lem:env}), the only mark $b$ and
$H_v(b)\le\Hmin+\delta_H$, gives $\Hmin\le p_{\rm C}(\Hmin+\delta_H)+3\xi p_{\rm T}+\pi+r+\lambda n$, where $p_{\rm C}$ and
$p_{\rm T}$ are the probabilities of a cross and of a true absorption before $n$. Since $p_{\rm C}\le1-p_{\rm T}$ and
$3\xi=\hst/4\le\Hmin/4$, $p_{\rm T}\le p_E$; also $1-p_{\rm C}\le p_{\rm T}+\pi$.
\emph{Selection.} Let $Y_k$ be the honest conditional probability of no cross before $n$ given the history at date $k$,
and $\Gamma_k=\sum_i(B_i(h_k)-F_i(h_k))$, where $F$ is the honest conditional payoff. $Y$ is a nonnegative martingale
with $Y_0\le p_{\rm T}+\pi$, and $\Gamma$ is a nonnegative supermartingale with $\Gamma_0\le r$ (the envelope dominates the
expected next envelope under honest play). Call a live date $k<n$ \emph{retained} if $Y_m\le\beta_1$ and
$\Gamma_m\le\beta_2$ for all $m\le k$. By Doob's maximal inequality the probability that some date is not retained is at
most $(p_{\rm T}+\pi)/\beta_1+r/\beta_2$. Hence, with $e(x)$ and $c(x)$ the true and cross hazards of the honest product
$x$, $\E\sum_{\rm retained}e(x_k)\le p_{\rm T}\le p_E$ and $\E\sum_{\rm retained}c(x_k)\ge1-\eta_h\ge\tfrac12$. So some
retained history $h$ has $c(x_h)>0$ and $e(x_h)\le2p_Ec(x_h)$.
\emph{Scores at $h$.} Every outcome pays at most $M$ and a cross pays $b$, so $F_i(h)\le b_i+\beta_1M$ and
$B_i(h)\le b_i+\gamma_0$. The envelope dominates every literal score of the comparison, which is at least the score at
natives $\varsigma_i(a_i;x_{h,-i})$ of Lemma~\ref{poly:lem-never} (bonuses are nonnegative, envelopes dominate natives
by \vlab{lem:env}, and $b\ge m(v)$). So $\varsigma_i(a_i;x_{h,-i})\le b_i+\gamma_0$ for all $i,a_i$.
\emph{A dry crossing product.} Let $a^*$ maximize $x_h(a)P(v\mid u,a)$ over the eight rows; then $x_h(a^*)\ge c(x_h)/8$
and $P(v\mid u,a^*)\ge\kappa$. Retain for each player the label $a^*_i$ and any label of probability at least $\nu_c$.
Each retained row $a$ has $x_h(a)\ge\nu_c^3x_h(a^*)\ge\nu_c^3c(x_h)/8>e(x_h)$; a wet row absorbs surely, so no
retained row is wet. Let $y$ be the product on the retained rectangle that equals $x_{h,i}$ when both labels of $i$ are
retained, except that the probability of $a^*_i$ is raised to $\nu_c/2$ if it is smaller, and is pure on $a^*_i$
otherwise. Then $y$ is dry, within total variation $\nu_c$ of $x_h$ for each player, $y(a^*)\ge(\nu_c/2)^3$, its cross
probability is at least $\qdry$, and, since the integrand of $\varsigma$ lies in $[0,1]$,
$\varsigma_i(a_i;y_{-i})\le b_i+\gamma_0+2\nu_c<b_i+s/2$.
\emph{The chart.} For $b''\in\Sigma_s$ take at $u$ the product $y$, parent $b''$, price $b''$ at every live successor of a
supported row, and, after an unsupported label $\alpha$ of $i$, price $m_i(w')$ in coordinate $i$ and $b''_j$ in the other
coordinates at the actual successor $w'$. Prices lie in the native boxes. A supported label scores $b''_i$ (its rows are
dry). An unsupported label scores $\varsigma_i(\alpha;y_{-i})<b_i+s/2\le b''_i$ in a lower coordinate, and at most
$1<b''_i$ in an upper one. The debt is zero. Lemma~\ref{poly:lem-barrier}(3) gives
$H_u(b'')\le\lambda+(1-c)H_u(b'')+cH_v(b'')$ with $c\ge\qdry$, that is $H_u(b'')-H_v(b'')\le\lambda/\qdry$. Exchanging
the hosts gives the other inequality.
\end{proof}

\begin{lemma}[stage hazard, trim, receipts and natives]\label{poly:lem-stage}
Let $x$ be a Nash equilibrium at host $u$ of the frozen game with bonus $\tau'\in[0,\tau]$ and offsets
$o_i(a_i)\in[0,\delta_{\rm off}]$, $\delta_{\rm off}\le\tfrac14$. Then
\begin{itemize}
\item[(a)] $e(u,x)\le e_{\rm st}:=(\delta_H+\lambda+3\delta_{\rm off})/(\hst-3\tau)$.
\end{itemize}
Let $\tilde x$ be a wide trim of $x$ at level $j$, and assume $e_{\rm st}\le\tau\nst^3/12$ and
$\delta_{\rm off}\le\tau\nst^2/6$, and $s\le\tau$. Then
\begin{itemize}
\item[(b)] $\tilde x$ is dry;
\item[(c)] every label $\alpha$ of $i$ has $e(u,\alpha,\tilde x_{-i})=0$ or $e(u,\alpha,\tilde x_{-i})\ge\nu_j^2$;
\item[(d)] if $\tau'=\tau$, every $\alpha$ with $e(u,\alpha,\tilde x_{-i})>0$ has conditional receipt
  $R_{\alpha,i}\le b_i-\tau/2$ against $\tilde x_{-i}$;
\item[(e)] if $\tau'=\tau$ and such equilibria are taken at both hosts, then $m_i(w)\le\max(0,b_i-\tau/2)$ for both
  states $w$ and every $i$;
\item[(f)] $\tilde x$ is $\gamma_{\rm st}$-loose with $\gamma_{\rm st}=2e_{\rm st}/\nu_j+\delta_{\rm off}+2M\nu_{j+1}$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $\hat b_i=\max_{a_i}\varphi^{\tau',o}_i(a_i,x_{-i})$ and $\check b=\hat b\wedge M$ (coordinatewise minimum);
$\hat b_i$ may exceed $M$, by at most $\delta_{\rm off}$, when $b_i$ is close to $M$. Take the chart at $u$ with product
$x$, parent $\check b$ and price $b$ at every live outcome. Its guards hold, since the literal score $g_i+(1-e)b_i$ of
every label is at most $\varphi^{\tau',o}_i\le\hat b_i$, and at most $M$ because a row of the normalized game either
absorbs surely (score at most $1$) or is dry (score $b_i\le M$). The vector $\hat b$ is native-valid
($\hat b_i\ge m_i(u)$), hence so is $\check b$ because $m_i(u)\le1\le M$, and $\check b\in\NB(u)$. Native validity of
$\hat b$: if some label has
$\varphi^{\tau',o}_i(a_i,x_{-i})\ge b_i$ then $\hat b_i\ge b_i\ge m_i(u)$; otherwise every label has $e_i>0$ and
$\rho_i:=g_i/e_i<b_i$ (evaluated at $(a_i,x_{-i})$), and against peers who play $x_{-i}$ at $u$ until the first move to
$v$ and then hold $i$ to $m_i(v)\le b_i$ (Lemma~\ref{poly:lem-natives}), the value $\bar W$ of $i$'s one-state problem
satisfies, at a maximizing label, $(e_i+c_i)\bar W\le e_i\rho_i+c_ib_i$, so
$\bar W\le e_i\rho_i+(1-e_i)b_i\le\hat b_i$ (because $w\mapsto w\rho_i+(1-w)b_i$ is decreasing and $e_i/(e_i+c_i)\ge e_i$),
and $m_i(u)\le\bar W$; this is the argument of \vthree{}, Section~\vlab{sec:components}, frozen-game paragraph. Supported
labels attain $\hat b_i\ge\check b_i$, so the debt is at most $\sum_i\E_x[\tau'e+o_i]\le3\tau e(u,x)+3\delta_{\rm off}$.
Lemma~\ref{poly:lem-barrier}(3) with $H_u(\check b)\ge\Hmin$ and $H_w(b)\le\Hmin+\delta_H$ gives
$\Hmin\le3\tau e+3\delta_{\rm off}+\lambda+(1-e)(\Hmin+\delta_H)$,
and $\Hmin\ge\hst$.
(b) A retained row has $x$-probability at least $\nu_j^3\ge\nst^3>e(u,x)$, and wet rows absorb surely.
(c) Every supported peer tuple of $\tilde x_{-i}$ has probability at least $\nu_j^2$, and $e(u,a)\in\{0,1\}$.
(d) The label of $i$ of probability at least $\tfrac12$ is retained and supported; its conditional hazard is at most
$e_{\rm st}/\nu_j$ and it attains $\hat b_i$, so $\hat b_i\le b_i+2e_{\rm st}/\nu_j+\delta_{\rm off}$. For $\alpha$ with
$e_\alpha=e(u,\alpha,\tilde x_{-i})\ge\nu_j^2$, since $\varphi^\tau\in[0,M]$ and the two peers move by total variation at
most $2\nu_{j+1}$,
$e_\alpha(R_{\alpha,i}+\tau-b_i)=\varphi^\tau_i(\alpha,\tilde x_{-i})-b_i\le\hat b_i-b_i+2M\nu_{j+1}$. Dividing by
$\nu_j^2$ and using $2e_{\rm st}/\nu_j^3\le\tau/6$, $\delta_{\rm off}/\nu_j^2\le\tau/6$ and
$2M\nu_{j+1}/\nu_j^2=s/8\le\tau/6$ gives $R_{\alpha,i}\le b_i-\tau/2$.
(e) Let the peers of $i$ repeat $\tilde x^w_{-i}$ at each state $w$ at every date. At each date the conditional expected
payoff of $i$ from absorption is $e_\alpha R_{\alpha,i}\le e_\alpha\max(0,b_i-\tau/2)$ by (d); nothing else pays. Summing over
dates, $i$ obtains at most $\max(0,b_i-\tau/2)$.
(f) $\varphi^0\le\varphi^{\tau',o}$, the bound on $\hat b_i$ from (d), and the total variation $2\nu_{j+1}$ of the peers.
\end{proof}

\begin{lemma}[derivative room]\label{poly:lem-room}
Let $\Pi=\prod_i[\ell_i,M]$ and let $H$ be $C^2$ on a neighbourhood of $\Pi$ with the bounds of
Lemma~\ref{poly:lem-barrier}(2). Let $b\in\Pi$ with $H(b)\le\min_\Pi H+\delta_H$ and $\ell_i\le\max(0,b_i-\tau/2)$ for every
$i$, and let $0<\delta_H\le K\min(\tau/2,1/2)^2$. Then for every $R'\in[0,1]^3$ and every set $I$ of players,
\[
 \sum_{i\in I}\partial_iH(b)(b_i-R'_i)\le6(M+1)\sqrt{K\delta_H}.
\]
\end{lemma}
\begin{proof}
Put $\sigma=\sqrt{\delta_H/K}\le\min(\tau/2,1/2)$ and $\omega=\delta_H/\sigma+K\sigma/2=\tfrac32\sqrt{K\delta_H}$. If
$b\pm\sigma e_i\in\Pi$, Taylor's bound and $H(b\pm\sigma e_i)\ge H(b)-\delta_H$ give $\pm\partial_iH(b)\ge-\omega$. An upward
move is feasible unless $b_i>M-\sigma$; a downward move is feasible when $b_i\ge\sigma$, because then
$b_i-\sigma\ge\max(0,b_i-\tau/2)\ge\ell_i$. If $\sigma\le b_i\le M-\sigma$, $|\partial_iH(b)|\le\omega$ and the term is at most
$M\omega$. If $b_i<\sigma$, $\partial_iH(b)\ge-\omega$; the term is at most $|\partial_iH|b_i\le K\sigma$ if $b_i\ge R'_i$, and at
most $\omega$ otherwise. If $b_i>M-\sigma$, $\partial_iH(b)\le\omega$ and $b_i-R'_i\ge M-\sigma-1>0$, so the term is at most
$M\omega$. Each term is at most $M\omega+K\sigma=(\tfrac32M+1)\sqrt{K\delta_H}$, and there are at most three.
\end{proof}

\noindent In the rest of this appendix we assume, besides the standing assumptions, that the native bound of
Lemma~\ref{poly:lem-stage}(e) holds; then Lemma~\ref{poly:lem-room} applies to $H=H_u$ on $\Pi=\NB(u)$ at $b$, since
$H_u(b)\le\Hmin+\delta_H\le\min_{\NB(u)}H_u+\delta_H$. We also assume the conclusion of Lemma~\ref{poly:lem-align}. Put
\[
 A_H:=6(M+1)\sqrt{K\delta_H}+K(M+1)s .
\]

\begin{lemma}[quantitative exposure test]\label{poly:lem-exposure}
Let $\nu\in(0,\tfrac12]$ and let $z$ be a dry, $\gamma$-loose product at host $u$ all of whose support labels have
probability at least $\nu$. Let $0<p\le s/(4M)$, $\gamma+3p\le s$, $\gamma\le s\nu^2/4$, $s\le1/4$, and
\[
 A_H+s+\frac{6KM^2p}{\nu^3}+\frac{2\lambda}{\qdry\nu^3p^3}\le\frac{\hst}2 .
\]
(i) No minimal wet pattern of size $k\ge2$ exists at $z$. (ii) If $\alpha\notin\supp z_i$ and $e_\alpha>0$, then
$e_\alpha\ge\nu^2$ and $R_{\alpha,i}\le b_i-\hst/2$, so $\varphi^0_i(\alpha,z_{-i})\le b_i-\nu^2\hst/2$.
\end{lemma}
\noindent Here a \emph{pattern} at $z$ is a set of labels $\alpha_j\notin\supp z_j$ of distinct players $j$; it is
\emph{wet} if some row whose coordinates are $\alpha_j$ for the pattern players and lie in $\supp z$ for the others is wet,
and \emph{minimal wet} if it is wet and no proper subpattern is wet. Since labels are binary, each pattern player is pure
under $z$.
\begin{proof}
Write $H=H_u$ and $b'=b^s$. We use two facts. First, by Lemma~\ref{poly:lem-align}, $H_v\le H+\lambda/\qdry$ on $\Sigma_s$.
Second, for $R'\in[0,1]^3$ and a set $I$ of players, by Lemma~\ref{poly:lem-barrier}(2) and Lemma~\ref{poly:lem-room},
\[
 \textstyle\sum_{i\in I}\partial_iH(b')(b'_i-R'_i)\le\sum_{i\in I}\partial_iH(b)(b_i-R'_i)+Ks+KMs\le A_H .\tag{$\ast$}
\]
(i) Let $J$ be a minimal wet pattern of size $k\in\{2,3\}$, and let $x^p$ be the product in which each $j\in J$ plays
$\alpha_j$ with probability $p$ and its old label otherwise, the others playing as in $z$. A row of $\supp x^p$ that uses
only some of the pattern labels is a row of a proper subpattern or of $\supp z$, hence dry; so wet rows use all $k$
pattern labels, and the true hazard $e$ of $x^p$ satisfies $\nu^3p^k\le e\le p^k$. For a label $a_i$ supported by $x^p$
write $e_i(a_i),g_i(a_i)$ for its hazard and expected prize against $x^p_{-i}$; then $e_i(a_i)\le p^{k-1}\le p$ for a
pattern label, $e_i=0$ for the old label of a pattern player, and $e_i\le p^k$ for the labels of the other players. Give the
chart at $u$ the product $x^p$, the parent $b'$, and at the live successor of a row $a$ the price vector with coordinate
$b'_i+\Delta_i(a_i)$, $\Delta_i(a_i)=(b'_ie_i(a_i)-g_i(a_i))/(1-e_i(a_i))$. Then every supported score equals $b'_i$, so
the debt is zero, and $|\Delta_i|\le2Me_i\le2Mp\le s/2$, so all supported children lie in $\Sigma_s$. An unsupported label
$\beta$ of a non-pattern player $j$ is priced at $m_j$ of the actual successor in coordinate $j$ and as above in the
others; its score is $\varsigma_j(\beta;x^p_{-j})\le\varsigma_j(\beta;z_{-j})+3p\le\varphi^0_j(\beta,z_{-j})+3p\le
b_j+\gamma+3p\le b'_j$ in a lower coordinate (natives are at most $b_j$ by Lemma~\ref{poly:lem-stage}(e)), and at most
$1<b'_j$ in an upper one. Lemma~\ref{poly:lem-barrier}(3), the first fact, and Taylor's bound give
\[
 eH(b')\le\lambda\Bigl(1+\frac1{\qdry}\Bigr)+\nabla H(b')\cdot\E_{\rm live}\Delta+\frac K2\E_{\rm live}\|\Delta\|_\infty^2,
\]
with $\E_{\rm live}\Delta_i=\sum_{a_i}x^p_i(a_i)(b'_ie_i(a_i)-g_i(a_i))=e(b'_i-R'_i)$, where $R'=g(x^p)/e\in[0,1]^3$, and
$\E_{\rm live}\|\Delta\|_\infty^2\le\sum_i\sum_{a_i}x^p_i(a_i)4M^2e_i(a_i)^2\le12M^2p^{2k-1}$. Divide by $e\ge\nu^3p^k$ and use
$(\ast)$ with $I$ all players: $\hst\le H(b')\le2\lambda/(\qdry\nu^3p^3)+A_H+6KM^2p/\nu^3<\hst$, a contradiction.
(ii) The peers' support tuples have probability at least $\nu^2$ and wet rows absorb surely, so $e_\alpha\ge\nu^2$; and
$i$ is pure under $z$. Let $x^p$ have $i$ play $\alpha$ with probability $p$ and its old label otherwise, the passive
players as in $z$. Only rows through $\alpha$ are wet, so $e=pe_\alpha$ and the passive hazards satisfy $e_j(a_j)\le p$
and $\sum_{a_j}z_j(a_j)e_j(a_j)=e$. Give the chart the parent $b'$, the price $b'_i$ in coordinate $i$ at every live
successor, the passive coordinates $b'_j+\Delta_j(a_j)$ as in (i), and natives for unsupported passive labels as in (i).
The old label of $i$ meets only rows of $\supp z$ and scores $b'_i$; $\alpha$ scores
$b'_i-e_\alpha(b'_i-R_{\alpha,i})\le b'_i$, because looseness gives $R_{\alpha,i}\le b_i+\gamma/e_\alpha\le b_i+s/4<b'_i$ in a
lower coordinate and $R_{\alpha,i}\le1<b'_i$ in an upper one. The debt is $e(b'_i-R_{\alpha,i})$. As in (i), with
$\E_{\rm live}\|\Delta\|^2_\infty\le\sum_{j\ne i}4M^2\sum_{a_j}z_j(a_j)e_j(a_j)^2\le8M^2pe$,
\[
 eH(b')\le e(b'_i-R_{\alpha,i})+\lambda\Bigl(1+\frac1{\qdry}\Bigr)+e\sum_{j\ne i}\partial_jH(b')(b'_j-R'_j)+4KM^2pe .
\]
Divide by $e\ge p\nu^2$ and use $(\ast)$ with $I=\{j\ne i\}$: $b'_i-R_{\alpha,i}\ge\hst-A_H-2\lambda/(\qdry p\nu^2)-4KM^2p\ge
\hst/2+s$. In a lower coordinate $b_i=b'_i-s$; in an upper one $b_i=b'_i+s$. So $b_i-R_{\alpha,i}\ge\hst/2$, and
$\varphi^0_i(\alpha,z_{-i})=b_i-e_\alpha(b_i-R_{\alpha,i})\le b_i-\nu^2\hst/2$.
\end{proof}

\noindent We now restate the structure of the equilibria of the frozen game proved in \vthree{},
Section~\vlab{sec:components}, items (a) to (f), in the form used here. A rectangle $S$ at $u$ is an \emph{equilibrium
rectangle} if it is dry and every product in $\Delta(S)$ is a Nash equilibrium of $\varphi^0$. For a dry equilibrium
$x^\circ$, a label $\alpha\notin\supp x^\circ_i$ is \emph{individually dry} at $x^\circ$ if every row $(\alpha,a_{-i})$ with
$a_{-i}\in\supp x^\circ_{-i}$ is dry, and $S^+(x^\circ)$ is the rectangle whose $i$th factor is $\supp x^\circ_i$ together
with the individually dry labels of $i$.

\begin{lemma}[equilibria of the frozen game]\label{poly:lem-unique}
Assume, at both hosts, the conclusions of Lemmas~\ref{poly:lem-stage} and~\ref{poly:lem-align}, and that the hypotheses
of Lemma~\ref{poly:lem-exposure} hold at every level $\nu=\nu_j$, $j\le5$, with every $\gamma\le s\nu_j^2/4$. Assume also
$e_{\rm st}\le s\nst^3/32$, $\delta_{\rm off}\le\min\{s\nst^2/16,\ \nst^2\hst/8\}$ and $s\le\hst/8$.
\begin{itemize}
\item[(A)] Let $z$ be a dry product at $u$ and $\tilde z$ a wide trim of $z$ at level $j$ that is $\gamma'$-loose with
  $\gamma'\le s\nu_j^2/4$. Then $z$ is a Nash equilibrium of $\varphi^0$, and every $\alpha\notin\supp z_i$ with
  $e(u,\alpha,z_{-i})>0$ has $\varphi^0_i(\alpha,z_{-i})<b_i$. In particular every dry $\gamma$-loose product with
  $\gamma\le s\nst^2/8$ is a Nash equilibrium of $\varphi^0$.
\item[(B)] At every dry Nash equilibrium $x^\circ$ of $\varphi^0$ there is no minimal wet pattern of size at least two,
  and every label that is not individually dry has a strict deficit. Consequently: $S^+(x^\circ)$ is dry and is an
  equilibrium rectangle; two equilibrium rectangles that meet in every factor lie in a common one; the maximal
  equilibrium rectangles are finitely many and pairwise have disjoint factors for some player; and if $S^*$ is maximal,
  $z\in\Delta(S^*)$ and $\alpha\notin S^*_i$, then $\alpha$ is not individually dry at $z$.
\item[(C)] Let the offsets be distinct for the two labels of each player, with values in $[0,\delta_{\rm off}]$. Every Nash
  equilibrium of $\varphi^{0,o}$ is the pure corner of a maximal equilibrium rectangle selected by the larger offsets,
  and each such corner is a strict equilibrium. Hence there is exactly one maximal equilibrium rectangle $\Comp_u$.
  Every Nash equilibrium of $\varphi^0$ is dry and lies in $\Delta(\Comp_u)$.
\item[(D)] $\Comp_u$ is a full dry component: a dry row that differs from a row of $\Comp_u$ in one player's label lies
  in $\Comp_u$.
\end{itemize}
\end{lemma}
\begin{proof}
(A) Supported labels of $z$ score $b_i$, since $z$ is dry. Let $\alpha\notin\supp z_i$. If $e(u,\alpha,\tilde z_{-i})>0$,
Lemma~\ref{poly:lem-exposure}(ii) at $\tilde z$ (level $\nu_j$) gives
$\varphi^0_i(\alpha,z_{-i})\le b_i-\nu_j^2\hst/2+2M\nu_{j+1}<b_i$, since $2M\nu_{j+1}=s\nu_j^2/8$. If
$e(u,\alpha,\tilde z_{-i})=0<e(u,\alpha,z_{-i})$, a wet row $(\alpha,a_{-i})$ with $a_{-i}\in\supp z_{-i}$ uses labels
deleted by the trim; the pattern formed by $\alpha$ and these labels is wet at $\tilde z$, its subpatterns without
$\alpha$ consist of labels of $\supp z$ and are dry, and $\{\alpha\}$ is dry; so a minimal wet subpattern has size at
least two, contrary to Lemma~\ref{poly:lem-exposure}(i) at $\tilde z$. If $e(u,\alpha,z_{-i})=0$, $\alpha$ scores $b_i$.
For the last sentence: a wide trim of a dry $\gamma$-loose product is $(\gamma+2M\nu_{j+1})$-loose and
$\gamma+2M\nu_{j+1}\le s\nst^2/8+s\nu_j^2/8\le s\nu_j^2/4$.
(B) Let $P$ be a minimal wet pattern at $x^\circ$ of size at least two and $\tilde x^\circ$ a wide trim of $x^\circ$
($2M\nu_{j+1}$-loose, so Lemma~\ref{poly:lem-exposure} applies at it). Let $D$ be the labels deleted by the trim that a
wet row of $P$ uses. Then $P\cup D$ is wet at $\tilde x^\circ$, and each of its subpatterns that does not contain $P$
yields only rows of a proper subpattern of $P$ at $x^\circ$ or of $\supp x^\circ$, which are dry; so a minimal wet
subpattern contains $P$, contrary to Lemma~\ref{poly:lem-exposure}(i). The strict deficit is (A) applied to $x^\circ$. With
these two facts in place of the minimal-pattern argument and the single-label deficit, the proofs of items (a), (b), (c)
and (d) of \vthree{}, Section~\vlab{sec:components}, give the four consequences; they use only these two facts at dry
equilibria, the continuity of $\varphi^0$, and set theory. We recall them. (a) A wet row of $S^+(x^\circ)$ would contain a
wet pattern of individually dry labels, whose minimal wet subpattern has size at least two. (b) The set of equilibria in
$\Delta(S^+(x^\circ))$ is closed and contains $x^\circ$; at an equilibrium $z$ in it, labels of $S^+(x^\circ)$ score
$b_i$, and a label $\alpha\notin S^+(x^\circ)_i$ is not individually dry at $z$ (otherwise a wet pattern at $z$ formed by
$\alpha$ and labels outside $\supp z$ would have a minimal wet subpattern of size at least two), so it has a strict
deficit at $z$, which persists near $z$; the set is open in the connected set $\Delta(S^+(x^\circ))$. (c) If $S,S'$ meet
in every factor, take $z$ with support $\prod_i(S_i\cap S'_i)$; then $S\cup S'\subseteq S^+(z)$. (d) If $\alpha\notin S^*_i$
were individually dry at $z\in\Delta(S^*)$, $S^+(z)$ would meet $S^*$ in every factor and contain $\alpha$, contrary to
maximality.
(C) Let $y$ be a Nash equilibrium of $\varphi^{0,o}$. Lemma~\ref{poly:lem-stage}(a) with $\tau'=0$ gives
$e(u,y)\le e_{\rm st}$. Let $\tilde y$ be a wide trim at level $j$; it is dry and $\gamma_{\rm st}$-loose
(Lemma~\ref{poly:lem-stage}(b),(f)), with $\gamma_{\rm st}=2e_{\rm st}/\nu_j+\delta_{\rm off}+2M\nu_{j+1}\le
s\nu_j^2/16+s\nu_j^2/16+s\nu_j^2/8=s\nu_j^2/4$. By (A) applied to $z=\tilde z=\tilde y$, $\tilde y$ is a dry Nash
equilibrium of $\varphi^0$, so $\tilde y\in\Delta(S^*)$ for a maximal $S^*$ by (B). Suppose $y_i(\beta)>0$ for some
$\beta\notin S^*_i$. Then $\beta$ was deleted, $y_i(\beta)<\nu_{j+1}$, and by (B) it is not individually dry at $\tilde y$;
by Lemma~\ref{poly:lem-exposure}(ii) at $\tilde y$, $\varphi^{0,o}_i(\beta,y_{-i})\le b_i-\nu_j^2\hst/2+2M\nu_{j+1}+
\delta_{\rm off}$. The retained label $a_i$ of $i$ of probability at least $\tfrac12$ lies in $S^*_i$ and has
$\varphi^{0,o}_i(a_i,y_{-i})\ge b_i-2M\nu_{j+1}$. Since $4M\nu_{j+1}+\delta_{\rm off}=s\nu_j^2/4+\delta_{\rm off}<\nu_j^2\hst/2$,
$\beta$ is not a best reply, a contradiction. So $y\in\Delta(S^*)$, all its rows are dry, and $i$'s payoff from
$a_i\in S^*_i$ is $b_i+o_i(a_i)$; as the offsets are distinct, $y$ is the corner $c$ of $S^*$ selected by the larger
offsets. At $c$, a label $\alpha\in S^*_i$ other than $c_i$ scores $b_i+o_i(\alpha)<b_i+o_i(c_i)$; a label
$\alpha\notin S^*_i$ is not individually dry at $c$ by (B), so the row $(\alpha,c_{-i})$ is wet and absorbs surely, and
Lemma~\ref{poly:lem-exposure}(ii) at the $0$-loose dry product $c$ (support probabilities $1$) gives the score
$R_{\alpha,i}+o_i(\alpha)\le b_i-\hst/2+\delta_{\rm off}<b_i$. So $c$ is strict. Conversely the selected corner of each
maximal $S^*$ is a Nash equilibrium of $\varphi^{0,o}$ by the same computation. Thus the equilibria of $\varphi^{0,o}$ are
finitely many strict pure equilibria, each of index $+1$, and the indices of the equilibria of a finite normal-form game
all of whose equilibria are regular sum to $+1$ (\hyperlink{cite.gps1993}{Gul et~al.}, \hyperlink{cite.gps1993}{1993}; \hyperlink{cite.ritzberger1994}{Ritzberger}, \hyperlink{cite.ritzberger1994}{1994}; \hyperlink{cite.govindanwilson}{Govindan and Wilson}, \hyperlink{cite.govindanwilson}{1997}). So there is exactly one
maximal rectangle. The argument of the first part of (C) with $o=0$ shows that every Nash equilibrium of $\varphi^0$ lies
in $\Delta(\Comp_u)$.
(D) As in \vthree{}, item (f): a dry row $(\alpha,a^\circ_{-i})$ next to a corner $a^\circ$ of $\Comp_u$ with
$\alpha\notin(\Comp_u)_i$ would make $\alpha$ individually dry at the pure equilibrium $a^\circ$, which (B) excludes.
\end{proof}

\begin{lemma}[the retained component crosses]\label{poly:lem-crosses}
Assume the hypotheses of Lemma~\ref{poly:lem-unique}, and let $\ntr\in(0,1)$ with $\gamma_0+6M\ntr\le s\nst^2/8$. Suppose
that every row of $\Comp_u$ holds surely. Consider the one-live comparison at host $u$ in which the rows of $\Comp_u$ are
kept, every live outcome of every other dry row is marked $b$, and every true absorption receives the bonus $\tau$; let
$\sigma$ be a profile of it with sum of regrets $r$ and probability of being live at $n$ at most $\pi$. Put
$E=r+\pi+\lambda n+\delta_H$, $\rho_0=8E/(3\hst)$, and assume $\tfrac43E/\hst\,(1+1/\beta_1)+r/\beta_2\le\tfrac12$ and
$\rho_0<\ntr^3/8$. Then a contradiction follows.
\end{lemma}
\begin{proof}
\emph{Mass.} Lemma~\ref{poly:lem-mass} with $H_u(B(h_0))\ge\Hmin$ and marks $b$ gives
$\Hmin\le p_{\rm M}(\Hmin+\delta_H)+3\tau p_{\rm T}+\pi+r+\lambda n$, where $p_{\rm M}$ is the probability of a marked
absorption before $n$. Since $p_{\rm T}\le1-p_{\rm M}$ and $3\tau=\hst/4$, $(1-p_{\rm M})\tfrac34\Hmin\le E$, so
$p_{\rm T}\le1-p_{\rm M}\le4E/(3\hst)$.
\emph{Selection.} As in Lemma~\ref{poly:lem-align}, with $Y_k$ the conditional probability of no mark before $n$, there is a
retained history $h$ with marked hazard $f(x_h)>0$, true hazard $e(x_h)\le\rho_0f(x_h)$, and $B_i(h)\le b_i+\gamma_0$.
\emph{A product outside $\Comp_u$.} A marked row is a dry row outside $\Comp_u$ and is marked with probability one. Let
$a^*$ be a marked row with $x_h(a^*)\ge f(x_h)/8$. Keep the labels of $a^*$ and every label of probability at least
$\ntr$, and let $\tilde y$ equal $x_{h,i}$ for a player with both labels kept and be pure on $a^*_i$ otherwise. Every kept
row has probability at least $\ntr^3x_h(a^*)>e(x_h)$, so the kept rectangle is dry. It contains $a^*$, so by
Lemma~\ref{poly:lem-unique}(D) it is disjoint from $\Comp_u$ (a rectangle is connected under single-label changes); and
every unilateral row $(a_i,a_{-i})$ with $a_{-i}\in\supp\tilde y_{-i}$ lies outside $\Comp_u$, since it differs in one label
from a kept dry row. Such a row is either a true row (it absorbs surely and pays its prize plus $\tau$) or a marked dry row
(it pays $b$ on every live outcome), so its comparison payoff is exactly $\varphi^\tau_i(a_i,a_{-i})$. The literal score of
$a_i$ is a function of the peers' labels with values in $[0,M]$ and is at most $B_i(h)$ against $x_{h,-i}$; the two peers
move by total variation at most $2\ntr$. Hence $\varphi^0_i(a_i,\tilde y_{-i})\le\varphi^\tau_i(a_i,\tilde y_{-i})\le
b_i+\gamma_0+6M\ntr\le b_i+s\nst^2/8$. By Lemma~\ref{poly:lem-unique}(A) $\tilde y$ is a dry Nash equilibrium of
$\varphi^0$, so it lies in $\Delta(\Comp_u)$ by (C), contrary to its support being disjoint from $\Comp_u$.
\end{proof}

\section{Polynomial horizon: the square branch}\label{poly:app-square}

\begin{proposition}[square branch]\label{poly:prop-square}
Let $G$ be normalized, of the class, with least positive kernel entry at least
$\kappa$, and suppose that at some live state, say $s$, there are a player $C$ and a label $W$ of $C$ such that the four
rows $(W,a_{-C})$ are dry and at least one of them crosses with positive probability. Let $0<\varepsilon_q<1$, put
$n_q=C_1(\varepsilon_q\kappa)^{-D_1}$ and $N_{\rm sq}=\lceil(n_q+1)/(\kappa\varepsilon_q^3)\rceil+n_q$. Then an
$(4\varepsilon_q,\max\{N_{\rm sq},2n_q+8\})$-controller exists from both roots, or an $(\varepsilon_q,\lceil1/\varepsilon_q\rceil+4)$-controller
exists from $s$.
\end{proposition}
\begin{proof}
\emph{The folded game} at $t$ is the one-live game in which every move from $t$ to $s$ is replaced by a hold at $t$, all
other outcomes of $G$ at $t$ kept. Its positive collapsed entries are at least $\kappa$, its payoffs lie in $[0,1]$, so it
is in the class of Theorem~\ref{poly:thm-onelive}. Let $m^{\rm f}_C$ be the native of $C$ in it and $y^{\rm f}$ the stationary
minimizing peer product (Lemma~\ref{poly:lem-natives}); let $\sigma^{\rm f}$ be its controller at tolerance $\varepsilon_q$.
Write $W'$ for the other label of $C$ at $s$, and let a \emph{context} be a pair $\bar a_{-C}$ of labels of the other two
players at $s$.

\emph{Bounds on the natives of $C$} (\vthree{}, ``A dry square''). Case 1: some context $\bar a_{-C}$ makes
$(W',\bar a_{-C})$ dry. Case 2: every row $(W',a_{-C})$ absorbs surely; let $o_C$ be the least reward of $C$ over these
four rows, attained at the context $\bar a_{-C}$. We use the upper-bound part of the proof of Lemma~\ref{poly:lem-natives}:
if the peers play fixed stationary products and $z\ge0$ satisfies $g_C+\sum_wP(w\mid\cdot)z(w)\le z(\text{state})$ for
every label of $C$ at both states, then $C$ obtains at most $z(w)$ from $w$, so $m_C(w)\le z(w)$.
First let the peers play $\bar a_{-C}$ at $s$ and $y^{\rm f}$ at $t$, and let $z\equiv V$ with $V=m^{\rm f}_C$ in case 1 and
$V=\max(m^{\rm f}_C,o_C)$ in case 2. At $t$ every label satisfies $g_C+(P(t\mid\cdot)+P(s\mid\cdot))m^{\rm f}_C\le m^{\rm f}_C$
(the fixed point of the folded game at its minimizer $y^{\rm f}$), hence also with $V\ge m^{\rm f}_C$ in place of
$m^{\rm f}_C$, since the live mass is at most $1$. At $s$ the row $(W,\bar a_{-C})$ is dry, with value $V$, and the row
$(W',\bar a_{-C})$ is dry (case 1) or pays $o_C\le V$ (case 2). So $m_C(t)\le m^{\rm f}_C$ in case 1 and
$m_C(t)\le\max(m^{\rm f}_C,o_C)$ in case 2.
Next let $V'=m_C(t)$ in case 1 and $V'=\max(o_C,m_C(t))$ in case 2, and suppose $m_C(s)>V'$. Let the peers play
$\bar a_{-C}$ at $s$ and the minimizer $y^C(t)$ of Lemma~\ref{poly:lem-natives} at $t$, and put $z(t)=m_C(t)$,
$z(s)=V'$. At $t$ every label satisfies $g_C+P(t\mid\cdot)m_C(t)+P(s\mid\cdot)V'\le g_C+P(t\mid\cdot)m_C(t)+
P(s\mid\cdot)m_C(s)\le m_C(t)$. At $s$ the row $(W,\bar a_{-C})$ is dry, with value at most $\max(V',m_C(t))=V'$, and
$(W',\bar a_{-C})$ is dry (case 1) or pays $o_C\le V'$ (case 2). Hence $m_C(s)\le V'$, a contradiction. So
$m_C(s)\le m_C(t)$ in case 1 and $m_C(s)\le\max(o_C,m_C(t))$ in case 2.

\emph{Anchor.} If case 1 fails and $m_C(t)\le o_C$, let $C$ play $W'$ at $s$ and the other two players play a Nash
equilibrium of the two-player game of the four rows $(W',a_{-C})$, which absorb surely. If $C$ plays $W$, the row is
executed (it is dry) and $C$ is held to its native at the actual successor, at most $\max(m_C(s),m_C(t))\le o_C$, which is
at most $C$'s honest payoff. The others cannot gain. Absorption occurs at the first date, so $\Defc_i(n)\le1/n$. The
controller has a healthy mode and three cap modes; this is the second alternative.

\emph{Relay.} Otherwise $m_C(t)\le m^{\rm f}_C$ and, in case 2, $o_C<m^{\rm f}_C$. The controller plays $\sigma^{\rm f}$ at
actual dates at $t$, its mode updated at a move to $s$ as at a folded hold. At every date at $s$ (\emph{relay}) $C$ plays $W$
and each other player plays its label in $\bar a_{-C}$ with probability $1-\varepsilon_q$ and its other label with
probability $\varepsilon_q$ (in case 1, $\bar a_{-C}$ is the context of case 1); the mode of $\sigma^{\rm f}$ is frozen until
the return to $t$. All relay rows are dry, and the crossing row has probability at least $\varepsilon_q^2$, so each relay
date returns to $t$ with probability at least $\kappa\varepsilon_q^2$, and every relay spell has expected length at most
$1/(\kappa\varepsilon_q^2)$. A first unsupported label at $t$ is handled by $\sigma^{\rm f}$ in the folded game; the first
time $C$ plays $W'$ at a relay date the row is executed and $C$ is held to its native at the actual successor.
\emph{Honest play.} Honest play returns from $s$ almost surely, and deleting the relay dates maps honest play to honest
play of $\sigma^{\rm f}$ with the same law and the same terminal payoffs.
\emph{Deviations of the two others.} Their relay labels give dry rows, which only delay or prevent the return, and
Never pays $0$. Deleting relay dates maps a strategy of such a player in $G$ to a strategy in the folded game that uses the
relay outcomes as private randomization; it is independent of the peers' future draws, so the payoff is at most that of the
folded honest play plus $\varepsilon_q$.
\emph{Deviations of $C$.} Before the first $W'$ at a relay date the same reduction applies. At that date the context is
$\bar a_{-C}$ with probability at least $1-2\varepsilon_q$, and then $C$ receives at most $o_C$ (case 2) or at most
$\max(m_C(s),m_C(t))\le m^{\rm f}_C$ (case 1); other contexts pay at most $1$. In the folded game the corresponding history
is after a folded hold, where $C$'s best continuation is at least $m^{\rm f}_C$, by the native bound of
Lemma~\ref{poly:lem-natives} applied to the folded game against the actual peer strategy. So $C$'s payoff is at most that of
a folded strategy plus $2\varepsilon_q$, hence at most the honest payoff plus $3\varepsilon_q$.
\emph{Deficit.} Let $\theta_{\rm f}$ be the folded absorption date, $R$ the number of relay dates before absorption, and
put $H_q=n_q$. By subadditivity, $\Defc_i(n)\le\E[X_i\min\{1,(\theta_{\rm f}+1)/n\}]+\E[X_i\min\{1,R/n\}]$. The first term is
the folded deficit, at most $\varepsilon_q$ for $n\ge n_q$. For the second, on $\{\theta_{\rm f}<H_q\}$ there are at most
$H_q+1$ relay spells (one more from the root $s$), so $\E[R\one\{\theta_{\rm f}<H_q\}]\le(H_q+1)/(\kappa\varepsilon_q^2)$; and
$\E[X_i\one\{\theta_{\rm f}+1\ge H_q\}]\le2\Defc^{\rm f}_i(2H_q)\le2\varepsilon_q$. So $\Defc_i(n)\le3\varepsilon_q+(n_q+1)/(\kappa
\varepsilon_q^2n)\le4\varepsilon_q$ for $n\ge N_{\rm sq}$. From the root $s$ the controller starts in relay. The modes are
those of $\sigma^{\rm f}$, each with a relay copy, and six cap modes.
\end{proof}

\section{Polynomial horizon: thin comparisons and their witnesses}\label{poly:app-thin}

\paragraph{The thin setting} (\vthree{}, \vlab{par:thin-setting}). Let $\mathcal G$ be a game with three players, two live
states $s,t$, two labels per player at each state, and the observation structure of
Section~\ref{poly:sec-statement}, in which every row is either \emph{dry} (it holds or crosses) or \emph{terminal} (it
ends the game surely and pays a terminal vector). Never pays $0$. Let $D_u$ be the set of dry rows at $u$. It is
\emph{thin} if it is (V) a vertex $\{a\}$ whose row crosses with positive probability, (CC) an edge of two adjacent rows
that both cross with positive probability, or (HC) an edge $\{h,c\}$ of two adjacent rows, where $h$ holds surely and $c$
crosses with positive probability. A player whose label is the same at every row of $D_u$ is an \emph{outsider} at $u$;
that label is \emph{quiet}, the other \emph{nonquiet}. At an edge the player whose label varies is the \emph{carrier}. A
\emph{mono} of an outsider $i$ at $u$ is a row obtained from a row of $D_u$ by changing $i$'s label to its nonquiet label;
it is terminal and $i$ is its \emph{owner}. Condition (G) says that for every player the own coordinates of the terminal
vectors of its monos, over both states, are pairwise distinct. For a profile with tolerance $\varepsilon$: an \emph{issuer}
plays a nonquiet label with positive honest probability, a date at which it does is an \emph{offer}, a \emph{collision} is
a date at which two or more outsiders play nonquiet labels, a \emph{cutoff} is a date at which the program stops by a
deterministic rule, and a \emph{fallback} is the continuation after one of finitely many designated events of total honest
probability at most $\varepsilon$. The profile from a root $u_0$ has form
(F1) if at every date of honest play before a fallback the realized row is in $D_u$ or is a mono, except at collisions;
(F2) if there are products $y_s,y_t$ played at every date before a cutoff date $N$, from either root;
(F3), with receiver $v=u_0$, if one product $y_v$ is played at every date at which play is at $v$ before a fallback, and
at the other state every honest row outside $D_u$ is a mono, except at collisions.
Properties (P1) to (P3): (P1) in (F2) and (F3) the nominated product at a state (in (F3) at the receiver) is the same at
every honest date there; (P2) in (F1) and (F3) the honest probability of collisions (in (F3) at the source) and of
fallbacks is at most $\varepsilon$, and in (F2) the honest probability of reaching the cutoff live is at most $\varepsilon$ from both roots;
(P3) a form-(F3) program starts at its receiver, and a form-(F2) program has ordinary regret at most $\varepsilon$ from both
roots.

\begin{lemma}[thin comparison selector; \vthree{}, \vlab{lem:thin}]\label{poly:lem-selector}
Let $\mathcal G$ be as above with $D_s$ and $D_t$ thin, terminal vectors with strictly positive coordinates, and (G). Then
there are $\varepsilon_j\downarrow0$, roots $u_j$ and profiles $\sigma_j$ with ordinary regret at most $\varepsilon_j$ from $u_j$,
of form (F1) from $u_j$, (F2), or (F3) with receiver $u_j$, with (P1) to (P3) at tolerance $\varepsilon_j$. Moreover each
$\sigma_j$ is one of the programs of \vthree{}, Appendix~A, listed in Table~\ref{poly:tab-cover} for the leaf at which the
selector argument ends.
\end{lemma}
\noindent This lemma, the selector map, its limits and the case tree are proved in \vthree{}, Appendix~A (Sections
\vlab{sec:selector} to \vlab{ax:thin-proof}), with the tools of its later appendices (Sections
\vlab{sec:signatures}, \vlab{ax:selector-limits}, \vlab{ax:calc} and the appendices on the physical programs); we
use them unchanged, with the qualifier of Remark~\ref{poly:rem-drying}. That proof is qualitative: it takes limits
along subsequences of discount gaps $d_k\downarrow0$, and its constants depend on the game. We use only its
conclusion for one fixed game, in Proposition~\ref{poly:prop-thin-witness}(E); the leaf data that enter the
witness conditions are exact limit objects of that game, and all uniformity in the game and the polynomial
dependence on the tolerance come from Proposition~\ref{poly:prop-compact}. The case tree (\vlab{ax:tree},
\vlab{ax:exhaustive}) ends in one of eight leaves, FAST, DORMANT, ANCHOR, DRYING, CONST, PARTIAL, COVER and CYCLE, and each
leaf is closed by programs whose hypotheses are listed below as the nine witness conditions.

\begin{remark}[a qualifier in the leaf DRYING]\label{poly:rem-drying}
In \vthree{}, leaf DRYING, Step~3, case ``$v$ mobile in the limit'', the paragraph \emph{Direct receiver anchors}
applies the receiver palette with $W=R'$. Its checks $W_B\ge b$ (when $R'$ is the $B$-mono) and $W_K=k$ use
$R'_B=T^*_B$ and $R'_K=k$, and these hold only when $R'$ is weighted ($\psi^*>0$ on $R'$). The paragraph is to be
taken for a weighted $R'$ only. If $R'$ is not weighted, then $D^*=R$ by (E3) of \vthree{}, so $R_A=D^*_A<a$,
$R_B=D^*_B>b+v_0$ and $F_{w^*}(R)=F_{w^*}(D^*)=0$; hence $w_R=w^*\ge v_0$, and the paragraph \emph{Otherwise} of
\vthree{} applies unchanged and ends in the mobile transfer (if $w_R>0$) or in the two-venue palette (if $w_R=0$).
With this qualifier every branch of the leaf ends in condition A, RP, MT or PP below, as listed in
Table~\ref{poly:tab-cover}.
\end{remark}

\paragraph{The thin comparison} (\vthree{}, \vlab{par:perturb}). In the thin branch of Step~7, let $G'$ be the comparison
with exactly $\Comp_s$ and $\Comp_t$ dry: every true row of $G$ keeps its prize plus $\tau$, and every other dry row of $G$
is marked $b$ on all its live outcomes. Since $G$ is normalized, every row of $G'$ outside $\Comp_s\cup\Comp_t$ is terminal,
and $D_u=\Comp_u$ is thin. Its terminal vectors lie in $[0,2]^3$ (prizes plus $\tau$ are at most $3/2$, marks at most $M=2$); they need not be
positive or satisfy (G). Every mono of
$G'$ is a true row of $G$: a row next to $\Comp_u$ outside $\Comp_u$ is wet by Lemma~\ref{poly:lem-unique}(D). A row of $G'$ is either a row of $\Comp_s\cup\Comp_t$, with its kernel in $G$, or terminal, with absorption
entry $1$; so the positive collapsed entries of $G'$ are at least $\kappa$.

\subsection{Windows and elapsed caps}

\begin{lemma}[window lengths]\label{poly:lem-window}
Let $0<k'\le1$, $0<p\le1$ and $0\le\chi<1$. A window that attempts with probability $p$ at each date, whose attempt
produces the event with probability $k'$, and whose last date uses a pulse $p_{\rm last}\in(0,p]$, can be given total event
probability exactly $\chi$ with at most $L(k',p,\chi):=2+[k'p(1-\chi)]^{-1}$ dates. A count $\lceil\log(a/\zeta)/b\rceil$
is at most $2+aZ/b$ with $Z=1/\zeta$. An elapsed cap $T=\lceil M_{\rm time}/\zeta\rceil+1$, where $M_{\rm time}$ bounds the
honest expected duration, is reached live with honest probability at most $\zeta$, and $T\le2+M_{\rm time}Z$.
\end{lemma}
\begin{proof}
Let $n$ be the largest integer with $(1-k'p)^n\ge1-\chi$; then $n\le\log\frac1{1-\chi}/(k'p)\le\chi/((1-\chi)k'p)$. If
equality holds stop; otherwise one more date with $p_{\rm last}=[1-(1-\chi)(1-k'p)^{-n}]/k'\in(0,p]$ by maximality of $n$.
The count bound uses $\log x\le x$, and the cap bound is Markov's inequality.
\end{proof}

\subsection{The nine witness conditions}

Throughout, $U=3$ bounds all terminal vectors, $p$ is a pulse, $\zeta$ an honest failure budget with $Z=1/\zeta$, and at a
cap that is reached live a player is named by the naming rule of \vthree{}, Lemma \emph{naming rule on a finite tree}
(\vlab{ax:naming-tree}), whose wrong-name probability is at most $3f^{1/4}$ for an event of honest probability $f$, and is
held to its native at the actual state (an exact cap, Lemma~\ref{poly:lem-natives}). Each condition is a first-order formula
in the data of $\mathcal G$ and a fixed number of real witness variables; its \emph{allowance} is an explicit algebraic
expression; its \emph{clock} $c(w)$ is an explicit algebraic upper bound for the elapsed cap $T_{\rm el}=\lceil M_{\rm time}Z\rceil+1$
of its program, where $M_{\rm time}$ is a proved bound on the honest expected duration (Lemmas~\ref{poly:lem-spells},
\ref{poly:lem-renewal} and~\ref{poly:lem-six-clocks}); the thin programs are used only in the analysis and are never
played, so their number of modes plays no role, and their score tapes and naming factors are the unrounded ones of
\vthree{}; and
$P_X(\mathcal G,w,\varepsilon)$ says that the condition holds and the allowance is at most $\varepsilon$. In the (HC) notation
$u$ is the source with quiet row $h$, carrier $K$ and outsiders $A,B$, $v$ is the other state, $X$ and $Y$ are the monos of
$A$ and $B$ at $h$ (their terminal vectors), $a=X_A$, $b=Y_B$, and $k$ is the crossing probability of the carrier's row $c$.

\subsection{Common data of the thin witness conditions}

\paragraph{Game data.}
A game $\mathcal G''$ of the thin setting is given by: for each live state $w\in\{s,t\}$ and each row
$a\in\{1,2\}^3$, either a terminal vector $g(w,a)\in[0,U]^3$ (a terminal row) or a crossing probability
$P(\text{cross}\mid w,a)\in[0,1]$ (a dry row, which holds with the complementary probability). Which rows are dry,
the thin type of $D_s,D_t$ (V, CC or HC) and the roles (outsiders, carrier, quiet labels) are fixed by the stratum
$\Sigma$ and are not variables. Throughout, $U=3$ and $\Ubar=4$. A product $x$ at $w$ is a point of $[0,1]^3$ (the
probabilities of label $1$). For a product $x$ at $w$ put
\[
 e_w(x)=\sum_{a\ \rm terminal}x(a),\qquad c_w(x)=\sum_{a\ \rm dry}x(a)P(\text{cross}\mid w,a),\qquad
 g_w(x)=\sum_{a\ \rm terminal}x(a)g(w,a),
\]
where $x(a)=\prod_ix_i(a_i)$. For a player $i$ and a label $j$ of $i$ write $e_{w,i}(j)$, $c_{w,i}(j)$,
$s_{w,i}(j)=1-e_{w,i}(j)-c_{w,i}(j)$ and $g_{w,i}(j)$ (the $i$-coordinate) for the same quantities when $i$ plays $j$
and the others draw from $x_{-i}$. All are polynomials in the data and in $x$. The natives $m(w)$ are first-order
definable (Lemma~\ref{poly:lem-natives}). For a player $i$ that is an outsider at $w$ and a dry product $y$ at $w$
(every row of $y$ in $D_w$), the \emph{column} $R^i(w;y)\in[0,U]^3$ is the terminal vector of $i$'s mono averaged
over $y$: $i$ plays its nonquiet label, the other outsiders are quiet, and the carrier of $w$ (if $w$ is an edge)
draws from $y$.

\paragraph{The (HC) source.} When a condition names an (HC) state $u$: its dry rows are $h$ (holds surely) and $c$
(crosses with probability $k=P(\text{cross}\mid u,c)>0$); $K$ is the carrier; $A,B$ are the outsiders; $X$ and $Y$
are the terminal vectors of the monos of $A$ and of $B$ at $h$; $a=X_A$, $b=Y_B$; $v$ is the other state. By
\vthree{}, Lemma \vlab{ax:natHC} (re-proved in Lemma~\ref{poly:lem-anchor}), $m_A(u)\le a$, $m_B(u)\le b$ and
$m_K(u)\le m_K(v)$.

\paragraph{Receiver predicate.} For a product $x$ at $v$ and vectors $Q,T\in\R^3$, $\mathrm{RI}(x,Q,T)$ says:
$e=e_v(x)>0$; with $c=c_v(x)$, $\alpha=e/(e+c)$ and $D\in\R^3$ defined by $eD=g_v(x)$, $T=\alpha D+(1-\alpha)Q$;
$T\ge m(v)$; and $g_{v,i}(j)+s_{v,i}(j)T_i+c_{v,i}(j)Q_i\le T_i$ for every player $i$ and every label $j$.

\paragraph{Windows and relays.} A \emph{window} of an actor with event factor $k'\in(0,1]$ (an outsider: $k'=1$;
the carrier $K$ of an (HC) state: $k'=k$), mesh $\bar p\in(0,\tfrac12]$ and total chance $\chi\in[0,1)$ is the
construction of Lemma~\ref{poly:lem-window}: the actor plays its active label with probability $\bar p$ on each date
and with a smaller probability on the last date, so that the event (a hit, or an actual crossing) has total
probability exactly $\chi$; a window with $\chi=0$ is omitted. Its number of dates $n$ satisfies
$n\le L(k',\bar p,\chi)=2+[k'\bar p(1-\chi)]^{-1}$, and the sum of its attempt probabilities times $k'$ is at most
$-\log(1-\chi)\le\chi/(1-\chi)$. A \emph{relay} of $K$ with pulse $\pi\in(0,\bar p]$ is the same with constant
probability $\pi$ and no last date; it ends at its first actual crossing, after $1/(k\pi)$ dates in expectation.

\paragraph{Calendars.} Let $\mathcal R=\{(w_l,o_l)\}$ be a finite family of pairs, $o_l$ an outsider at $w_l$,
with marks $R^l=R^{o_l}(w_l;y_{w_l})$, and let $W\in\R^3$. A \emph{calendar for $W$} is one of:
\begin{itemize}
\item[(C)] \emph{cover}: one pair with $R^1\ge W$ and $R^1_{o_1}=W_{o_1}$; one slot with hit chance $\chi_1=\tfrac12$;
  start value $V^0=R^1$;
\item[(S)] \emph{exact cycle}: $r\in\{2,3\}$ pairs, hit chances $\chi_l\in(0,1)$ and vectors $V_l\ge W$ with
  $V_l=\chi_lR^l+(1-\chi_l)V_{l+1}$ (indices mod $r$) and $(V_l)_{o_l}=(V_{l+1})_{o_l}=R^l_{o_l}=W_{o_l}$;
  start value $V^0=V_1$;
\item[(Z)] \emph{centered}: $r\le3$ pairs, weights $\theta_l>0$ with $\sum\theta_l=1$, $\bar R:=\sum_l\theta_lR^l\ge W$,
  $R^l_{o_l}=\bar R_{o_l}=W_{o_l}$, and a period mass $\varpi\in(0,\tfrac14]$; slot $l$ has hit chance
  $\chi_l=\varpi\theta_l/(1-\varpi\sum_{l'<l}\theta_{l'})$; start value $V^0=\bar R$.
\end{itemize}
Put $\chi_{\rm rot}=1-\prod_l(1-\chi_l)$ (equal to $\varpi$ in case (Z)) and $\Lambda_*=\sum_l\chi_l/(1-\chi_l)$.
A slot is a window of the owner $o_l$ at the state $w_l$; its length is $n_l\le L_l:=L(1,\bar p,\chi_l)$.

\paragraph{Clocks.} $Z=1/\zeta$. For a program with a proved bound $M_{\rm time}$ on the honest expected number of
dates before absorption or a counting cap, the elapsed cap is $T_{\rm el}=\lceil M_{\rm time}Z\rceil+1$; it is
reached live with honest probability at most $\zeta$ (Lemma~\ref{poly:lem-window}), and the clock is
$c(w)=2+M_{\rm time}Z\ge T_{\rm el}$. At every cap that is reached live a player is named by \vthree{}, Lemma
\emph{naming rule on a finite tree} (\vlab{ax:naming-tree}) (wrong-name probability at most $3f^{1/4}$ when the set
of cap histories has honest probability $f$) and held to its native at the actual state, exactly
(Lemma~\ref{poly:lem-natives}); a fault is executed and its owner held to its native at the actual successor.

\subsection{Two duration lemmas}

\begin{lemma}[spells]\label{poly:lem-spells}
Suppose that on every honest play of a program, before absorption or a counting cap, (i) at most $N_{\rm c}$ dates
are \emph{counted}, and (ii) every other date belongs to a \emph{spell}, at most $N_{\rm s}$ spells start, and the
conditional expected length of a spell given the history at its start is at most $S$. Then the honest expected number
of dates before absorption or a counting cap is at most $M_{\rm time}=N_{\rm c}+N_{\rm s}S$.
\end{lemma}
\begin{proof}
Let $\tau_m$ be the start of the $m$-th spell ($\infty$ if there is none) and $\ell_m$ its length. Then
$\E[\ell_m\one_{\{\tau_m<\infty\}}]=\E[\one_{\{\tau_m<\infty\}}\E[\ell_m\mid\mathcal F_{\tau_m}]]\le S$, and the number of
dates is at most $N_{\rm c}+\sum_{m\le N_{\rm s}}\ell_m\one_{\{\tau_m<\infty\}}$.
\end{proof}

\begin{lemma}[renewals]\label{poly:lem-renewal}
Let $\mathcal R$ be a set of modes of a program. Suppose that, under honest play, the expected number of dates from
the root to the first visit to $\mathcal R$ or absorption is at most $\ell_0$; and that, conditionally on the
history at any visit to $\mathcal R$, the expected number of dates to the next visit or absorption is at most $\ell$
and the probability of absorption before the next visit is at least $q>0$. Then the honest expected number of dates
before absorption is at most $M_{\rm time}=\ell_0+\ell/q$.
\end{lemma}
\begin{proof}
Let $\nu$ be the number of visits to $\mathcal R$. Conditionally on a visit, a further visit occurs with probability
at most $1-q$, so $\Pp(\nu\ge r)\le(1-q)^{r-1}$ and $\E\nu\le1/q$. The stretch after the $r$-th visit has conditional
expected length at most $\ell$, so the expected total length of these stretches is at most
$\ell\sum_r\Pp(\nu\ge r)\le\ell/q$.
\end{proof}

\subsection{Conditions F, A and C}

\paragraph{F (stationary).}
Data: $0<d<\tfrac12$, $\beta=1-d$; products $x_s,x_t$; $V_u,q_u\in[0,U]^3$; $a_{\rm nat}\ge0$; $\Theta\ge1$;
$W\in[1,\Theta]^2$. Conditions: for every $u$, $i$ and $a_i$,
$g_i(u,a_i,x_{u,-i})+\sum_wP(w\mid u,a_i,x_{u,-i})V_{w,i}\le(V_{u,i}-dq_{u,i})/\beta$, with equality on supported labels;
$m_i(u)\le V_{u,i}+a_{\rm nat}$; $W_u\ge1+\sum_wP(w\mid u,x_u)W_w$. Program: play $x_u$ at the current state before
$N=\lceil\sqrt{\Theta/d}\rceil$; at $N$, if live, name and cap. Clock $c=1+\sqrt{\Theta/d}$. Allowance
$\varepsilon_F=a_{\rm nat}+2(1+\sqrt{\Theta/d})\,dU/\beta+U\sqrt{\Theta d}+3U(\Theta d)^{1/8}$; since
$\sqrt{\Theta/d}\le N\le1+\sqrt{\Theta/d}$, it is at least $a_{\rm nat}+2NdU/\beta+U\Theta/N+3U(\Theta/N)^{1/4}$, and
it is an algebraic function of the witness. Form (F2).

\begin{lemma}[F]\label{poly:lem-F}
Under F, from either root the honest payoff of $i$ is at least $V_{u_0,i}-NdU/\beta-U\Theta/N$, every unilateral
deviation gains at most $\varepsilon_F$, and the honest probability of being live at $N$ is at most $\Theta/N$.
\end{lemma}
\begin{proof}
$W$ is a supersolution of the expected-time equation, so the honest expected absorption time is at most $\Theta$ and
$f:=\Pp(\text{live at }N)\le\Theta/N$. Since $q\ge0$ and $V\le U$, every literal satisfies $g_i+P_{\rm live}V_i\le V_i+dU/\beta$;
so (payoff absorbed before $N$) $+V_i\one_{\{\text{live at }N\}}$ is bounded in expectation by $V_{u_0,i}+NdU/\beta$
(\vthree{}, Lemma \vlab{ax:supermart}, with quote $V_i$ and one-date excess $dU/\beta$). At $N$ a correctly named $i$ at $w$
gets at most $m_i(w)\le V_{w,i}+a_{\rm nat}$; a wrong name has probability at most $3f^{1/4}$ and costs at most $U$. In honest
play supported equality gives increments $d(V_i-q_i)/\beta\in[-dU/\beta,dU/\beta]$, so the honest payoff is at least
$V_{u_0,i}-NdU/\beta-Uf$. Subtract. The ranges $q,V\in[0,U]^3$ are needed for both one-date bounds.
\end{proof}

\paragraph{A (anchor).} For an (HC) state $u$ of either name, with $v$ the other state: $Y_B\le X_B$ and $m_K(v)\le X_K$;
data $p,\zeta\in(0,1)$. Program: at $u$, $B$ and $K$ play their $h$-labels and $A$ plays nonquiet with probability $p$;
any other label of $B$ or $K$ is a \emph{fault}: the row is executed and the faulter is held to its native at the actual
successor; elapsed cap $T=\lceil1/(p\zeta)\rceil+1$. Allowance $Up+3U\zeta^{1/4}+U\zeta$; form (F1).

\begin{lemma}[A]\label{poly:lem-anchor}
Under A the honest payoff is within $U\zeta$ of $X$, the honest expected duration is at most $1/p$, the program is of form
(F1) with fallback probability at most $\zeta$, and every unilateral gain is at most $Up+3U\zeta^{1/4}+U\zeta$.
\end{lemma}
\begin{proof}
By \vthree{}, Lemma \vlab{ax:natHC}, $m_A(u)\le a=X_A$, $m_B(u)\le b=Y_B\le X_B$ and $m_K(u)\le m_K(v)\le X_K$: against
$h$-labels of the other two, an outsider either stays for ever or ends at its own mono, and the carrier is held below its
native at $v$ by quiet outsiders until it arrives there. Healthy play never leaves $u$. Use the quote $X$ at every healthy
history. $A$: both labels approved; nonquiet pays $X_A$, quiet keeps the quote. $B$: nonquiet is a fault and terminal: with
probability $1-p$ the mono $Y$ with $Y_B\le X_B$, with probability $p$ a collision row worth at most $U$; excess at most
$Up$, once. $K$: its other label is a fault; with probability $p$ a collision, otherwise the row is dry and at the actual
child $w$ the carrier is held to $m_K(w)\le X_K$. At the cap (state $u$) a correctly named $i$ gets at most $m_i(u)\le X_i$;
a wrong name has probability at most $3\zeta^{1/4}$ and costs at most $U$. The honest cap probability is $(1-p)^T\le\zeta$.
A stall of $A$ leads to the cap, where $A$'s likelihood factor is large and $A$ is named.
\end{proof}

\paragraph{C (cover).} For an (HC) state $u$: a product $x$ at $v$ with $e=e(x)>0$, $D=g(x)/e$, $a\le D_A$, $b\le D_B$, and
$g_i(j)\le e_i(j)D_i$ for every $i$ and label $j$ at $v$ against $x_{-i}$; data $p,\zeta$. Program: at $u$ the outsiders
play quiet and $K$ plays $c$ with probability $p$; at $v$ play $x$ at every date; elapsed cap $T=\lceil M_{\rm time}/\zeta\rceil+1$
with $M_{\rm time}=1/e+(1+1/e)/(kp)$. Allowance $Up+3U\zeta^{1/4}+U\zeta$; form (F3) with receiver $v$.

\begin{lemma}[C]\label{poly:lem-cover}
Under C, $m(u)\le D$ and $m(v)\le D$; the honest payoff from either root is within $U\zeta$ of $D$; the honest expected
duration is at most $M_{\rm time}$; the form is (F3) with receiver $v$; and every unilateral gain is at most
$Up+3U\zeta^{1/4}+U\zeta$.
\end{lemma}
\begin{proof}
\emph{Natives.} Fix $i$; let the peers play $x_{-i}$ at $v$ and their $h$-labels at $u$. The constant quote $D_i$ at both
states satisfies every one-date inequality of $i$: at $v$, $g_i(j)+(1-e_i(j))D_i\le D_i$; at $u$, the carrier's labels give
dry rows, and an outsider's nonquiet label gives its mono, with own coordinate $a\le D_A$ or $b\le D_B$. By \vthree{},
Lemma \vlab{ax:supermart}, $i$ gets at most $D_i$; Never pays $0$.
\emph{Duration.} Each date at $v$ is terminal with probability $e$, so there are at most $1/e$ dates at $v$ in expectation;
the number of spells at $u$ is at most one more, each of expected length $1/(kp)$ (Wald).
\emph{Deviations.} Quote $D$ everywhere. At $v$ every label is approved and has excess at most $0$. At $u$, $K$'s labels are
dry, and an outsider's nonquiet label is terminal: its $h$-mono with probability $1-p$, a $c$-mono with probability $p$
(at most $U$); excess at most $Up$, once. At the cap, at the actual state $w$, a correctly named player gets at most
$m_i(w)\le D_i$; wrong names cost at most $3U\zeta^{1/4}$. A stall only leads to the cap.
\end{proof}

\subsection{The six remaining conditions}\label{poly:sec-six}

Each condition below is a first-order formula in the data of $\mathcal G''$, in finitely many real witness variables
and in a finite discrete choice (case, owners, order of slots), with a semialgebraic allowance and a semialgebraic
clock; fourth roots enter through a variable $r\ge0$ with $r^4=\zeta$. In each, the program is determined by the
witness; the bound on the unilateral gain over the honest payoff is the bound proved in \vthree{} for that program,
read with the following substitutions, each of which only increases it: $\Pbar$ (the largest terminal payoff) by $U$,
or by $\Ubar$ where \vthree{} uses $U=\Pbar+1$; $\eta'=0$ (exact caps); $\log(1/\zeta)$ and $\log((H+2)/\zeta)$ by $Z$ and
$(H_*+2)Z$; $e^{-y}$ by $1/y$; and the wrong-name probability $2\sqrt f$ of \vthree{}, Lemma \vlab{ax:variable-cut}, by
$3f^{1/4}$.

\paragraph{RP (receiver palette).} \emph{Data:} $u$ is (HC); a dry product $y$ at $v$; $W\in\R^3$; a calendar for $W$
whose pairs are outsiders of $v$ at $v$; $\zeta,\vartheta\in(0,1)$;
mesh $\bar p\in(0,\tfrac12]$; relay sprinkle $p_c\in(0,1]$.
\emph{Conditions:} (R2) $W_A\ge a$, $W_B\ge b$, $W_K\ge m_K(v)$; (R3) $R^i_i(v;y)\le W_i$ for every outsider $i$ of
$v$; (R4) $W\ge m(v)$, and $m_j(u)\le W_j$ if $v$ is an edge with carrier $j$.
\emph{Program} (\vthree{}, proof of Lemma \vlab{ax:dry-receiver-palette}): production dates at $v$ follow the calendar
(the owner of the current slot plays nonquiet with the window probability, other outsiders of $v$ quiet, the carrier
of $v$ draws from $y$); a crossing from $v$ starts a relay of $K$ at $u$ with pulse $p_c$, the outsiders quiet; the
carrier of $v$ is score-tested at production dates with threshold $\vartheta$; production cap
$N_{\rm tk}=$ least $N$ with $\sum_{n\le N}p_n\ge\log(1/\zeta)$; elapsed cap $T_{\rm el}$.
\emph{Clock:} $M_{\rm time}=N_*\bigl(1+1/(kp_c)\bigr)$ with $N_*=(1+Z/\chi_{\rm rot})\sum_lL_l$.
\emph{Allowance:} $\varepsilon_{\rm RP}=3\varepsilon_{\rm cal}(2+Z)+U(3\bar p+p_c)+\vartheta+3U(2\zeta)^{1/4}+2U\zeta+16U^3\bar p(1+Z)/\vartheta^2$,
with $\varepsilon_{\rm cal}=4U\varpi$ in case (Z) and $0$ otherwise. \emph{Form} (F1) from $v$.

\paragraph{PP (two-venue palette).} \emph{Data:} dry products $y_s,y_t$; $W\in\R^3$; a calendar for $W$ with pairs at
either state; $\zeta,\vartheta\in(0,1)$; mesh $\bar p\in(0,\tfrac12]$. Put $q_w=c_w(y_w)$ if it is positive and
$q_w=\bar pk_w$ if $w$ is (HC) and $y_w$ is its pure hold row (then the carrier pulses with probability $\bar p$ in
transit; $k_w$ is the crossing probability of its cross row), and $q_{\rm nav}=\min(q_s,q_t)$.
\emph{Conditions:} (PP2) $W\ge m(s)$ and $W\ge m(t)$; (PP3) $R^i_i(w;y_w)\le W_i$ for every state $w$ and every outsider
$i$ at $w$; $q_{\rm nav}>0$.
\emph{Program} (\vthree{}, the two-venue palette program before Lemma \vlab{ax:physical-palette}): ticks follow the
calendar at the state of the pending slot; at the other state the transit context is played; movers are
score-tested at ticks with threshold $\vartheta$; rotation cap $J=\lceil\log(1/\zeta)/\chi_{\rm rot}\rceil$; elapsed
cap $T_{\rm el}$.
\emph{Clock:} $M_{\rm time}=(J_*+1)\bigl(\sum_lL_l\bigr)(1+1/q_{\rm nav})$ with $J_*=1+Z/\chi_{\rm rot}$.
\emph{Allowance:} $\varepsilon_{\rm PP}=4\varpi\Ubar(5+4Z)+\vartheta+3\bar p\Ubar+3\Ubar(2\zeta)^{1/4}+2\Ubar\zeta+32\Ubar B_*/\vartheta^2$,
$B_*=U^2\bar p(J_*+1)\Lambda_*$ ($\varpi=0$ in cases (C), (S)). \emph{Form} (F1) from the state of the first slot.

\paragraph{MT (mobile transfer).} \emph{Data:} $u$ is (HC); $K$ is an outsider of $v$; a dry product $y$ at $v$ with
$\bar c=c_v(y)>0$; $R=R^K(v;y)$; $G=(a,b,G_K)$ in the order $(A,B,K)$; positive numbers
$a_0,b_0,g_0,f_0,c_R,k_R$; $v_0\ge0$; trial pulse $p$; $\zeta,\vartheta\in(0,1)$; mesh $\bar p\in(0,\tfrac12]$;
launch sprinkle $p_c\in(0,1]$.
\emph{Conditions:} $X-G=a_0e_K-b_0e_B$, $Y-G=g_0e_A-f_0e_K$, $R-G=-c_Re_A+k_Re_B$;
$w_R=(a_0g_0k_R-b_0c_Rf_0)/(a_0g_0+c_R(f_0+a_0))>0$; $v_0\le w_R$; with $p_A=w_R/(b_0+w_R)$, $u_K=a_0p_A$,
$p_B=u_K/(f_0+u_K)$, $u_A=g_0p_B$, $\upsilon=u_A/(c_R+u_A)$: $0<p\le\bar c\upsilon/4$; $T:=G+v_0e_B\ge m(v)$;
$R^i_i(v;y)\le T_i$ for every outsider $i$ of $v$; $m_j(u)\le G_j$ if $v$ is an edge with carrier $j$. Put
$\varrho=p(1-\upsilon)/((1-p)\bar c\upsilon)$ and $C_{\rm mt}=U(1+2/(\bar c\upsilon))$
(the constant $C_{\rm tr}$ of \vthree{}, (DR.7), with $\Pbar$ replaced by $U$).
\emph{Program} (\vthree{}, proof of Lemma \vlab{ax:mobile-transfer}): trials at $v$ ($K$ nonquiet with probability
$p$, other outsiders quiet, carrier from $y$); after a crossing from $v$: a reset window of $K$ with total crossing
chance $1-\varrho$, then a window of $B$ with chance $p_B$, a window of $A$ with chance $p_A$, and a launch relay of
$K$ with pulse $p_c$; every crossing into $v$ starts a trial; score test of the carrier of $v$ at trials; trial cap
$N_{\rm tr}=\lceil\log(1/\zeta)/p\rceil$; elapsed cap $T_{\rm el}$.
\emph{Clock:} $M_{\rm time}=(1+Z/p)\bigl[1+L(k,\bar p,1-\varrho)+L(1,\bar p,p_B)+L(1,\bar p,p_A)+1/(kp_c)\bigr]$.
\emph{Allowance:} $\varepsilon_{\rm MT}=\vartheta+2C_{\rm mt}p+U(p+\bar p+p_c)+3U(2\zeta)^{1/4}+2U\zeta+16UC_{\rm mt}^2p(1+Z)/\vartheta^2$.
\emph{Form} (F1) from $v$.

\paragraph{WE (exact wet phases).} \emph{Data:} $u$ is (HC); a product $x$ at $v$; $G=(a,b,G_K)$; $Q,T\in\R^3$; mesh
$\bar p\in(0,\tfrac12]$; $\zeta\in(0,1)$; and one of two calendars.
\emph{Cycle:} $\chi_K,\chi_B,\chi_A\in[0,1)$ and $W_K,W_B,W_A\in\R^3$ with $W_K=Q$,
$W_K=\chi_KT+(1-\chi_K)W_B$, $W_B=\chi_BY+(1-\chi_B)W_A$, $W_A=\chi_AX+(1-\chi_A)W_K$; $W_K,W_B,W_A\ge G$;
$T_K=(W_K)_K=(W_B)_K$ if $\chi_K>0$; $Y_B=(W_B)_B=(W_A)_B$ if $\chi_B>0$; $X_A=(W_A)_A=(W_K)_A$ if $\chi_A>0$; and
$q:=\chi_K\alpha+(1-\chi_K)[\chi_B+(1-\chi_B)\chi_A]>0$. Program: start at $v$; $x$ at every date at $v$; a crossing
from $v$ starts a $K$-window with crossing chance $\chi_K$ (a crossing enters $v$); its expiry starts a window of $B$
(chance $\chi_B$), then of $A$ (chance $\chi_A$), then the $K$-window again; elapsed cap $T_{\rm el}$.
\emph{Prefix:} $\chi_A\in[0,1)$, relay pulse $\pi\in(0,\bar p]$, $Q=\chi_AX+(1-\chi_A)T$, $Q\ge G$, $T\ge G$, $X_A=T_A$ if
$\chi_A>0$. Program: start at $v$; $x$ at $v$; a crossing from $v$ starts a window of $A$ (chance $\chi_A$), whose
expiry starts a relay of $K$ with pulse $\pi$; elapsed cap $T_{\rm el}$.
\emph{Conditions (both):} $\mathrm{RI}(x,Q,T)$ and $G_K\ge m_K(v)$. Both programs are wet
phase programs in the sense of \vthree{}, Lemma \vlab{ax:wet-dev}: every label at $v$ is approved, and a
fault can only be a passive player's other label at $u$; this holds also when the data come from items
2(a), 2(b) of the leaf PARTIAL, whose fault rule at $v$ is not used.
\emph{Clock:} cycle $M_{\rm time}=1/e+[L(k,\bar p,\chi_K)+L(1,\bar p,\chi_B)+L(1,\bar p,\chi_A)+1/e]/q$; prefix
$M_{\rm time}=1/e+[L(1,\bar p,\chi_A)+1/(k\pi)+1/e]/\alpha$.
\emph{Allowance:} $\varepsilon_{\rm WE}=U\bar p+3U\zeta^{1/4}+U\zeta$. \emph{Form} (F3) with receiver $v$.

\paragraph{WS (segment).} \emph{Data:} $u$ is (HC); a product $x$ at $v$; $Q,S,T\in\R^3$; a return chance
$\chi_{\rm ret}\in[0,1)$; weights $\mu_X,\mu_Y\ge0$, $z>0$ with $\mu_X+\mu_Y+z=1$; $G=(a,b,T_K)$; period mass $\varpi$;
mesh $\bar p\in(0,\tfrac12]$; $\zeta\in(0,1)$.
\emph{Conditions:} $\mathrm{RI}(x,Q,T)$; $Q=(1-\chi_{\rm ret})S+\chi_{\rm ret}T$; $S=\mu_XX+\mu_YY+zT$; $T\ge S\ge G$;
$S_K=T_K$; $X_A=S_A$ if $\mu_X>0$; $Y_B=S_B$ if $\mu_Y>0$; $0<\varpi\le\min(\tfrac14,\alpha/2)$.
\emph{Program} (\vthree{}, leaf PARTIAL, item 1): start at $v$; $x$ at $v$; a crossing from $v$ starts the return
$K$-window (crossing chance $\chi_{\rm ret}$), whose expiry starts the $S$-mode: periods of a window of $A$, a window of
$B$ and a $K$-window, with weights $\theta=(\mu_X,\mu_Y,z)$ and chances
$\chi_l=\varpi\theta_l/(1-\varpi\sum_{l'<l}\theta_{l'})$ (hits for the outsider windows, a crossing for the
$K$-window); a crossing ends the run; caps: $H=\lceil\log(1/\zeta)/(-\log(1-e))\rceil$ dates at $v$ and
$J=\lceil\varpi^{-1}\log((H+2)/\zeta)\rceil$ completed periods per run.
\emph{Clock} (a sure bound, so no elapsed cap is needed; take $T_{\rm el}=\lfloor M_{\rm sure}\rfloor+1$): with
$H_*=1+Z/e\ge H$ and $J_*=1+(H_*+2)Z/\varpi\ge J$,
$M_{\rm sure}=H_*+H_*\bigl[L(k,\bar p,\chi_{\rm ret})+(J_*+1)\bigl(L(1,\bar p,\chi_1)+L(1,\bar p,\chi_2)+L(k,\bar p,\chi_3)\bigr)\bigr]$,
and $c(w)=1+M_{\rm sure}$.
\emph{Allowance:} $\varepsilon_{\rm WS}=20\varpi\Ubar(H_*+2)[1+(H_*+2)Z]+\bar p\Ubar+4\Ubar\zeta^{1/4}+3\Ubar\zeta$.
\emph{Form} (F3) with receiver $v$.

\paragraph{WZ (centered portfolio).} \emph{Data:} $u$ is (HC); a product $x$ at $v$; $G=(a,b,G_K)$; weights
$\theta_X,\theta_Y,\theta_D\ge0$ with sum one; $\varpi$; mesh $\bar p\in(0,\tfrac12]$; $\zeta\in(0,1)$.
\emph{Conditions:} $\mathrm{RI}(x,G,T)$ (so $Q=G$); $\theta_XX+\theta_YY+\theta_DD=G$; $G_K=D_K\ge m_K(v)$;
$0<\varpi\le\alpha/4$.
\emph{Program} (\vthree{}, the centered portfolio of Lemma \vlab{ax:wet-centered}): start at $v$; $x$ at $v$;
periods of a window of $A$, a window of $B$ and a $K$-window, with chances $\psi_X=\varpi\theta_X$,
$\psi_Y=\varpi\theta_Y/(1-\varpi\theta_X)$ and crossing chance $\psi_D/\alpha$,
$\psi_D=\varpi\theta_D/(1-\varpi\theta_X-\varpi\theta_Y)$; a return from $v$, like an expiry, starts the next period;
caps $N_P=\lceil\log(1/\zeta)/\varpi\rceil$ completed periods and $N_c=\lceil\log(1/\zeta)/\alpha\rceil$ entries into
$v$; elapsed cap $T_{\rm el}$.
\emph{Clock:} $M_{\rm time}=(2+Z/\varpi)\bigl[L(1,\bar p,\psi_X)+L(1,\bar p,\psi_Y)+L(k,\bar p,\psi_D/\alpha)\bigr]+(2+Z/\alpha)/e$.
\emph{Allowance:} $\varepsilon_{\rm WZ}=24U\varpi(Z+2)/\alpha+U\bar p+4U\zeta^{1/4}+3U\zeta$. \emph{Form} (F3) with receiver
$v$.

\subsection{The clocks}

\begin{lemma}[clocks of the six programs]\label{poly:lem-six-clocks}
In each of RP, PP, MT, WE, WZ the honest expected number of dates before absorption or a counting cap is at most the
stated $M_{\rm time}$, so the elapsed cap $T_{\rm el}$ is reached live with honest probability at most $\zeta$. In WS
every play reaches absorption or a counting cap within $M_{\rm sure}$ dates.
\end{lemma}
\begin{proof}
In all programs every window has at most $L(\cdot)$ dates (Lemma~\ref{poly:lem-window}).

\emph{RP.} Counted dates: the production dates at $v$; every date at $v$ is one. One rotation of the calendar has
attempt sum $\sum p_n\ge1-\prod(1-p_n)=\chi_{\rm rot}$, so $\lceil\log(1/\zeta)/\chi_{\rm rot}\rceil\le1+Z/\chi_{\rm rot}$
rotations reach the exposure $\log(1/\zeta)$, and $N_{\rm tk}\le N_*$. Spells: the relays at $u$; one can start only
after a production date (a crossing from $v$), and a relay ends at each date with probability $kp_c$. Play starts at
$v$. Lemma~\ref{poly:lem-spells} with $N_{\rm c}=N_{\rm s}=N_*$ and $S=1/(kp_c)$.

\emph{PP.} Counted dates: ticks, at most $(J+1)\sum_ln_l$ since the rotation cap stops play after $J$ completed
rotations; $J\le J_*$. Spells: transits; one can start only after a tick (play starts at the first tick), and a
transit at $w$ ends at each date with probability $q_w\ge q_{\rm nav}$ (its first crossing brings play to the state of
the pending tick). Lemma~\ref{poly:lem-spells} with $S=1/q_{\rm nav}$.

\emph{MT.} Counted dates: trials; every date at $v$ is a trial, and $N_{\rm tr}\le1+Z/p$. Spells: the dates at $u$
between a crossing from $v$ and the next trial: at most the reset window, the $B$- and $A$-windows and a launch
relay, of conditional expected length at most $L(k,\bar p,1-\varrho)+L(1,\bar p,p_B)+L(1,\bar p,p_A)+1/(kp_c)$; a spell
starts only after a trial, and play starts with a trial. Lemma~\ref{poly:lem-spells}.

\emph{WE.} Lemma~\ref{poly:lem-renewal}. Each date at $v$ ends the episode at $v$ with probability $e+c$, so an
episode has expected length $1/(e+c)\le1/e$ and ends with a terminal row with probability $\alpha$. Cycle: let
$\mathcal R$ be the start of the $K$-window; $\ell_0=1/(e+c)$; a stretch from one visit to the next is the $K$-window
followed either by an episode at $v$ or by the $B$- and $A$-windows, so
$\ell\le L(k,\bar p,\chi_K)+L(1,\bar p,\chi_B)+L(1,\bar p,\chi_A)+1/e$, and the stretch ends play with probability
exactly $q$. Prefix: let $\mathcal R$ be the start of the $A$-window; a stretch is the window, then (without a hit) the
relay, of expected length $1/(k\pi)$, and an episode at $v$; it ends play with probability
$\chi_A+(1-\chi_A)\alpha\ge\alpha$.

\emph{WZ.} Counted dates: dates at $u$, at most $(N_P+1)$ periods of at most
$L(1,\bar p,\psi_X)+L(1,\bar p,\psi_Y)+L(k,\bar p,\psi_D/\alpha)$ dates, and $N_P+1\le2+Z/\varpi$. Spells: episodes at
$v$, at most $N_c+1\le2+Z/\alpha$ before the entry cap, each of expected length $1/(e+c)\le1/e$.
Lemma~\ref{poly:lem-spells}.

\emph{WS.} Every date at $v$ is counted by the cap $H\le H_*$. Between two dates at $v$ there is at most one run at
$u$: the return window and at most $J+1\le J_*+1$ periods of the $S$-mode, each of at most
$L(1,\bar p,\chi_1)+L(1,\bar p,\chi_2)+L(k,\bar p,\chi_3)$ dates; a run starts only after a crossing from $v$, so at most
$H$ runs occur. No relay is used, so the bound holds on every play.

The bounds $H\le1+Z/e$ and $J\le1+(H_*+2)Z/\varpi$ use $\lceil y\rceil\le1+y$, $-\log(1-e)\ge e$ and $\log y\le y$.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{lp{8.6cm}l}
leaf of \vthree{} & programs of \vthree{} used & conditions\\ \hline
FAST & \vlab{ax:fast} & F\\
DORMANT & \vlab{ax:fast}; \vlab{ax:anchor}; \vlab{ax:dry-constant-controller}; \vlab{ax:physical-palette} & F, A, PP\\
ANCHOR & \vlab{ax:anchor} & A\\
DRYING & \vlab{ax:anchor} (at $u$, or at an (HC) state $v$); \vlab{ax:dry-receiver-palette};
 \vlab{ax:mobile-transfer}; \vlab{ax:dry-constant-controller}; \vlab{ax:physical-palette} & A, RP, MT, PP\\
CONST & \vlab{ax:anchor}; \vlab{ax:cover} & A, C\\
PARTIAL & \vlab{ax:anchor}; items 1, 2(a), 2(b), 3 of PARTIAL, bound (P.6) & A, WE, WS, WZ\\
COVER & \vlab{ax:cover} & C\\
CYCLE & \vlab{ax:anchor}; \vlab{ax:wet-exact}; \vlab{ax:wet-centered} & A, WE, WZ
\end{tabular}
\caption{The eight leaves of the selector argument and the witness conditions that cover them. The lemma
\vlab{ax:dry-constant-controller} (constant callback with a drying receiver) is not the leaf CONST: its outcomes are A at
$u$, A at $v$ with the roles of $u$ and $v$ exchanged, and PP; this is why condition A is stated for an (HC) state of either
name.}\label{poly:tab-cover}
\end{table}

\subsection{Witnesses for thin comparisons}

\begin{proposition}[witnesses for thin comparisons]\label{poly:prop-thin-witness}
Let $P_{\rm thin}$ be the disjunction of the nine conditions F, A, C, RP, PP, MT, WE, WS, WZ, each with
``allowance at most $\varepsilon$''. (E) For every game $\mathcal G$ of the thin setting with terminal vectors in
$[0,2]^3$ and every $0<\varepsilon\le2$ there are a game $\mathcal G''$ with the same kernel, terminal vectors in
$(0,3]^3$ within $\varepsilon/2$ of those of $\mathcal G$, satisfying (G), and a witness $w$ with
$P_{\rm thin}(\mathcal G'',w,\varepsilon/2)$. (TL) If $P_{\rm thin}(\mathcal G'',w,\varepsilon)$ holds and $\mathcal G''$ has
terminal vectors in $[0,U]^3$, the program of $w$ has in $\mathcal G''$ ordinary regret at most $\varepsilon$ from its
root, the form and (P1) to (P3) of its condition at tolerance $\varepsilon$, honest probability of reaching its elapsed
cap live at most $\varepsilon$ (at most $\zeta\le\varepsilon$ for the six conditions of Section~\ref{poly:sec-six}; in form (F2)
from both roots, Lemma~\ref{poly:lem-F}), and elapsed cap at most $c(w)$.
\end{proposition}
\begin{proof}
(E) Raise every terminal vector by $\varepsilon/4$ and perturb it by less than $\varepsilon/4$ so that (G) holds; (G)
excludes finitely many hyperplanes, and the kernel is unchanged. By Lemma~\ref{poly:lem-selector} the selector
argument of \vthree{} ends at a leaf of Table~\ref{poly:tab-cover}, whose programs have the hypotheses listed above:
for RP, (R1) of \vthree{} yields a calendar by \vthree{}, Lemma \vlab{ax:palette}, as in the proof of
\vlab{ax:dry-receiver-palette}; for PP, Step 1 of the two-venue palette program; for MT, the hypotheses of
\vlab{ax:mobile-transfer}; for WE, the strict and weak cycles and the prefix program of the leaf CYCLE and items 2(a),
2(b) of the leaf PARTIAL (their caps on dates at $v$ are not needed by \vthree{}, Lemma \vlab{ax:wet-exact}); for WS,
item 1 of PARTIAL; for WZ, the centered programs of CYCLE and of PARTIAL item 3 (both satisfy the hypotheses of
\vlab{ax:wet-centered}: $Q=G$, $G_K=D_K\ge m_K(v)$, $m(v)\le T$, (RI$_0$)). Each allowance tends to zero when the
parameters are chosen in the order of \vthree{} for that program, and every clock is finite because
$k,p_c,q_{\rm nav},p,e,\alpha,q,\pi,\varpi,\chi_{\rm rot}$ and $1-\chi_l$ are positive. So parameters with allowance
at most $\varepsilon/2$ exist.
(TL) For F, A, C: Lemmas~\ref{poly:lem-F}, \ref{poly:lem-anchor}, \ref{poly:lem-cover}. For the other six: the gain
bound proved in \vthree{} (RP: (DR.5); PP: Lemma \vlab{ax:physical-palette}(i),(ii); MT: (DR.7); WE: (WD) of Lemma
\vlab{ax:wet-dev} with its slack $\xi$ and its floor, owner, receiver and exposure errors all equal to $0$, whose
hypotheses (W1) to (W4) follow from the conditions of WE exactly as in the proof of \vlab{ax:wet-exact} (values inside
a window lie on the segment between its start and expiry values, which are $\ge G$; the owner equalities give
$R_\iota=W_\iota(h')$; a return enters a mode with quote $Q$), plus the honest loss $Uf$, $f\le\zeta$; WS: (P.6) with
the honest loss $3\Ubar\zeta$; WZ: Lemma \vlab{ax:wet-centered} with the honest loss $Uf$, $f\le3\zeta$), with the
substitutions listed at the head of Section~\ref{poly:sec-six} and with the unrounded score tapes and naming factors of
\vthree{}, is at most the allowance; Lemma~\ref{poly:lem-six-clocks} gives the elapsed cap.
\end{proof}

\section{Polynomial horizon: transfer, compactness and growth}\label{poly:app-compact}

\begin{lemma}[transfer of a fixed controller]\label{poly:lem-transfer}
Let $0<\varepsilon\le1/6$. Let $\mathcal G,\mathcal G''$ be games of the thin setting with the same kernel support, positive
collapsed entries of $\mathcal G$ at least $t$, terminal vectors in $[0,U]^3$ within $\varepsilon$ of each other, and
collapsed entries within $r=\varepsilon t/(c+1)$, where $c$ is the elapsed cap of a fixed controller $\sigma$ which, at a
cap and after a fault, holds the named player (the faulter) $i$ with the stationary products $y^i$ of $\mathcal G''$
while $i$ itself plays a fixed stationary product. Then: (a) the honest payoff vectors of $\sigma$ in $\mathcal G$ and
$\mathcal G''$ differ by at most $16U\varepsilon$ in each coordinate; (b) for every player $j$, the suprema over the
strategies $\sigma'_j$ (which may depend on the full realized history) of $j$'s payoff under $(\sigma'_j,\sigma_{-j})$
in $\mathcal G$ and in $\mathcal G''$ differ by at most $16U\varepsilon$; (c) the honest probabilities of collisions,
fallbacks and of reaching the cap live differ by at most $2\varepsilon$; (d) the form and (P1), (P3) are the same. In
particular the ordinary regret of $\sigma$ from a root in $\mathcal G$ is at most its ordinary regret from that root in
$\mathcal G''$ plus $32U\varepsilon$.
\end{lemma}
\begin{proof}
Call the \emph{stop} the first cap, fault or absorption; it occurs by date $c$ under every strategy. Couple the two
games up to the stop: the same strategies, the same label draws, and Nature's outcomes coupled row by row, with
discrepancy probability at most $\tfrac32r$ per date (three collapsed entries, each within $r$); a deviation is the same
function of the realized history in both games. A discrepancy before the stop has probability at most
$2cr\le2\varepsilon$ under every strategy, which gives (c), and costs at most $2U\varepsilon$ in any payoff. After a stop at
a live state $w$, the two players other than any given player $j$ play stationary products, so $j$'s best continuation
payoff is the value $V^j(w)$ of a finite Markov decision problem with rewards only at absorption. By the proof of
Lemma~\ref{poly:lem-native-cont} (with fixed stationary products of the others; $\delta=r\le t/6$ because
$\varepsilon\le1/6$), $|V^j_{\mathcal G}(w)-V^j_{\mathcal G''}(w)|\le\varepsilon+12Ur/t\le13U\varepsilon$, and the same bound holds
for the honest continuation, which is a stationary Markov chain. Before the stop, absorbed payoffs differ by at most
$\varepsilon$ (prizes). This gives (a). For (b), every strategy of $j$ obtains in $\mathcal G$ at most
$\E_{\mathcal G}[\text{payoff before the stop}+V^j_{\mathcal G}(\text{state at the stop})\one_{\rm live}]$, which by the
coupling is at most the same expression in $\mathcal G''$ plus $2U\varepsilon+\varepsilon+13U\varepsilon$; in $\mathcal G''$
that expression is attained by the strategy that follows $\sigma'_j$ up to the stop and then a stationary best reply.
Exchange the games. (d) holds because the form and (P1), (P3) are properties of the controller and of the support of
the kernel.
\end{proof}

\begin{lemma}[growth of a semialgebraic function]\label{poly:lem-growth}
Let $F:(0,1]\to[0,\infty)$ be semialgebraic and nonincreasing. Then there are $C',D'$ with $F(t)\le C't^{-D'}$ on $(0,1]$.
\end{lemma}
\begin{proof}
The graph of a semialgebraic function of one variable is contained in the zero set of a nonzero polynomial
$P(t,y)=\sum_{k\le d}a_k(t)y^k$ (\hyperlink{cite.bcr1998}{Bochnak et~al.}, \hyperlink{cite.bcr1998}{1998}, Chapter~2). Restricting to an interval $(0,t_1)$ on which the leading
coefficient $a_d$ that does not vanish identically has no zero (it has finitely many zeros), $d\ge1$ there, and
$|a_d(t)|\ge c_0t^m$ for small $t$ by its lowest-order term. Cauchy's bound on the roots of $P(t,\cdot)$ gives
$F(t)\le1+\max_k|a_k(t)/a_d(t)|\le C''t^{-m}$ on $(0,t_1)$, and $F\le F(t_1)$ on $[t_1,1]$.
\end{proof}

\begin{proposition}[polynomial clock for thin comparisons]\label{poly:prop-compact}
There are universal constants $C_{\rm th},D_{\rm th}$ such that, with $C_{\rm tr}=3+32U$, for every game
$\mathcal G$ of the thin setting with terminal vectors in $[0,2]^3$ and positive collapsed entries at least $\kappa$, and
every $0<t\le1/6$, there is a controller of form (F1), (F2) or (F3) with (P1) and (P3), with ordinary regret at most
$C_{\rm tr}t$ from its root (in form (F2) from both roots), honest probabilities of collisions, fallbacks and reaching
its cap live at most $C_{\rm tr}t$ (in form (F2) from both roots),
and elapsed cap at most $C_{\rm th}(t\kappa)^{-D_{\rm th}}$.
\end{proposition}
\begin{proof}
A \emph{stratum} $\Sigma$ is a support pattern of the collapsed kernel together with the thin types of $D_s,D_t$; there are
finitely many. Let $S_\Sigma(t)$ be the set of games of $\Sigma$ with terminal vectors in $[0,2]^3$ and positive collapsed
entries at least $t$; it is compact and semialgebraic. Define
\begin{multline*}
 Q_\Sigma(\mathcal G,w,t):\iff\exists\mathcal G''\in\Sigma\ \bigl[\mathrm{term}(\mathcal G'')\subset[0,U]^3\wedge
 P_{\rm thin}(\mathcal G'',w,t)\wedge\|\mathrm{prize}(\mathcal G)-\mathrm{prize}(\mathcal G'')\|_\infty\le t\\
 \wedge\|P_{\mathcal G}-P_{\mathcal G''}\|_\infty\le t^2/(c(w)+1)\bigr],
\end{multline*}
where $\mathrm{term}(\mathcal G'')$ is the set of terminal vectors of $\mathcal G''$, and
$F_\Sigma(t)=\sup_{\mathcal G\in S_\Sigma(t)}\inf\{c(w):Q_\Sigma(\mathcal G,w,t)\}$ ($F_\Sigma(t)=0$ if $S_\Sigma(t)$ is
empty). Without the existential over
$\mathcal G''$ the function would not be finite: the conditions contain exact equalities in the data (owner equalities,
flow equations, supported equality), so a witness for one game is not a witness for its neighbours.
\emph{Semialgebraic.} The natives are first-order definable (Lemma~\ref{poly:lem-natives}), and so are $S_\Sigma(t)$,
$P_{\rm thin}$ and $c$; by the Tarski--Seidenberg theorem (\hyperlink{cite.bcr1998}{Bochnak et~al.}, \hyperlink{cite.bcr1998}{1998}, Chapter~2) the set $\{(t,T):\forall\mathcal G\in S_\Sigma(t)\ \exists w\
[Q_\Sigma(\mathcal G,w,t)\wedge c(w)\le T]\}$ is semialgebraic, and $F_\Sigma$ is a semialgebraic function.
\emph{Monotone.} For $t<t'$, $S_\Sigma(t')\subseteq S_\Sigma(t)$, and $Q_\Sigma(\mathcal G,w,t)$ implies
$Q_\Sigma(\mathcal G,w,t')$, since every condition involving the tolerance is an upper bound. So $F_\Sigma$ is nonincreasing.
\emph{Finite.} For $\mathcal G\in S_\Sigma(t)$, Proposition~\ref{poly:prop-thin-witness}(E) gives $\mathcal G''_{\mathcal G}$
and $w_{\mathcal G}$ with $P_{\rm thin}(\mathcal G''_{\mathcal G},w_{\mathcal G},t/2)$ (its terminal vectors lie in
$(0,2+t/2]^3\subset[0,U]^3$). The set of games of $\Sigma$ with terminal vectors at distance less than $t/2$ from those
of $\mathcal G$ and kernel at distance less than $t^2/(c(w_{\mathcal G})+1)$ from that of $\mathcal G$ is relatively open, and $Q_\Sigma(\cdot,w_{\mathcal G},t)$ holds on it. A finite subcover of the compact set $S_\Sigma(t)$
gives $F_\Sigma(t)<\infty$.
\emph{Growth.} Lemma~\ref{poly:lem-growth} gives $F_\Sigma(t)\le C_\Sigma t^{-D_\Sigma}$.
\emph{Conclusion.} Let $t'=\min(t,\kappa)\ge t\kappa$; then $\mathcal G\in S_\Sigma(t')$, and some $w$ with
$c(w)\le F_\Sigma(t')+1$ and $Q_\Sigma(\mathcal G,w,t')$ exists. By Proposition~\ref{poly:prop-thin-witness}(TL) and
Lemma~\ref{poly:lem-transfer} with $\varepsilon=t'$ the controller of $w$ has the stated properties in $\mathcal G$: a regret changes by at most twice
$16Ut'$, and the probabilities by at most $2t'$. Take the maxima over the strata.
\end{proof}

\section{Polynomial horizon: the de-retraction}\label{poly:app-deretract}

\begin{proposition}[de-retraction]\label{poly:prop-deretract}
Assume the hypotheses of Lemma~\ref{poly:lem-unique} at both hosts, and that $\Comp_s,\Comp_t$ are thin. Let $\sigma$ be a
profile of the thin comparison $G'$ given by Proposition~\ref{poly:prop-compact}, with ordinary regret sum at most $r_{\rm th}$
from its root (and from both roots in form (F2)), honest probabilities of collisions, fallbacks and of being live at its cap
$N_{\rm th}$ at most $\varepsilon_c$. Put $E_2=\delta_H+\varepsilon_c+r_{\rm th}+\lambda N_{\rm th}$ and assume $8\varepsilon_c+4E_2/\hst\le1$,
$\rho_{\rm F2}:=16E_2/(3\hst)<\ntr^3/8$ and $\gamma_{\rm F2}:=8E_2/(3\hst)+M\varepsilon_c+r_{\rm th}+6M\ntr\le s\nst^2/8$. Then a
contradiction follows.
\end{proposition}
\begin{proof}
\emph{(i) Mass from a root $w_0$ at which $\sigma$ has regret sum at most $r_{\rm th}$.} Lemma~\ref{poly:lem-mass} with
$n=N_{\rm th}$, $H_{w_0}(B(h_0))\ge\Hmin$ and every mark equal to $b$, whose barrier value at either actual successor is at
most $\Hmin+\delta_H$, gives $\Hmin\le p_{\rm M}(\Hmin+\delta_H)+3\tau p_{\rm T}+E_2-\delta_H$. With $p_{\rm T}\le1-p_{\rm M}$ and
$3\tau=\hst/4$: $p_{\rm T}\le1-p_{\rm M}\le4E_2/(3\hst)$. The term $p_{\rm M}\delta_H$ is the correction needed because the
common quote is only $\delta_H$-minimal.
\emph{Form (F1).} Before a fallback every honest row is in $\Comp_u$ or a mono, except at collisions; monos are true rows, and
rows of $\Comp_u$ are unmarked. So $p_{\rm M}\le3\varepsilon_c$ (collisions, fallbacks, and the cap reached live before $N_{\rm th}$), contrary to
$p_{\rm M}\ge1-4E_2/(3\hst)>3\varepsilon_c$.
\emph{(ii) A nominated product.} In form (F3) with receiver $v=u_0$, the marked mass at the source is at most $2\varepsilon_c$, and
$y_v$ is played at every honest date at $v$ before a fallback (P1); with $Q_v$ the expected number of such dates,
$a(y_v)Q_v\le p_{\rm T}$ and $f(y_v)Q_v\ge p_{\rm M}-2\varepsilon_c$, where $a(y)$ and $f(y)$ are the probabilities of a true row and
of a marked row under $y$. Put $w=v$. In form (F2), from the original root $u_0$, $\sum_wa(y_w)Q_w\le p_{\rm T}(u_0)$ and
$\sum_wf(y_w)Q_w\ge p_{\rm M}(u_0)-\varepsilon_c$; choose $w$ with $f(y_w)Q_w\ge\tfrac12(p_{\rm M}(u_0)-\varepsilon_c)$. Put $x=4E_2/(3\hst)$,
so that $p_{\rm T}\le x$ and $p_{\rm M}\ge1-x$. The hypothesis gives $2\varepsilon_c\le(1-3x)/4$, hence
$x+2\varepsilon_c\le\tfrac14+\tfrac x4\le\tfrac34$ and $x+\varepsilon_c\le\tfrac18+\tfrac58x\le\tfrac12$; so
$f(y_v)Q_v\ge p_{\rm M}-2\varepsilon_c\ge\tfrac14$ in (F3) and $f(y_w)Q_w\ge\tfrac12(p_{\rm M}-\varepsilon_c)\ge\tfrac14$ in (F2).
In both cases $f(y_w)>0$ and $a(y_w)\le4x\,f(y_w)=\rho_{\rm F2}f(y_w)$, a property of the product $y_w$ only.
\emph{(iii) The rerun at the nominated root.} By (P3) the same program is played from the root $w$ (in (F3) it starts there),
plays $y_w$ on its first date, and has regret sum at most $r_{\rm th}$ from $w$. By (i) at $w_0=w$, the honest payoff satisfies
$F_i(w)\le(1+\tau)p_{\rm T}(w)+b_i+M\varepsilon_c\le b_i+8E_2/(3\hst)+M\varepsilon_c$ (a mark pays $b$ exactly, Never pays $0$).
The envelope at the root dominates the literal score of every first-date label, which is the expectation over
$y_{w,-i}$ of a function of the first row with values in $[0,M]$; so every label $a_i$ scores at most
$F_i(w)+r_{\rm th}$ against $y_{w,-i}$.
\emph{(iv) Trim and contradiction.} Let $a^*$ be a marked row with $y_w(a^*)\ge f(y_w)/8$; keep its labels and every label of
probability at least $\ntr$, and let $\tilde y_w$ be the product on the kept rectangle as in Lemma~\ref{poly:lem-crosses}. Every
kept row has probability at least $\ntr^3f(y_w)/8>a(y_w)$, so the kept rectangle is dry (a wet row of $G$ is a true row of
$G'$ with probability one of true absorption); it contains the marked dry row $a^*$, so it is disjoint from $\Comp_w$ and
every unilateral row against it lies outside $\Comp_w$ (Lemma~\ref{poly:lem-unique}(D)). Such a row is a true row or a
marked dry row, so its first-row payoff is exactly $\varphi^\tau_i$. The peers move by total variation at most $2\ntr$, so
$\varphi^0_i(a_i,\tilde y_{w,-i})\le\varphi^\tau_i(a_i,\tilde y_{w,-i})\le b_i+\gamma_{\rm F2}\le b_i+s\nst^2/8$. By
Lemma~\ref{poly:lem-unique}(A) $\tilde y_w$ is a dry Nash equilibrium of $\varphi^0$ at $w$, so it lies in
$\Delta(\Comp_w)$ by (C), contrary to its support being disjoint from $\Comp_w$. No conditional law at late histories is
used: only the first date from the nominated root.
\end{proof}

\section{Polynomial horizon: the parameter order and the assembly}\label{poly:app-order}

Fix $\varepsilon\in(0,1)$ and $\kappa\in(0,1]$; $M=2$, $U=3$. The parameters are defined in the following order; each is a
universal constant times a power of earlier ones, except the clocks, which are polynomial by
Theorem~\ref{poly:thm-onelive} and Proposition~\ref{poly:prop-compact}.
\begin{enumerate}
\item $\varepsilon'=\varepsilon\kappa/8$, $N_L=\lceil\kappa^{-1}\log(4/\varepsilon)\rceil\le1+4/(\kappa\varepsilon)$,
  $\varepsilon_1=\varepsilon'/2$.
\item $\rho=(\varepsilon_1/41)^4$, $\delta_0=\rho/12$, $\hst=\rho/2$, $K=9C_\varphi\delta_0^{-2}$.
\item $\tau=\xi=\hst/12$.
\item $s=\hst/(24K(M+1))$; then $s\le\hst/72$, $s\le\tau$ and $K(M+1)s=\hst/24$.
\item $\nu_1=\tfrac12$, $\nu_{j+1}=s\nu_j^2/(16M)$, $\nst=\nu_5$; $\nu_c=s/(12M)$; $\qdry=\kappa(\nu_c/2)^3$.
\item $p=\min\{s/(48M),\ \hst\nst^3/(96KM^2)\}$; $\delta_{\rm off}=\hst s\nst^3/1000$.
\item $\gamma_0=s\nst^2/16$, $\beta_1=\gamma_0/(2M)$, $\beta_2=\gamma_0/2$; $\ntr=s\nst^2/(96M)$, so that $6M\ntr=s\nst^2/16$.
\item $\bar\delta_H=\min\{\hst^2/(2304(M+1)^2K),\ \hst\ntr^3/1000\}$.
\item $\eo=\hst\bar\delta_H/(60K)$; the floor $\zeta_f=\eo^2/16$ and the one-live tolerance $\varepsilon_S=\eo^3/384$, with
  clock $n_S=C_1(\varepsilon_S\kappa)^{-D_1}$; the thin tolerance $t_{\rm th}=\eo/(3C_{\rm tr})$ with clock
  $N_{\rm th}=C_{\rm th}(t_{\rm th}\kappa)^{-D_{\rm th}}$; the square tolerance $\varepsilon_q=\varepsilon_1/4$ with clock
  $n_q=C_1(\varepsilon_q\kappa)^{-D_1}$.
\item $\lambda=\min\{\eo/n_S,\ \eo/N_{\rm th},\ \hst s\nst^3/1000,\ \hst\qdry\nst^3p^3/16\}$.
\item $H=\lceil1/\lambda\rceil$, $\Delta=\rho/(3(2H+1))$, $L=H+1$, $B=(6\rho)^{-1/4}$, and $N_c$ of
  Proposition~\ref{poly:prop-compiler}.
\item $N_1=\max\{N_c,\ \lceil1/\varepsilon_q\rceil+4,\ \lceil(n_q+1)/(\kappa\varepsilon_q^3)\rceil+2n_q+8\}$.
\end{enumerate}

\paragraph{Checks.} We verify each inequality used, in the order of the proof.
\emph{Compiler} (Proposition~\ref{poly:prop-compiler}): $\rho\le1/6$, $41\rho^{1/4}=\varepsilon_1$, and $N_c\le N_1$.
\emph{One-live profiles} (Lemma~\ref{poly:lem-oneprofile}): the regret sum is $r\le9\varepsilon_S+3\zeta_f\le\eo^2/4$, so
$\sqrt r\le\eo/2\le\varepsilon_1$ and the Never alternative of Lemma~\ref{poly:lem-never} gives an $(\varepsilon_1,4)$-controller,
excluded by the negation; hence the Never probability is at most $\sqrt r$, and the probability of being live at $n_S$ is
$\pi\le6\varepsilon_S/\zeta_f+\sqrt r\le\eo/4+\eo/2\le\eo$. Also $\lambda n_S\le\eo$.
\emph{Common quote} (Lemma~\ref{poly:lem-quote}): $E_1=r+\pi+\lambda n_S\le3\eo$ and $p_{\rm T}\le8E_1/(3\hst)$, so
$\delta_H\le3E_1+K(16E_1/(3\hst)+3E_1)\le6KE_1/\hst\le18K\eo/\hst=0.3\bar\delta_H$, using $3+3K\le K/(2\hst)$.
\emph{Derivative room}: $\delta_H\le\bar\delta_H\le K(\tau/2)^2$ since $K\ge1$.
\emph{Alignment} (Lemma~\ref{poly:lem-align}) and \emph{crosses} (Lemma~\ref{poly:lem-crosses}): $E\le3\eo+\delta_H\le0.31\bar\delta_H
\le0.31\hst\ntr^3/1000$, so $8E/(3\hst)<\ntr^3/8<\nu_c^3/8$; $p_E+\pi\le\ntr^3$, and $(p_E+\pi)(1+1/\beta_1)+r/\beta_2\le
\ntr^3+\ntr^2+\ntr^3\le\tfrac12$ because $\ntr<\beta_1,\beta_2$; and $2(\gamma_0+3M\nu_c)=2\gamma_0+s/2<s$. For
Lemma~\ref{poly:lem-crosses}, $\gamma_0+6M\ntr=s\nst^2/8$.
\emph{Stage} (Lemma~\ref{poly:lem-stage}): $e_{\rm st}=\tfrac4{3\hst}(\delta_H+\lambda+3\delta_{\rm off})\le\tfrac4{3\hst}\cdot
\tfrac{5\hst s\nst^3}{1000}\le s\nst^3/32\le\tau\nst^3/12$; $\delta_{\rm off}\le\tau\nst^2/6$; $s\le\tau$.
\emph{Exposure} (Lemma~\ref{poly:lem-exposure}) at every $\nu=\nu_j$: $p\le s/(4M)$; $\gamma+3p\le s$ and $\gamma\le s\nu^2/4$
for every looseness used ($\gamma\le s\nu_j^2/4$ in Lemma~\ref{poly:lem-unique}); $A_H+s\le\hst/8+\hst/24+\hst/72=13\hst/72$;
$6KM^2p/\nu^3\le\hst/16$; $2\lambda/(\qdry\nu^3p^3)\le\hst/8$; total below $\hst/2$.
\emph{Uniqueness} (Lemma~\ref{poly:lem-unique}): $e_{\rm st}\le s\nst^3/32$; $\delta_{\rm off}\le\min\{s\nst^2/16,\nst^2\hst/8\}$;
$s\le\hst/8$.
\emph{Square} (Proposition~\ref{poly:prop-square}): $4\varepsilon_q=\varepsilon_1$, and both of its horizons are at most $N_1$.
\emph{De-retraction} (Proposition~\ref{poly:prop-deretract}): the regret sum $r_{\rm th}\le3C_{\rm tr}t_{\rm th}=\eo$,
$\varepsilon_c\le C_{\rm tr}t_{\rm th}\le\eo$, and
$\lambda N_{\rm th}\le\eo$, so $E_2\le0.3\bar\delta_H+3\eo\le0.31\hst\ntr^3/1000$; then $\rho_{\rm F2}<\ntr^3/8$,
$8E_2/(3\hst)+M\varepsilon_c+r_{\rm th}\le s\nst^2/16$, so $\gamma_{\rm F2}\le s\nst^2/8$, and $8\varepsilon_c+4E_2/\hst\le1$
because $\varepsilon_c\le\eo$ and $4E_2/\hst<10^{-3}$.
\emph{Polynomial size.} Each item is a universal constant times a power of $\varepsilon_1$, of $\kappa$, or of a clock; the clocks
are polynomial in $(\varepsilon_1\kappa)^{-1}$. So $N_1\le C(\varepsilon'\kappa)^{-D}$ for universal $C,D$.

\paragraph{Proof of Theorem~\ref{poly:thm-main}.}
Let $G_0$ be a game of the class and $0<\varepsilon<1$. Apply Proposition~\ref{poly:prop-layers} with the controllers of
Proposition~\ref{poly:prop-normalized} at target $\eta=\varepsilon'=\varepsilon\kappa/8$ in each layer game $G_k$ and depth
$N_L$. Since $(1-\kappa)^{N_L}\le e^{-\kappa N_L}\le\varepsilon/4$, the layered controller has ordinary regret at most
$\varepsilon/8+\varepsilon/4$ and honest deficit at most $3\varepsilon/8$ at every $n\ge C_N(\varepsilon'\kappa)^{-D_N}$, and size
at most $1+2N_LC_N(\varepsilon'\kappa)^{-D_N}$. This gives (i), and Lemma~\ref{poly:lem-uniform} gives (ii) with gain at most
$3\varepsilon/8+3\varepsilon/8<\varepsilon$. Both the size and the horizon are at most $C(\varepsilon\kappa)^{-D}$.
\qed

\section{Results of version 1.3 used in the polynomial horizon proof}\label{poly:app-v13}

Version 1.3 (\hyperlink{cite.atashbarv13}{Atashbar}, \hyperlink{cite.atashbarv13}{2026a}) is cited by the labels of its archived source. ``Proved in \vthree{}'' marks results whose
proofs we use unchanged.

\begin{itemize}
\item \emph{Terms} (Section \vlab{sec:terms}). A row is \emph{dry} if it never absorbs and \emph{wet} otherwise. A
  \emph{chart} at $u$ is a product $x$, a parent quote $b\in\NB(u)$ and child prices $y(a,w)\in\NB(w)$ with the guard
  $b_i\ge\E_{x_{-i}}[g_i+P_{\rm live}y_i]$ for every label; its debt is the sum of the guard slacks at $x$. A
  \emph{comparison game} replaces some live outcomes by absorption with a \emph{mark} (a vector in the native box of the
  actual successor) and may add a nonnegative \emph{bonus} to true absorption; the \emph{envelope} $B_i(h)$ is player
  $i$'s best conditional payoff against the others' profile, and the honest payoff is $F_i(h)$.
\item \emph{Comparison envelopes} (\vlab{lem:env}). Hypotheses: a comparison game with marks in the native boxes of the
  actual successors and bonuses in $[0,\frac12]^3$, so that prizes plus bonuses lie in $[0,M]^3$. Conclusion: $B(h)\in\NB(w)$ at every live history at $w$. Reason: a player
  can always secure its native from the current state, and marks are at least natives. Used in
  Lemmas~\ref{poly:lem-mass}, \ref{poly:lem-never}, \ref{poly:lem-quote} and~\ref{poly:lem-align}.
\item \emph{Regret identity} (\vlab{eq:regret}). $\sum_iB_i(h_0)-F_i(h_0)=\E\sum_n\sum_iD_i(h_n)+\E[\one_{\rm Never}\sum_iB_i(\infty)]$
  with nonnegative local Bellman slacks $D_i$. Used in Lemmas~\ref{poly:lem-mass} and~\ref{poly:lem-never}.
\item \emph{Wet layers} (Section \vlab{sec:layers}): the layered construction, used with the estimates of
  Proposition~\ref{poly:prop-layers}.
\item \emph{Never exclusion} (\vlab{lem:never}), Steps 1 to 3 (L\'evy's conditional Borel--Cantelli lemma along one play):
  used in Lemma~\ref{poly:lem-never} without the gap hypothesis and without positivity of prizes.
\item \emph{Frozen game and native validity} (Section \vlab{sec:components}, frozen-game paragraph); \emph{items (a) to (d)
  and (f)} of the same section: restated with proofs in Lemmas~\ref{poly:lem-stage} and~\ref{poly:lem-unique}; the index
  facts (\hyperlink{cite.gps1993}{Gul et~al.}, \hyperlink{cite.gps1993}{1993}; \hyperlink{cite.ritzberger1994}{Ritzberger}, \hyperlink{cite.ritzberger1994}{1994}; \hyperlink{cite.govindanwilson}{Govindan and Wilson}, \hyperlink{cite.govindanwilson}{1997}) as in item (e).
\item \emph{A dry square} and \emph{Vertices and edges} (Section \vlab{sec:finish}): restated in
  Proposition~\ref{poly:prop-square} and Step~7.
\item \emph{First-entry splice} (\vlab{ax:splice}). If $\sigma^u$ has terminal-payoff regret at most $\varepsilon$ from $u$
  with honest payoff $\mathbf v^u$, and $\sigma^v$ has terminal-payoff regret at most $\varepsilon$ in the one-live game $G_v$
  in which every move to $u$ ends with $\mathbf v^u$, then ``$\sigma^v$ until the first arrival at $u$, then $\sigma^u$
  afresh'' has regret at most $2\varepsilon$ from $v$. Proof: before the arrival a deviation is a strategy of $G_v$; after
  it, conditionally on the history, it is a deviation from $\sigma^u$ started at $u$. Proved in \vthree{}; used in
  Lemma~\ref{poly:lem-splice}.
\item \emph{Comparison with pending values} (\vlab{ax:device}). Let $\sigma$ be a public controller with approved labels
  (containing the supported ones), cutoff histories $\mathcal E$ and a naming map $\iota$ on $\mathcal E$; after the first
  unapproved label (a \emph{fault}) the row is executed and the owner is held to its native at the actual successor; at a
  cutoff the named player is held to its native at the current state. Let $P_i(h)\in[0,\Pbar]$ be given at every healthy
  live history, and put $\varepsilon_i(h,a)=\E[M_i\one_{\rm term}+P_i(h')\one_{\rm alive}\mid h,a]-P_i(h)$ for approved
  $a$. If (a) for every strategy of $i$ and every $n$ the expected signed sum of $\varepsilon_i$ over the healthy dates
  before $n$ is at most $\varepsilon_{\rm exc}$; (b) every fault of $i$ at $h$ has
  $\E[M_i\one_{\rm term}+m_i(w)\one_{\rm alive}\mid h,a]\le P_i(h)+e_{\rm fault}$; and (c) $m_i(w)\le P_i(h)+e_{\rm cap}$
  at every cutoff $h$ at $w$, then $\E_{\tau_i,\sigma_{-i}}M_i\le P_i(h_0)+\varepsilon_{\rm exc}+e_{\rm fault}+e_{\rm cap}
  +\Pbar\,\Pp_{\tau_i,\sigma_{-i}}(\text{cutoff reached and }\iota\ne i)$, where $\Pbar$ is the largest terminal payoff
  (the proof charges $\Pbar\le P_i+\Pbar$ at a wrong name). With exact caps the native tolerance of \vthree{} is $0$.
  Proved in \vthree{}; used in Proposition~\ref{poly:prop-compiler} and in the witness programs.
\item \emph{Naming rule on a finite tree} (\vlab{ax:naming-tree}). Let $E$ be a set of healthy histories of length at
  most $N_E$, none a prefix of another, $p=\Pp_\sigma(E)>0$, and $\pi(x)=\Pp_\sigma(E\mid x)$ for a prefix $x$ of reveals
  (labels of players $1,2,3$, then Nature, within a date). Each player and Nature carries a factor, multiplied at each
  of its reveals $r$ by $\pi(xr)/\pi(x)$, frozen once a label of honest probability zero occurs. On $E$ name the owner of
  the first label of honest probability zero, if any; otherwise a player of largest factor, or player $1$ if Nature's
  factor is larger than all three. Then for every $i$ and $\tau_i$, $\Pp_{\tau_i,\sigma_{-i}}(E,\ \iota\ne i)\le3p^{1/4}$.
  Proof: on $E$ the four factors multiply to $1/p$; the factor of $j\ne i$ and Nature's are nonnegative martingales of
  mean one under $(\tau_i,\sigma_{-i})$; Ville's inequality and a union bound. Proved in \vthree{}; used in
  Lemma~\ref{poly:lem-naming} and in the witness programs.
\item \emph{Supermartingale bound} (\vlab{ax:supermart}) and \emph{natives at an (HC) state} (\vlab{ax:natHC}): restated in
  the proofs of Lemmas~\ref{poly:lem-F}, \ref{poly:lem-anchor} and~\ref{poly:lem-cover}.
\item \emph{Thin comparison selector} (\vlab{lem:thin}) and the selector argument of Appendix A (\vlab{sec:selector},
  \vlab{ax:map}, \vlab{ax:limits}, \vlab{ax:inner}, \vlab{ax:cluster}, \vlab{ax:tree}, \vlab{ax:exhaustive}, and the leaf
  programs of Table~\ref{poly:tab-cover} with their bounds (DR.5), (DR.7), (P.6), (WD) and \vlab{ax:wet-centered}, together
  with \vlab{ax:palette} and \vlab{ax:wet-dev}). Proved in
  \vthree{}; stated in Lemma~\ref{poly:lem-selector}, Appendix~\ref{poly:app-thin} and, for \vlab{ax:palette} and
  \vlab{ax:wet-dev}, the next two items.
\item \emph{Palette} (\vlab{ax:palette}). Let $W\in\R^3$, let $R^1,\dots,R^n$ be marks with owners $o(j)$ and
  $R^j_{o(j)}=W_{o(j)}$, and let $\pi_j\ge0$ be weights with $\sum_j\pi_j>0$ and $\sum_j\pi_j(R^j-W)\ge0$
  coordinatewise. Put $v^j=R^j-W$. A column $j$ with $\pi_j>0$ whose two coordinates other than $o(j)$ have opposite
  strict signs is a \emph{transfer}: an edge from the player $h_j$ with $v^j_{h_j}<0$ to the player $f_j$ with
  $v^j_{f_j}>0$, with gain $\gamma_j=v^j_{f_j}/|v^j_{h_j}|$. Then either some $R^j$ with $\pi_j>0$ satisfies $R^j\ge W$,
  or the graph of the transfers has a cycle whose gains have product at least $1$; every cycle of length $2$ consists
  of two columns with the same owner. Proved in \vthree{}; used, as in the proof of \vlab{ax:dry-receiver-palette}, to
  obtain the calendar of condition RP in the proof of Proposition~\ref{poly:prop-thin-witness}(E).
\item \emph{Wet phase programs} (\vlab{ax:wet-dev}), in the case used here (all error terms zero). For an (HC) source
  $u$ and a product $x$ at $v$, a \emph{wet phase program} is a public controller in which every mode at $u$ is a date
  of a window or of a relay (its owner is active, the two others play their $h$-labels), every date at $v$ uses $x$, a hold at $v$ keeps the mode, a
  crossing from $v$ enters a mode at $u$ that depends only on the current mode, and honest play without caps is
  absorbed with probability one. Its approved labels are the supported labels at $u$ and every label at $v$; faults,
  caps and naming are as in the paragraph \emph{Clocks} of Appendix~\ref{poly:app-thin}. Let $W(h)$ be the honest value
  without caps at a healthy history $h$ (the pending quote), and let $G,Q,T\in\R^3$. Assume: (W1) $W(h)\ge G$ at every
  healthy history at $u$, and $m_K(v)\le G_K$; (W2) at every date of a window or relay with active player $\iota$,
  $R_\iota=W_\iota(h')$, where $R$ is the value of a hit and $h'$ the history after the date without a hit; (W3)
  $\mathrm{RI}(x,Q,T)$ holds, every mode entered by a crossing from $v$ has pending quote $Q$, and $m(v)\le T$. Then
  for every player $i$, every healthy root $h_0$ and every strategy $\tau_i$,
  $\E_{\tau_i,\sigma_{-i}}M_i\le W_i(h_0)+\Pbar\bar p+2\Pbar\sqrt f$, where $M_i$ is $i$'s payoff ($0$ on Never), $\bar p$
  is the mesh and $f$ the honest probability of reaching a cap; and the honest payoff from $h_0$ lies within $\Pbar f$
  of $W(h_0)$. This is (WD) of \vthree{} with $\xi=\varepsilon_c=\varepsilon_o=\varepsilon_r=\Lambda=0$ and exact
  caps; its hypothesis (W4) holds with $\Lambda=0$ by (W2). With the naming rule \vlab{ax:naming-tree} the term
  $2\Pbar\sqrt f$ becomes $3\Pbar f^{1/4}$. Proved in \vthree{}; used for condition WE in
  Proposition~\ref{poly:prop-thin-witness}(TL).
\item \emph{Natives and the ledgers of the selector argument} (\vlab{ax:mbeta}, \vlab{ax:natHC}, \vlab{ax:ledger},
  \vlab{ax:recv}, \vlab{ax:native-limit}) and the leaf DRYING (with Remark~\ref{poly:rem-drying}). Statements:
  the discounted native $m^\beta$ is the fixed point of the discounted min-max operator, $0\le m^\beta\le m$ and
  $m^\beta\to m$ as $\beta\uparrow1$; at a declaring (HC) source the value is a mixture of the two $h$-monos and the
  receiver value up to errors $O(s_0)$, with explicit guards and pins; the receiver value satisfies
  $T=\alpha D+(1-\alpha)Q$ with $\alpha=(d+\beta e_v)/(d+\beta L_v)\ge e_v$; limits of values dominate the
  natives. They are used only inside the proof of Lemma~\ref{poly:lem-selector}, for one fixed game; no rate of
  convergence is used. Their limit forms appear in the witness conditions as the receiver predicate, the
  inequalities $T\ge m(v)$ and $W\ge m(\cdot)$, and the term $a_{\rm nat}$ of condition F. Proved in \vthree{}.
\item \emph{Monitoring} (\vlab{ax:monitor}) and \emph{gain of a tested player} (\vlab{ax:monitor-gain}). If player $j$
  draws its label at predictable tested dates from a law $x_n$ known given the public past, $|f_n|\le b_n$ with
  $\sum b_n^2\le\mathcal V$ surely, $\xi_n=f_n(a_{j,n})-\E_{x_n}f_n$, and an alarm is raised when $\sum_{k\le n}\xi_k\ge
  \vartheta$, then an honest $j$ is alarmed with probability at most $\exp(-\vartheta^2/(8\mathcal V))$ whatever the
  others do; if $j$'s one-date excess at a tested date equals $\xi_n$ up to $\varepsilon_n$ and an alarmed $j$ is held to a
  native at most its pending value, $j$'s total excess from tested dates is at most $\vartheta+2\bar b+\E\sum\varepsilon_n$
  with $\bar b\ge b_n$, and the alarm raises another player's payoff by at most $\Pbar\exp(-\vartheta^2/(8\mathcal V))$.
  Proved in \vthree{}; used, with unrounded score tapes, in the conditions RP, PP and MT.
\end{itemize}

\providecommand{\supp}{\operatorname{supp}}

\section{Proofs for Section~\ref{ol:sec}}\label{ol:app}\label{qd:app}

Subsections~\ref{ol:app-tools} to~\ref{qd:app-module} prove Proposition~\ref{qd:prop-module} and Theorem~\ref{ol:thm}
(one live state); Subsections~\ref{qd:app-moves} and~\ref{qd:app-thm} prove Proposition~\ref{qd:prop-moves} and
Theorem~\ref{qd:thm}. In Subsections~\ref{ol:app-tools} to~\ref{qd:app-module}, $G$ is a game of the class $\mathcal C_1(R)$ of
Appendix~\ref{poly:app-onelive}, and we use its notation: rows $a\in\{0,1\}^3$, absorption probabilities $e(a)$, prizes
$r(a)\in[0,R]^3$, $g=e\,r$, the multilinear extensions $e(x)$ and $g(x)$ to products $x$, $u(x)=g(x)/e(x)$ when $e(x)>0$,
the natives $m_i\in[0,R]$ with their minimizing peer products $y^{(i)}$. The number $\kappa_0\in(0,1]$ is a lower bound
for the positive absorption probabilities of the rows: $e(a)\ge\kappa_0$ for every row $a$ with $e(a)>0$ (if every row has
$e(a)=0$, any $\kappa_0\in(0,1]$ will do). The number $\kappa_0(G)$ of Section~\ref{sep:sec-games}, the least positive absorption probability (with $\kappa_0(G)=1$ if every row has $e(a)=0$), is such a number, and so
is $\kappa(G)\le\kappa_0(G)$. No statement below depends on the prizes except through $R$. A product is written $x=(x_1,x_2,x_3)$, where $x_i$ is a
probability vector on $\{0,1\}$, and $\supp x_i$ is the set of labels to which $x_i$ gives positive probability; a row is
the product of three point masses. For a player $i$, a label $b$ and a product $x$ we write $e(b,x_{-i})$ and
$g(b,x_{-i})$ for the values at the product in which $i$ plays $b$ and the others play $x_{-i}$. A row $a$ is \emph{dry}
if $e(a)=0$ and \emph{wet} if $e(a)>0$. For a row $a$ and a nonempty set $S$ of players, $a^S$ is the row in which the
players of $S$ play the label other than their label in $a$ and the others keep theirs; $a^{(i)}=a^{\{i\}}$ is the
\emph{neighbour} of $a$ in direction $i$. A \emph{dry edge} is a pair $\{a,a^{(i)}\}$ of dry rows. Payoffs, horizons and
regrets are those of Section~\ref{sep:sec-payoffs}: $\tau$ is the number of unpaid rounds, $X_i$ the terminal payoff
($0$ if play is never absorbed), $\gamma^i_n(\sigma)=\E_\sigma[X_i(1-\tau/n)^+]$ and $\gamma^i(\sigma)=\E_\sigma X_i$.
Two facts from Appendix~\ref{poly:app-onelive} and Lemma~\ref{poly:lem-natives} are used repeatedly: $m_i=\lim_kT_i^k0$,
where $T_iz=\min_y\max_b[g_i(b,y)+(1-e(b,y))z]$ is monotone in $z$, the minimum running over products $y$ of the two
peers; and if the peers play $y^{(i)}$ at every date, then $g_i(b,y^{(i)})+(1-e(b,y^{(i)}))m_i\le m_i$ for both labels $b$
of $i$.

\subsection{Stationary products with naming}\label{ol:app-tools}

\begin{definition}\label{ol:def-naming}
For a product $x$, the profile $\sigma[x]$ is given by the following public controller with four modes: an initial mode
and one mode ``$i$ named'' for each player $i$. In the initial mode every player draws its label from $x$, independently.
If at a date of the initial mode play is not absorbed and some player $i$ played a label outside $\supp x_i$, the
controller passes to the mode ``$i$ named'' (for the smallest such $i$). In the mode ``$i$ named'' the two other players
play $y^{(i)}$ at every date and $i$ plays the label $0$.
\end{definition}

In honest play every label lies in the support of its player's prescription, so nobody is named, and the profile repeats
$x$. When a single player $i$ deviates, only $i$ can play a label outside its support, so only $i$ can be named.

\begin{lemma}[ledger]\label{ol:lem-ledger}
Let $x$ be a product, $\sigma=\sigma[x]$, and $U=u(x)$ if $e(x)>0$, $U=0$ if $e(x)=0$.
\begin{itemize}
\item[(a)] $\gamma(\sigma)=U$, $\E_\sigma\tau=1/e(x)$, and $0\le\gamma^i(\sigma)-\gamma^i_n(\sigma)\le R/(e(x)n)$ for every $i$
  and $n\ge1$ (when $e(x)=0$ nothing is ever absorbed, $\gamma(\sigma)=\gamma_n(\sigma)=U=0$ and $\E_\sigma\tau=\infty$; the bound $R/(e(x)n)$ is then read as $0$).
\item[(b)] Let $i$ be a player and $c_i,d_i\ge0$ numbers such that
\begin{align}
 g_i(b,x_{-i})-e(b,x_{-i})\,U_i&\le c_i\,e(b,x_{-i})&&\text{for every }b\in\supp x_i,\label{ol:L1}\\
 g_i(b,x_{-i})+(1-e(b,x_{-i}))\,m_i-U_i&\le d_i&&\text{for every }b\notin\supp x_i.\label{ol:L2}
\end{align}
Then every strategy $s_i$ of $i$, which may use the whole history, satisfies
$\gamma^i(s_i,\sigma_{-i})\le U_i+c_i+d_i$, and for every $n\ge1$,
$\gamma^i_n(s_i,\sigma_{-i})\le\gamma^i_n(\sigma)+c_i+d_i+R/(e(x)n)$.
\item[(c)] More generally, let $Q_i\in[0,R]$ be any number (a \emph{quote} for $i$) and suppose that~\eqref{ol:L1}
  and~\eqref{ol:L2} hold with $Q_i$ in place of $U_i$. Then every strategy $s_i$ of $i$ satisfies
  $\gamma^i(s_i,\sigma_{-i})\le Q_i+c_i+d_i$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) In honest play each date is absorbed with probability $e(x)$, independently of the past, and an absorbed date pays
the conditional mean prize $u(x)$; so $\tau$ is geometric with mean $1/e(x)$ and $\gamma(\sigma)=u(x)$. By
Lemma~\ref{sep:lem-identity}, $\gamma^i(\sigma)-\gamma^i_n(\sigma)=\E_\sigma[X_i\min(n,\tau)]/n\le R\,\E_\sigma\tau/n$. If
$e(x)=0$ nothing is ever absorbed and all payoffs are $0$.

(b) Fix $s_i$. Let $D_t$ be the event that play is live at date $t$ and nobody has been named before date $t$, and $N_t$
the event that play is live at date $t$ and $i$ has been named. Put
$Y_t=X_i\one\{\tau\le t\}+U_i\one_{D_t}+m_i\one_{N_t}$. Given the history up to date $t$ and $i$'s label $b$ at date $t$, the
peers draw their labels independently of $b$. On $D_t$, if $b\in\supp x_i$, then $\E[Y_{t+1}-Y_t]=g_i(b,x_{-i})+
(1-e(b,x_{-i}))U_i-U_i$, which is at most $c_i\,e(b,x_{-i})$ by~\eqref{ol:L1}; here $e(b,x_{-i})$ is the conditional
probability that play is absorbed at date $t$. If $b\notin\supp x_i$, then $i$ is named unless play is absorbed, so
$\E[Y_{t+1}-Y_t]=g_i(b,x_{-i})+(1-e(b,x_{-i}))m_i-U_i\le d_i$ by~\eqref{ol:L2}. On $N_t$ the peers play $y^{(i)}$, and
$\E[Y_{t+1}-Y_t]=g_i(b,y^{(i)})+(1-e(b,y^{(i)}))m_i-m_i\le0$. Summing over dates,
\[
\E Y_t\le U_i+c_i\sum_{s<t}\Pp(D_s,\ \text{absorbed at }s)+d_i\sum_{s<t}\Pp(D_s,\ b_s\notin\supp x_i)\le U_i+c_i+d_i,
\]
because absorption happens at most once, and a date of $D_s$ at which $i$ plays outside $\supp x_i$ is followed by
absorption or by naming, so it happens at most once on each play. All terms of $Y_t$ are nonnegative, so
$X_i\one\{\tau\le t\}\le Y_t$; as $t\to\infty$, $X_i\one\{\tau\le t\}$ increases to $X_i$ (which is $0$ on plays that are never
absorbed), and monotone convergence gives $\gamma^i(s_i,\sigma_{-i})\le U_i+c_i+d_i$. Finally
$\gamma^i_n(s_i,\sigma_{-i})\le\gamma^i(s_i,\sigma_{-i})$ by Lemma~\ref{sep:lem-identity}, and $U_i\le\gamma^i_n(\sigma)+R/(e(x)n)$
by (a). The proof of (c) is the proof of (b) with $Q_i$ in place of $U_i$ in the definition of $Y_t$ and in the three
displayed increments; it uses only $Q_i\ge0$.
\end{proof}

\begin{lemma}[natives below a fixed peer product]\label{ol:lem-natfix}
Let $i$ be a player, $y$ a product of the two peers' mixed labels and $\rho\ge0$ such that $g_i(b,y)\le\rho\,e(b,y)$ for
both labels $b$ of $i$. Then $m_i\le\rho$. In particular, if $y$ is a pair of labels and each of the two rows in which the
peers play $y$ is dry or pays $i$ at most $\rho$, then $m_i\le\rho$; if both rows are dry, $m_i=0$.
\end{lemma}

\begin{proof}
If $\rho\ge R$ there is nothing to prove, since $m_i\le R$. Otherwise $T_i\rho\le\max_b[g_i(b,y)+(1-e(b,y))\rho]\le\rho$,
so by monotonicity $T_i^k0\le T_i^k\rho\le\rho$ for every $k$, and $m_i=\lim_kT_i^k0\le\rho$.
\end{proof}

\subsection{Pure rows and a single perturbing player}\label{ol:app-pure}

\begin{lemma}[a dry row with dry neighbours]\label{ol:lem-anchor}
Let $v$ be a dry row whose three neighbours $v^{(1)},v^{(2)},v^{(3)}$ are dry. Then there is a row $z$ such that
$\sigma[z]$ has ordinary regret $0$ and, if $z$ is wet, $\E\tau=1/e(z)\le1/\kappa_0$; if $z$ is dry, every row of $G$ is dry
and every profile pays $0$.
\end{lemma}

\begin{proof}
Write $T=v^{\{1,2,3\}}$ and, for a pair $S$ of players, $k_S$ for the third player. For a row $z$ the only label outside
$\supp z_i$ is the other label of $i$, and~\eqref{ol:L1} holds with $c_i=0$ because $g_i(z)-e(z)U_i=0$. So by
Lemma~\ref{ol:lem-ledger} it suffices to show, for each player $i$,
\begin{equation}\label{ol:anchorL2}
e(z^{(i)})\,r_i(z^{(i)})+(1-e(z^{(i)}))\,m_i\le U_i .
\end{equation}
\emph{Case 1: the three rows $v^S$ with $|S|=2$ and the row $T$ are dry.} Then all eight rows are dry, nothing is ever
absorbed, and $z=v$ has regret $0$.
\emph{Case 2: the rows $v^S$ with $|S|=2$ are dry and $T$ is wet.} Take $z=T$, so $U=r(T)$. For each $i$, $z^{(i)}$ is the
row $v^S$ with $S=\{1,2,3\}\setminus\{i\}$, which is dry. With the peers fixed at their labels in $T$, the two rows of
$i$ are $T$ and $z^{(i)}$, so $m_i\le r_i(T)$ by Lemma~\ref{ol:lem-natfix}, which is~\eqref{ol:anchorL2}.
\emph{Case 3: some row $v^S$ with $|S|=2$ is wet, and either $T$ is dry or $r_{k}(T)\le r_{k}(v^S)$ for $k=k_S$.} Take
$z=v^S$, $U=r(v^S)$. For $i\in S$, $z^{(i)}=v^{S\setminus\{i\}}$ is a neighbour of $v$, hence dry; with the peers fixed at
their labels in $z$, the two rows of $i$ are $z$ and $z^{(i)}$, so $m_i\le r_i(z)$, which is~\eqref{ol:anchorL2}. For $k$,
$z^{(k)}=T$; with the peers fixed at their labels in $z$, the two rows of $k$ are $z$ and $T$, and $T$ is dry or pays $k$ at
most $r_k(z)$; so $m_k\le r_k(z)$, and the left side of~\eqref{ol:anchorL2} is at most $e(T)r_k(z)+(1-e(T))r_k(z)$.
\emph{Case 4: $T$ is wet, some row $v^S$ with $|S|=2$ is wet, and $r_{k_S}(T)>r_{k_S}(v^S)$ for every wet such row.}
Take $z=T$, $U=r(T)$. For each $k$, $z^{(k)}=v^S$ with $S=\{1,2,3\}\setminus\{k\}$ is dry or wet with
$r_k(v^S)<r_k(T)$; with the peers fixed at their labels in $T$, Lemma~\ref{ol:lem-natfix} gives $m_k\le r_k(T)$,
and~\eqref{ol:anchorL2} follows as in Case~3.
The four cases are exhaustive: if every row $v^S$ with $|S|=2$ is dry we are in Case 1 or 2; otherwise Case 3 applies
unless $T$ is wet and every wet row $v^S$ fails its comparison, which is Case 4. A wet row absorbs with probability at least
$\kappa_0$, so $\E\tau=1/e(z)\le1/\kappa_0$.
\end{proof}

\begin{lemma}[one perturbing player at a dry row]\label{ol:lem-issuer}
Let $v$ be a dry row and $j$ a player whose neighbour $v^{(j)}$ is wet; put $w=e(v^{(j)})$ and $P=r(v^{(j)})$. For
$p\in(0,1]$ let $x=x(v,j,p)$ be the product in which each player $i\ne j$ plays its label in $v$ and $j$ plays the label
other than $v_j$ with probability $p$. Assume that for every player $i\ne j$
\begin{equation}\label{ol:cover}
e(v^{(i)})\,r_i(v^{(i)})+(1-e(v^{(i)}))\,m_i\le P_i .
\end{equation}
Then $\sigma[x]$ has honest payoff $P$, $\E\tau=1/(pw)\le1/(p\kappa_0)$, ordinary regret at most $pR$, and regret at most
$pR+R/(p\kappa_0 n)$ at every horizon $n$.
\end{lemma}

\begin{proof}
The honest rows are $v$ (dry) and $v^{(j)}$, so $e(x)=pw$, $g(x)=pwP$ and $U=P$. For $j$ and $p<1$, both labels are supported:
the label $v_j$ gives $g_j(v)-e(v)P_j=0$, and the other label gives $wP_j-wP_j=0$; so~\eqref{ol:L1} holds with $c_j=0$. If $p=1$, only the label other than $v_j$ is supported, and~\eqref{ol:L1} holds for it with $c_j=0$ as just shown; at the label $v_j$ the row is the dry row $v$, so the left side of~\eqref{ol:L2} is $m_j-P_j$, which is at most $0$ by Lemma~\ref{ol:lem-natfix} (with the peers fixed at their labels in $v$, the two rows of $j$ are $v$ and $v^{(j)}$); so~\eqref{ol:L2} holds for $j$ with $d_j=0$. For
$i\ne j$, the label $v_i$ is the honest one and gives $g_i(x)-e(x)U_i=0$. At the other label $b$ of $i$, the row is $v^{(i)}$
if $j$ keeps $v_j$ (probability $1-p$) and $v^{\{i,j\}}$ otherwise, so by~\eqref{ol:cover} and $m_i\le R$,
\[
g_i(b,x_{-i})+(1-e(b,x_{-i}))m_i\le(1-p)P_i+pR\le P_i+pR ,
\]
which is~\eqref{ol:L2} with $d_i=pR$. Lemma~\ref{ol:lem-ledger} gives the claims.
\end{proof}

Condition~\eqref{ol:cover} holds in particular for a player $i$ whose neighbour $v^{(i)}$ is dry and whose native is $0$,
and for a player $i$ whose neighbour $v^{(i)}$ absorbs with probability one and pays $i$ at most $P_i$.

\subsection{Games without a dry edge}\label{ol:app-nodry}

\begin{lemma}\label{ol:lem-nodry}
Suppose $G$ has no dry edge. Then every product $x$ with $e(x)=0$ is a dry row, every neighbour of a dry row is wet, and
every mask of a dry row $x$ (Appendix~\ref{poly:app-onelive}) is a singleton $\{i\}$, with $b_i$ the label other than
$x_i$; each of the three singletons is a mask.
\end{lemma}

\begin{proof}
$e(x)$ is a combination with positive weights of the values $e(a)$ over the rows $a$ of the support rectangle
$\supp x_1\times\supp x_2\times\supp x_3$, so $e(x)=0$ means that all these rows are dry. If some $\supp x_i$ had two
labels, two rows of the rectangle would differ only in the label of $i$, a dry edge. A neighbour of a dry row is wet, since
otherwise the two rows form a dry edge. For a mask $L$ of a dry row $x$, every $i\in L$ plays its other label; if
$|L|\ge2$, then for $i\in L$ the proper subset $\{i\}$ has $e(x^{(i)})>0$, against minimality. Each singleton $\{i\}$ is a
mask because $x^{(i)}$ is wet.
\end{proof}

\begin{lemma}[single perturbations, stationary]\label{ol:lem-single}
Let $x$ be a dry row whose three neighbours are wet; put $w_i=e(x^{(i)})\ge\kappa_0$ and $u^i=r(x^{(i)})$. Let $\nu$ be a
probability vector on the players, $V=\sum_i\nu_iu^i$, and assume
\begin{itemize}
\item[(S1)] $u^i_i=V_i$ for every $i$ with $\nu_i>0$;
\item[(S2)] $w_iu^i_i+(1-w_i)m_i\le V_i$ for every $i$ with $\nu_i=0$.
\end{itemize}
Let $0<p\le\kappa_0/4$, $\pi_i=p\nu_i/w_i$, and let $x^p$ be the product in which each player $i$ plays the label other than
$x_i$ with probability $\pi_i$. Then $e(x^p)\ge3p/4$, the honest payoff $U$ of $\sigma[x^p]$ satisfies
$|U_i-V_i|\le2pR/\kappa_0^2$ for every $i$, the ordinary regret of $\sigma[x^p]$ is at most $5pR/\kappa_0^2$, and its regret at
horizon $n$ is at most $5pR/\kappa_0^2+4R/(3pn)$.
\end{lemma}

\begin{proof}
For a player $i$ write $j,l$ for the two other players and $\Pi_i=(1-\pi_j)(1-\pi_l)$. Since $\sum_k\pi_k\le
(p/\kappa_0)\sum_k\nu_k=p/\kappa_0\le1/4$, we have $1-\Pi_i\le p/\kappa_0$ and $\Pi_i\ge3/4$.

\emph{Hazard and honest payoff.} Exactly the player $i$ changes its label with probability $\pi_i\Pi_i$; the row is then
$x^{(i)}$, which absorbs with probability $w_i$ and pays $u^i$; this contributes $\pi_i\Pi_iw_i=p\nu_i\Pi_i$ to $e(x^p)$ and
$p\nu_i\Pi_iu^i$ to $g(x^p)$. At least two players change their labels with probability
$\mu\le\sum_{k<k'}\pi_k\pi_{k'}\le\frac12(\sum_k\pi_k)^2\le p^2/(2\kappa_0^2)$; let $e_m\le\mu$ and $g_m$ be the
contributions of these rows to $e(x^p)$ and $g(x^p)$, so that $0\le g_{m,i},e_mV_i\le e_mR$. Hence
$e(x^p)\ge p\sum_i\nu_i\Pi_i\ge3p/4$. Since $\sum_i\nu_i(u^i-V)=0$,
\[
g(x^p)-e(x^p)V=-p\sum_i\nu_i(1-\Pi_i)(u^i-V)+(g_m-e_mV),
\]
whose coordinates are at most $p^2R/\kappa_0+p^2R/(2\kappa_0^2)$ in absolute value. Dividing by $e(x^p)\ge3p/4$ and using
$\kappa_0\le1$ gives $|U_i-V_i|\le2pR/\kappa_0^2$.

\emph{A player $i$ with $\nu_i>0$.} Both labels are in $\supp x^p_i$ (as $0<\pi_i\le1/4$), so only~\eqref{ol:L1} is
needed. At the label $x_i$ the rows are $x^{(j)}$ (probability $\pi_j(1-\pi_l)$), $x^{(l)}$ (probability
$\pi_l(1-\pi_j)$), $x^{\{j,l\}}$ (probability $\pi_j\pi_l$) and the dry row $x$. Hence
\[
g_i(x_i,x^p_{-i})-e(x_i,x^p_{-i})U_i
 =p\nu_j(1-\pi_l)(u^j_i-U_i)+p\nu_l(1-\pi_j)(u^l_i-U_i)+\pi_j\pi_l\,e(x^{\{j,l\}})\bigl(r_i(x^{\{j,l\}})-U_i\bigr).
\]
By (S1), $\nu_ju^j_i+\nu_lu^l_i=V_i-\nu_iu^i_i=(1-\nu_i)V_i$, so the first-order part
$p\nu_j(u^j_i-U_i)+p\nu_l(u^l_i-U_i)$ equals $p(1-\nu_i)(V_i-U_i)$. The rest is at most
$p(\nu_j\pi_l+\nu_l\pi_j)R+\pi_j\pi_lR\le p^2(1-\nu_i)R/\kappa_0+p^2\nu_j\nu_lR/\kappa_0^2$, and
$\nu_j\nu_l\le(\nu_j+\nu_l)^2/4\le(1-\nu_i)/4$. So the left side is at most
$p(1-\nu_i)\bigl(2pR/\kappa_0^2+pR/\kappa_0+pR/(4\kappa_0^2)\bigr)\le\frac{13}{4}p^2(1-\nu_i)R/\kappa_0^2$. On the other hand
$e(x_i,x^p_{-i})\ge p\nu_j(1-\pi_l)+p\nu_l(1-\pi_j)\ge\frac34p(1-\nu_i)$. So~\eqref{ol:L1} holds at $x_i$ with
$c_i=\frac{13}{3}pR/\kappa_0^2$ (both sides vanish if $\nu_i=1$). At the other label $b_i$, the row is $x^{(i)}$ with
probability $\Pi_i$, and by (S1) it contributes $\Pi_iw_i(u^i_i-U_i)=\Pi_iw_i(V_i-U_i)\le2\Pi_iw_ipR/\kappa_0^2$; the other
rows have total probability $1-\Pi_i\le p/\kappa_0$ and contribute at most $pR/\kappa_0$. Since $e(b_i,x^p_{-i})\ge\Pi_iw_i\ge
\frac34\kappa_0$, we have $pR/\kappa_0\le\frac43e(b_i,x^p_{-i})pR/\kappa_0^2$, and~\eqref{ol:L1} holds at $b_i$ with the constant
$2+\frac43\le\frac{13}{3}$ times $pR/\kappa_0^2$.

\emph{A player $i$ with $\nu_i=0$.} Its only supported label is $x_i$, at which~\eqref{ol:L1} holds with $c_i=0$, since
$x^p_i=x_i$ and $g_i(x^p)-e(x^p)U_i=0$. At its other label $b_i$ the row is $x^{(i)}$ with probability $\Pi_i$, where by
(S2) the score $w_iu^i_i+(1-w_i)m_i$ is at most $V_i$; the other rows have probability at most $p/\kappa_0$ and score at
most $R$. So the left side of~\eqref{ol:L2} is at most $V_i+pR/\kappa_0-U_i\le3pR/\kappa_0^2$.

Lemma~\ref{ol:lem-ledger} gives ordinary regret at most $\frac{13}{3}pR/\kappa_0^2\le5pR/\kappa_0^2$ and deficit at most
$R/(e(x^p)n)\le4R/(3pn)$.
\end{proof}

\begin{proposition}[no dry edge]\label{ol:prop-nodry}
Suppose $G$ has no dry edge. Then one of the following holds.
\begin{itemize}
\item[(Z)] Some product $x$ has $\gamma(\sigma[x])=0$ and every deviation from $\sigma[x]$ has payoff $0$.
\item[(W)] Some product $x$ with $e(x)>0$ is a witness of type (W) of Definition~\ref{poly:def-witness1}, and the profile of Lemma~\ref{poly:lem-chartW}
  (four modes) has ordinary regret $0$ and honest deficit at most $R/(e(x)n)$ at horizon $n$.
\item[(M)] There are $x$ and $\nu$ as in Lemma~\ref{ol:lem-single}, so that for every $p\in(0,\kappa_0/4]$ the profile
  $\sigma[x^p]$ has ordinary regret at most $5pR/\kappa_0^2$ and deficit at most $4R/(3pn)$.
\item[(Y)] $G$ has a witness of type (Y) of Definition~\ref{poly:def-witness1}, and there are $q\in(0,1]$ and $A\ge0$ such that for every $p\in(0,1]$ the profile of Lemma~\ref{poly:lem-chartY}
  has ordinary regret at most $pR$, honest deficit at most $RL/(qn)$ at horizon $n$ with $L\le3+A/p$, and $L+3$ modes.
\end{itemize}
\end{proposition}

\begin{proof}
Proposition~\ref{poly:prop-structure} gives a witness of type (Z), (W), (M) or (Y). For (Z), Lemma~\ref{poly:lem-chartZ}
gives the first item for the profile that repeats $x$. For $\sigma[x]$, the conditions of (Z) give~\eqref{ol:L1} and~\eqref{ol:L2} with $U=0$ and $c_i=d_i=0$, so Lemma~\ref{ol:lem-ledger} bounds the terminal payoff of every deviation by $0$; the $n$-round averages are at most the terminal payoffs. For (W),
Lemma~\ref{poly:lem-chartW} gives ordinary regret $0$, $\gamma=V$ and $\mathrm{tr}_n\le1/(e(x)n)$, so the deficit is at most
$R\,\mathrm{tr}_n$. For (M), the witness product $x$ has $e(x)=0$, so by Lemma~\ref{ol:lem-nodry} it is a dry row with three
wet neighbours and every mask is a singleton; write $\nu_i$ for the weight of the mask $\{i\}$. Then $V=\sum_i\nu_iu^i$,
condition (M2) of the witness is (S1), and its condition (M1) at the label $b_i$ against $x_{-i}$ is $w_iu^i_i+(1-w_i)m_i\le V_i$, which contains (S2);
Lemma~\ref{ol:lem-single} applies. For (Y), after exchanging the names of players $2$ and $3$ if the cycle is
left-cyclic, Lemma~\ref{poly:lem-chartY} gives the stated bounds with
$q=1-\prod_k(1-\alpha_k)$ and $A=\sum_k\alpha_k/((1-\alpha_k)w_k)$, which depend only on the witness.
\end{proof}

\subsection{Stationary equilibria of the discounted game}\label{ol:app-disc}

For $\beta\in(0,1)$ and a profile $\sigma$ let $v^\beta_i(\sigma)=\E_\sigma\bigl[\sum_{t\ge0}(1-\beta)\beta^t\,
(\text{stage payoff of }i\text{ at date }t)\bigr]=\E_\sigma[\beta^\tau X_i]$, since $X_i$ is paid at the dates
$\tau,\tau+1,\dots$. Put $\zeta=(1-\beta)/\beta$. For a product $x$ repeated at every date, absorption at date $\theta$ has
probability $(1-e(x))^\theta e(x)$, so
\begin{equation}\label{ol:vbeta}
v^\beta(x)=\sum_{\theta\ge0}(1-e(x))^\theta\beta^{\theta+1}g(x)=\frac{g(x)}{\zeta+e(x)} .
\end{equation}
A product $x$ is a \emph{stationary $\beta$-equilibrium} if for each $i$ no strategy of $i$, which may use the whole
history, gives $i$ a larger value of $v^\beta_i$ against $x_{-i}$ than $x_i$.

\begin{lemma}[stationary discounted equilibria]\label{ol:lem-disc}
For every $\beta\in(0,1)$ a stationary $\beta$-equilibrium $x$ exists. With $V=v^\beta(x)$, for every player $i$ and label
$b$,
\begin{equation}\label{ol:bellman}
(\zeta+e(b,x_{-i}))\,V_i\ \ge\ g_i(b,x_{-i}),\quad\text{with equality if }b\in\supp x_i ,
\end{equation}
and $V\le u(x)$ coordinatewise if $e(x)>0$.
\end{lemma}

\begin{proof}
This is a special case of the existence of stationary equilibria in discounted stochastic games (\hyperlink{cite.fink1964}{Fink}, \hyperlink{cite.fink1964}{1964}); we
give the short argument for one live state. Fix $i$ and a product $x_{-i}$ of the peers, and write $g(b)$, $e(b)$ for
$g_i(b,x_{-i})$, $e(b,x_{-i})$. Let $V^*$ be the supremum of $v^\beta_i$ over all strategies of $i$ against $x_{-i}$, and
$F(z)=\max_b\beta[g(b)+(1-e(b))z]$. Conditioning on the first date, and noting that after a date at which play stays
live $i$ faces the same problem again, every strategy has $v^\beta_i\le F(V^*)$, so $V^*\le F(V^*)$. The map $F$ is
monotone and a contraction with factor $\beta$; let $W^*$ be its fixed point and $b^*$ a label at which the maximum in
$F(W^*)$ is attained. Iterating $V^*\le F(V^*)$ gives $V^*\le W^*$, and the strategy ``always $b^*$'' has value
$\beta g(b^*)/(1-\beta(1-e(b^*)))$, which solves $z=\beta[g(b^*)+(1-e(b^*))z]$ and therefore equals $W^*$. So $V^*=W^*$ is
attained by a pure stationary strategy.

For a mixed label $s\in[0,1]$ of $i$ (the probability of label $1$), \eqref{ol:vbeta} gives
$v^\beta_i(s,x_{-i})=g_i(s,x_{-i})/(\zeta+e(s,x_{-i}))$, a ratio of two affine functions of $s$ with denominator at least
$\zeta>0$. Its upper level sets $\{s:g_i(s,x_{-i})-c(\zeta+e(s,x_{-i}))\ge0\}$ are intervals, so the set of maximizers of
$s\mapsto v^\beta_i(s,x_{-i})$ on $[0,1]$ is a nonempty closed interval; it depends upper hemicontinuously on $x_{-i}$,
because $v^\beta$ is continuous on $[0,1]^3$. By Kakutani's fixed-point theorem there is a product $x$ in which each $x_i$
maximizes $v^\beta_i(\cdot,x_{-i})$ over $[0,1]$. Since pure stationary strategies are among these, $v^\beta_i(x)\ge V^*$,
so $x_i$ is optimal among all strategies: $x$ is a stationary $\beta$-equilibrium, and $V_i=W^*=F(V_i)$. Dividing
$V_i\ge\beta[g_i(b,x_{-i})+(1-e(b,x_{-i}))V_i]$ by $\beta$ gives the inequality in~\eqref{ol:bellman}. By~\eqref{ol:vbeta},
$V_i(\zeta+e(x))=g_i(x)$; the two sides are the averages with weights $x_i(b)$ of the two sides of~\eqref{ol:bellman}, so
equality holds at every $b\in\supp x_i$. Finally $V=u(x)\,e(x)/(\zeta+e(x))\le u(x)$ because $u(x)\ge0$.
\end{proof}

\begin{lemma}[limits that keep absorbing]\label{ol:lem-limit}
Let $\beta_n\uparrow1$, let $x^n$ be stationary $\beta_n$-equilibria with $x^n\to x^*$, and suppose
$e(x^n)\ge c>0$ for all $n$. Then $e(x^*)\ge c$, and $\sigma[x^*]$ has ordinary regret $0$ and honest deficit at most
$R/(e(x^*)T)$ at every horizon $T\ge1$.
\end{lemma}

\begin{proof}
$e$ and $g$ are continuous, so $e(x^*)\ge c$ and $V^n=g(x^n)/(\zeta_n+e(x^n))\to u(x^*)=:U$. Letting $n\to\infty$
in~\eqref{ol:bellman} gives $g_i(b,x^*_{-i})\le e(b,x^*_{-i})U_i$ for every $i$ and $b$. This is~\eqref{ol:L1} with $c_i=0$.
By Lemma~\ref{ol:lem-natfix} with $y=x^*_{-i}$ and $\rho=U_i$, $m_i\le U_i$; so for $b\notin\supp x^*_i$ the left side
of~\eqref{ol:L2} is at most $g_i(b,x^*_{-i})+(1-e(b,x^*_{-i}))U_i-U_i\le0$. Lemma~\ref{ol:lem-ledger} gives the claims.
\end{proof}

\subsection{Games with a dry edge}\label{ol:app-edge}

\paragraph{Notation at a dry edge.} Let $G$ have a dry edge. Call $K$ the player whose label differs between its two rows
and $A$, $B$ the other two players, and rename the labels of $A$ and $B$ so that both are $0$ in the two rows of the edge.
We write rows as triples (label of $A$, label of $B$, label of $K$); the edge consists of $(0,0,0)$ and $(0,0,1)$. For
$k\in\{0,1\}$ let
\[
\begin{gathered}
a_k=e(1,0,k),\qquad b_k=e(0,1,k),\qquad c_k=e(1,1,k),\\
X^k=r(1,0,k),\qquad Y^k=r(0,1,k),\qquad Z^k=r(1,1,k),
\end{gathered}
\]
where a prize is used only when the corresponding row is wet. For $q\in[0,1]$, the probability that $K$ plays $1$, put
$a(q)=(1-q)a_0+qa_1$, $b(q)=(1-q)b_0+qb_1$, $c(q)=(1-q)c_0+qc_1$, and, when $a(q)>0$ or $b(q)>0$ respectively,
\[
X(q)=\frac{(1-q)a_0X^0+qa_1X^1}{a(q)},\qquad Y(q)=\frac{(1-q)b_0Y^0+qb_1Y^1}{b(q)} .
\]
$X(q)$ is the conditional prize of an absorption caused by $A$'s change of label when $B$ plays $0$ and $K$ plays $q$;
similarly $Y(q)$. With $B$ and $K$ fixed at $(0,k)$ the two rows of $A$ are $(0,0,k)$ (dry) and $(1,0,k)$, so
Lemma~\ref{ol:lem-natfix} gives $m_A\le X^k_A$ when $a_k>0$; likewise $m_B\le Y^k_B$ when $b_k>0$; and with $A$, $B$ fixed at
$(0,0)$ both rows of $K$ are dry, so $m_K=0$.

\begin{lemma}[mixtures of the two labels of $K$]\label{ol:lem-mix}
Suppose $a_k,b_k>0$ for $k=0,1$ and
\begin{equation}\label{ol:harm}
X^k_B-m_B<b_k\,(Y^k_B-m_B)\quad\text{and}\quad Y^k_A-m_A<a_k\,(X^k_A-m_A)\qquad(k=0,1).
\end{equation}
Then $X^k_B<Y^k_B$, $Y^k_A<X^k_A$ and $X^k_A>0$, $Y^k_B>0$ for $k=0,1$; and for every $q\in[0,1]$, $X_B(q)<Y_B(q)$ or
$Y_A(q)<X_A(q)$.
\end{lemma}

\begin{proof}
Since $m_B\le Y^k_B$ and $b_k\le1$, \eqref{ol:harm} gives $X^k_B-m_B<Y^k_B-m_B$; then $Y^k_B>X^k_B\ge0$. The statements for
$A$ are the same with $A$ and $B$ exchanged. Fix $q$ and suppose $a(q)\ge b(q)$. Then
\[
X_B(q)-m_B=\frac{\sum_k q_ka_k(X^k_B-m_B)}{a(q)}<\frac{\sum_kq_ka_kb_k(Y^k_B-m_B)}{a(q)}\le\frac{b(q)}{a(q)}\bigl(Y_B(q)-m_B\bigr)
\le Y_B(q)-m_B ,
\]
with $q_0=1-q$, $q_1=q$: the strict inequality uses~\eqref{ol:harm} and $a(q)>0$, the next one $a_k\le1$ and
$Y^k_B-m_B\ge0$, and the last one $Y_B(q)-m_B\ge0$. So $X_B(q)<Y_B(q)$. If $b(q)\ge a(q)$ the same computation with $A$ and $B$
exchanged gives $Y_A(q)<X_A(q)$.
\end{proof}

\begin{proposition}[a dry edge]\label{ol:prop-edge}
Suppose $G$ has a dry edge. Then one of the following holds.
\begin{itemize}
\item[(E1)] Some row $z$ is such that $\sigma[z]$ has ordinary regret $0$ and deficit at most $R/(\kappa_0 n)$ at horizon $n$.
\item[(E2)] For every $p\in(0,1]$ there is a product $x^p$ such that $\sigma[x^p]$ has ordinary regret at most $pR$ and
  $\E\tau\le1/(p\kappa_0)$, so regret at most $pR+R/(p\kappa_0 n)$ at horizon $n$.
\item[(E3)] Some product $x^*$ with $e(x^*)>0$ is such that $\sigma[x^*]$ has ordinary regret $0$ and deficit at most
  $R/(e(x^*)n)$. Moreover, in the notation above, $a_k>0$ and $b_k>0$ for $k=0,1$, and with $V=u(x^*)$,
  for every player $i$,
  \begin{equation}\label{qd:tiesE3}
  \begin{aligned}
  &g_i(b,x^*_{-i})=e(b,x^*_{-i})V_i&&\text{for }b\in\supp x^*_i,\\
  &g_i(b,x^*_{-i})+(1-e(b,x^*_{-i}))m_i\le V_i&&\text{for both labels }b .
  \end{aligned}
  \end{equation}
\end{itemize}
\end{proposition}

\begin{proof}
Use the notation above.

\emph{Case (a): $a_k=b_k=0$ for some $k$.} The row $(0,0,k)$ is dry and its three neighbours $(1,0,k)$, $(0,1,k)$ and
$(0,0,1-k)$ are dry. Lemma~\ref{ol:lem-anchor} gives (E1).

\emph{Case (b): for some $k$ exactly one of $a_k,b_k$ is positive.} Say $a_k>0=b_k$ (the other case is the same with $A$
and $B$ exchanged). Apply Lemma~\ref{ol:lem-issuer} with $v=(0,0,k)$ and $j=A$. Condition~\eqref{ol:cover} for $B$: the
row $(0,1,k)$ is dry, and with $A,K$ fixed at $(0,k)$ both rows of $B$ are dry, so $m_B=0$. For $K$: the row $(0,0,1-k)$ is
dry and $m_K=0$. This gives (E2).

From now on $a_k,b_k>0$ for $k=0,1$.

\emph{Case (c): one of the four inequalities of~\eqref{ol:harm} fails.} If $X^k_B\ge b_kY^k_B+(1-b_k)m_B$ for some $k$,
apply Lemma~\ref{ol:lem-issuer} with $v=(0,0,k)$ and $j=A$: \eqref{ol:cover} for $B$ is this inequality, and for $K$ it holds
because $(0,0,1-k)$ is dry and $m_K=0$. If $Y^k_A\ge a_kX^k_A+(1-a_k)m_A$ for some $k$, apply it with $j=B$. This gives (E2).

From now on~\eqref{ol:harm} holds, and Lemma~\ref{ol:lem-mix} applies.

\emph{Case (d): $c_0=c_1=0$.} Apply Lemma~\ref{ol:lem-issuer} with $v=(1,1,0)$, which is dry, and $j=A$; then
$v^{(A)}=(0,1,0)$, $w=b_0$, $P=Y^0$. Condition~\eqref{ol:cover} for $B$: $v^{(B)}=(1,0,0)$; with $A,K$ fixed at $(1,0)$ the
two rows of $B$ are $(1,1,0)$ (dry) and $(1,0,0)$, so $m_B\le X^0_B$, and the left side of~\eqref{ol:cover} is at most
$X^0_B<Y^0_B$. For $K$: $v^{(K)}=(1,1,1)$ is dry, and with $A,B$ fixed at $(1,1)$ both rows of $K$ are dry, so $m_K=0$. This
gives (E2).

\emph{Case (e): $c_0+c_1>0$.} Let $\beta_n=1-1/(n+1)$, let $x^n$ be stationary $\beta_n$-equilibria
(Lemma~\ref{ol:lem-disc}), $V^n=v^{\beta_n}(x^n)$ and $\zeta_n=(1-\beta_n)/\beta_n\to0$. Write $x^n=(x,y,q)$ for the
probabilities with which $A$, $B$ and $K$ play label $1$ (we suppress $n$). Passing to a subsequence, $x^n\to(x^*,y^*,q^*)$
and $e(x^n)$ converges. The rows $(0,0,k)$ are dry, so
\begin{equation}\label{ol:eedge}
\begin{aligned}
e(x^n)&=x(1-y)a(q)+(1-x)yb(q)+xyc(q),\\
g(x^n)&=x(1-y)a(q)X(q)+(1-x)yb(q)Y(q)+xy\,g^{AB}(q),
\end{aligned}
\end{equation}
with $g^{AB}(q)=(1-q)c_0Z^0+qc_1Z^1$; and $e(x^n)\ge\kappa_0\,[x(1-y)+(1-x)y]$ since $a(q),b(q)\ge\kappa_0$.

\emph{(e1): $\lim e(x^n)>0$.} Lemma~\ref{ol:lem-limit} gives (E3) for $x^*=\lim x^n$, with $e(x^*)>0$. Its proof shows
$g_i(b,x^*_{-i})\le e(b,x^*_{-i})V_i$ for both labels $b$ and $m_i\le V_i$; the average of the first inequality with the
weights $x^*_i(b)$ is the equality $g_i(x^*)=e(x^*)V_i$, so equality holds at every $b\in\supp x^*_i$, and the second
part of~\eqref{qd:tiesE3} follows from $g_i\le e\,V_i$ and $m_i\le V_i$. In case (e) we have $a_k,b_k>0$, since cases (a) and
(b) are excluded.

\emph{(e2): $e(x^n)\to0$.} Then $x^*(1-y^*)+(1-x^*)y^*=0$, so $(x^*,y^*)$ is $(0,0)$ or $(1,1)$.

\emph{(e2.1): $(x^*,y^*)=(0,0)$.} If $e(x^n)=0$ for some large $n$, then $x=y=0$ and $V^n=0$, while~\eqref{ol:bellman} for
$A$ at the label $1$ gives $(\zeta_n+a(q))\cdot0\ge a(q)X_A(q)>0$ (Lemma~\ref{ol:lem-mix}); so $e(x^n)>0$ for large $n$. Put
$\alpha_n=x(1-y)a(q)/e(x^n)$ and $\alpha'_n=(1-x)yb(q)/e(x^n)$. The remaining weight $xyc(q)/e(x^n)$ is $0$ if $y=0$ and
otherwise at most $xy/(\kappa_0(1-x)y)=x/(\kappa_0(1-x))$, by the term $(1-x)yb(q)\ge\kappa_0(1-x)y$ of $e(x^n)$; so it tends
to $0$; hence $u(x^n)=\alpha_nX(q)+(1-\alpha_n)Y(q)+o(1)$. By~\eqref{ol:bellman} for $A$ at the label $1$, where
$e(1,y,q)=(1-y)a(q)+yc(q)\le(1-y)a(q)+y$ and $g_A(1,y,q)\ge(1-y)a(q)X_A(q)$,
\[
V^n_A\ \ge\ \frac{(1-y)a(q)X_A(q)}{\zeta_n+(1-y)a(q)+y}\ \longrightarrow\ X_A(q^*),
\]
because $a(q)\ge\kappa_0$ and $X$ is continuous on $[0,1]$. Likewise $\liminf V^n_B\ge Y_B(q^*)$. Pass to a subsequence with
$\alpha_n\to\alpha^*$. Since $V^n\le u(x^n)$ (Lemma~\ref{ol:lem-disc}),
\[
X_A(q^*)\le\alpha^*X_A(q^*)+(1-\alpha^*)Y_A(q^*),\qquad Y_B(q^*)\le\alpha^*X_B(q^*)+(1-\alpha^*)Y_B(q^*).
\]
If $0<\alpha^*<1$, these say $X_A(q^*)\le Y_A(q^*)$ and $Y_B(q^*)\le X_B(q^*)$, which Lemma~\ref{ol:lem-mix} excludes.

Let $\alpha^*=1$. The second inequality gives $Y_B(q^*)\le X_B(q^*)$. We show that $q^*\in(0,1)$ and $X^0_K=X^1_K$. First,
$u_A(x^n)\to X_A(q^*)>0$ and $\liminf V^n_A\ge X_A(q^*)$, while $V^n=u(x^n)\,e(x^n)/(\zeta_n+e(x^n))$; hence
$e(x^n)/(\zeta_n+e(x^n))\to1$, that is, $\zeta_n/e(x^n)\to0$, and $V^n\to X(q^*)$. Next, $\alpha'_n/\alpha_n=
(1-x)yb(q)/(x(1-y)a(q))\to0$ and $b(q)/a(q)\ge\kappa_0$ give $y/x\to0$; so $e(x^n)/x=(1-y)a(q)+(1-x)(y/x)b(q)+yc(q)\to a(q^*)$,
and $\zeta_n/x\to0$. Now~\eqref{ol:bellman} for $K$ at the label $k$ reads
\[
\bigl(\zeta_n+x(1-y)a_k+(1-x)yb_k+xyc_k\bigr)V^n_K\ \ge\ x(1-y)a_kX^k_K+(1-x)yb_kY^k_K+xyc_kZ^k_K .
\]
Dividing by $x$ and letting $n\to\infty$ gives $a_kX_K(q^*)\ge a_kX^k_K$, that is, $X^k_K\le X_K(q^*)$ for $k=0,1$. As
$X_K(q^*)$ is the average of $X^0_K,X^1_K$ with weights $(1-q^*)a_0,q^*a_1$, equality holds for every $k$ of positive weight.
If $q^*=0$, then $X(q^*)=X^0$, $Y(q^*)=Y^0$ and $Y_B(q^*)\le X_B(q^*)$ contradicts $X^0_B<Y^0_B$ (Lemma~\ref{ol:lem-mix});
likewise $q^*\ne1$. So $q^*\in(0,1)$ and $X^0_K=X^1_K=X_K(q^*)$.

For $p\in(0,1]$ let $x^p$ be the product in which $A$ plays $1$ with probability $p$, $B$ plays $0$, and $K$ plays $1$ with
probability $q^*$. The honest rows are $(0,0,k)$ (dry) and $(1,0,k)$, so $e(x^p)=pa(q^*)\ge p\kappa_0$ and $U=X(q^*)$. For
$A$: if $p<1$ the label $0$ gives $0$ in~\eqref{ol:L1}, and if $p=1$ it is not supported and gives $m_A-U_A\le0$ in~\eqref{ol:L2}, because $m_A\le\min_kX^k_A\le X_A(q^*)$; and the label $1$ gives $a(q^*)X_A(q^*)-a(q^*)U_A=0$. For $K$: the label $k$
gives $pa_k(X^k_K-U_K)=0$. For $B$: the label $0$ is honest and gives $0$; at the label $1$, if $A$ plays $0$ (probability
$1-p$) the row is $(0,1,k)$ with $k$ drawn from $q^*$, so the left side of~\eqref{ol:L2} is at most
\[
(1-p)\bigl[b(q^*)Y_B(q^*)+(1-b(q^*))m_B\bigr]+pR-U_B\le pR ,
\]
because $m_B\le\min_kY^k_B\le Y_B(q^*)\le X_B(q^*)=U_B$. Lemma~\ref{ol:lem-ledger} gives (E2).

If $\alpha^*=0$, the same argument with $A$ and $B$ exchanged (and $Y$ in place of $X$) gives (E2).

\emph{(e2.2): $(x^*,y^*)=(1,1)$.} By~\eqref{ol:eedge}, $e(x^n)\ge xyc(q)$ with $xy\to1$, so $c(q)\to0$. If $c_0,c_1$ were
both positive, $c(q)\ge\kappa_0$; so exactly one of them is positive. Exchanging the names of $K$'s labels if necessary,
$c_0=0<c_1$; then $c(q)=qc_1$ and $q\to0$. Write $Z=Z^1$. The row $(1,1,0)$ is dry, and with $B,K$ fixed at $(1,0)$ the two
rows of $A$ are $(1,1,0)$ and $(0,1,0)$, so $m_A\le Y^0_A$; likewise $m_B\le X^0_B$.

If $Z_K\le\max\{X^0_K,Y^0_K\}$, say $X^0_K\ge Y^0_K$, apply Lemma~\ref{ol:lem-issuer} with $v=(1,1,0)$ and $j=B$; then
$v^{(B)}=(1,0,0)$, $P=X^0$. Condition~\eqref{ol:cover} for $A$: $v^{(A)}=(0,1,0)$ and the left side is at most
$b_0Y^0_A+(1-b_0)Y^0_A=Y^0_A<X^0_A$. For $K$: $v^{(K)}=(1,1,1)$ and the left side is $c_1Z_K+(1-c_1)m_K=c_1Z_K\le X^0_K$. If
$Y^0_K>X^0_K$, apply the lemma with $j=A$ and $P=Y^0$ in the same way. This gives (E2).

Let $Z_K>\max\{X^0_K,Y^0_K\}\ge0$. If $e(x^n)=0$ for some large $n$, then $x=y=1$ and $q=0$, so $V^n=0$,
while~\eqref{ol:bellman} for $K$ at the label $1$ gives $(\zeta_n+c_1)\cdot0\ge c_1Z_K>0$; so $e(x^n)>0$ for large $n$.
By~\eqref{ol:bellman} for $K$ at the label $1$, with $e(x,y,1)\le x(1-y)+(1-x)y+xyc_1$,
\[
V^n_K\ \ge\ \frac{xyc_1Z_K}{\zeta_n+x(1-y)+(1-x)y+xyc_1}\ \longrightarrow\ Z_K .
\]
By~\eqref{ol:eedge}, $u(x^n)=\lambda^A_nX^0+\lambda^B_nY^0+\lambda^Z_nZ+\lambda^\circ_nw_n$, where
$\lambda^A_n=(1-q)x(1-y)a_0/e(x^n)$, $\lambda^B_n=(1-q)(1-x)yb_0/e(x^n)$, $\lambda^Z_n=xyqc_1/e(x^n)$, the weights sum to
one, $w_n\in[0,R]^3$, and $\lambda^\circ_n=q[x(1-y)a_1+(1-x)yb_1]/e(x^n)\le q/\kappa_0\to0$. Along a subsequence the weights
converge to $(\ell_A,\ell_B,\ell_Z,0)$. From $V^n_K\le u_K(x^n)$, $Z_K\le\ell_AX^0_K+\ell_BY^0_K+\ell_ZZ_K$, and since $Z_K$
exceeds $X^0_K$ and $Y^0_K$, $\ell_Z=1$. So $u(x^n)\to Z$; as $Z_K>0$ and $V^n=u(x^n)e(x^n)/(\zeta_n+e(x^n))$ with
$\liminf V^n_K\ge Z_K$, also $e(x^n)/(\zeta_n+e(x^n))\to1$ and $V^n\to Z$. By~\eqref{ol:bellman} for $A$ at the label $0$,
where $e(0,y,q)=yb(q)$ and $g_A(0,y,q)=yb(q)Y_A(q)$,
\[
V^n_A\ \ge\ \frac{yb(q)}{\zeta_n+yb(q)}\,Y_A(q)\ \longrightarrow\ Y^0_A ,
\]
so $Z_A\ge Y^0_A$; likewise, from $B$ at the label $0$, $Z_B\ge X^0_B$. Apply Lemma~\ref{ol:lem-issuer} with $v=(1,1,0)$ and
$j=K$: $v^{(K)}=(1,1,1)$, $w=c_1$, $P=Z$. Condition~\eqref{ol:cover} for $A$: the left side is at most $b_0Y^0_A+(1-b_0)m_A
\le Y^0_A\le Z_A$; for $B$: at most $X^0_B\le Z_B$. This gives (E2).

The cases (a) to (e) are exhaustive, and in every case (E1), (E2) or (E3) holds.
\end{proof}

\subsection{Slow stationary products}\label{qd:app-dilate}

The profiles $\sigma[x]$ of Lemma~\ref{ol:lem-limit} and of a witness of type (W) have regret $0$, but their expected time
to absorption $1/e(x)$ is not bounded in terms of $\kappa_0$. The next lemma replaces a product with small $e(x)$ by one
whose absorption probability is of order $p$, at a cost of order $p$ in the regret.

\begin{lemma}[dilation of a slow product]\label{qd:lem-dilate}
Let $x$ be a product with $e(x)>0$ and $V=u(x)$ such that for every player $i$
\begin{equation}\label{qd:TG}
 g_i(b,x_{-i})=e(b,x_{-i})V_i\ \ (b\in\supp x_i),\qquad g_i(b,x_{-i})+(1-e(b,x_{-i}))\,m_i\le V_i\ \ (b\notin\supp x_i).
\end{equation}
Let $z$ be a dry row and $S$ a set of at least two players; for $i\in S$ let $o_i$ be the label other than $z_i$ and
$\pi_i=x_i(o_i)$. Assume that $\pi_i\le1/2$ for every $i\in S$, that $r=\sum_{i\in S}\pi_i>0$, and that one of the following
holds:
\begin{itemize}
\item[(I)] $S=\{1,2,3\}$, and the three neighbours of $z$ are wet;
\item[(II)] $S=\{i,j\}$; the third player is called $K$; and for every $k\in\supp x_K$ the row $z^k$ in which $i$ and $j$
  play $z_i$ and $z_j$ and $K$ plays $k$ is dry, while its neighbours $(z^k)^{(i)}$ and $(z^k)^{(j)}$ are wet.
\end{itemize}
Let $0<p\le1/8$ and $\lambda=p/r$, and let $x'$ be the product in which each $i\in S$ plays $o_i$ with probability
$\pi'_i=\lambda\pi_i$ and $z_i$ otherwise, and, in case (II), $K$ plays $x_K$. Put $c=R(r+p)/(\kappa_0(1-p))$. Then
$e(x')\ge\kappa_0(1-p)p$, $|u_i(x')-V_i|\le c$ for every player $i$, and $\sigma[x']$ has ordinary regret at most
$2c+R(r+p)$ and $\E\tau=1/e(x')\le1/(\kappa_0(1-p)p)$.
\end{lemma}

\begin{proof}
For $\rho=(\rho_l)_{l\in S}\in[0,1/2]^S$ let $x^\rho$ be the product in which each $l\in S$ plays $o_l$ with probability
$\rho_l$ and $z_l$ otherwise, and, in case (II), $K$ plays $x_K$; so $x=x^\pi$ and $x'=x^{\pi'}$, and since $\lambda>0$ we
have $\supp x'_i=\supp x_i$ for every $i$. The label $z_l$ of $l\in S$ is in both supports, since $\pi_l\le1/2$ and
$\pi'_l\le\sum_{l'}\pi'_{l'}=p$. For a player $i$ and a row $a$ put
\[
 \Phi_i(a)=g_i(a)-e(a)V_i=e(a)\bigl(r_i(a)-V_i\bigr),\qquad \Psi_i(a)=g_i(a)+(1-e(a))\,m_i .
\]
Since $r_i(a)$, $V_i$ and $m_i$ lie in $[0,R]$, $\Phi_i(a)$ lies in the interval $[-V_i,R-V_i]$ of length $R$, and $\Psi_i(a)$
in $[0,R]$. For a label $b$ of $i$ let $f^b_i(\rho)=g_i(b,x^\rho_{-i})-e(b,x^\rho_{-i})V_i$ and
$h^b_i(\rho)=g_i(b,x^\rho_{-i})+(1-e(b,x^\rho_{-i}))m_i$: these are the expectations of $\Phi_i$ and $\Psi_i$ at the row in
which $i$ plays $b$ and the others draw their labels from $x^\rho_{-i}$, and they depend only on the $\rho_l$ with
$l\in S\setminus\{i\}$. Condition~\eqref{qd:TG} says $f^b_i(\pi)=0$ for $b\in\supp x_i$ and $h^b_i(\pi)\le V_i$ for
$b\notin\supp x_i$.

\emph{Step 1.} For all $\rho,\rho'$, $|f^b_i(\rho)-f^b_i(\rho')|\le R\sum_{l\in S\setminus\{i\}}|\rho_l-\rho'_l|$, and the
same holds for $h^b_i$. Indeed, changing $\rho_l$ alone to $\rho'_l$ changes $f^b_i$ by $\rho'_l-\rho_l$ times the
difference between two expectations of $\Phi_i$ (with $l$ playing $o_l$ and $z_l$ respectively), and both expectations lie
in an interval of length $R$; likewise for $\Psi_i$. Since $\pi'_l=\lambda\pi_l$,
$\sum_{l\in S}|\pi'_l-\pi_l|\le\sum_{l\in S}(\pi'_l+\pi_l)=p+r$.

\emph{Step 2.} Let $i$ be a player and $b$ a label of $i$ such that every row in which $i$ plays $b$, every $l\in
S\setminus\{i\}$ plays $z_l$ and, in case (II) with $i\ne K$, $K$ plays a label of $\supp x_K$, is dry. Expanding the
independent draws, if $S\setminus\{i\}=\{j\}$ then $f^b_i(\rho)=\rho_j\bar\Phi$, where $\bar\Phi$ is the expectation of
$\Phi_i$ when $i$ plays $b$, $j$ plays $o_j$ and $K$ draws from $x_K$; and if $S\setminus\{i\}=\{j,l\}$ then
\[
 f^b_i(\rho)=\rho_j\Phi_{10}+\rho_l\Phi_{01}+\rho_j\rho_l\bigl[(\Phi_{11}-\Phi_{10})-(\Phi_{01}-\Phi_{00})\bigr],
\]
where $\Phi_{\epsilon\epsilon'}$ is the value of $\Phi_i$ at the row in which $i$ plays $b$, $j$ plays $o_j$ if $\epsilon=1$
and $z_j$ if $\epsilon=0$, and $l$ plays $o_l$ if $\epsilon'=1$ and $z_l$ if $\epsilon'=0$; here $\Phi_{00}=0$ because that
row is dry. So $f^b_i=\Lambda+\Theta$, where $\Lambda$ is linear in $\rho$ with no constant term and
$|\Theta(\rho)|\le2R\rho_j\rho_l\le\frac R2(\rho_j+\rho_l)^2$ ($\Theta=0$ if $S\setminus\{i\}$ has one element). Suppose
moreover $b\in\supp x_i$. Then $f^b_i(\pi)=0$, so $|\Lambda(\pi)|=|\Theta(\pi)|\le\frac R2s^2$ with
$s=\sum_{l\in S\setminus\{i\}}\pi_l$; with $s'=\lambda s=\sum_{l\in S\setminus\{i\}}\pi'_l$ we get
$f^b_i(\pi')=\lambda\Lambda(\pi)+\Theta(\pi')$ and
\begin{equation}\label{qd:quietbound}
 |f^b_i(\pi')|\le\tfrac R2\bigl(\lambda s^2+s'^2\bigr)=\tfrac R2\,s'(s+s')\le\tfrac R2\,s'(r+p),
\end{equation}
and $f^b_i(\pi')=\lambda f^b_i(\pi)=0$ if $S\setminus\{i\}$ has one element. If, in addition, every row in which $i$ plays
$b$, exactly one $l\in S\setminus\{i\}$ plays $o_l$, the others in $S\setminus\{i\}$ play $z$, and $K$ (in case (II), $i\ne K$)
plays a label of $\supp x_K$, is wet, then $e(b,x'_{-i})\ge\kappa_0\sum_{l}\pi'_l\prod_{l'\ne l}(1-\pi'_{l'})\ge
\kappa_0(1-p)s'$, the sums and products running over $S\setminus\{i\}$.

\emph{Step 3: all labels.} We show that $|f^b_i(\pi')|\le c\,e(b,x'_{-i})$ for every player $i$ and every $b\in\supp x'_i$,
and $h^b_i(\pi')\le V_i+R(r+p)$ for every $b\notin\supp x'_i$.
\begin{itemize}
\item $i\in S$, $b=z_i$. In case (I) Step~2 applies with the dry row $z$ and the wet rows $z^{(j)}$, $z^{(l)}$:
  $|f^{z_i}_i(\pi')|\le\frac R2s'(r+p)\le c\,\kappa_0(1-p)s'\le c\,e(z_i,x'_{-i})$. In case (II) Step~2 applies with the dry
  rows $z^k$ and $S\setminus\{i\}$ has one element, so $f^{z_i}_i(\pi')=0$.
\item Case (II), $i=K$, $b=k\in\supp x_K$. Step~2 applies with the dry row $z^k$ and the wet rows $(z^k)^{(i)}$,
  $(z^k)^{(j)}$, and $s'=p$: $|f^k_K(\pi')|\le\frac R2p(r+p)\le c\,\kappa_0(1-p)p\le c\,e(k,x'_{-K})$.
\item $i\in S$, $b=o_i$ with $\pi_i>0$. Then $f^{o_i}_i(\pi)=0$, and by Step~1, $|f^{o_i}_i(\pi')|\le R(r+p)$. With
  probability at least $1-\sum_{l\in S\setminus\{i\}}\pi'_l\ge1-p$ every $l\in S\setminus\{i\}$ plays $z_l$, and the row is
  then $z^{(i)}$ (case (I)) or $(z^k)^{(i)}$ with $k$ drawn from $x_K$ (case (II)), which is wet; so
  $e(o_i,x'_{-i})\ge(1-p)\kappa_0$ and $|f^{o_i}_i(\pi')|\le c\,e(o_i,x'_{-i})$.
\item $b\notin\supp x'_i=\supp x_i$: this is $b=o_i$ for $i\in S$ with $\pi_i=0$, or, in case (II), a label of $K$ outside
  $\supp x_K$. Then $h^b_i(\pi)\le V_i$ by~\eqref{qd:TG}, and Step~1 gives $h^b_i(\pi')\le V_i+R(r+p)$.
\end{itemize}

\emph{Conclusion.} With probability $\sum_{l\in S}\pi'_l\prod_{l'\in S\setminus\{l\}}(1-\pi'_{l'})\ge p(1-p)$ exactly one
$l\in S$ plays $o_l$, and the row is then $z^{(l)}$ or $(z^k)^{(l)}$, which is wet; so $e(x')\ge\kappa_0(1-p)p$. Since
$g_i(x')-e(x')V_i=\sum_bx'_i(b)f^b_i(\pi')$, Step~3 gives $|u_i(x')-V_i|\le c\sum_bx'_i(b)e(b,x'_{-i})/e(x')=c$. By Step~3,
\eqref{ol:L1} and~\eqref{ol:L2} hold with the quote $Q_i=V_i$, $c_i=c$ and $d_i=R(r+p)$, so by
Lemma~\ref{ol:lem-ledger}(c) every strategy of $i$ obtains at most $V_i+c+R(r+p)\le u_i(x')+2c+R(r+p)$, while the honest
payoff is $u(x')$ and $\E\tau=1/e(x')$ by Lemma~\ref{ol:lem-ledger}(a).
\end{proof}

\subsection{Cyclic witnesses}\label{qd:app-cyclic}

\begin{lemma}[cyclic witnesses with rescaled shares]\label{qd:lem-cyclic}
Let $x$ be a witness of type (Y) (Definition~\ref{poly:def-witness1}), with $y_i$, $w_i\ge\kappa_0$ and $u^i$ as there and
$(u^1,u^2,u^3)$ right-cyclic, and let $\alpha_1,\alpha_2,\alpha_3\in(0,1)$ be the shares of Lemma~\ref{poly:lem-chartY}.
Let $0<p\le1/8$, $\lambda=\max\{1,p/\max_k\alpha_k\}$ and $\alpha'_k=\lambda\alpha_k$. For $k=1,2,3$ let $n_k$ be the least
integer $n\ge1$ with $(1-pw_k)^n\le1-\alpha'_k$, and $p'_k\in(0,p]$ the number with
$(1-pw_k)^{n_k-1}(1-p'_kw_k)=1-\alpha'_k$. Let $\sigma^{\rm cyc}$ be the profile of Lemma~\ref{poly:lem-chartY} with these
numbers: phases $k=1,2,3$ follow each other in a cycle; phase $k$ lasts $n_k$ dates, at each of which player $k$ plays
$y_k$ with probability $p$, except at the last date of the phase, where it uses $p'_k$, and the two other players play their
labels in $x$; a player who plays its label $y_j$ at a date outside its own phase is named. Then:
\begin{itemize}
\item[(a)] the ordinary regret of $\sigma^{\rm cyc}$ is at most $15pR/7$;
\item[(b)] in honest play $\E\tau\le3/p+1/(\kappa_0p)\le4/(\kappa_0p)$;
\item[(c)] $n_k\le1+\alpha'_k/((1-\alpha'_k)p\kappa_0)$; if $\lambda>1$ then $n_k\le1+8/(7\kappa_0)$, and if $\lambda=1$ then
  $\sum_kn_k\le3+A/p$ with $A=\sum_k\alpha_k/((1-\alpha_k)\kappa_0)$. The controller has $n_1+n_2+n_3+3$ modes.
\end{itemize}
\end{lemma}

\begin{proof}
Indices of players and phases are taken modulo $3$. Right-cyclic means $u^{i+1}_i<u^i_i<u^{i+2}_i$ for every $i$; put
$\ell_i=u^i_i-u^{i+1}_i>0$ and $\delta_i=u^{i+2}_i-u^i_i\in(0,R]$.

\emph{The equations of the shares.} For shares $\beta\in(0,1)^3$ and vectors $v^1,v^2,v^3\in\R^3$ let $S^k(\beta,v)$ be the
solution of $S^k=\beta_kv^k+(1-\beta_k)S^{k+1}$ ($k=1,2,3$); it is unique because $\prod_k(1-\beta_k)<1$. For a player $i$,
the coordinates $\xi=S^{i+1}_i$ and $\eta=S^i_i$ satisfy the two linear equations
$\xi=\beta_{i+1}v^{i+1}_i+(1-\beta_{i+1})\bigl(\beta_{i+2}v^{i+2}_i+(1-\beta_{i+2})\eta\bigr)$ and $\eta=\beta_iv^i_i+(1-\beta_i)\xi$,
whose solution is unique. Hence $S^{i+1}_i=v^i_i$ holds if and only if $(\xi,\eta)=(v^i_i,v^i_i)$ solves them, that is,
if and only if
\begin{equation}\label{qd:cyceq}
 \beta_{i+1}\bigl(v^i_i-v^{i+1}_i\bigr)=(1-\beta_{i+1})\,\beta_{i+2}\bigl(v^{i+2}_i-v^i_i\bigr),
\end{equation}
and then also $S^i_i=v^i_i$. By Lemma~\ref{poly:lem-chartY}, $S^{i+1}_i(\alpha,u)=u^i_i$ for every $i$, so
$\alpha_{i+1}\ell_i=(1-\alpha_{i+1})\alpha_{i+2}\delta_i$.

\emph{Modified prizes.} Put $\delta'_i=\delta_i(1-\alpha_{i+1})/(1-\alpha'_{i+1})$, and let $\tilde u^k$ agree with $u^k$
except in the coordinate $i=k+1$, where $\tilde u^{i+2}_i=u^i_i+\delta'_i$. Then
$(1-\alpha'_{i+1})\alpha'_{i+2}\delta'_i=\lambda\alpha_{i+2}(1-\alpha_{i+1})\delta_i=\lambda\alpha_{i+1}\ell_i=\alpha'_{i+1}\ell_i$,
so~\eqref{qd:cyceq} holds for $\beta=\alpha'$ and $v=\tilde u$, and the vectors $\tilde S^k=S^k(\alpha',\tilde u)$ satisfy
$\tilde S^{i+1}_i=\tilde S^i_i=u^i_i$ for every $i$. If $\lambda=1$, then $\tilde u=u$. If $\lambda>1$, then
$\alpha'_k\le p$ and $0\le\delta'_i-\delta_i=\delta_i(\alpha'_{i+1}-\alpha_{i+1})/(1-\alpha'_{i+1})\le Rp/(1-p)\le8pR/7$.
In both cases $\tilde u^k\ge u^k$ coordinatewise, $\tilde u^k-u^k\le8pR/7$, and $\tilde u^{i+2}_i>u^i_i$.

\emph{Analytical values.} At a date of phase $k$ let $\rho\in(0,\alpha'_k]$ be the honest probability that play is absorbed
during the remaining dates of phase $k$, given that it is live at that date; $\rho=\alpha'_k$ at the first date of the
phase. Put $\tilde V(t)=\rho\tilde u^k+(1-\rho)\tilde S^{k+1}$; so $\tilde V=\tilde S^k$ at the first date of phase $k$. If
the active probability at the date is $\pi$ ($p$ or $p'_k$), then $\rho=\pi w_k+(1-\pi w_k)\rho^+$, where $\rho^+$ is the
value at the next date of the phase, and $\rho^+$ is read as $0$ at the last date; hence
\begin{equation}\label{qd:cycmart}
 \tilde V(t)=\pi w_k\tilde u^k+(1-\pi w_k)\tilde V(t+1),
\end{equation}
where $\tilde V(t+1)=\tilde S^{k+1}$ at the first date of the next phase. Moreover, for every player $i$: (i) in phase $i$,
$\tilde V_i(t)=\rho u^i_i+(1-\rho)\tilde S^{i+1}_i=u^i_i$; (ii) $\tilde V_i(t)\ge u^i_i$ at every date. For (ii) in phase
$i+2$: $\tilde V_i$ is a mixture of $\tilde u^{i+2}_i>u^i_i$ and $\tilde S^i_i=u^i_i$. In phase $i+1$: $\tilde V_i$ is affine in
$\rho\in[0,\alpha'_{i+1}]$, equal to $\tilde S^{i+1}_i=u^i_i$ at $\rho=\alpha'_{i+1}$ and to $\tilde S^{i+2}_i=\alpha'_{i+2}\tilde
u^{i+2}_i+(1-\alpha'_{i+2})\tilde S^i_i\ge u^i_i$ at $\rho=0$.

\emph{Deviations.} Fix a player $i$ and a strategy $s_i$; only $i$ can be named. Let $Y_t=X_i\one\{\tau\le t\}+\tilde
V_i(t)\one_{D_t}+m_i\one_{N_t}$, where $D_t$ is the event that play is live at date $t$ and nobody has been named, and $N_t$
that it is live and $i$ has been named. Given the history up to a date $t$ of $D_t$ in phase $k$ with active probability
$\pi\le p$, and $i$'s label:
\begin{itemize}
\item $k=i$. Both labels are prescribed with positive probability. The label $x_i$ gives the dry row $x$, and
  $\tilde V_i(t+1)=u^i_i=\tilde V_i(t)$ by (i), also when the phase ends, since $\tilde S^{i+1}_i=u^i_i$. The label $y_i$ gives
  absorption with probability $w_i$ and prize $u^i$, and otherwise the value $u^i_i$; the expected increment is
  $w_iu^i_i+(1-w_i)u^i_i-u^i_i=0$.
\item $k\ne i$ and the label $x_i$. By~\eqref{qd:cycmart}, the expected increment is
  $\pi w_ku^k_i+(1-\pi w_k)\tilde V_i(t+1)-\tilde V_i(t)=\pi w_k(u^k_i-\tilde u^k_i)\le0$.
\item $k\ne i$ and the label $y_i$. Play is absorbed or $i$ is named. If $k$ keeps its label in $x$ (probability $1-\pi$)
  the row is $(y_i,x_{-i})$, which pays $u^i$ with probability $w_i$; otherwise the row pays at most $R$, and $m_i\le R$. So
  $\E[Y_{t+1}]\le(1-\pi)\bigl[w_iu^i_i+(1-w_i)m_i\bigr]+\pi R\le u^i_i+pR\le\tilde V_i(t)+pR$, by (Y1) and (ii). This happens
  at most once on each play.
\end{itemize}
On $N_t$ the peers play $y^{(i)}$ and the expected increment is at most $0$ (Lemma~\ref{poly:lem-natives}). Summing,
$\E Y_t\le\tilde S^1_i+pR$ for every $t$; since $0\le X_i\one\{\tau\le t\}\le Y_t$, monotone convergence gives
$\gamma^i(s_i,\sigma^{\rm cyc}_{-i})\le\tilde S^1_i+pR$.

\emph{Honest payoff.} In honest play nobody is named, and each cycle of three phases ends in absorption with probability
$q'=1-\prod_k(1-\alpha'_k)>0$, so play is absorbed with probability one. Let $\tilde X_i$ be the terminal payoff in which
the prize of each row $(y_k,x_{-k})$ is replaced by $\tilde u^k$. By~\eqref{qd:cycmart} the process
$\tilde X_i\one\{\tau\le t\}+\tilde V_i(t)\one\{\text{live at }t\}$ is a bounded martingale in honest play, so
$\E\tilde X_i=\tilde S^1_i$. Since $0\le\tilde X_i-X_i\le8pR/7$, $\gamma^i(\sigma^{\rm cyc})\ge\tilde S^1_i-8pR/7$, and (a)
follows.

\emph{Expected time.} Given that play is live at the first date of phase $k$, the date $t$ of the phase ($t=0,\dots,n_k-1$)
is reached with probability $(1-pw_k)^t$, so the expected number of dates of the phase that are reached is
$1+\sum_{t=1}^{n_k-1}(1-pw_k)^t\le1+\bigl(1-(1-pw_k)^{n_k-1}\bigr)/(pw_k)\le1+\alpha'_k/(p\kappa_0)$, because
$1-(1-pw_k)^{n_k-1}\le1-(1-pw_k)^{n_k-1}(1-p'_kw_k)=\alpha'_k$. Summing over the phases that are reached, $\E\tau$ is at most
the expected number of phases reached plus $(p\kappa_0)^{-1}$ times the sum, over these phases, of the probability of
reaching the phase times its share $\alpha'_k$. This sum is the probability that play is ever absorbed, at most $1$. The
expected number of phases reached is at most $3\sum_{c\ge0}(1-q')^c=3/q'$. Finally $q'\ge\max_k\alpha'_k\ge p$: if
$\lambda>1$ the largest $\alpha'_k$ equals $p$, and if $\lambda=1$ some $\alpha_k$ is at least $p$. This gives (b).

\emph{Modes.} By the choice of $n_k$, $(1-pw_k)^{n_k-1}>1-\alpha'_k$, so $n_k-1<\log(1/(1-\alpha'_k))/(pw_k)\le
\alpha'_k/((1-\alpha'_k)pw_k)$, which gives the first bound in (c) since $w_k\ge\kappa_0$. If $\lambda>1$ then $\alpha'_k\le p\le1/8$
and $\alpha'_k/(1-\alpha'_k)\le p/(1-p)$; if $\lambda=1$ then $\alpha'_k=\alpha_k$. The modes are the $n_1+n_2+n_3$ dates of a
cycle and the three modes ``$i$ named''.
\end{proof}

\subsection{Proof of Proposition~\ref{qd:prop-module}}\label{qd:app-module}

Fix $p\in(0,\kappa_0/8]$. We give, in every case, a profile of the form $\sigma[x]$ or $\sigma^{\rm cyc}$ whose ordinary regret
is at most $43pR\kappa_0^{-2}$ and whose honest play either is never absorbed (then $X_i\tau=0$) or has $\E\tau\le4/(\kappa_0p)$;
then $\E[X_i\tau]\le R\,\E\tau\le4R/(\kappa_0p)$, and the bound on $\gamma^i-\gamma^i_n$ is Lemma~\ref{sep:lem-identity}.
Both kinds of profile are finite public controllers of independent prescriptions that read only the realized rows.

\emph{No dry edge.} Proposition~\ref{ol:prop-nodry} applies.
\begin{itemize}
\item (Z): the witness $x$ of type (Z) has $e(x)=0$, so honest play is never absorbed, and every deviation has payoff $0$:
  ordinary regret $0$.
\item (W): let $x$ be the witness of type (W) and $V=u(x)$. Condition (W1) gives the equalities of~\eqref{qd:TG} (when
  $e(b,x_{-i})=0$ both sides vanish) and (W2) the inequalities. If $e(x)\ge p$, then $\sigma[x]$ has ordinary regret $0$
  (Lemma~\ref{ol:lem-ledger} with $c_i=d_i=0$) and $\E\tau=1/e(x)\le1/p$. If $e(x)<p$, let $z_i$ be a label with
  $x_i(z_i)\ge1/2$ for each $i$. The row $z$ has probability at least $1/8$ under $x$, so $e(z)\le8e(x)<8p\le\kappa_0$ and $z$
  is dry. By Lemma~\ref{ol:lem-nodry} its three neighbours are wet; $z^{(i)}$ has probability at least $\pi_i/4$ under $x$,
  where $\pi_i=1-x_i(z_i)\le1/2$, so $\pi_i\le4e(x)/\kappa_0<4p/\kappa_0$. As $e(x)>0=e(z)$, $r=\sum_i\pi_i>0$, and
  $r<12p/\kappa_0$. Lemma~\ref{qd:lem-dilate} in case (I) gives $\sigma[x']$.
\item (M): Lemma~\ref{ol:lem-single} with this $p\le\kappa_0/4$: ordinary regret at most $5pR/\kappa_0^2$ and
  $\E\tau=1/e(x^p)\le4/(3p)$.
\item (Y): after exchanging the names of players $2$ and $3$ if the cycle is left-cyclic, Lemma~\ref{qd:lem-cyclic}:
  ordinary regret at most $15pR/7$ and $\E\tau\le4/(\kappa_0p)$.
\end{itemize}

\emph{A dry edge.} Proposition~\ref{ol:prop-edge} applies; we use its notation.
\begin{itemize}
\item (E1) comes from Lemma~\ref{ol:lem-anchor}: $\sigma[z]$ has ordinary regret $0$, and either $z$ is wet and
  $\E\tau\le1/\kappa_0$, or every row is dry and play is never absorbed.
\item (E2): ordinary regret at most $pR$ and $\E\tau\le1/(p\kappa_0)$.
\item (E3): $x^*$ satisfies~\eqref{qd:TG} with $V=u(x^*)$, by~\eqref{qd:tiesE3}. If $e(x^*)\ge p$, $\sigma[x^*]$ has ordinary
  regret $0$ and $\E\tau\le1/p$. Let $e(x^*)<p$, and write $x^*=(x,y,q)$ for the probabilities with which $A$, $B$ and $K$ play
  label $1$. By~\eqref{ol:eedge} and $a(q),b(q)\ge\kappa_0$, the number $s=x(1-y)+(1-x)y$ satisfies $s\le e(x^*)/\kappa_0<p/\kappa_0\le1/8$.
  If $x\le1/2$, then $y\le2s$ and $x\le s/(1-y)\le2s$; if $x>1/2$, then $1-y\le2s$ and $1-x\le s/y\le2s$. Since the rows
  $(0,0,k)$ are dry and $e(x^*)>0$, $x$ and $y$ are not both $0$.

  \emph{If $x,y\le2s$:} take $z=(0,0,0)$, $S=\{A,B\}$, $\pi_A=x$, $\pi_B=y$. For each $k$ the row $(0,0,k)$ is dry and its
  neighbours $(1,0,k)$, $(0,1,k)$ are wet ($a_k,b_k>0$): case (II), with $0<r\le4s<4p/\kappa_0$.

  \emph{If $1-x,1-y\le2s$ and $c_k=0$ for every $k\in\supp x^*_K$:} take $z=(1,1,k_0)$ for a label $k_0\in\supp x^*_K$, which is a dry row, $S=\{A,B\}$, $\pi_A=1-x$,
  $\pi_B=1-y$. For $k\in\supp x^*_K$ the row $(1,1,k)$ is dry and its neighbours $(0,1,k)$, $(1,0,k)$ are wet: case (II),
  with $r\le4s<4p/\kappa_0$, and $r>0$ because $e(x^*)>0$.

  \emph{If $1-x,1-y\le2s$ and $c_k>0$ for some $k\in\supp x^*_K$:} since $xy\ge9/16$, $e(x^*)\ge xy\,c(q)$ and
  $e(x^*)<p\le\kappa_0/8$, the numbers $c_0,c_1$ are not both positive. Exchanging the names of $K$'s labels if necessary,
  $c_0=0<c_1$; then $e(x^*)\ge xyqc_1\ge\frac9{16}\kappa_0q$, so $q\le16e(x^*)/(9\kappa_0)<2p/\kappa_0$. Take $z=(1,1,0)$, which
  is dry, $S=\{A,B,K\}$, $\pi_A=1-x$, $\pi_B=1-y$, $\pi_K=q$, all below $2p/\kappa_0\le1/4$. The neighbours $(0,1,0)$,
  $(1,0,0)$, $(1,1,1)$ of $z$ are wet ($b_0,a_0,c_1>0$): case (I), with $0<r<6p/\kappa_0$.

  In each case Lemma~\ref{qd:lem-dilate} gives $\sigma[x']$.
\end{itemize}

\emph{Constants.} Wherever Lemma~\ref{qd:lem-dilate} is used, $r<12p/\kappa_0$ and $p\le1/8$, so $r+p<13p/\kappa_0$,
$c<13pR/(\kappa_0^2(1-p))\le\frac{104}7pR\kappa_0^{-2}$, the ordinary regret is at most
$2c+R(r+p)<\bigl(\frac{208}7+13\bigr)pR\kappa_0^{-2}<43pR\kappa_0^{-2}$, and $\E\tau\le8/(7\kappa_0p)$. The other cases have
ordinary regret at most $\max\{pR,5pR\kappa_0^{-2},15pR/7\}$ and $\E\tau$ at most
$\max\{1/\kappa_0,1/(\kappa_0p),1/p,4/(3p),4/(\kappa_0p)\}=4/(\kappa_0p)$. The profiles $\sigma[\cdot]$ have four modes, and the
cyclic profile, used only without a dry edge, has $n_1+n_2+n_3+3$ modes. \qed

\subsection{Proof of Theorem~\ref{ol:thm}}\label{ol:app-proof}

Let $\kappa_0=\kappa_0(G)$ and apply Proposition~\ref{qd:prop-module} with $R=1$ and $p=\kappa_0^2\varepsilon/86\le\kappa_0/8$.
The ordinary regret is at most $43p\kappa_0^{-2}=\varepsilon/2$, and for $n\ge688\kappa_0^{-3}\varepsilon^{-2}$ the honest
deficit is at most $4/(\kappa_0pn)=344/(\kappa_0^3\varepsilon n)\le\varepsilon/2$, which is (i). By
Lemma~\ref{sep:lem-identity} the regret at horizon $n$ is at most the ordinary regret plus $\max_i\E[X_i\min(n,\tau)]/n$,
hence at most $\varepsilon$, which is (ii). In the cyclic case Lemma~\ref{qd:lem-cyclic}(c) bounds the number of modes by
$3+3\bigl(1+8/(7\kappa_0)\bigr)\le6+4/\kappa_0$ if $\lambda>1$, and by $6+A/p=6+86A\kappa_0^{-2}\varepsilon^{-1}$ if $\lambda=1$;
put $A_G=A$. The case of the proof of Proposition~\ref{qd:prop-module} and its data (the witness, the product $x^*$ or the row $z$, and in the cyclic case the shares $\alpha_k$) are chosen once for $G$; only $p$ depends on $\varepsilon$, so $A_G$ depends only on $G$. Finally $\kappa(G)\le\kappa_0(G)$, since $\kappa(G)$ is the least positive number among all $e(a)$ and
$1-e(a)$. \qed

\subsection{Proof of Proposition~\ref{qd:prop-moves}}\label{qd:app-moves}

In this subsection and the next, $G$ is a game as in Section~\ref{ol:sec}, with live states $S$, $|S|=d$, rows $a$ at $u$,
absorption probabilities $e(u,a)$, mean terminal payoffs $R(u,a)\in[0,1]^3$, and $D(u,a)$ as defined there. A
\emph{departure} from $u$ is a date at $u$ at which play is absorbed or crosses. Every positive $D(u,a)$, $e(u,a)$ and
$P(w\mid u,a)$ is at least $\kappa$, since each is a positive entry, or a sum of entries, of a collapsed kernel.

\emph{(a).} We argue by induction on $j$; for $j=0$ there is nothing to prove. Fix a control and a public history $h$
ending at $u$. For $t\ge0$ and a row $a$ at $u$ let $\beta_t(a)$ be the conditional probability, given $h$, that play is still
at $u$ at the $t$-th date after $h$ without a departure in between, and that $a$ is played at that date. Given this, a
departure follows with probability $D(u,a)$, so $\sum_{t,a}\beta_t(a)D(u,a)\le1$. Given that $a$ is played at such a date,
play crosses to $w\ne u$ with probability $P(w\mid u,a)$, and by the induction hypothesis, applied to the history extended
by this date, at least $j$ further crosses then follow with conditional probability at most $\varphi_j(w)$. Hence the
probability of at least $j+1$ crosses after $h$ is at most
\[
 \sum_{t,a}\beta_t(a)\sum_{w\ne u}P(w\mid u,a)\,\varphi_j(w)\ \le\ \sum_{t,a:\,D(u,a)>0}\beta_t(a)\,D(u,a)\,\varphi_{j+1}(u)\
 \le\ \varphi_{j+1}(u).
\]
For the second claim, let $a_j(u)$ be a row at which the maximum in~\eqref{qd:eq-depth} defining $\varphi_j(u)$ is attained
($j\ge1$; any row if there is none), and let the players, at a state $u$ after $m<j$ crosses, play $a_{j-m}(u)$. If
$D(u,a_j(u))>0$ the row is repeated until a departure, which occurs with probability one and is a cross to $w$ with
probability $P(w\mid u,a)/D(u,a)$; by induction the probability of at least $j$ crosses is
$\sum_{w\ne u}\frac{P(w\mid u,a)}{D(u,a)}\varphi_{j-1}(w)=\varphi_j(u)$. If no row at $u$ has $D(u,a)>0$, then
$\varphi_j(u)=0$.

\emph{(b).} By induction $0\le\varphi_j\le1$. Since $\sum_{w\ne u}P(w\mid u,a)/D(u,a)=1-e(u,a)/D(u,a)$, the value
$\varphi_{j+1}(u)$ equals $1$ if and only if some row with $D(u,a)>0$ has $e(u,a)=0$ and $\varphi_j(w)=1$ for every $w\ne u$
with $P(w\mid u,a)>0$; so $\mathcal K_j=\{\varphi_j=1\}$ for every $j$, by induction from $\mathcal K_0=S$. The sets decrease:
$\mathcal K_1\subseteq\mathcal K_0$, and if $\mathcal K_j\subseteq\mathcal K_{j-1}$, a row that places $u$ in $\mathcal K_{j+1}$
also places it in $\mathcal K_j$. If $\mathcal K_{j+1}=\mathcal K_j$ for some $j$, the sets are constant from $j$ on;
otherwise they strictly decrease, and $\mathcal K_d=\emptyset=\mathcal K_{d+1}$. A closed set $K$ lies in every $\mathcal K_j$,
by induction, since a row that keeps $K$ at $u\in K$ crosses only to states of $K$. Conversely, if $\mathcal K_d=\mathcal K_{d+1}$ is
nonempty, every $u\in\mathcal K_d$ has a row with $e(u,a)=0$, $D(u,a)>0$ that crosses only to states of $\mathcal K_d$, so
$\mathcal K_d$ is closed.

\emph{(c).} If $K$ is closed and the players play at each state $u$ of $K$ a row $a_u$ that keeps $K$, play is never absorbed and never leaves
$K$, and at each date a cross occurs with probability at least $\min_{u\in K}D(u,a_u)>0$;
so there are infinitely many crosses with probability one. Suppose that no set is closed, so $\mathcal K_d=\emptyset$ by (b).
We show by induction on $j$ that $\varphi_j(u)\le1-\kappa^j$ for $u\notin\mathcal K_j$; for $j=0$ there is no such $u$. Let
$u\notin\mathcal K_{j+1}$ and let $a$ be a row with $D(u,a)>0$. If $e(u,a)>0$, then
$\sum_{w\ne u}\frac{P(w\mid u,a)}{D(u,a)}\varphi_j(w)\le1-e(u,a)/D(u,a)\le1-\kappa$. If $e(u,a)=0$, then, as
$u\notin\mathcal K_{j+1}$, some $w\notin\mathcal K_j\cup\{u\}$ has $P(w\mid u,a)\ge\kappa$, and the sum is at most
$1-\frac{P(w\mid u,a)}{D(u,a)}(1-\varphi_j(w))\le1-\kappa\cdot\kappa^j$. So $\varphi_{j+1}(u)\le1-\kappa^{j+1}$. With $j=d$,
$b=\max_u\varphi_d(u)\le1-\kappa^d$. Under any control, apply (a) at the history at which the $md$-th cross has just occurred:
the probability of at least $(m+1)d$ crosses is at most $b$ times that of at least $md$ crosses. So the probability of at least
$j$ crosses is at most $b^{\lfloor j/d\rfloor}$, and the expected number of crosses plus one is
$\sum_{j\ge0}\Pp(\text{at least }j\text{ crosses})\le\sum_{j\ge0}b^{\lfloor j/d\rfloor}=d/(1-b)\le d\kappa^{-d}$. \qed

\subsection{Proof of Theorem~\ref{qd:thm}}\label{qd:app-thm}

Fix $\varepsilon\in(0,1)$ and put
\[
 p=\frac{\varepsilon\kappa^{d+2}}{129\,d},\qquad J=d\,\bigl\lceil\kappa^{-d}\log(3/\varepsilon)\bigr\rceil ,
\]
so that $p\le\kappa/8$. Number the crosses of a play $1,2,\dots$; \emph{stretch} $j$ consists of the dates from the date
that follows the $j$-th cross (from date $0$ if $j=0$) up to and including the next departure, or of all later dates if
there is none. Let
$X^J_i=X_i$ if play is absorbed in a stretch $j<J$, and $X^J_i=0$ otherwise; so $0\le X^J_i\le X_i\le1$, and $X^J_i=X_i$
unless there are at least $J$ crosses.

\emph{The games with one live state.} Put $W^J(w)=0$ for $w\in S$. For $j=J-1,\dots,0$ and $u\in S$, let $\Gamma^{j,u}$ be the
game of $\mathcal C_1(1)$ with the labels of $G$ at $u$, in which the row $a$ is absorbed with probability $D(u,a)$ with mean
prize
\[
 r^{j,u}(a)=\frac{e(u,a)R(u,a)+\sum_{w\ne u}P(w\mid u,a)\,W^{j+1}(w)}{D(u,a)}\in[0,1]^3
\]
when $D(u,a)>0$, and otherwise stays; the prize lies in $[0,1]^3$ because it is an average, with the weights
$e(u,a)/D(u,a)$ and $P(w\mid u,a)/D(u,a)$, of $R(u,a)$ and of the vectors $W^{j+1}(w)$, which lie in $[0,1]^3$ as
honest payoffs of games of $\mathcal C_1(1)$ (and $W^J=0$). Every positive absorption probability of
$\Gamma^{j,u}$ is at least $\kappa$, since $D(u,a)$ is a sum of entries of a collapsed kernel. Let
$\sigma^{j,u}$ be the profile of Proposition~\ref{qd:prop-module} for $\Gamma^{j,u}$, a game of $\mathcal C_1(1)$, with $\kappa_0=\kappa$ and this $p$,
and $W^j(u)=\gamma(\Gamma^{j,u};\sigma^{j,u})$ its honest payoff.

\emph{The profile.} The controller records the number $j$ of crosses so far, the current state $u$ and, while $j<J$, a mode
of the controller of $\sigma^{j,u}$; at the start of each stretch $j<J$, at the state $u$, this controller is started at its
initial mode, and at each hold it is updated with the realized row. In stretch $j<J$ the players play $\sigma^{j,u}$; after the
$J$-th cross every player plays the label $0$. This is a finite public controller that reads the live states and the
realized rows, and its profile $\sigma$ lies in $\Sh$. Within a stretch at $u$, whatever the players do, a date with row $a$
is a hold with probability $1-D(u,a)$ and a departure otherwise, and a departure with row $a$ is an absorption with
payoff of mean $R(u,a)$ with probability $e(u,a)/D(u,a)$ and a cross to $w$ with probability $P(w\mid u,a)/D(u,a)$. So the
labels played in a stretch $j<J$ that starts at $u$, up to its departure, have the law of the labels in $\Gamma^{j,u}$ up to
absorption, under the strategies that the players use in the stretch, which may depend on the history before it.

\emph{Honest values.} By backward induction on $j$, in honest play $\E[X^J_i\mid h]=W^j_i(u)$ at every history $h$ at which a
stretch $j\le J$ starts at $u$: for $j=J$ both sides are $0$; for $j<J$, given the departure row $a$, the conditional
expectation of $X^J_i$ is $r^{j,u}_i(a)$, by the induction hypothesis at the next stretch and because the controller of
the next stretch starts afresh; and if there is no departure, $X^J_i=0$, as is the prize in $\Gamma^{j,u}$.

\emph{Deviations.} Let $\delta=43p\kappa^{-2}$. Fix a player $i$ and a strategy $s_i$, which may depend on $n$ and on the
whole history. For a history $h$ at which a stretch $j<J$ starts at $u$, let $M_h$ be the number of stretches with index
below $J$ that start at or after $h$. We show $\E[X^J_i\mid h]\le W^j_i(u)+\delta\,\E[M_h\mid h]$ under $(s_i,\sigma_{-i})$, by
backward induction on $j$. Given $h$, the part of $s_i$ used in the stretch is a strategy of $i$ in $\Gamma^{j,u}$, played
against $\sigma^{j,u}_{-i}$. At a departure with row $a$ that crosses to $w$, the next stretch starts at a history $h'$, and
$\E[X^J_i\mid h']\le W^{j+1}_i(w)+\delta\E[M_{h'}\mid h']$, by the induction hypothesis if $j+1<J$ and trivially if $j+1=J$
(then $X^J_i=0$ and $M_{h'}=0$). At a departure that is an absorption, $X^J_i$ is the terminal payoff, of mean $R_i(u,a)$. So,
given the departure row $a$, the conditional expectation of $X^J_i$ is at most $r^{j,u}_i(a)$ plus $\delta$ times the
conditional expectation of the number of later stretches. Taking expectations, $\E[X^J_i\mid h]$ is at most the payoff of
$i$'s strategy in $\Gamma^{j,u}$ plus $\delta\E[M_h-1\mid h]$, and by Proposition~\ref{qd:prop-module}(a) the payoff in
$\Gamma^{j,u}$ is at most $W^j_i(u)+\delta$. At the initial history, $\E[M]$ is at most the expected number of crosses plus
one, hence at most $d\kappa^{-d}$ by Proposition~\ref{qd:prop-moves}(c), applied to the control defined by $(s_i,\sigma_{-i})$.
So $\E[X^J_i]\le W^0_i(u_0)+\delta d\kappa^{-d}$, where $u_0$ is the initial state.

\emph{Honest delay.} Let $T_j$ be the number of dates of stretch $j$ that are reached. Then $X^J_i\tau=\sum_{j<J}X^J_iT_j$,
since $X^J_i=0$ unless play is absorbed in a stretch $j<J$, and then $\tau$ is the sum of the lengths of the stretches up
to that one. At a history $h$ at which a stretch $j<J$ starts at $u$, given the labels of the stretch and its departure row
$a$, the conditional expectation of $X^J_i$ is $r^{j,u}_i(a)$ (honest values), and it is $0$ if there is no departure. So
$\E[X^J_iT_j\mid h]$ is the expectation of the prize times the time to absorption in $\Gamma^{j,u}$ under $\sigma^{j,u}$,
which is at most $4/(\kappa p)$ by Proposition~\ref{qd:prop-module}(b). By Proposition~\ref{qd:prop-moves}(c) for honest play,
$\E[X^J_i\tau]\le(4/(\kappa p))\,d\kappa^{-d}$.

\emph{Bounds.} Let $b_J=(1-\kappa^d)^{J/d}\le\exp(-\log(3/\varepsilon))=\varepsilon/3$; by Proposition~\ref{qd:prop-moves}(c)
the probability of at least $J$ crosses is at most $b_J$ under every control. For every $n\ge1$, by
Lemma~\ref{sep:lem-identity} and $X_i\ge X^J_i\ge0$,
\[
 \gamma^i_n(\sigma)\ge\E_\sigma\bigl[X^J_i(1-\tau/n)^+\bigr]\ge\E_\sigma X^J_i-\E_\sigma[X^J_i\tau]/n\ge W^0_i(u_0)-
 \frac{4d\kappa^{-d-1}}{pn},
\]
and for every deviation $\gamma^i_n(s_i,\sigma_{-i})\le\gamma^i(s_i,\sigma_{-i})\le\E[X^J_i]+b_J\le W^0_i(u_0)+\delta
d\kappa^{-d}+b_J$. Here $\delta d\kappa^{-d}=43d\kappa^{-d-2}p=\varepsilon/3$, and
$4d\kappa^{-d-1}/(pn)=516d^2\kappa^{-(2d+3)}/(\varepsilon n)\le\varepsilon/3$ for $n\ge1548d^2\kappa^{-(2d+3)}\varepsilon^{-2}$.
So the gain of every deviation at such $n$ is at most $\varepsilon$, which is (ii). For (i), $\gamma^i(\sigma)-\gamma^i_n(\sigma)
=\E[X_i\min(n,\tau)]/n\ge0$ by Lemma~\ref{sep:lem-identity}, and $X_i\min(n,\tau)/n\le X^J_i\tau/n+\one\{X_i\ne X^J_i\}$; so
$\gamma^i(\sigma)-\gamma^i_n(\sigma)\le4d\kappa^{-d-1}/(pn)+b_J\le2\varepsilon/3$. \qed
\section{Proof of the cubic horizon under persistent crossings}\label{cr:app}

Throughout this appendix $G$ is a fixed game of the class of Theorem~\ref{thm:A} with persistent crossings
(Definition~\ref{cr:def-pc}), with live states $s,t$; $\bar u$ denotes the live state other than $u$.

\subsection{Notation and two tools}\label{cr:sec-notation}

\paragraph{Rows and products.} At a live state $u$ a row $a$ is absorbed with probability $e(u,a)$, with mean terminal
vector $R(u,a)\in[0,1]^3$ (defined when $e(u,a)>0$), stays at $u$ (a hold) with probability $P(u\mid u,a)$ and crosses
to $\bar u$ with probability $P(\bar u\mid u,a)$. For a product $y$ at $u$ we write $y(a)=\prod_iy_i(a_i)$ and
\[
 e(u,y)=\sum_ay(a)e(u,a),\quad c(u,y)=\sum_ay(a)P(\bar u\mid u,a),\quad g(u,y)=\sum_ay(a)e(u,a)R(u,a)\in\R^3,
\]
so that $g(u,y)$ is the absorption probability times the mean terminal vector given absorption; when $e(u,y)>0$ we
call $R(u,y)=g(u,y)/e(u,y)$ the \emph{mean terminal vector} of $y$. For a player $i$, a label $a_i$ and a product $y$
we write $(a_i,y_{-i})$ for the product in which $i$ plays $a_i$ and the others play $y_{-i}$. A row or a product at $u$
is \emph{dry} if its absorption probability is $0$. The \emph{support} of a product is the set of rows of positive
probability; a label $a_i$ is \emph{supported} in $y$ if $y_i(a_i)>0$. A dry product has only dry rows in its support.

\paragraph{Naming.} For each player $i$ fix the stationary peer products $y^i(u)$ of Lemma~\ref{poly:lem-natives}, which
attain the minimum in $(T_im_i)(u)=m_i(u)$. Thus for every label $a_i$ at $u$,
\begin{equation}\label{cr:eq-cap}
 g_i(u,a_i,y^i_{-i}(u))+\sum_wP(w\mid u,a_i,y^i_{-i}(u))\,m_i(w)\le m_i(u).
\end{equation}
All profiles below are described for honest play together with one rule: at the end of the first date at which a
player uses a label that is not supported in the product prescribed at that date, that player (the smallest index, if
several) is \emph{named}, and from the next date on the other two play $y^i$ for ever. By Lemma~\ref{poly:lem-natives}
a named player $i$ obtains at most $m_i(w)$ in eventual payoff from the live state $w$ at which it is named.

\paragraph{Accounting.} The following lemma is used for every deviation bound below. It formalizes the
supermartingale arguments of Lemmas~\ref{poly:lem-chartW} and~\ref{poly:lem-chartY}.

\begin{lemma}[accounting]\label{cr:lem-account}
Let $\sigma$ be a profile with the naming rule, $f$ a player, and $U$ a function that assigns to every public history
$h$ ending at a live state, at which $f$ is not named, a number $U(h)\in[0,1]$. For such $h$ and a label $a_f$ let $Z$
be the random variable defined at the end of the date: $Z=X_f$ if play is absorbed at that date, $Z=U(h')$ if play is
live and $f$ is not named at the next history $h'$, and $Z=m_f(w)$ if play is live at $w$ and $f$ has just been named.
Suppose that $\E[Z\mid h,a_f]\le U(h)+\delta(h,a_f)$, where the expectation is over the labels of the other two players
drawn from $\sigma$ and over the transition. If for some $\Delta$ and every strategy $\sigma'_f$ of $f$ and every $T$ the
expected sum of $\delta(h_t,a_{f,t})$ over the dates $t<T$ before absorption and before $f$ is named is at most
$\Delta$, then $\gamma^f(u;\sigma'_f,\sigma_{-f})\le U(h_0)+\Delta$ for every strategy $\sigma'_f$, where $u$ is the
root and $h_0$ the history that consists of the root alone.
\end{lemma}

\begin{proof}
Let $Y_t$ be $X_f$ if play is absorbed before date $t$, $U(h_t)$ if play is live at date $t$ and $f$ is not named, and
$m_f(w_t)$ if $f$ is named, where $w_t$ is the state at date $t$. Before naming,
$\E[Y_{t+1}-Y_t\mid h_t]\le\E[\delta(h_t,a_{f,t})\mid h_t]$ by assumption (the label $a_{f,t}$ may be randomized by $f$;
the other labels are drawn independently from $\sigma$). After naming, $\E[Y_{t+1}-Y_t\mid h_t]\le0$ by
\eqref{cr:eq-cap}, and after absorption $Y$ is constant. Hence $\E Y_T\le U(h_0)+\Delta$ for every $T$. Since $Y_T\ge0$,
$Y_T\to X_f$ on absorbed plays and $X_f=0$ on plays that are never absorbed, Fatou's lemma gives
$\E X_f\le\liminf_T\E Y_T$.
\end{proof}

\noindent From ordinary regret and honest absorption time to every horizon we use, as in
Lemma~\ref{poly:lem-uniform}: if a profile has ordinary regret at most $\varepsilon_0$ from $u$ and honest
$\E\tau\le T$, then by Lemma~\ref{sep:lem-identity} its honest deficit at horizon $n$ is at most
$\E[X_i\min(n,\tau)]/n\le T/n$, and every deviation's $n$-round average is at most its eventual payoff; so at every
$n\ge T/\varepsilon_0$ the honest $n$-round average is within $\varepsilon_0$ of the honest payoff and the regret at
horizon $n$ is at most $2\varepsilon_0$. \hfill($\ast$)

\subsection{The limit of the discounted equilibria}\label{cr:sec-limit}

Fix discount factors $\beta_n\to1$ and stationary $\beta_n$-discounted equilibria $x^n$ as in
Definition~\ref{cr:def-pc}, and let $V^n(u)\in[0,1]^3$ be their discounted payoffs from $u$. Against the stationary
products $x^n_{-i}$, player $i$ faces a discounted Markov decision problem with two live states; its optimal value is
$V^n_i$ and satisfies the optimality equation, and $x^n_i(u)$ puts positive weight only on maximizing labels
(\hyperlink{cite.puterman1994}{Puterman}, \hyperlink{cite.puterman1994}{1994}). With $d_n=1-\beta_n$ this reads: for every player $i$, state $u$ and label $a_i$,
\begin{equation}\label{cr:eq-bellman}
 V^n_i(u)\ge g_i(u,a_i,x^n_{-i}(u))+\beta_n\sum_wP(w\mid u,a_i,x^n_{-i}(u))V^n_i(w),
\end{equation}
with equality if $a_i$ is supported in $x^n_i(u)$. (A date at which play is absorbed contributes its terminal payoff
undiscounted from that date, which is the convention $\E[\beta^{\tau-1}X]$ of Section~\ref{cr:sec}.)

\begin{lemma}[limit objects]\label{cr:lem-limit}
Along a subsequence, $x^n(u)\to x(u)$ and $V^n(u)\to W(u)$ for both $u$, and
$c_0:=\min_uc(u,x(u))>0$. Moreover:
\begin{itemize}
\item[(a)] for every $i$, $u$ and label $a_i$, $W_i(u)\ge g_i(u,a_i,x_{-i}(u))+\sum_wP(w\mid u,a_i,x_{-i}(u))W_i(w)$,
  with equality if $a_i$ is supported in $x_i(u)$;
\item[(b)] $W_i(u)\ge m_i(u)$ for every $i$ and $u$;
\item[(c)] for every $i$, $u$ and label $a_i$,
  $g_i(u,a_i,x_{-i}(u))+\sum_wP(w\mid u,a_i,x_{-i}(u))\,m_i(w)\le W_i(u)$.
\end{itemize}
\end{lemma}

\begin{proof}
The products and the values lie in compact sets, so a subsequence converges; $c(u,\cdot)$ is continuous, so
$c(u,x(u))\ge\liminf_nc(u,x^n(u))>0$. (a) The two sides of \eqref{cr:eq-bellman} are continuous in $(\beta,x,V)$. A label
supported in the limit $x_i(u)$ is supported in $x^n_i(u)$ for all large $n$, so the equality passes to the limit too.
(b) For $\beta\in(0,1]$ and $z\in[0,1]^{\{s,t\}}$ let
$(T^\beta_iz)(u)=\min_{y}\max_{a_i}[g_i(u,a_i,y_{-i})+\beta\sum_wP(w\mid u,a_i,y_{-i})z(w)]$, the minimum over peer
products; $T^1_i=T_i$ is the operator of Lemma~\ref{poly:lem-natives}. Each $T^\beta_i$ is monotone, and for $\beta<1$ it
is a contraction with a unique fixed point $z^\beta$. By \eqref{cr:eq-bellman}, $V^n_i(u)=\max_{a_i}[\cdots]\ge
(T^{\beta_n}_iV^n_i)(u)$; iterating, $V^n_i\ge(T^{\beta_n}_i)^kV^n_i\to z^{\beta_n}$. Since $z^\beta\ge0$ and
$T^\beta_i$ is monotone, $z^\beta=(T^\beta_i)^kz^\beta\ge(T^\beta_i)^k0$ for every $k$. The bracket for $\beta$ and for
$1$ differ by at most $1-\beta$ when $z\in[0,1]$, and $T^\beta_i$ is $1$-Lipschitz in the sup norm, so
$|(T^\beta_i)^k0-T_i^k0|\le k(1-\beta)$. Hence $W_i\ge\lim_n(T^{\beta_n}_i)^k0=T_i^k0$ for every $k$, and
$W_i\ge\lim_kT_i^k0=m_i$. (c) follows from (a), (b) and $P\ge0$.
\end{proof}

\begin{lemma}[an absorbing limit]\label{cr:lem-wet}
If $e(u,x(u))>0$ for some $u$, then the profile that plays $x(u)$ at every date at $u$, with the naming rule, has
ordinary regret $0$ from both roots, honest payoff $W(u)$ from $u$, and honest $\E\tau\le T_0$ for a constant $T_0$ that
depends on $x$ only. In particular it satisfies the conclusion of Theorem~\ref{cr:thm} at every horizon
$n\ge2T_0/\varepsilon$.
\end{lemma}

\begin{proof}
Let $\rho=\min\{e(u,x(u)),\,c(\bar u,x(\bar u))e(u,x(u))\}>0$ for a state $u$ with $e(u,x(u))>0$; from either state
honest play is absorbed within two dates with probability at least $\rho$, so $\E\tau\le2/\rho=:T_0$. Averaging the
equalities of Lemma~\ref{cr:lem-limit}(a) over the supported labels of $x_i(u)$ gives
$W_i(u)=g_i(u,x(u))+\sum_wP(w\mid u,x(u))W_i(w)$; the honest payoff $H$ satisfies the same linear equations, and the
difference $D=W-H$ satisfies $D=P_xD$ with a substochastic matrix $P_x$ whose powers tend to $0$; so $H=W$. For a
deviation of $f$ apply Lemma~\ref{cr:lem-account} with $U(h)=W_f(\text{state of }h)$: a supported label gives
$\E[Z\mid h,a_f]=U(h)$ by Lemma~\ref{cr:lem-limit}(a), and an unsupported label gives $\E[Z\mid h,a_f]\le U(h)$ by
Lemma~\ref{cr:lem-limit}(c). So $\Delta=0$. The last sentence is ($\ast$) with $\varepsilon_0=\varepsilon/2$.
\end{proof}

\noindent From now on $x(s)$ and $x(t)$ are both dry. Write $e^n_u=e(u,x^n(u))$, $c^n_u=c(u,x^n(u))$,
$g^n_u=g(u,x^n(u))$ and $V^n_u=V^n(u)$; for large $n$, $c^n_u\ge c_0/2$.

\begin{lemma}[the ledger of a dry limit]\label{cr:lem-dry}
For every $n$ and $u$,
\begin{equation}\label{cr:eq-ledger}
 g^n_u=d_nV^n_u+\beta_ne^n_uV^n_u+\beta_nc^n_u(V^n_u-V^n_{\bar u}).
\end{equation}
If $e^n_s+e^n_t=0$ for infinitely many $n$, then $W=0$, and the profile that plays the dry product $x(u)$ at $u$, with
the naming rule, has regret $0$ and honest deficit $0$ at every horizon. Otherwise, for large $n$ let
$\Lambda_n=c^n_te^n_s+c^n_se^n_t>0$ and $M_n=(c^n_tg^n_s+c^n_sg^n_t)/\Lambda_n$. Then:
\begin{itemize}
\item[(a)] $M_n=\bigl[d_n(c^n_tV^n_s+c^n_sV^n_t)+\beta_n(c^n_te^n_sV^n_s+c^n_se^n_tV^n_t)\bigr]/\Lambda_n$, and $M_n$ is a
  convex combination of the mean terminal vectors of $x^n(s)$ and $x^n(t)$ (those of positive absorption probability);
\item[(b)] $W(s)=W(t)=:W$, and every limit point $M$ of $(M_n)$ satisfies $M\ge W$ coordinatewise;
\item[(c)] for large $n$ and every coordinate, $d_nV^n_{u,i}\le2\Lambda_n/c_0$ and
  $|V^n_{s,i}-V^n_{t,i}|\le24\Lambda_n/c_0^2$; moreover $\tfrac{c_0}2(e^n_s+e^n_t)\le\Lambda_n\le e^n_s+e^n_t$.
\end{itemize}
\end{lemma}

\begin{proof}
For each coordinate $i$, averaging the equalities in \eqref{cr:eq-bellman} for player $i$ over the labels of
$x^n_i(u)$ gives
$V^n_u=g^n_u+\beta_n[(1-e^n_u-c^n_u)V^n_u+c^n_uV^n_{\bar u}]$, which is \eqref{cr:eq-ledger}. If $e^n_s+e^n_t=0$, then
$g^n=0$ and $V^n=0$, and \eqref{cr:eq-bellman} with $V^n=0$ gives $g_i(u,a_i,x^n_{-i}(u))=0$ for every label; in the
limit $g_i(u,a_i,x_{-i}(u))=0$ and, by Lemma~\ref{cr:lem-limit}(b), $m=0$. So in Lemma~\ref{cr:lem-account} with
$U\equiv0$ every label gives $\E[Z\mid h,a_f]\le0$; the honest play is never absorbed and pays $0$, and so does every
$n$-round average. (a) Add $c^n_t$ times \eqref{cr:eq-ledger} at $s$ to $c^n_s$ times \eqref{cr:eq-ledger} at $t$: the terms
$\beta_nc^n_tc^n_s(V^n_s-V^n_t)$ and $\beta_nc^n_sc^n_t(V^n_t-V^n_s)$ cancel. The second statement holds because
$g^n_u=e^n_uR(u,x^n(u))$, with weights $c^n_te^n_s/\Lambda_n$ and $c^n_se^n_t/\Lambda_n$. (b) By \eqref{cr:eq-ledger},
$\beta_nc^n_u|V^n_{u,i}-V^n_{\bar u,i}|\le g^n_{u,i}+d_nV^n_{u,i}+e^n_uV^n_{u,i}\le2e^n_u+d_n\to0$, since $x(u)$ is dry;
with $c^n_u\ge c_0/2$ the limits coincide. All terms in (a) are nonnegative, so $M_{n,i}\ge\beta_n(c^n_te^n_sV^n_{s,i}+
c^n_se^n_tV^n_{t,i})/\Lambda_n$, a convex combination of $V^n_{s,i},V^n_{t,i}$ times $\beta_n$, which tends to $W_i$.
(c) From (a) and $M_{n,i}\le1$: $d_n(c^n_tV^n_{s,i}+c^n_sV^n_{t,i})\le\Lambda_n$, so $d_nV^n_{u,i}\le2\Lambda_n/c_0$. Then
\eqref{cr:eq-ledger} gives $\beta_nc^n_u|V^n_{u,i}-V^n_{\bar u,i}|\le e^n_u+d_nV^n_{u,i}+e^n_u\le4\Lambda_n/c_0+
2\Lambda_n/c_0$, using $e^n_u\le2\Lambda_n/c_0$ (from $\Lambda_n\ge c^n_{\bar u}e^n_u$); with $\beta_n\ge\frac12$ and
$c^n_u\ge c_0/2$ this gives $|V^n_{u,i}-V^n_{\bar u,i}|\le24\Lambda_n/c_0^2$. The last claim follows from $c_0/2\le c^n_u\le1$.
\end{proof}

\noindent From now on $\Lambda_n>0$ for all $n$ of the subsequence; we pass to a further subsequence along which $M_n$
converges to $M\ge W$, and along which each of the finitely many weights $\omega^n_{u,L}\in[0,1]$ of
Section~\ref{cr:sec-masks} converges.

\subsection{Masks and their weights}\label{cr:sec-masks}

\paragraph{Pure and mixed players.} At a state $u$, a player $i$ is \emph{pure at $u$} if $x_i(u)$ puts probability
$1$ on one label, its \emph{limit label} $\bar a_i(u)$; its other label is $b_i(u)$, and $r^n_i(u)=x^n_i(u)(b_i(u))\to0$
(possibly $r^n_i(u)=0$). Otherwise $i$ is \emph{mixed at $u$}: both labels have positive probability in $x_i(u)$, hence in
$x^n_i(u)$ for large $n$. Let $\mathcal P_u$ and $\mathcal K_u$ be the sets of pure and of mixed players at $u$. A
\emph{context} at $u$ is a choice $\eta$ of labels for the players of $\mathcal K_u$; its probability
$x^n_{\mathcal K}(\eta)=\prod_{k\in\mathcal K_u}x^n_k(u)(\eta_k)$ tends to $x_{\mathcal K}(\eta)>0$. A \emph{mask} at $u$ is a
nonempty set $L\subseteq\mathcal P_u$. For a mask $L$ and a context $\eta$ let $a^{L,\eta}$ be the row in which the
players of $L$ play $b$, the other pure players play their limit labels and the mixed players play $\eta$. Put
\[
 E^n_{u,L}=\sum_\eta x^n_{\mathcal K}(\eta)\,e(u,a^{L,\eta}),\qquad E_{u,L}=\sum_\eta x_{\mathcal K}(\eta)\,e(u,a^{L,\eta}),
\]
\[
 \varphi^n_{u,L}=\prod_{i\in L}r^n_i(u)\prod_{i\in\mathcal P_u\setminus L}(1-r^n_i(u))\,E^n_{u,L},\qquad
 \omega^n_{u,L}=c^n_{\bar u}\varphi^n_{u,L}/\Lambda_n .
\]
The mask $L$ is \emph{absorbing} if $E_{u,L}>0$, that is, if $e(u,a^{L,\eta})>0$ for some context $\eta$; then
$E^n_{u,L}\to E_{u,L}$, and otherwise $E^n_{u,L}=0$ for all large $n$. For an absorbing mask let $R_{u,L}$ be the mean
terminal vector of the product in which the players of $L$ play $b$, the other pure players their limit labels and
the mixed players $x_{\mathcal K}(u)$:
$R_{u,L}=\sum_\eta x_{\mathcal K}(\eta)e(u,a^{L,\eta})R(u,a^{L,\eta})/E_{u,L}$. The mask is \emph{material} if
$\lim_n\omega^n_{u,L}>0$; we write $\omega_{u,L}$ for the limit.

\begin{lemma}[the limit law and its masks]\label{cr:lem-mask}
\begin{itemize}
\item[(a)] $\sum_{u,L}\omega^n_{u,L}=1$, and $M=\sum\omega_{u,L}R_{u,L}$, the sum over the material masks.
\item[(b)] A material mask $L$ at $u$ is absorbing, and no nonempty proper subset of $L$ is absorbing.
\item[(c)] If at a state $u$ with exactly one mixed player $k$ the pair $\mathcal P_u=\{i,j\}$ is material, then for
  both labels $\ell$ of $k$ the rows $(b_i,\bar a_j,\ell)$ and $(\bar a_i,b_j,\ell)$ are dry.
\item[(d)] If all players are pure at $u$ and either $\{1,2,3\}$ or two different pairs are material masks at $u$, then
  the three rows in which one player plays $b$ and the others their limit labels are dry.
\item[(e)] If all players are pure at $u$ and neither case of (d) holds, then at most one pair $\{i,j\}$ is material at
  $u$; its rows $(b_i,\bar a_{-i})$ and $(b_j,\bar a_{-j})$ are dry; and the only other material mask at $u$ that may
  exist is $\{k\}$, $k$ the third player.
\item[(f)] At a state with at least two mixed players every mask has one element.
\end{itemize}
\end{lemma}

\begin{proof}
Every row of $x^n(u)$ in which all pure players play their limit labels is in the support of the dry product $x(u)$
and is therefore dry. Sorting the other rows by the set of pure players that play $b$ and using independence,
$e^n_u=\sum_L\varphi^n_{u,L}$ and $g^n_u=\sum_L\varphi^n_{u,L}R^n_{u,L}$, where $R^n_{u,L}$ is the mean terminal
vector of the rows of mask $L$ under $x^n_{\mathcal K}$. Hence $\sum\omega^n=(c^n_te^n_s+c^n_se^n_t)/\Lambda_n=1$ and
$M_n=\sum\omega^n_{u,L}R^n_{u,L}$. For a material mask, (b) gives $E_{u,L}>0$, so $R^n_{u,L}\to R_{u,L}$; the other
terms have weights tending to $0$ and bounded vectors. This proves (a) once (b) is shown. (b) If $L$ is not absorbing,
$\varphi^n_{u,L}=0$ for large $n$. Let $\emptyset\ne L'\subsetneq L$ be absorbing. If $r^n_i=0$ for some $i\in L'$, then
$\varphi^n_{u,L}=0$. Otherwise $\Lambda_n\ge c^n_{\bar u}e^n_u\ge c^n_{\bar u}\varphi^n_{u,L'}$, so
\[
 \omega^n_{u,L}\le\frac{\varphi^n_{u,L}}{\varphi^n_{u,L'}}=\prod_{i\in L\setminus L'}\frac{r^n_i}{1-r^n_i}\cdot
 \frac{E^n_{u,L}}{E^n_{u,L'}}\to0 .
\]
(c) By (b) the masks $\{i\}$ and $\{j\}$ are not absorbing; since both contexts have positive limit probability, all
four rows are dry. (d) If $\{1,2,3\}$ is material, no singleton is absorbing by (b). If $\{i,j\}$ and $\{j,k\}$ are
material, (b) applied to each excludes $\{i\},\{j\}$ and $\{j\},\{k\}$. (e) The material masks form a family in which,
by (b), no member contains an absorbing proper subset. Without $\{1,2,3\}$ and with at most one pair, say $\{i,j\}$, the
material masks are $\{i,j\}$ and singletons, and (b) excludes $\{i\}$ and $\{j\}$. (f) A mask is a nonempty set of pure
players. (Every state is covered: with $0$ or $1$ pure players by (f); with $2$ pure players the only mask with
more than one element is the pair $\mathcal P_u$, so either (c) applies or every material mask at $u$ is a singleton;
with $3$ pure players by (d) or (e).)
\end{proof}

\noindent A program of Section~\ref{sec:code} enumerates every pattern of absorbing masks for $0$ to $3$ pure players
and every family of candidate material masks allowed by (b), and confirms the case split (c)--(f); the proof above
does not rely on it.

\begin{definition}[relay]\label{cr:def-relay}
A \emph{relay} at a live state $u$ is a pure row $z$ at $u$ such that $e(u,z)=0$, $P(\bar u\mid u,z)>0$, and for every
player $i$ and every label $a_i$ the row $(a_i,z_{-i})$ is dry.
\end{definition}

\begin{corollary}[three cases]\label{cr:cor-cases}
Exactly one of the following holds.
\begin{itemize}
\item[(R)] Some live state has a relay.
\item[(P)] No live state has a relay, and some material mask is a pair $\{i,j\}$ at a state $u$ at which all players
  are pure, with $R_{u,\{i,j\}}\ge W$.
\item[(S)] Neither (R) nor (P) holds. Then every material mask is a singleton or a pair as in (P) with
  $R_{u,\{i,j\}}\not\ge W$.
\end{itemize}
If the hypothesis of Lemma~\ref{cr:lem-mask}(c) or (d) holds at a state, (R) holds.
\end{corollary}

\begin{proof}
Under (c), the two rows $(\bar a_i,\bar a_j,\ell)$ are in the support of the dry $x(u)$, every unilateral deviation from
either of them is dry (a deviation of $k$ leads to the other one), and $c(u,x(u))=\sum_\ell x_k(u)(\ell)P(\bar u\mid
u,(\bar a_i,\bar a_j,\ell))\ge c_0>0$, so one of them is a relay. Under (d) the row $x(u)$ itself is a relay, as
$c(u,x(u))\ge c_0$. If no state has a relay, the hypotheses of (c) and (d) hold at no state; so at a state with two
pure players the pair is not material, and by (e) and (f) every material mask is a
singleton or a pair at a state where all players are pure.
\end{proof}

\subsection{Indifference of the issuing players}\label{cr:sec-pins}

\begin{lemma}[indifference]\label{cr:lem-pins}
\begin{itemize}
\item[(a)] If $\{i\}$ is a material mask at $u$, then $R_{u,\{i\},i}=W_i$.
\item[(b)] If, at a state $u$ where all players are pure, $\{i,j\}$ is a material mask and no other mask with two or
  three elements is material at $u$, then $R_{u,\{i,j\},i}=W_i$ and $R_{u,\{i,j\},j}=W_j$.
\end{itemize}
\end{lemma}

\begin{proof}
In both parts let $L$ be the material mask ($L=\{i\}$ in (a), $L=\{i,j\}$ in (b)) and $b=b_i(u)$. As $\omega_{u,L}>0$, $r^n_i(u)>0$ for large $n$, so $b$ is
supported in $x^n_i(u)$ and \eqref{cr:eq-bellman} is an equality for $b$. Let $\epsilon_n=e(u,b,x^n_{-i}(u))$ and
$\gamma_n=c(u,(b,x^n_{-i}(u)))$, and let $\pi_n$ be the mean of $i$'s terminal payoff given absorption under
$(b,x^n_{-i}(u))$. Exactly as \eqref{cr:eq-ledger}, the equality gives
\begin{equation}\label{cr:eq-pin}
 \pi_n=\frac{d_nV^n_{u,i}}{\epsilon_n}+\beta_nV^n_{u,i}+\beta_n\frac{\gamma_n}{\epsilon_n}(V^n_{u,i}-V^n_{\bar u,i}).
\end{equation}
By Lemma~\ref{cr:lem-dry}(c) and $\gamma_n\le1$, for large $n$ the first and the last terms are at most
$(2/c_0+24/c_0^2)\Lambda_n/\epsilon_n$ in absolute value.
(a) For a mask $L'\ni i$ at $u$ put $\nu^n_{L'}=\bigl(\prod_{j\in L'\setminus\{i\}}r^n_j\bigr)\bigl(\prod_{j\in\mathcal P_u
\setminus L'}(1-r^n_j)\bigr)$. Sorting the rows of $(b,x^n_{-i}(u))$ by the set of pure players that play their label
$b$, as in the proof of Lemma~\ref{cr:lem-mask}(a), and using independence,
\[
 \epsilon_n=\sum_{L'\ni i}\nu^n_{L'}E^n_{u,L'},\qquad
 \epsilon_n\pi_n=g_i(u,b,x^n_{-i}(u))=\sum_{L'\ni i}\nu^n_{L'}\sum_\eta x^n_{\mathcal K}(\eta)\,e(u,a^{L',\eta})R_i(u,a^{L',\eta}).
\]
For $L'=\{i\}$ we have $\nu^n_{\{i\}}\to1$, $E^n_{u,\{i\}}\to E_{u,\{i\}}>0$ (the mask is absorbing by
Lemma~\ref{cr:lem-mask}(b)), and the inner sum tends to $E_{u,\{i\}}R_{u,\{i\},i}$. Every other $L'$ contains a player
$j\ne i$, so $\nu^n_{L'}\le r^n_j\to0$, while its inner sum lies in $[0,E^n_{u,L'}]\subseteq[0,1]$. Hence
$\epsilon_n\to E_{u,\{i\}}$, $\epsilon_n\pi_n\to E_{u,\{i\}}R_{u,\{i\},i}$ and $\pi_n\to R_{u,\{i\},i}$. On the right side of
\eqref{cr:eq-pin}, $\beta_nV^n_{u,i}\to W_i$, and the other two terms tend to $0$, since $\Lambda_n\le e^n_s+e^n_t\to0$
($x$ is dry) while $\epsilon_n$ has a positive limit. So $R_{u,\{i\},i}=W_i$.
(b) Write $r_\ell=r^n_\ell(u)$ and $k$ for the third player. Masks $\{i\}$ and $\{j\}$ are not absorbing
(Lemma~\ref{cr:lem-mask}(b)), so
$\epsilon_n=r_j(1-r_k)E_{u,\{i,j\}}+r_k(1-r_j)E^n_{u,\{i,k\}}+r_jr_kE^n_{u,\{1,2,3\}}$ (all players are pure, so
$E^n=E$). Since $\omega^n_{u,\{i,j\}}=c^n_{\bar u}r_ir_j(1-r_k)E_{u,\{i,j\}}/\Lambda_n$ has a positive limit
$\omega$, for large $n$ we have $\Lambda_n\le(2/\omega)r_ir_jE_{u,\{i,j\}}$. So $\Lambda_n/\epsilon_n\le
(4/\omega)r_i\to0$, since $\epsilon_n\ge r_j(1-r_k)E_{u,\{i,j\}}\ge\frac12r_jE_{u,\{i,j\}}$ for large $n$; so the right
side of \eqref{cr:eq-pin} tends to $W_i$. The mask $\{i,k\}$ is not material by hypothesis, so
$c^n_{\bar u}r_ir_k(1-r_j)E_{u,\{i,k\}}/\Lambda_n\to0$; with $\Lambda_n\le(2/\omega)r_ir_jE_{u,\{i,j\}}$ this gives $r_kE_{u,\{i,k\}}/r_j\to0$; also $r_jr_k/r_j=r_k\to0$. Thus
the absorption law under $(b,x^n_{-i}(u))$ tends to that of the row $(b_i,b_j,\bar a_k)$, whose mean terminal vector
is $R_{u,\{i,j\}}$, and $R_{u,\{i,j\},i}=W_i$. The same holds for $j$.
\end{proof}

\subsection{Case (R): a relay}\label{cr:sec-fold}

\begin{lemma}[reduction to one live state; the only use of Theorem~\ref{ol:thm}]\label{cr:lem-fold}
Suppose $z$ is a relay at $u$, with $c=P(\bar u\mid u,z)>0$, and let $v=\bar u$. Let $\Gamma$ be the game with the one
live state $v$, the labels of $G$ at $v$, and, for each row $a$, absorption with probability $e(v,a)$ and mean
terminal vector $R(v,a)$, and otherwise a stay at $v$ (the probability $P(u\mid v,a)$ of $G$ is added to that of a
hold). Then for every $\varepsilon\in(0,1)$ and each initial live state of $G$ there is a profile of $\Sh$ satisfying
(i) and (ii) of Theorem~\ref{cr:thm} at every horizon $n\ge N$ with $N=\max\{C_\Gamma(\varepsilon')^{-2},\,
2/(c\varepsilon)\}$, $\varepsilon'=c\varepsilon/8$, where $C_\Gamma$ is the constant of Theorem~\ref{ol:thm} for $\Gamma$.
\end{lemma}

\begin{proof}
$\Gamma$ is a game with one live state, two labels per player and terminal payoffs in $[0,1]^3$, in which a row may be
absorbed with any probability; Theorem~\ref{ol:thm} gives a profile $\sigma^\Gamma$ of the public history of $\Gamma$
whose honest $n$-round average is within $\varepsilon'$ of its expected terminal payoff and whose regret is at most
$\varepsilon'$ at every $n\ge N_\Gamma:=C_\Gamma(\varepsilon')^{-2}$. For a fixed deviation the $n$-round averages tend to
the eventual payoffs (Lemma~\ref{sep:lem-identity}), so the ordinary regret of $\sigma^\Gamma$ is at most $\varepsilon'$;
and its honest deficit is at most $\varepsilon'$ for $n\ge N_\Gamma$.

\emph{The profile.} For a public history $h$ of $G$ let $\phi(h)$ be the history of $\Gamma$ obtained by deleting
every date at $u$ and replacing the outcome ``cross to $u$'' of every date at $v$ by ``stay at $v$''. The profile
$\sigma$ plays $z$ at every date at $u$, and $\sigma^\Gamma(\phi(h))$ at every date at $v$. It is a profile of $\Sh$.

\emph{Honest play.} At $u$ honest play is never absorbed and returns to $v$ after a number of dates $L$ with
$\Pp(L=\ell)=(1-c)^{\ell-1}c$; the image of honest play under $\phi$ is honest play of $\Gamma$, and the honest
eventual payoffs agree.

\emph{Ordinary regret.} Let $f$ deviate in $G$ with a strategy $\sigma'_f$. Define a strategy of $f$ in $\Gamma$: at each
date of $\Gamma$, $f$ simulates, with its own randomization, the dates of $G$ that $\phi$ deletes. When a date of
$\Gamma$ ends with a stay after the row $a$, $f$ decides with probabilities proportional to $P(v\mid v,a)$ and $P(u\mid
v,a)$ whether in $G$ it was a hold or a cross; after a cross it simulates the play at $u$, in which the peers play the
pure labels $z_{-f}$, $f$ plays $\sigma'_f$, and the transition is drawn from $G$; since every row $(a_f,z_{-f})$ is dry,
the simulated play at $u$ ends only by a return to $v$, or never. Then $f$ plays at $v$ what $\sigma'_f$ plays after the
simulated history; if a simulated stay at $u$ never ends, $f$ plays any fixed label from then on. The joint law of
the history of $\Gamma$ and the simulated dates equals the law in $G$ of $(\phi(h),\text{deleted dates})$ under
$(\sigma'_f,\sigma_{-f})$, as long as no simulated stay at $u$ is infinite. On plays of $G$ with an infinite stay at $u$
the payoff in $G$ is $0$, and on the others the terminal payoffs coincide. The simulating strategy uses private
randomization and memory; by Lemma~\ref{sep:lem-kuhn} it has the same payoffs as a behavioral strategy of $\Gamma$.
Hence the eventual payoff of $\sigma'_f$ in $G$ is at most that of a deviation in $\Gamma$, which is at most the honest
payoff plus $\varepsilon'$. The same holds from the root $u$ (the initial stay at $u$ is simulated in the same way).

\emph{Honest deficit.} Number the dates at $v$ of honest play $1,2,\dots$; let $L_k$ be the length of the stay at $u$
that follows the $k$-th date at $v$ ($L_k=0$ if that date does not cross) and $L_0$ the initial stay if the root is
$u$. Let $\tau_\Gamma$ be the number of unpaid rounds of the image in $\Gamma$. Then
$\tau=\tau_\Gamma+L_0+\sum_{k<\tau_\Gamma}L_k$. Since $\min\{n,a+b\}\le\min\{n,a\}+b$ for $a,b\ge0$, and since
$\min(n,\tau)\le n=\min(n,\tau_\Gamma)$ when $\tau_\Gamma>n$ (also when $\tau_\Gamma=\infty$),
\[
 \min(n,\tau)\le\min(n,\tau_\Gamma)+L_0+\sum_{k=1}^{\min(n,\tau_\Gamma)}\tilde L_k ,
\]
where $\tilde L_k\ge L_k$ are independent geometric variables of mean $1/c$, independent of the play at $v$ (realize
the stay at $u$ after the $k$-th date at $v$ as $\tilde L_k$ if that date crosses). Multiplying by $X_i\ge0$ and using
independence,
\[
 \E[X_i\min(n,\tau)]\le(1+1/c)\,\E[X_i\min(n,\tau_\Gamma)]+1/c .
\]
Dividing by $n$: the honest deficit in $G$ is at most $(1+1/c)\varepsilon'+1/(cn)\le\varepsilon/4+\varepsilon/2$ for
$n\ge N$. With the ordinary regret at most $\varepsilon'\le\varepsilon/8$ and Lemma~\ref{sep:lem-identity}, the regret at
horizon $n$ is at most $\varepsilon/8+3\varepsilon/4<\varepsilon$.
\end{proof}

\subsection{Case (P): a pair that covers the limit value}\label{cr:sec-pair}

\begin{lemma}[two issuing players]\label{cr:lem-pair}
In case (P), with pair $\{i,j\}$ at $u$, third player $k$, $e_{ij}=e(u,(b_i,b_j,\bar a_k))>0$ and $Q=R_{u,\{i,j\}}\ge W$,
let $p\in(0,\frac12]$ and let $\sigma_p$ be: at $u$, players $i$ and $j$ play $b_i$ and $b_j$ with probability $p$ each,
independently, and $k$ plays $\bar a_k$; at $\bar u$, play $x(\bar u)$; with the naming rule. Then from both roots the
honest payoff is $Q$, the ordinary regret is at most $2p$, and $\E\tau\le(1+2/c_0)(1+1/(p^2e_{ij}))$.
\end{lemma}

\begin{proof}
At $u$ the rows of $\sigma_p$ are $(\bar a_i,\bar a_j,\bar a_k)=x(u)$, which is dry, $(b_i,\bar a_j,\bar a_k)$ and
$(\bar a_i,b_j,\bar a_k)$, which are dry by Lemma~\ref{cr:lem-mask}(e), and $(b_i,b_j,\bar a_k)$; so each date at $u$ is
absorbed with probability exactly $p^2e_{ij}$, with mean terminal vector $Q$. The product $x(\bar u)$ is dry and crosses
with probability at least $c_0$ at every date. The number of dates at $u$ before absorption has mean $1/(p^2e_{ij})$;
every stay at $\bar u$ starts at the root or after a date at $u$ and has mean length at most $1/c_0$; this gives the
bound on $\E\tau$, and the honest payoff is $Q$.
Apply Lemma~\ref{cr:lem-account} to a deviating player $f$ with $U\equiv Q_f$. At $u$, if $f\in\{i,j\}$, both labels of
$f$ are supported; each leads to absorption with mean terminal vector $Q$ or to a live state, so
$\E[Z\mid h,a_f]=Q_f$. At $u$, if $f=k$, the label $\bar a_k$ gives $\E[Z\mid h,a_f]=Q_k$; the label $b_k$ names $k$, and
with probability at least $(1-p)^2\ge1-2p$ the others play $\bar a_{-k}=x_{-k}(u)$, where
Lemma~\ref{cr:lem-limit}(c) bounds the expectation by $W_k\le Q_k$; so $\E[Z\mid h,b_k]\le Q_k+2p$. At $\bar u$ a supported
label leads to a dry row and $\E[Z\mid h,a_f]=Q_f$; an unsupported label names $f$, and Lemma~\ref{cr:lem-limit}(c) gives
$\E[Z\mid h,a_f]\le W_f\le Q_f$. A positive $\delta$ occurs only at the date at which $f$ is named, so $\Delta=2p$.
\end{proof}

\noindent With $p=\varepsilon/4$, ($\ast$) gives the conclusion of Theorem~\ref{cr:thm} at every
$n\ge K\varepsilon^{-3}$ with $K=64(1+2/c_0)(1+1/e_{ij})$.

\subsection{Case (S): rows with one issuing player}\label{cr:sec-mono}

\paragraph{Offers.} In case (S) let $\mathcal M$ be the set of material singleton masks; we call $m=(u_m,\{o_m\})\in
\mathcal M$ an \emph{offer} of the \emph{issuer} $o_m$ at $u_m$, with label $b_m=b_{o_m}(u_m)$. The \emph{offer product}
at $u_m$ with probability $\pi$ is: $o_m$ plays $b_m$ with probability $\pi$ and $\bar a_{o_m}$ otherwise; every other
player plays $x_\cdot(u_m)$. Put $e_m=e(u_m,(b_m,x_{-o_m}(u_m)))=E_{u_m,\{o_m\}}>0$ and $R_m=R_{u_m,\{o_m\}}$. Under the
offer product a date at $u_m$ is absorbed with probability $\pi e_m$, with mean terminal vector $R_m$ (rows in which
$o_m$ plays $\bar a$ lie in the support of $x(u_m)$ and are dry). By Lemma~\ref{cr:lem-pins}(a), $R_{m,o_m}=W_{o_m}$. For a
player $k$ mixed at $u_m$ and a label $\ell$ of $k$ let $e_m(\ell)=e(u_m,(b_m,\ell,x_{-o_mk}(u_m)))$ and, if positive,
$R_m(\ell)$ the corresponding mean terminal vector; $\sum_\ell x_k(u_m)(\ell)e_m(\ell)=e_m$. Let $J=|\mathcal M|\le6$
and $e_{\min}=\min_me_m$.

\begin{lemma}[weights]\label{cr:lem-weights}
In case (S) there are weights $\theta_m\ge0$, $\sum_m\theta_m=1$, with $\sum_m\theta_mR_m\ge W$.
\end{lemma}

\begin{proof}
Since no state has a relay, Lemma~\ref{cr:lem-mask}(d) shows that the hypothesis of
Lemma~\ref{cr:lem-pins}(b) holds for every material pair, and by that lemma every material pair $\{i,j\}$ has $R_i=W_i$, $R_j=W_j$, and, as it does not cover $W$,
$R_k<W_k$; so $R\le W$ with a strict coordinate. By Lemma~\ref{cr:lem-mask}(a), $W\le M=\sum\omega_mR_m+\sum\omega_PR_P$
(offers and pairs). If $\sum_m\omega_m=0$, then $M\le W$ with a strict coordinate, a contradiction. Otherwise
$\sum_m\omega_mR_m\ge W-\sum_P\omega_PR_P\ge(\sum_m\omega_m)W$; normalize.
\end{proof}

\noindent For each issuer $i$ let $\mathcal M_i$ be its offers. If $\Theta_i=\sum_{m\in\mathcal M_i}\theta_m>0$, the
\emph{column} of $i$ is $C_i=\sum_{m\in\mathcal M_i}(\theta_m/\Theta_i)R_m$; then $C_{i,i}=W_i$ and
$\sum_i\Theta_iC_i\ge W$. A column \emph{covers} if $C_i\ge W$.

\begin{lemma}[arithmetic of columns]\label{cr:lem-columns}
One of the following holds.
\begin{itemize}
\item[(Cov)] Some column covers.
\item[(Cyc)] After renumbering the players, all three columns exist and do not cover, and with
  $\mathfrak g_i=C_{i,i+1}-W_{i+1}>0$ and $\mathfrak h_i=W_{i-1}-C_{i,i-1}>0$ (indices modulo $3$) there are
  $q_1,q_2,q_3\in(0,1)$ such that the vectors $V_i=W+q_i\mathfrak g_i\,\mathbf e_{i+1}$ ($\mathbf e$ the unit vectors)
  satisfy $V_i=q_iC_i+(1-q_i)V_{i+1}$; moreover $V_i\ge W$ and $V_{i,i}=V_{i+1,i}=W_i$.
\item[(Eq)] There are weights $\vartheta_m\ge0$, $\sum\vartheta_m=1$, with $\sum_m\vartheta_mR_m=W$.
\end{itemize}
\end{lemma}

\begin{proof}
Work with $D_i=C_i-W$; then $D_{i,i}=0$ and $\sum\Theta_iD_i\ge0$. Suppose no column covers. Drop every column whose two
other entries are both $\le0$; the remaining weighted sum is still $\ge0$, since each dropped term is $\le0$. If no
column remained, every column would be $\le0$ with a negative entry and the sum could not be $\ge0$. If one column
remained, it would be $\ge0$ and cover. If two remained, of players $i$ and $j$, the $i$-th coordinate of the sum is
$\Theta_jD_{j,i}\ge0$ and the $j$-th is $\Theta_iD_{i,j}\ge0$; the third coordinate forces $D_{i,k}\ge0$ or $D_{j,k}\ge0$,
and that column covers. So three columns remain, none covers, and each has exactly one positive and one negative entry
outside its own coordinate (one entry is $<0$ as it does not cover, one is $>0$ as it was not dropped). Every coordinate
$i$ of the sum is $\ge0$ and has $D_{i,i}=0$, so it receives a positive entry from another column; three columns give
three positive entries, so each coordinate receives exactly one, and ``column $i$ is positive at $j$'' is a cyclic
permutation. Renumber so that column $i$ is positive at $i+1$ and negative at $i-1$. Coordinate $i$ of the sum is
$\Theta_{i-1}\mathfrak g_{i-1}-\Theta_{i+1}\mathfrak h_{i+1}\ge0$; multiplying the three inequalities,
$\prod\mathfrak g\ge\prod\mathfrak h$, with equality only if all three are equalities.
If $\prod\mathfrak g=\prod\mathfrak h$, the sum of the three columns is $0$, that is $\sum\Theta_iC_i=W\sum\Theta_i$ over
the kept columns; normalizing the corresponding $\theta_m$ gives (Eq).
If $\prod\mathfrak g>\prod\mathfrak h$, let $\alpha_i=\mathfrak g_{i+1}/\mathfrak h_i$ and $f_i(y)=\alpha_iy/(1+\alpha_iy)$.
The composition $f_1\circ f_2\circ f_3$ is $y\mapsto Ay/(1+By)$ with $A=\alpha_1\alpha_2\alpha_3=\prod\mathfrak g/\prod
\mathfrak h>1$ and $B=\alpha_3+\alpha_2\alpha_3+A>A-1$, so it has the fixed point $q_1=(A-1)/B\in(0,1)$; put
$q_3=f_3(q_1)$, $q_2=f_2(q_3)$, all in $(0,1)$, so that $q_i/(1-q_i)=q_{i+1}\mathfrak g_{i+1}/\mathfrak h_i$ for all $i$. In
coordinates relative to $W$: $q_iD_i+(1-q_i)(V_{i+1}-W)$ is $0$ at $i$, $q_i\mathfrak g_i$ at $i+1$, and
$-q_i\mathfrak h_i+(1-q_i)q_{i+1}\mathfrak g_{i+1}=0$ at $i-1=i+2$. This is $V_i-W$. The remaining claims are read off.
\end{proof}

\noindent A program of Section~\ref{sec:code} evaluates these identities in exact arithmetic on random rational
columns.

\paragraph{The records.} The profiles of cases (Cov), (Cyc) and (Eq) keep the following public records, which are
functions of the public history: the current phase (or period), the remaining weights of its offers, a number $S$,
and a \emph{credit} $\chi_k>0$ for each player $k$. Initially $\chi_k=\varepsilon_c$ (a parameter). Put
\[
 F(\chi)=\varepsilon_c^{-2}+\chi_1^{-2}+\chi_2^{-2}+\chi_3^{-2},\qquad p=\lambda/F(\chi),
\]
where $\lambda\in(0,\frac14]$ is a constant fixed below; note $p\le\lambda\varepsilon_c^2$ and $p\le\lambda\chi_k^2$
for all $k$. To \emph{travel} to a state $w$ means: while the current state is not $w$, play $x(\cdot)$ at the current
state; this ends after a number of dates of mean at most $1/c_0$ in honest play, and a supported label never leads to
absorption during travel (the products $x(\cdot)$ are dry).

\paragraph{Phases (cases (Cov) and (Cyc)).} A phase has an issuer $i$, weights $\vartheta_m=\theta_m/\Theta_i$ on
$m\in\mathcal M_i$, a height $q\in(0,1)$, and an end vector $V^{\rm end}$ with $V^{\rm end}_i=W_i$; its start vector is
$V^{\rm start}=qC_i+(1-q)V^{\rm end}$. In case (Cov), with $i$ a covering player, every phase is $(i,\vartheta,\frac12,
C_i)$, so $V^{\rm start}=V^{\rm end}=C_i$. In case (Cyc) the phases cycle through $i=1,2,3$, phase $i$ having height
$q_i$, end vector $V_{i+1}$ and start vector $V_i$ (Lemma~\ref{cr:lem-columns}). In both cases $V^{\rm start},V^{\rm end}\ge
W$ and all offers of the phase, $V^{\rm start}$ and $V^{\rm end}$ have $i$-th coordinate $W_i$. A phase keeps remaining
weights $w_m$ (initially $q\vartheta_m$), a number $S$ (initially $1$) and consumptions $\mathrm{cons}_m=q\vartheta_m-w_m$.
Its \emph{reference} is
\[
 U=\Bigl(\sum_{m\in\mathcal M_i}w_mR_m+(1-q)V^{\rm end}\Bigr)\Big/S .
\]
A \emph{slot} of the phase: choose an offer $m$ with $w_m>0$ and $\mathrm{cons}_m-\vartheta_m\sum_{m'}\mathrm{cons}_{m'}\le0$;
travel to $u_m$; play the offer product with probability $\pi=\min\{p,\,w_m/(Se_m)\}$ for one date (with $p$ computed from
the current credits); put $l=\pi e_m$ and update the credits as below; if play is not absorbed, put
$w_m\leftarrow w_m-Sl$, $S\leftarrow S(1-l)$, and start the next slot; when all $w_m$ are $0$, start the next phase.

\begin{lemma}[the record of a phase]\label{cr:lem-book}
(a) A slot can always be chosen while $\sum w_m>0$. (b) Throughout the phase $S=\sum w_m+1-q\ge1-q$; in honest play a slot is
absorbed with conditional probability $l$ given the past, and $S$ is the product of the factors $1-l$ of the slots of
the phase played so far, so that $S=1-q$ when the phase is completed. (c) If $U'$ is the reference after a slot that is not absorbed, then $U=lR_m+(1-l)U'$. (d) $U_i=W_i$ for
the issuer $i$, and $U\ge W-\zeta$ coordinatewise, with $\zeta=2J\lambda\varepsilon_c^2/(1-q)$. (e) At most $J$ slots of
a phase have $\pi<p$.
\end{lemma}

\begin{proof}
(a) Let $D_m=\mathrm{cons}_m-\vartheta_m\sum\mathrm{cons}$; $\sum D_m=0$. An offer with $\vartheta_m=0$ has
$w_m=\mathrm{cons}_m=D_m=0$ throughout and is never chosen. Suppose $\sum w>0$. An offer with $\vartheta_m>0$ and $w_m=0$
has $\mathrm{cons}_m=q\vartheta_m$, hence $D_m=\vartheta_m(q-\sum\mathrm{cons})=\vartheta_m\sum w>0$. If no offer had both
$w_m>0$ and $D_m\le0$, every offer with $\vartheta_m>0$ would have $D_m>0$, and $\sum D_m>0$, a contradiction. (b) The update subtracts $Sl$ from both $S$ and $\sum w$,
and $\pi\le w_m/(Se_m)$ keeps $w_m\ge0$; in honest play the slot is absorbed with conditional probability $\pi e_m=l$, and
the update $S\leftarrow S(1-l)$ multiplies $S$ by $1-l$. (c) $(1-l)U'=(SU-SlR_m)/S$. (d) Every term has $i$-th coordinate
$W_i$. With $\bar C=\sum\vartheta_mR_m=C_i$ and $U^{\rm seg}=(\sum w\cdot C_i+(1-q)V^{\rm end})/S$, the point $U^{\rm seg}$
is the convex combination of $V^{\rm start}$ and $V^{\rm end}$ with weights $\sum w/(qS)$ and $1-\sum w/(qS)$ (note $\sum
w\le qS$), so $U^{\rm seg}\ge W$. Since $w_m-\vartheta_m\sum w=-D_m$ and $\sum D_m=0$,
$U-U^{\rm seg}=-\sum D_m(R_m-W)/S$. Each slot increases one $D_m$, with $D_m\le0$ before, by at most $Sl\le p\le\lambda
\varepsilon_c^2$, and decreases the others; so $D_m\le\lambda\varepsilon_c^2$, and with $\sum D=0$, $\sum|D_m|\le
2J\lambda\varepsilon_c^2$. As $|R_m-W|\le1$ and $S\ge1-q$, $|U-U^{\rm seg}|\le\zeta$. (e) If $\pi<p$, then $\pi=w_m/(Se_m)$
and the slot sets $w_m=0$; each offer is exhausted once per phase.
\end{proof}

\paragraph{Credits.} At a slot of offer $m$ with issuer $i$ and reference $U$, for a player $k\ne i$ that is mixed at
$u_m$ and a label $\ell$ of $k$, let
\[
 s_k(\ell)=\pi e_m(\ell)\bigl(R_m(\ell)_k-U'_k\bigr)+U'_k-U_k ,
\]
the conditional expectation, given that $k$ plays $\ell$ and the others follow the offer product, of ($k$'s terminal
payoff if the slot is absorbed, $U'_k$ otherwise) minus $U_k$; here $U'$ is the reference that the record would have
after the slot if it is not absorbed. After the slot the credit of $k$ is replaced by $\chi_k-s_k(\ell_k)$, $\ell_k$ the label actually played by $k$. Credits of other players do not change.

\begin{lemma}[credits]\label{cr:lem-credit}
(a) $\sum_\ell x_k(u_m)(\ell)s_k(\ell)=0$ and $|s_k(\ell)|\le2\pi\le2l/e_{\min}$. (b) Credits stay positive: the new
credit is at least half the old one. (c) Along every play, the sum of $s_k(\ell_k)$ over all slots of the play before
absorption (or up to any date) is less than $\varepsilon_c$.
\end{lemma}

\begin{proof}
(a) Averaging over $\ell$ gives $\pi e_m(R_{m,k}-U'_k)+U'_k-U_k=lR_{m,k}+(1-l)U'_k-U_k=0$ by
Lemma~\ref{cr:lem-book}(c). By (c) of that lemma, $|U'-U|=l|U'-R_m|\le l\le\pi$, and the first term is at most $\pi$.
(b) $|s_k|\le2p\le2\lambda\min\{\chi_k^2,\varepsilon_c^2\}$; if $\chi_k\le1$ this is at most $2\lambda\chi_k\le\chi_k/2$,
and if $\chi_k>1$ it is at most $2\lambda\le\frac12<\chi_k/2$. (c) The sum telescopes to $\varepsilon_c-\chi_k$ with
$\chi_k>0$ by (b).
\end{proof}

\begin{lemma}[deviations in cases (Cov) and (Cyc)]\label{cr:lem-phase-regret}
The profile of phases from either root (first travel to the state of the first offer) has honest payoff
$V^{\rm start}$ of its first phase, and every unilateral deviation of any player $f$ gains at most
$\varepsilon_c+\lambda\varepsilon_c^2+\zeta$ in eventual payoff.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{cr:lem-account} with $U(h)$ the reference of the current phase (it does not change during travel).
\emph{Travel dates.} A supported label leads to a dry row and leaves $U$ unchanged: $\delta=0$. An unsupported label
names $f$ and, by Lemma~\ref{cr:lem-limit}(c), $\E[Z\mid h,a_f]\le W_f\le U_f+\zeta$.
\emph{Slots, $f=i$ the issuer.} Both labels are supported ($\pi>0$). The label $b_m$ gives absorption with
probability $e_m$ and mean $i$-th coordinate $R_{m,i}=W_i$, or $U'_i=W_i$; the limit label gives a dry row and $U'_i=W_i$.
So $\E[Z\mid h,a_f]=W_i=U_i$.
\emph{Slots, $f$ pure at $u_m$, $f\ne i$.} The limit label is $f$'s only supported label, so
$\E[Z\mid h,\bar a_f]=lR_{m,f}+(1-l)U'_f=U_f$ by Lemma~\ref{cr:lem-book}(c). The other label names
$f$; with probability $1-\pi$ the issuer plays $\bar a_i$, the row is $(b_f,x_{-f}(u_m))$ and Lemma~\ref{cr:lem-limit}(c)
bounds the expectation by $W_f$; so $\E[Z\mid h,b_f]\le W_f+\pi\le U_f+\zeta+\lambda\varepsilon_c^2$.
\emph{Slots, $f$ mixed at $u_m$.} Both labels are supported and $\E[Z\mid h,\ell]=U_f+s_f(\ell)$.
No bound on the number of slots or travel dates under a deviation is used: a deviator who prevents crossings by
supported labels obtains $0$ on a play that is never absorbed, and one who causes many returns between the two states
only adds travel dates, at which $\delta=0$, and slots, whose scores are charged to its credit.
A positive $\delta$ outside the credits occurs only at the date of naming. By Lemma~\ref{cr:lem-credit}(c), the sum of
$s_f$ before naming or absorption is less than $\varepsilon_c$ along every play, so $\Delta\le\varepsilon_c+
\lambda\varepsilon_c^2+\zeta$. In honest play every $\delta$ is $0$ and every $s_k$ has conditional mean $0$, so $Y$ of
Lemma~\ref{cr:lem-account} is a bounded martingale; honest play is absorbed almost surely by
Lemma~\ref{cr:lem-clock}, and the honest payoff is $U$ at the start, that is $V^{\rm start}$.
\end{proof}

\begin{lemma}[honest clock in cases (Cov) and (Cyc)]\label{cr:lem-clock}
Let $0<\lambda\le\min\{\frac14,\,e_{\min}^2/400\}$. In honest play the expected number of slots with $\pi=p$ is at most
$8\varepsilon_c^{-2}/(\lambda e_{\min})$, the expected number of phases is at most $1/q_{\min}$ with $q_{\min}=\frac12$ in
case (Cov) and $\min_iq_i$ in case (Cyc), and
\[
 \E\tau\le\Bigl(1+\frac1{c_0}\Bigr)\Bigl(\frac{8}{\lambda e_{\min}}\varepsilon_c^{-2}+\frac{J}{q_{\min}}\Bigr).
\]
\end{lemma}

\begin{proof}
Consider a slot with credits $\chi$, $F=F(\chi)$, absorption probability $l\le p=\lambda/F$, and new credits
$\chi'=\chi-s$ (with $s_k=0$ for players whose credit does not change). Let $N$ be the indicator that the slot is not
absorbed. For $y\ge\chi_k/2$ between $\chi_k$ and $\chi'_k$, Taylor's formula for $y\mapsto y^{-2}$ gives
$\chi_k'^{-2}\le\chi_k^{-2}+2\chi_k^{-3}s_k+48\chi_k^{-4}s_k^2$. By Lemma~\ref{cr:lem-credit}(a),
$\E[s_k]=0$, so $|\E[Ns_k]|=|\E[(1-N)s_k]|\le l\cdot2l/e_{\min}$, and $\E[Ns_k^2]\le4l^2/e_{\min}^2$. Hence
\[
 \E[F(\chi')N]\le F(1-l)+\sum_k\Bigl(\frac{4l^2}{e_{\min}\chi_k^3}+\frac{192\,l^2}{e_{\min}^2\chi_k^4}\Bigr).
\]
Now $l\le\lambda\min\{\chi_k^2,\varepsilon_c^2\}$, so $l/\chi_k\le\lambda$ (if $\chi_k\le1$, $l/\chi_k\le\lambda\chi_k$;
otherwise $l/\chi_k\le l\le\lambda$) and $l/\chi_k^2\le\lambda$. So the sum is at most
$\lambda Fl(4/e_{\min}+192/e_{\min}^2)\le196\lambda Fl/e_{\min}^2\le Fl/2$, and $\E[F(\chi')N]\le F-Fl/2$. Travel
dates leave $F$ unchanged and are never absorbed. So $K=F(\chi)\one\{\text{live}\}$, observed at the slots, decreases in
expectation by at least $Fl/2$ at each slot; at a slot with $\pi=p$ this is $e_m\lambda/2\ge e_{\min}\lambda/2$. Since
$K\ge0$ and $K=4\varepsilon_c^{-2}$ at the start, the expected number of such slots is at most
$8\varepsilon_c^{-2}/(\lambda e_{\min})$. In particular, in honest play only finitely many slots have $\pi=p$,
almost surely. Hence every phase that begins ends almost surely, by absorption or by completion: in honest play every
travel ends almost surely, after a slot that is not absorbed the next slot begins (in the same phase while
$\sum w_m>0$), and a phase has at most $J$ slots with $\pi<p$ (Lemma~\ref{cr:lem-book}(e)), so a phase that is never
absorbed and never completed would have infinitely many slots with $\pi=p$. Fix the history at the start of a phase of
height $q$, let $S_r$ be the record $S$ after the $r$-th slot of the phase and $N_r$ the indicator that play is live
after it ($S_0=N_0=1$). By Lemma~\ref{cr:lem-book}(b), $\E[N_{r+1}\mid\text{past}]=N_r(1-l_{r+1})$ and
$S_{r+1}=S_r(1-l_{r+1})$, so $N_r/S_r$ is a martingale with values in $[0,1/(1-q)]$. Stopped at the end of the phase it
equals $1/(1-q)$ if the phase is completed and $0$ if play is absorbed; by bounded convergence the phase is completed
without absorption with conditional probability exactly $1-q\le1-q_{\min}$. So the $r$-th phase begins with
probability at most $(1-q_{\min})^{r-1}$, the expected number of phases is at most $1/q_{\min}$, and the expected
number of slots with $\pi<p$ is at most $J/q_{\min}$. Each slot is one date, preceded by travel of mean at most $1/c_0$.
\end{proof}

\paragraph{Periods (case (Eq)).} Let $\vartheta_m>0$ on $\mathcal M'\subseteq\mathcal M$ with $\sum\vartheta_mR_m=W$
(Lemma~\ref{cr:lem-columns}), $J'=|\mathcal M'|$, and list $\mathcal M'$ as $m_1,\dots,m_{J'}$. A \emph{period} starts
with credits $\chi$, sets $h=\lambda'/F(\chi)$, fixed during the period, with $\lambda'$ fixed below, and runs the slots
$k=1,\dots,J'$: travel to $u_{m_k}$ and play the offer product of $m_k$ with probability
$\pi_k=h\vartheta_{m_k}/(S_ke_{m_k})$, where $S_k=1-h\sum_{k'<k}\vartheta_{m_{k'}}$. In honest play slot $k$ is absorbed
with probability $l_k=h\vartheta_{m_k}/S_k$ given survival, the period is absorbed with probability exactly $h$, and the
references
\[
 U^{(k)}=\Bigl(\sum_{k'\ge k}h\vartheta_{m_{k'}}R_{m_{k'}}+(1-h)W\Bigr)\Big/S_k
\]
satisfy $U^{(1)}=W$, $U^{(J'+1)}=W$, $U^{(k)}=l_kR_{m_k}+(1-l_k)U^{(k+1)}$ and $|U^{(k)}-W|\le h/S_k\le2h$. At slot $k$
every player $f$ with two supported labels (the issuer of $m_k$ and the players mixed at $u_{m_k}$) has the score
$s_f(\ell)=\E[Z\mid\ell]-U^{(k)}_f$, defined as above with $U=U^{(k)}$, $U'=U^{(k+1)}$, and its credit is updated by
$\chi_f\leftarrow\chi_f-s_f(\ell_f)$.

\begin{lemma}[case (Eq)]\label{cr:lem-eq}
Let $\lambda'=\min\{e_{\min}/(16J'),\,e_{\min}^2/(4000J'^2)\}$. The profile of periods has honest payoff $W$; every unilateral
deviation gains at most $\varepsilon_c+4\lambda'\varepsilon_c^2/e_{\min}$; and in honest play
$\E\tau\le J'(1+1/c_0)\,8\varepsilon_c^{-2}/\lambda'$.
\end{lemma}

\begin{proof}
\emph{Scores.} $\pi_k\le2h/e_{\min}$ and $l_k\le2h$. For the issuer, $|R_{m_k,i}-U^{(k+1)}_i|=|W_i-U^{(k+1)}_i|\le2h$ and
$|U^{(k+1)}-U^{(k)}|\le l_k\le2h$, so $|s_i|\le4h$; for a mixed player $|s_f|\le\pi_k+2h\le4h/e_{\min}$. Every score has
conditional mean $0$ (as in Lemma~\ref{cr:lem-credit}(a)). Over a period the total change of a credit is at most
$4J'h/e_{\min}\le4J'\lambda'\min\{\chi_f^2,\varepsilon_c^2\}/e_{\min}$, which is at most $\chi_f/2$ by the choice of
$\lambda'$ (as in Lemma~\ref{cr:lem-credit}(b)); so credits stay positive, and the sum of the scores of $f$ along any play
is less than $\varepsilon_c$.
\emph{Deviations.} As in Lemma~\ref{cr:lem-phase-regret}, with the reference $U^{(k)}$ in the role of $U$ at slot $k$
and during the travel before it; below, expectations are conditional on the current public history. A player with two
supported labels has $\E[Z\mid\ell]=U_f+s_f(\ell)$. An unsupported label (at a slot or during travel) names $f$ with
$\E[Z\mid a_f]\le W_f+\pi_k\le U_f+2h+2h/e_{\min}$. With $h\le\lambda'\varepsilon_c^2$ this gives the
bound. The honest payoff is $U^{(1)}=W$.
\emph{Clock.} Let $\Sigma_f$ be the sum of the scores of $f$ over one period, stopped at absorption. It has mean $0$,
$|\Sigma_f|\le4J'h/e_{\min}$, and the period is absorbed with probability $h$; with $N$ the indicator of survival of the
period, $|\E[N\Sigma_f]|\le4J'h^2/e_{\min}$ and $\E[N\Sigma_f^2]\le16J'^2h^2/e_{\min}^2$. As in Lemma~\ref{cr:lem-clock},
with $F_0=F(\chi)$ at the start of the period, $h/\chi_f\le\lambda'$ and $h/\chi_f^2\le\lambda'$,
\[
 \E[F(\chi-\Sigma)N]\le F_0(1-h)+F_0h\lambda'\Bigl(\frac{8J'}{e_{\min}}+\frac{768J'^2}{e_{\min}^2}\Bigr)\le F_0(1-h/2),
\]
so $F\one\{\text{live}\}$, observed at period starts, decreases in expectation by at least $F_0h/2=\lambda'/2$ per period.
The expected number of periods is at most $2\cdot4\varepsilon_c^{-2}/\lambda'$; each has $J'$ slots, each preceded by
travel of mean at most $1/c_0$.
\end{proof}

\subsection{Proof of Theorem~\ref{cr:thm}}\label{cr:sec-proof}

Fix one sequence as in Definition~\ref{cr:def-pc} and the subsequence and limit objects of
Lemmas~\ref{cr:lem-limit} and~\ref{cr:lem-dry}; all constants below depend only on these and on $G$. Let
$\varepsilon\in(0,1)$.
If $x$ absorbs at some state, Lemma~\ref{cr:lem-wet} gives the conclusion for $n\ge2T_0/\varepsilon$. If $x$ is dry at both
states and $e^n_s+e^n_t=0$ infinitely often, Lemma~\ref{cr:lem-dry} gives it for every $n$. Otherwise one of the cases
of Corollary~\ref{cr:cor-cases} holds.
In case (R), Lemma~\ref{cr:lem-fold} gives it for $n\ge\max\{C_\Gamma(c\varepsilon/8)^{-2},2/(c\varepsilon)\}$.
In case (P), Lemma~\ref{cr:lem-pair} with $p=\varepsilon/4$ and ($\ast$) give it for
$n\ge64(1+2/c_0)(1+1/e_{ij})\varepsilon^{-3}$.
In case (S), Lemma~\ref{cr:lem-columns} gives (Cov), (Cyc) or (Eq). Take $\varepsilon_c=\varepsilon/4$ and, in cases
(Cov) and (Cyc), replace $\lambda$ by $\min\{\lambda,(1-q_{\max})/(8J)\}$ ($q_{\max}$ the largest height), which keeps
Lemma~\ref{cr:lem-clock} valid; then $\lambda\varepsilon_c^2+\zeta\le\varepsilon_c$ and by
Lemma~\ref{cr:lem-phase-regret} the ordinary regret is at most $2\varepsilon_c=\varepsilon/2$; similarly in case (Eq)
by Lemma~\ref{cr:lem-eq}. With $\E\tau\le K'\varepsilon^{-2}$ from Lemma~\ref{cr:lem-clock} or~\ref{cr:lem-eq}, the
honest deficit at horizon $n$ is at most $K'\varepsilon^{-2}/n\le\varepsilon/2$ for $n\ge2K'\varepsilon^{-3}$, and the
regret at horizon $n$ is at most $\varepsilon$ by Lemma~\ref{sep:lem-identity}. Taking $C_G$ the largest of the constants
of the cases that occur proves the theorem. \qed

\subsection{The game \texorpdfstring{$G_2$}{G\_2}}\label{cr:sec-G2}

\begin{proposition}\label{cr:prop-G2}
The game $G_2$ of Section~\ref{sec:results}, with its payoffs divided by $17$, does not have persistent crossings: along
every sequence of stationary discounted equilibria with discount factors tending to $1$, the smaller of the two
crossing probabilities has limit inferior $0$.
\end{proposition}

\begin{proof}
We use the units of Table~\ref{tab:game}; $W$ and $Q$ without an index are the labels of that table, and $W_i$ is
a coordinate of the common limit value. Suppose a sequence as in Definition~\ref{cr:def-pc} exists, and take the
limit objects of Lemma~\ref{cr:lem-limit}. If the limit $x$ absorbs at some level, Lemma~\ref{cr:lem-wet} gives a profile of $\Sh$
with ordinary regret $0$ and honest $\E\tau\le T_0$; it is an ordinary $\varepsilon$-equilibrium for every $\varepsilon$
with expected delay at most $T_0$, contrary to the lower bound $\Del_{\rm hist}(\varepsilon)\ge c_2\varepsilon^{-2}$ of
Theorem~\ref{thm:C}(a) for small $\varepsilon$.
So $x$ is dry at both levels. Every row at level $2$ other than $WWW$ is absorbed, so $x(2)=WWW$. At level $1$ a row with
two or three $Q$ is absorbed, so at most one player, say $i$, has $Q$ in the support of $x(1)$, and the crossing
probability from level $1$ is $r=x_i(1)(Q)$, which is positive. A player that plays $Q$ at level $1$ and again at level $2$ is absorbed within two dates with a terminal
payoff of at least $14$, whatever the others do, so the discounted payoffs are at least $14\beta_n>0$, the case $e^n_s+e^n_t=0$ of
Lemma~\ref{cr:lem-dry} does not occur, and Lemma~\ref{cr:lem-dry}(b) gives a common limit $W$ and a limit law
$M\ge W$, a convex combination of terminal vectors of $G_2$. Lemma~\ref{cr:lem-limit}(a) for player $i-1$ and the label
$Q$ at level $1$ (the others play $x(1)$: $i$ plays $Q$ with probability $r$, $i+1$ plays $W$) reads
$W_{i-1}\ge17r+(1-r)W_{i-1}$, since with probability $r$ the pair $\{i-1,i\}$ quits and $i-1$ receives $17$, and
otherwise play moves to level $2$. So $W_{i-1}\ge17$, and $M_{i-1}\ge17$. The only terminal vector of $G_2$ whose
coordinate $i-1$ equals $17$ is that of the pair $\{i-1,i\}$, which gives $14$ to $i$; since no terminal payoff
exceeds $17$, the convex combination $M$ puts all its weight on that vector, and $M_i=14$. But
Lemma~\ref{cr:lem-limit}(a) for $i$ and the label $Q$ at level $2$ against $WWW$ gives $W_i\ge16$, and $M_i\ge W_i\ge16$,
a contradiction.
\end{proof}
\section{Cubic horizons from a finite proper interface}\label{if:app}

This appendix concerns only games of the class of Theorem~\ref{thm:A} whose rows are \emph{deterministic}: every row at a
live state is absorbed with probability one, or crosses with probability one, or holds with probability one;
equivalently $\kappa=1$. Rows whose probabilities of absorption, crossing or holding lie strictly between $0$ and $1$ are
not treated. For such games we give a sufficient condition, a \emph{proper finite interface} with a score condition, under
which some independent profile has regret at most $\varepsilon$ at every horizon $n\ge2K\varepsilon^{-3}$, where $K$ depends on the
game and on the interface (Theorem~\ref{if:thm}). Not every game satisfies the condition: the game $G_2$ of
Table~\ref{tab:game} has no proper interface (Proposition~\ref{if:prop-g2}), and the appendix says nothing about $G_2$. The
appendix does not bound the horizon of Theorem~\ref{thm:A}, and the general bound of Theorem~\ref{thm:A} is not claimed to be
cubic.

Throughout, $G$ is a game of the class of Theorem~\ref{thm:A} with deterministic rows; $R(u,a)\in[0,1]^3$ is the terminal
payoff of a row $a$ at $u$ that is absorbed (Section~\ref{sep:sec-games}). A row at $u$ \emph{leaves} $u$ if it is absorbed
or crosses. The definitions, results and proofs below apply word for word to games with one live state, in which no row
crosses.

\subsection{One run and its scores}\label{if:sec-run}

\begin{definition}[one-run game, leaving probability, score]\label{if:def-run}
Let $u$ be a live state, and let a \emph{price} $\varpi(a)\in[0,1]^3$ be given for every row $a$ at $u$ that crosses. For a row
$a$ at $u$ that leaves $u$ put $f(a)=R(u,a)$ if $a$ is absorbed and $f(a)=\varpi(a)$ if $a$ crosses. The \emph{one-run game}
$\Gamma_u(\varpi)$ has the single live state $u$: a row that leaves $u$ ends play with terminal payoff $f(a)$, a row that holds
keeps play at $u$, and a play that never ends pays $0$. Prices are analytical quantities; they are never paid in $G$. For a
product $y$ at $u$, a player $i$ and a label $z$ of $i$:
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item $\ell_i(z;y)$ is the probability that the row $(z,y_{-i})$ leaves $u$, the two peers' labels being drawn from $y_{-i}$,
  and $\ell(y)$ is the probability that the row drawn from $y$ leaves $u$;
\item the \emph{score} $q_i(z;y,\varpi)$ is the conditional expectation of $f_i(a)$ given that the row $a=(z,y_{-i})$ leaves
  $u$, with $q_i(z;y,\varpi)=0$ if $\ell_i(z;y)=0$;
\item if $\ell(y)>0$, the \emph{leaving law} $\mu_y$ is the conditional law of the row drawn from $y$ given that it leaves $u$.
\end{itemize}
\end{definition}

If the peers of $i$ play $y_{-i}$ at every date of $\Gamma_u(\varpi)$, with fresh draws, then no strategy of $i$ obtains more
than $\max_zq_i(z;y,\varpi)$: at each live date the expected payoff received is at most this maximum times the conditional
probability of leaving at that date, and these probabilities, weighted by the probability of being live, add up to at
most one. The score condition below asks that this bound be close to a value computed from a limit chain.

\subsection{Interfaces}\label{if:sec-interface}

\begin{definition}[finite interface]\label{if:def-interface}
A \emph{finite interface} of $G$ consists of
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item a finite set $\mathcal M$ of \emph{modes} and, for each mode $j$, a live state $u_j$, the \emph{state of the mode};
\item for each mode $j$ and \emph{every} row $a$ at $u_j$ that crosses, a \emph{successor mode} $\nu(j,a)\in\mathcal M$ whose state
  is the other live state (different crossing rows may have different successor modes);
\item for each mode $j$ a sequence $(y^{j,n})_{n\ge1}$ of products at $u_j$ with $\ell(y^{j,n})>0$ that converges to a product
  $x^j$, and whose leaving laws converge to a law $\mu_j$, the \emph{limiting leaving law} of $j$.
\end{enumerate}
The \emph{limit chain} is the Markov chain on $\mathcal M$ and one absorbing point in which, from a mode $j$, a row $a$ is drawn
from $\mu_j$; if $a$ is absorbed, the chain is absorbed with terminal payoff $R(u_j,a)$, and if $a$ crosses, the chain moves to
$\nu(j,a)$. The interface is \emph{proper} if the limit chain is absorbed with probability one from every mode. Then
$\psi(j)\in[0,1]^3$ denotes the expected terminal payoff of the limit chain from $j$; it is the unique solution of
\begin{equation}\label{if:eq-value}
\psi(j)=\sum_a\mu_j(a)\,g_j(a),\quad g_j(a)=\one\{a\text{ is absorbed}\}R(u_j,a)+\one\{a\text{ crosses}\}\psi(\nu(j,a))
\quad(j\in\mathcal M),
\end{equation}
since the difference of two solutions is a bounded function that is harmonic for a chain that is absorbed with probability
one. The \emph{prices of mode $j$} are $\varpi_j(a)=\psi(\nu(j,a))$ for the rows $a$ at $u_j$ that cross. The interface
satisfies the \emph{score condition} if for every mode $j$, every player $i$ and every label $z$ of $i$
\begin{equation}\label{if:eq-score}
\limsup_{n\to\infty}q_i(z;y^{j,n},\varpi_j)\le\psi_i(j).
\end{equation}
\end{definition}

Properness concerns absorption, not returns: if every crossing row at each state leads to one mode at the other state (two
modes), the interface is proper exactly when $\mu_j$ gives positive probability to an absorbed row for one of the two modes.
Condition \eqref{if:eq-score} is required for both labels of every player, also for labels that $y^{j,n}$ does not use.

\begin{theorem}[cubic horizon from a proper finite interface]\label{if:thm}
Let $G$ be a game of the class of Theorem~\ref{thm:A} with deterministic rows, and let $G$ have a proper finite interface that
satisfies the score condition. There are $K,\varepsilon_0>0$, depending on $G$ and on the interface, such that for every
$\varepsilon\in(0,\varepsilon_0]$ and every mode $j_0$ there is an independent profile $\sigma$ from $u_{j_0}$ with the following properties.
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=2pt]
\item No unilateral deviation raises the deviator's ordinary payoff by more than $\varepsilon/2$; deviations may use the full
  history, and this includes deviations under which play crosses infinitely often.
\item $|\gamma^i(u_{j_0};\sigma)-\psi_i(j_0)|\le\varepsilon/2$ for every player $i$.
\item $\E_\sigma\tau\le K\varepsilon^{-2}$.
\item At every horizon $n\ge2K\varepsilon^{-3}$ the regret of $\sigma$ is at most $\varepsilon$, and the honest $n$-round average of
  every player is within $\varepsilon/2$ of its ordinary payoff.
\end{enumerate}
The profile $\sigma$ is given by a public controller with countably many modes: it records the current mode of the interface
and the number of crossings so far, which is not bounded. It is not a finite public controller.
\end{theorem}

The constants depend on the limit products $x^j$, on the limits of ratios of the probabilities used by the products $y^{j,n}$,
and on the conditional probabilities of leaving in the limit (Lemma~\ref{if:lem-program}), and on the limit chain through the numbers $d$ and $\delta$ of Lemma~\ref{if:lem-chain}; the proof gives no bound on them that is uniform over games or
interfaces. The theorem gives no lower bound and does not say that the exponent $3$ is attained in some game that has a proper
interface. If every program of Lemma~\ref{if:lem-program} used in the proof leaves with probability at least a constant times
$\eta$, the same proof gives $\E_\sigma\tau=O(\varepsilon^{-1})$ and regret at most $\varepsilon$ at every horizon of order
$\varepsilon^{-2}$; this is the case in every example of this appendix to which the theorem applies.

\subsection{From a sequence of products to one program}\label{if:sec-program}

\begin{lemma}[programs for one run]\label{if:lem-program}
Let $u$ be a live state, $\varpi$ prices at $u$, and $(y^n)$ products at $u$ with $\ell(y^n)>0$, $y^n\to x$, $\mu_{y^n}\to\mu$, and
$\limsup_nq_i(z;y^n,\varpi)\le\psi_i$ for all players $i$ and labels $z$, where $\psi=\sum_a\mu(a)f(a)$. There are $K_1\ge1$ and
$c_1,\eta_1>0$ such that for every $\eta\in(0,\eta_1]$ there are a product $\hat y_\eta$ at $u$ and a set $F$ of labels, the same
for all $\eta$, with:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item the leaving law of $\hat y_\eta$ is within $K_1\eta$ of $\mu$ in total variation, and $\ell(\hat y_\eta)\ge c_1\eta^2$;
\item $q_i(z;\hat y_\eta,\varpi)\le\psi_i+K_1\eta$ for every player $i$ and every label $z$ of $i$ that is not in $F$;
\item either $F$ is empty, or there is a labelling $A,B,C$ of the players such that $F$ consists of one label $\bar b_B$ of $B$
  and one label $\bar b_C$ of $C$, the players $B$ and $C$ play under $\hat y_\eta$ their other labels $b_B$ and $b_C$ with
  probability one, $A$ plays a label $\bar b_A$ with probability $\eta$ and its other label $b_A$ otherwise, and every row at $u$
  in which $A$ plays $b_A$ and at least one of $B,C$ plays $b_B$, resp.\ $b_C$, holds.
\end{enumerate}
\end{lemma}

The labels of $F$ have probability zero under $\hat y_\eta$; we call them \emph{off-plan labels}. Example~\ref{if:ex-offplan}
shows why they are needed.

\begin{proof}
For a function with values in $[0,1]$ the expectations under two laws differ by at most their total variation distance. A
\emph{test} is a pair (player $i$, label $z$); in the \emph{honest test} no label is fixed. So (b) follows if for every test
with $z\notin F$ either $\ell_i(z;\hat y_\eta)=0$, or $\ell_i(z;y^n)>0$ for all large $n$ and the conditional law of the leaving
row of $(z,\hat y_{\eta,-i})$ is within $K_1\eta$ of the limit of the conditional laws of the leaving rows of $(z,y^n_{-i})$: the
expectation of $f_i$ under that limit is $\lim_nq_i(z;y^n,\varpi)\le\psi_i$. Statement (a) is the same requirement for the
honest test together with the bound on $\ell(\hat y_\eta)$. We pass to subsequences as needed; the hypotheses and the limits are
unchanged.

\emph{Positive leaving in the limit.} If $\ell(x)>0$, put $\hat y_\eta=x$ and $F=\emptyset$. The leaving law is continuous at $x$,
so $\mu_x=\mu$; for every test with $\ell_i(z;x)>0$ the conditional law is continuous at $x$, so $q_i(z;x,\varpi)=\lim_nq_i(z;y^n,
\varpi)\le\psi_i$; for every other test $q_i(z;x,\varpi)=0\le\psi_i$. Here $\ell(\hat y_\eta)=\ell(x)$ does not depend on $\eta$.

From now on $\ell(x)=0$: every row whose labels lie in the supports of $x_1,x_2,x_3$ holds. A player is \emph{mixed} if $x$
gives positive probability to both of its labels, and \emph{quiet} otherwise. A quiet player $j$ has a \emph{base label} $b_j$
with $x_j(b_j)=1$ and another label $\bar b_j$, which $y^n$ uses with probability $p^n_j\to0$. Passing to a subsequence, each
$p^n_j$ is either $0$ for all $n$ (then $j$ is \emph{absent}) or positive for all $n$, and for any two sets $S,S'$ of quiet
players that are not absent the ratio $p^n_S/p^n_{S'}$, where $p^n_S=\prod_{j\in S}p^n_j$, converges in $[0,\infty]$. For quiet $j,l$ that are not
absent, $j$ \emph{dominates} $l$ if $p^n_l/p^n_j\to0$, and $j,l$ are \emph{comparable} if the ratio has a limit in $(0,\infty)$.
If there is no quiet player every row holds and $\ell(y^n)=0$; so there are one, two or three quiet players.

\emph{Masks and weights.} Fix a test. A \emph{mask} is a set $S$ of quiet players other than the tested one. Its rows are those
in which the players of $S$ play $\bar b$, the other quiet players other than the tested one play their base labels, the tested
player plays its fixed label, and the mixed players other than the tested one play any labels. The mask \emph{leaves} if one of
its rows leaves $u$. For a product $y$ in which each mixed player plays $x$ or $y^n$, let $\chi_S(y)$ be the probability, under
the untested mixed players' mixed actions, that the row of the mask leaves, $\lambda_S(y)$ the conditional law of that row given
that it leaves, and
\[
w_S(y)=\chi_S(y)\prod_{j\in S}y_j(\bar b_j)\prod_{j}y_j(b_j),
\]
the second product being over the quiet players outside $S$ other than the tested one. The conditional law of the leaving row in
the test is $\sum_Sw_S\lambda_S/\sum_Sw_S$. As $n\to\infty$, $\chi_S(y^n)\to\chi_S(x)$, which is positive exactly when $S$ leaves
(the mixed players have full support under $x$); $\lambda_S(y^n)\to\lambda_S(x)$ when $S$ leaves; and $w_S(y^n)=\chi_S(y^n)p^n_S
(1+o(1))$. Every program $\hat y_\eta$ below keeps each mixed player $H$ at its limit mixed action $x_H$ and gives each quiet player $j$
a probability $\hat p_j\in[0,1]$ of $\bar b_j$, positive only if $j$ is not absent. So $\chi_S(\hat y_\eta)=\chi_S(x)$ and
$\lambda_S(\hat y_\eta)=\lambda_S(x)$, and a mask with positive weight under $\hat y_\eta$ has positive weight under every $y^n$ with
$n$ large. Let $\omega_S$ be the limit of the normalized weights $w_S(y^n)/\sum_{S'}w_{S'}(y^n)$ and $\hat\omega_S$ the normalized
weights under $\hat y_\eta$; the total variation distance between the two conditional laws of the test is at most
$\sum_S|\hat\omega_S-\omega_S|$. So for each test it suffices to show that either all weights under $\hat y_\eta$ vanish, or
$\sum_S|\hat\omega_S-\omega_S|=O(\eta)$; we say that a mask \emph{carries} the limit (or the law under $\hat y_\eta$) if its
normalized weight is $1$ (or $1-O(\eta)$). Two facts are used repeatedly:
(M1) if a mask $S$ leaves, $p^n_S>0$ and $S\subsetneq S'$, then $w_{S'}(y^n)/w_S(y^n)\to0$, so $\omega_{S'}=0$;
(M2) the mask $\emptyset$ does not leave in a test whose fixed label lies in the support of $x$, in particular in the honest test.
A mask is \emph{material} if $\omega_S>0$ in the honest test.

\emph{Ladder.} For a set $J$ of quiet players that are not absent, order the classes of comparable players $J_1,\dots,J_r$ so that
every member of $J_m$ dominates every member of $J_{m'}$ for $m<m'$; in each class fix $l_m$ with $\lim p^n_j/p^n_{l_m}\le1$ for
$j\in J_m$, and put $\rho_j=\lim p^n_j/p^n_{l_m}\in(0,1]$. The \emph{ladder} on $J$ gives $j\in J_m$ the probability $\hat p_j=\rho_j\eta^m$.
Then $\hat p_j/\hat p_l=\lim p^n_j/p^n_l$ for comparable $j,l$, and $\hat p_l/\hat p_j\le\eta/\rho_j$ if $j$ dominates $l$.

Below, ``$j$ on'' means $\hat p_j=1$ and ``$j$ off'' means $\hat p_j=0$; the test ``$j$ on'' fixes $\bar b_j$ and the test ``$j$ off''
fixes $b_j$; a test of a mixed player $H$ fixes one of its labels. We write $AB$ for the mask (or the set) $\{A,B\}$, ``the row
$A$'' for the row in which only $A$ plays its label $\bar b$ (three quiet players), and so on. Every $O(\eta)$ below has a constant
that depends only on the numbers $\chi_S(x)$, $\rho_j$, the finite positive limits of the ratios $p^n_S/p^n_{S'}$, and the
probabilities of $x$; $K_1$ and $c_1$ are the worst constants over the finitely many cases and tests, and $\eta_1$ is so small that
every probability assigned below lies in $[0,1]$ and every factor $1-\hat p_j$ with $\hat p_j<1$ is at least $\frac12$.

\emph{Case 1: one quiet player $A$.} Some mask leaves with positive weight, so $A$ is not absent and $\{A\}$ leaves. Program: $A$ on.
In every test in which $A$ is not tested, by (M2) only the mask $\{A\}$ can leave, under $y^n$ and under $\hat y_\eta$; in the test
$A$ on only the mask $\emptyset$ remains, under both; in the test $A$ off every row holds. The leaving probability is
$\chi_{\{A\}}(x)>0$.

\emph{Case 2: two quiet players $A,B$ and one mixed player $H$.} The masks of the honest test are $\emptyset$ (which does not leave),
$\{A\}$, $\{B\}$ and $AB$. A mask that does not leave in the honest test does not leave in a test of $H$, nor in a test of a
quiet player that fixes the label that the mask gives to that player.

\emph{2a: neither $\{A\}$ nor $\{B\}$ leaves.} Then $AB$ leaves and $A,B$ are not absent. Program: $A$ on, $B$ on. In the honest test,
the tests $A$ on, $B$ on and the tests of $H$, only the rows of $AB$ can leave, under both. In the test $A$ off the only rows that
can have positive weight are those of $\{B\}$, which do not leave; the test $B$ off is symmetric. Leaving probability
$\chi_{AB}(x)$.

\emph{2b: $\{A\}$ leaves and $\{B\}$ does not.} Then $A$ is not absent. Program: $A$ on, $B$ off. Honest test: under $\hat y_\eta$ only
$\{A\}$ has weight; under $y^n$, $\{A\}$ carries the limit by (M1). The test $B$ off is the same. Test $A$ on: masks $\emptyset$ (the
rows of $\{A\}$) and $\{B\}$ (the rows of $AB$); only the first has weight under $\hat y_\eta$, and it carries the limit. Test $A$
off: only the rows of $\{B\}$ remain, which do not leave. Test $B$ on: only the rows of $AB$ can leave, under both. Test of $H$:
if the rows of $\{A\}$ with $H$'s fixed label leave, they carry both laws; otherwise all weights under $\hat y_\eta$ vanish.
Leaving probability $\chi_{\{A\}}(x)$.

\emph{2c: both $\{A\}$ and $\{B\}$ leave.} Program: the ladder on the players of $AB$ that are not absent; an absent player is off.
Honest test: by (M1) the limit is carried by $\{A\}$ and $\{B\}$ in the limiting ratio of $\chi_{\{A\}}(x)\,p^n_A$ to
$\chi_{\{B\}}(x)\,p^n_B$; under $\hat y_\eta$ the two singleton weights have this ratio up to a factor $1+O(\eta)$ if $A,B$ are comparable,
the dominated or absent one has relative weight $O(\eta)$ or $0$, and $AB$ has relative weight $O(\eta)$. Leaving probability at least
$c\eta$. Test $A$ on: the mask $\emptyset$ (rows of $\{A\}$) carries both laws up to $O(\eta)$, since the mask $\{B\}$ (rows of $AB$) has
weight $\hat p_B\chi_{AB}(x)=O(\eta)$ under $\hat y_\eta$ and normalized weight $0$ in the limit. Test $A$ off: only $\{B\}$ can leave,
under both. The tests of $B$ are symmetric. Test of $H$: if both singleton masks leave with $H$'s fixed label, as in the honest test;
if one does, it carries both laws up to $O(\eta)$, or all weights of leaving masks under $\hat y_\eta$ vanish if its player is absent; if neither, only $AB$ remains.

\emph{Case 3: three quiet players.} There is no mixed player, every mask has one row, and $\chi_S\in\{0,1\}$. Let $\mathcal O$ be the
set of players $j$ such that the row $j$ leaves.

\emph{3a: $|\mathcal O|\ge2$.} Program: the players outside $\mathcal O$ are off; the ladder on the players of $\mathcal O$ that are not
absent (there is one, since otherwise only rows in which a player outside $\mathcal O$ plays $\bar b$ alone could have weight, and they
hold). Every mask with two or three players contains a player of $\mathcal O$; if that player is not absent the mask has normalized
limit weight $0$ by (M1) and relative weight $O(\eta)$ under $\hat y_\eta$, and if all its players in $\mathcal O$ are absent its weight
is $0$ under both. So the honest limit is carried by the rows $j$, $j\in\mathcal O$ not absent, in the ratios $\lim p^n_j/p^n_l$, which
the ladder reproduces up to $O(\eta)$; the top class of the ladder has a player with probability $\eta$, so the leaving probability is
at least $\eta/4$. Test $j$ on, $j\in\mathcal O$: the row $j$ carries both laws up to $O(\eta)$. Test $j$ off, $j\in\mathcal O$: if the
other two players are in $\mathcal O$, as in the honest test; if the other players are $l\in\mathcal O$ and $h\notin\mathcal O$, the
row $l$ carries the limit (the row $lh$ is negligible by (M1)) and is the only one with weight under $\hat y_\eta$, as $h$ is off;
if moreover $l$ is absent, all weights under $\hat y_\eta$ vanish. Test $h$ on, $h\notin\mathcal O$, with $\mathcal O=\{l,j\}$: the
masks $\{l\}$, $\{j\}$, $\{l,j\}$ have the rows $hl$, $hj$, $hlj$; if $hl$ and $hj$ both leave, they carry the limit in the ratio
$\lim p^n_l/p^n_j$, reproduced by the ladder up to $O(\eta)$, and $hlj$ has relative weight $O(\eta)$; if exactly one of them leaves,
it carries both laws up to $O(\eta)$, or all weights of leaving masks under $\hat y_\eta$ vanish if its player in $\mathcal O$ is absent; if neither, only $hlj$ remains. Test $h$ off: as the honest test.

\emph{3b: $\mathcal O=\emptyset$.} Call a pair an \emph{edge} if its row leaves.
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item \emph{No material edge.} Then the triple is material, so no player is absent, and there is no edge (an edge would have larger
  weight than the triple). Program: all on. In every test that fixes some $\bar b_j$ only the triple can leave; in a test that fixes
  some $b_j$ only rows with at most two players on remain, and they hold. Leaving probability $1$.
\item \emph{Three material edges.} Then $p^n_Ap^n_B$, $p^n_Ap^n_C$, $p^n_Bp^n_C$ are comparable, so $A,B,C$ are comparable. Program: the
  ladder on $ABC$ (one class). Honest test: the three edges in their limiting ratios up to $O(\eta)$, the triple with relative weight
  $O(\eta)$; leaving probability at least $c\eta^2$. Test $j$ on: the two edges of $j$ in the ratio of the other two probabilities, the
  triple $O(\eta)$. Test $j$ off: only the complementary edge.
\item \emph{Two material edges, say $AB$ and $AC$.} Then $B,C$ are comparable, and if $BC$ is an edge then $p^n_B$ and $p^n_C$ are
  $o(p^n_A)$, since $BC$ is not material. Program: $A$ on and the ladder on $BC$. Honest test: under $\hat y_\eta$ the rows $AB$ and $AC$
  in the ratio $\lim p^n_B/p^n_C$ and the triple with relative weight $O(\eta)$, rows without $A$ having weight $0$; under $y^n$, $BC$ and
  the triple are negligible. Leaving probability at least $c\eta$. Test $A$ on: as the honest test. Test $A$ off: only $BC$ can leave,
  under both. Test $B$ on: the rows $AB$, $BC$, $ABC$ have weights $1-\hat p_C$, $0$, $\hat p_C$ under $\hat y_\eta$; under $y^n$ the row
  $AB$ carries the limit, because $p^n_C=o(p^n_A)$ if $BC$ is an edge and the triple is negligible. Test $B$ off: only $AC$ can leave,
  under both. The tests of $C$ are symmetric.
\item \emph{One material edge, say $AB$.} Then $A,B$ are not absent; if $AC$ is an edge then $p^n_C=o(p^n_B)$, and if $BC$ is an edge then
  $p^n_C=o(p^n_A)$. Program: $C$ off and (i) if $A,B$ are comparable, the ladder on $AB$; (ii) if $A$ dominates $B$ and $AC$ is an edge,
  $A$ on and $\hat p_B=\eta$; (iii) if $A$ dominates $B$ and $AC$ is not an edge, $\hat p_A=\hat p_B=\eta$; if $B$ dominates $A$, the same
  with $A$ and $B$ exchanged. Honest test and test $C$ off: under $\hat y_\eta$ only the row $AB$ can leave, and it carries the limit.
  Leaving probability at least $c\eta^2$. Test $A$ on: the rows $AB$, $AC$, $ABC$; under $\hat y_\eta$ only $AB$ has weight, and under
  $y^n$ it carries the limit by the relations above. Test $B$ on: the same with the rows $AB$, $BC$, $ABC$. Tests $A$ off and $B$ off:
  the only rows that can leave contain $C$ together with another player, and they have weight $0$ under $\hat y_\eta$. Test $C$ on:
  the rows $AC$, $BC$, $ABC$; under $y^n$ the limit is carried by $AC$ and $BC$ in the ratio $\lim p^n_A/p^n_B$ if both are edges, by
  the one that is an edge if only one is, and by the triple otherwise. In (i) the ladder keeps the ratio and the triple has relative
  weight $O(\eta)$. In (ii) the rows $AC$, $BC$, $ABC$ have weights $1-\eta$, $0$, $\eta$, and under $y^n$ the row $AC$ carries the limit
  because $A$ dominates $B$. In (iii) the row $AC$ holds, $BC$ has weight $\eta(1-\eta)$ and $ABC$ weight $\eta^2$; under $y^n$, $BC$
  carries the limit if it is an edge and the triple otherwise.
\end{itemize}

\emph{3c: $\mathcal O=\{A\}$} (the cases $\mathcal O=\{B\}$, $\{C\}$ are the same after renaming). The rows $B$, $C$ and the row with
no player on hold. Every mask that contains $A$ and differs from $\{A\}$ is negligible by (M1), or has weight $0$ if $A$ is absent;
so the material masks are among $\{A\}$ and $BC$.
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item \emph{$BC$ is not an edge.} Then $\{A\}$ is the only material mask and $A$ is not absent. Program: $A$ on, $B$ and $C$ off. Honest
  test: the row $A$ under both; leaving probability $1$. Test $A$ on: the same. Test $A$ off: every row with positive weight holds. Test
  $B$ on: under $\hat y_\eta$ only the row $AB$ has weight; under $y^n$ the rows $AB$ and $ABC$, the latter negligible; if $AB$ holds, all
  weights under $\hat y_\eta$ vanish. Test $B$ off: the row $A$ under both. The tests of $C$ are symmetric.
\item \emph{Only $BC$ is material}, that is $p^n_A=o(p^n_Bp^n_C)$. Program: $A$ off, $\hat p_B=\hat p_C=\eta$. Honest test: $BC$ under
  both; leaving probability $\eta^2$. Test $A$ on: the row $A$ has weight $(1-\eta)^2$ and carries both laws up to $O(\eta)$. Test $A$ off:
  $BC$ under both. Test $B$ on: the rows $AB$, $BC$, $ABC$ have weights $0$, $\eta$, $0$; under $y^n$ the row $BC$ carries the limit
  because $p^n_A=o(p^n_C)$. Test $B$ off: the rows $A$ and $AC$ have weight $0$ under $\hat y_\eta$, and the row $C$ holds. The tests of
  $C$ are symmetric.
\item \emph{$\{A\}$ and $BC$ are both material}, that is $r=\lim p^n_A/(p^n_Bp^n_C)\in(0,\infty)$. Program: $\hat p_B=\hat p_C=\eta$,
  $\hat p_A=r\eta^2$. Honest test: the rows $A$ and $BC$ have weights $r\eta^2(1-\eta)^2$ and $(1-r\eta^2)\eta^2$, in the ratio $r(1+O(\eta))$,
  and the other rows have relative weight $O(\eta)$; leaving probability at least $c\eta^2$. Test $A$ on: the row $A$ carries both laws up
  to $O(\eta)$. Test $A$ off: $BC$. Test $B$ on: the row $BC$ has weight $(1-r\eta^2)\eta$, the rows $AB$ and $ABC$ have weights $O(\eta^2)$;
  under $y^n$, $BC$ carries the limit because $p^n_A=O(p^n_Bp^n_C)=o(p^n_C)$. Test $B$ off: the row $A$ carries both laws up to $O(\eta)$,
  the row $AC$ being negligible. The tests of $C$ are symmetric.
\item \emph{Only $\{A\}$ is material and $BC$ is an edge}, that is $p^n_Bp^n_C=o(p^n_A)$. Program: $\hat p_A=\eta$, $B$ and $C$ off, and
  $F=\{\bar b_B,\bar b_C\}$. Honest test: only the row $A$ can leave, and it carries the limit; leaving probability $\eta$. Test $A$ on: the
  same. Test $A$ off: every row with positive weight holds. Tests $B$ off and $C$ off: under $\hat y_\eta$ only the row $A$ can leave, and
  under $y^n$ it carries the limit by (M1). The labels $\bar b_B$, $\bar b_C$ are in $F$ and are not tested. Statement (c) holds: the
  rows in which $A$ plays $b_A$ and at most one of $B,C$ plays $\bar b$ are the rows $B$, $C$ and the row with no player on, which hold.
\end{itemize}

In every case the leaving probability is at least $c\eta^2$ and the honest total variation distance is $O(\eta)$, which gives (a); the
tests give (b); and (c) holds by construction.
\end{proof}

\subsection{Proof of Theorem~\ref{if:thm}}\label{if:sec-proof}

\begin{lemma}[perturbed proper chains]\label{if:lem-chain}
Let the interface be proper, let $d=|\mathcal M|$, and let $\delta>0$ be the least probability, over the modes, that the limit chain
is absorbed within $d$ steps. Consider a process that moves on $\mathcal M$ like the limit chain, except that at its $k$-th step from a
mode $j$ the row is drawn from a law $\mu_{j,k}$, which may depend on $k$ and on the past, within total variation $\beta$ of $\mu_j$. If
$d\beta\le\delta/2$, then from every mode and at every step the probability of absorption within the next $d$ steps is at least
$\delta/2$; so the probability of making at least $k$ steps is at most $(1-\delta/2)^{\lfloor k/d\rfloor}$.
\end{lemma}

\begin{proof}
$\delta>0$ because from every mode of a finite chain that is absorbed with probability one there is a path of positive probability and
length at most $d$ to absorption. At each step couple the drawn row with a row drawn from $\mu_j$ so that they differ with probability
at most $\beta$; over $d$ steps the process agrees with the limit chain with probability at least $1-d\beta$, so it is absorbed within
$d$ steps with probability at least $\delta-d\beta\ge\delta/2$. Iterate over blocks of $d$ steps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{if:thm}]
\emph{The profile.} For each mode $j$ apply Lemma~\ref{if:lem-program} to $u_j$, the prices $\varpi_j$ and the sequence $(y^{j,n})$; its
hypotheses are \eqref{if:eq-value} and \eqref{if:eq-score}. Let $K_1\ge1$, $c_1$, $\eta_1$ be the worst constants over the modes, and
write $\hat y^j_\eta$ and $F_j$ for the products and the off-plan labels. Put
\[
\eta_k=\frac{\eta_*}{(k+1)^2}\quad(k=0,1,2,\dots),\qquad\eta_*=\frac{\varepsilon}{10K_1},
\]
and choose $\varepsilon_0$ so small that $\eta_*\le\eta_1$ and $dK_1\eta_*\le\delta/2$ for $\varepsilon\le\varepsilon_0$, with $d,\delta$ as in
Lemma~\ref{if:lem-chain}. The \emph{run index} at a date is the number of crossings realized before it. The controller starts in mode $j_0$
with run index $0$. At a date at which no off-plan label has been realized, with mode $j$ and run index $k$, play is at $u_j$ and the
players use $\hat y^j_{\eta_k}$. After a row that holds, mode and run index stay; after a row $a$ that crosses, the mode becomes $\nu(j,a)$,
whose state is the actual new state, and the run index becomes $k+1$. Honest players never play a label of $F_j$, so a realized row
contains a label of $F_j$ of at most one player $i$, and only if $i$ deviates. If it does, the row is executed with its actual outcome,
and if play is still live, at a state $w$, the other two players \emph{hold $i$ to its native}: from then on they play the stationary
products $y^i$ of Lemma~\ref{poly:lem-natives} at every date. The modes of the controller are the pairs (mode of the interface, run
index) and the six pairs (held player, live state).

\emph{Regret.} Fix a player $i$ and any strategy of $i$; the peers follow $\sigma$. Put $E_k=K_1\sum_{l\ge k}\eta_l$. At a live history $h$
at which nobody is held, with mode $j$ and run index $k$, let $\Lambda_i(h)=\psi_i(j)+E_k$; at a live history at which $i$ is held, at
the state $w$, let $\Lambda_i(h)=m_i(w)$, the native of Lemma~\ref{poly:lem-natives}. Let $U_t$ be $i$'s terminal payoff if play is absorbed
before date $t$, and $\Lambda_i(h_t)$ if play is live at date $t$ with history $h_t$. We bound $\E[U_{t+1}-U_t\mid h_t]$ for live $h_t$. The
peers' labels at date $t$ are drawn independently of $i$'s, so the bound for a mixed action of $i$ is the mixture of the bounds for
its labels.
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item Nobody held, $i$ plays $z\notin F_j$. Write $\hat y=\hat y^j_{\eta_k}$, and let $\varrho$ be the conditional probability that the row
  crosses given that it leaves. Absorbed rows give $R_i(u_j,a)$, crossing rows give $\psi_i(\nu(j,a))+E_{k+1}$, rows that hold give
  $\Lambda_i(h_t)$. Since $E_{k+1}-E_k=-K_1\eta_k$, Lemma~\ref{if:lem-program}(b) gives
  \begin{align*}
  \E[U_{t+1}-U_t\mid h_t]&=\ell_i(z;\hat y)\bigl[q_i(z;\hat y,\varpi_j)+\varrho E_{k+1}-\psi_i(j)-E_k\bigr]\\
  &\le\ell_i(z;\hat y)\bigl[q_i(z;\hat y,\varpi_j)-\psi_i(j)-K_1\eta_k\bigr]\le0 .
  \end{align*}
\item Nobody held, $i$ plays $z\in F_j$; in the notation of Lemma~\ref{if:lem-program}(c), $i$ is $B$ or $C$, say $B$. The others play
  $b_C$, and $b_A$ with probability $1-\eta_k$. If $A$ plays $b_A$, the row holds by Lemma~\ref{if:lem-program}(c) and $i$ is held at
  $u_j$. Against the labels $b_A,b_C$ both labels of $i$ hold, so $(T_i\zeta)(u_j)\le\zeta(u_j)$ for the operator $T_i$ of
  Lemma~\ref{poly:lem-natives} and every nonnegative $\zeta$ in its domain; by induction $(T_i^r0)(u_j)=0$ for all $r$, so $m_i(u_j)=0$ and $U_{t+1}=0$. If $A$
  plays $\bar b_A$ (probability $\eta_k$), $U_{t+1}\le1$. Hence $\E[U_{t+1}-U_t\mid h_t]\le\eta_k\le\eta_*$. After a label of $F_j$ is
  realized, $i$ is held or play is absorbed, so this case occurs at most once in a play.
\item $i$ held: $\E[U_{t+1}-U_t\mid h_t]\le0$, because the terminal payoff plus $m_i$ of the current live state is a supermartingale under
  every strategy of $i$ against the products $y^i$ (proof of Lemma~\ref{poly:lem-natives}).
\end{itemize}
Weighting the second case by the probability that $i$ plays a label of $F_j$, its contributions add up to at most $\eta_*$ over a play.
Hence $\E U_t\le U_0+\eta_*=\psi_i(j_0)+E_0+\eta_*$ for every $t$. Since $U_t$ is at least $i$'s terminal payoff times the indicator of
absorption before $t$, monotone convergence gives
\[
\gamma^i(u_{j_0};\sigma'_i,\sigma_{-i})\le\psi_i(j_0)+E_0+\eta_*
\]
for every strategy $\sigma'_i$ of $i$. A play that crosses infinitely often is never absorbed and pays $0$; no bound on the number of
crossings is used. With a tolerance that does not fall with the run index this step fails (Remark~\ref{if:rem-returns}).

\emph{Honest play.} Under $\sigma$ nobody is held, and the sequence of modes at the starts of the runs moves as in Lemma~\ref{if:lem-chain}
with $\beta=K_1\eta_*$, by Lemma~\ref{if:lem-program}(a): the row that ends a run is drawn from the leaving law of the product used in that
run. Hence run $k$ is reached with probability at most $(1-\delta/2)^{\lfloor k/d\rfloor}$. In run $k$ the leaving probability at each
date is at least $c_1\eta_k^2$, so the expected number of dates of run $k$, if it is reached, is at most $(k+1)^4/(c_1\eta_*^2)$.
Therefore play is absorbed with probability one and
\[
\E_\sigma\tau\le\frac1{c_1\eta_*^2}\sum_{k\ge0}(k+1)^4(1-\delta/2)^{\lfloor k/d\rfloor}=:\frac{K_2}{\eta_*^2}=\frac{100K_1^2K_2}{\varepsilon^2},
\]
which is (iii) with $K=100K_1^2K_2$. For the honest payoff let $V_t$ be the terminal payoff if play is absorbed before $t$, and $\psi(j_t)$
if play is live at $t$ in mode $j_t$. At a date of run $k$ in mode $j$, by \eqref{if:eq-value}, $\E[V_{t+1}-V_t\mid h_t]$ is the leaving
probability times the difference of the expectations of $g_j$ under the leaving law of $\hat y^j_{\eta_k}$ and under $\mu_j$; each
coordinate of this difference is at most $K_1\eta_k$ in absolute value. Over the dates of one run the leaving probabilities, weighted by
the probability of being live in that run, add up to at most one. So $|\E V_t-\psi(j_0)|\le K_1\sum_k\eta_k\le1.65K_1\eta_*$, and $V_t$
converges boundedly to the terminal payoff. Thus $|\gamma^i(u_{j_0};\sigma)-\psi_i(j_0)|\le1.65K_1\eta_*<\varepsilon/2$, which is (ii), and
the ordinary regret is at most $E_0+\eta_*+1.65K_1\eta_*\le(3.3K_1+1)\eta_*<\varepsilon/2$, which is (i).

\emph{Horizons.} By Lemma~\ref{sep:lem-identity}, the honest $n$-round average of every player differs from its ordinary payoff by
$\E_\sigma[X_i\min(n,\tau)]/n\le\E_\sigma\tau/n\le\varepsilon/2$ for $n\ge2K\varepsilon^{-3}$, and the $n$-round average of every deviation is at
most its ordinary payoff, since payoffs are nonnegative. With (i) this gives (iv), as in the proof of Lemma~\ref{poly:lem-uniform}.
\end{proof}

\begin{remark}[why the tolerance falls with the run index]\label{if:rem-returns}
A deviator may be able to make play cross as often as it wishes, gaining a term of order $\eta$ in each run; a tolerance that is constant
across runs then does not suffice. Example: at $s$, the rows in which exactly one of players $A,B$ plays $Q$ cross to $t$, the rows in
which both play $Q$ are absorbed with payoff $(1,0,0)$ to $(A,B,C)$, and the rows in which both play $W$ hold; at $t$, the rows in which
$A$ and $B$ play $W$ are absorbed with payoff $(\frac12,\frac12,\frac12)$, and all other rows cross to $s$; the label of $C$ never matters.
Take two modes $s,t$ and products in which $A$ and $B$ play $Q$ at $s$ with probability $1/n$, and everybody plays $W$ at $t$. The
limiting leaving law at $s$ gives probability $\frac12$ to each crossing row with one $Q$, the one at $t$ is the point mass on the
absorbed row; the interface is proper with $\psi(s)=\psi(t)=(\frac12,\frac12,\frac12)$, and the score condition holds (the score of $Q$
for $A$ at $s$ is $\frac12+\frac1{2n}$). If $A$ and $B$ play $Q$ at $s$ with a fixed probability $\eta$ in every run (the program of Case~3a of Lemma~\ref{if:lem-program}), the deviation of
$A$ that plays $Q$ at both states leads with probability one to the absorbed row with two $Q$'s at $s$ and pays $A$ the payoff $1$,
while the honest payoff of $A$ is $\frac12+\frac12\eta/(2-\eta)$. With $\eta_k$ as in the proof, the supremum of the payoffs of $A$ over
its strategies is $1-\frac12\prod_{l\ge0}(1-\eta_{2l})\le\frac12+\frac12\sum_l\eta_{2l}$.
\end{remark}

\subsection{A sufficient condition, and two examples}\label{if:sec-examples}

\begin{corollary}[stationary approximate equilibria]\label{if:cor-stationary}
Let $G$ be a game of the class of Theorem~\ref{thm:A} with deterministic rows. Suppose that for a sequence $\varepsilon_n\to0$ there are
stationary profiles $x^n=(x^n_s,x^n_t)$ that are ordinary $\varepsilon_n$-equilibria from both live states, with $\ell(x^n_s)>0$ and
$\ell(x^n_t)>0$, and that along a subsequence their leaving laws converge to laws $\mu_s,\mu_t$ at least one of which gives positive
probability to an absorbed row. Then the conclusions of Theorem~\ref{if:thm} hold from both live states; in particular
$\Nh(\varepsilon)\le2K\varepsilon^{-3}$ from each live state for $\varepsilon\le\varepsilon_0$, with $K,\varepsilon_0$ depending on $G$ and on the sequence.
\end{corollary}

\begin{proof}
Take two modes $s,t$ with $u_s=s$, $u_t=t$, every crossing row leading to the mode of the other state, and the products $x^n_u$, along
a further subsequence on which $x^n$ and the honest payoffs $V^n(u)=\gamma(u;x^n)$ converge, to $V(u)$. The limit chain alternates
between $s$ and $t$ and is absorbed at each step from $u$ with probability $\mu_u(\text{absorbed rows})$, which is positive for one of the
two states; so it is proper. Under $x^n$ play leaves $u$ with probability one, and after a crossing to $v$ the continuation is $x^n$ from
$v$; hence $V^n(u)=\sum_a\mu_{x^n_u}(a)[\one\{a\text{ is absorbed}\}R(u,a)+\one\{a\text{ crosses}\}V^n(v)]$, and in the limit $V$ solves
\eqref{if:eq-value}, so $V=\psi$. The deviation of $i$ that plays $z$ at $u$ until play leaves $u$ and then follows $x^n$ obtains
$q_i(z;x^n_u,\varpi^n)$ with the prices $\varpi^n(a)=V^n(v)$, so $q_i(z;x^n_u,\varpi^n)\le V^n_i(u)+\varepsilon_n$. Replacing the prices $V^n(v)$ by
$\psi(v)$ changes the score by at most $\max|V^n-\psi|\to0$; this gives \eqref{if:eq-score}.
\end{proof}

\begin{example}[the game $G_1$]\label{if:ex-g1}
The game $G_1$ of Section~\ref{sep:sec-game} has one live state; we work in the units of its payoffs. Take one mode and the products in
which player~$1$ plays $Q$ with probability $1/n$ and players~$2,3$ play $W$. Every row other than $WWW$ is absorbed, the leaving law is
the point mass on the row in which only player~$1$ plays $Q$, and $\psi=(16,16,16)$. By Lemma~\ref{sep:lem-onedate} the scores of $Q$ are
$16$ for player~$1$, $16-2/n$ for player~$2$ and $16+1/n$ for player~$3$; the score of $W$ is $0$ for player~$1$ and $16$ for players~$2$
and $3$. So the score condition holds, and the interface is proper. The rows in which one player plays $Q$ are absorbed and players~$2,3$
are absent, so Lemma~\ref{if:lem-program} is in Case~3a with the ladder on player~$1$ alone: player~$1$ plays $Q$ with probability $\eta$
and the others play $W$. This is the one-bit profile of Proposition~\ref{sep:prop-onebit} with $k=1$ and with the probability $p=\eta_*$ of the proof of Theorem~\ref{if:thm} in place of $\varepsilon/4$, in which no singleton advance exists
and the bit is never set. No row crosses, so there is one run, with leaving probability $\eta_*$; the construction gives
$\E\tau=O(\varepsilon^{-1})$ and regret at most $\varepsilon$ at every horizon of order $\varepsilon^{-2}$, the order of Theorem~\ref{thm:C}(a) for $k=1$.
\end{example}

\begin{proposition}[$G_2$ has no proper interface]\label{if:prop-g2}
The game $G_2$ of Table~\ref{tab:game}, with payoffs divided by $17$, has no proper finite interface that satisfies the score condition.
\end{proposition}

\begin{proof}
Suppose it has one; we work in the units of the table. By Theorem~\ref{if:thm}, for every mode $j$ and every small $\varepsilon>0$ there is
an ordinary $\varepsilon$-equilibrium from the level of $j$ whose honest payoff is within $\varepsilon$ of $\psi(j)$. By Lemma~\ref{sep:lem-budget}
its honest payoff is at least $L-\varepsilon$ for every player. Hence $\psi_i(j)\ge16$ for all $i$ and $j$. Every terminal payoff vector of
$G_2$ has sum at most $48$, with equality only at a singleton stop; joint stops have sums $47$ and $45$. The limit chain from $j$ is absorbed
with probability one and its expected payoff $\psi(j)$ has sum at least $48$; so it is absorbed at singleton stops with probability one,
$\psi(j)=(16,16,16)$, and $\mu_j$ gives probability $0$ to every joint stop. At level~$1$ only joint stops are absorbed, so $\mu_j$ gives
probability $0$ to every absorbed row if $j$ is at level~$1$. Let $j$ be a mode at level~$2$ and let $p_m$ be the limit of the probability
$p^n_m$ with which player $m$ plays $Q$ under $y^{j,n}$. At level~$2$ every row leaves, so $\mu_j$ is the law of the row under the limit
product. Every row at level~$2$ in which $m$ plays $Q$ is absorbed, so by Lemma~\ref{sep:lem-onedate} the score of $Q$ for $m$ under
$y^{j,n}$ is $16+p^n_{m+1}-2p^n_{m-1}$, and \eqref{if:eq-score} with $\psi_m(j)=16$ gives $p_{m+1}\le2p_{m-1}$ for every $m$. If $\mu_j$
gave positive probability to the singleton stop of a player $i$, then $p_i>0$; the inequality with $m=i-1$ gives $p_i\le2p_{i+1}$, so
$p_{i+1}>0$, and with $m=i$ it gives $p_{i+1}\le2p_{i-1}$, so $p_{i-1}>0$. Then the triple stop has positive probability under $\mu_j$, a
contradiction. So $\mu_j$ gives probability $0$ to every absorbed row at every mode, and the limit chain is never absorbed, contrary to
properness.
\end{proof}

So Theorem~\ref{if:thm} says nothing about $G_2$. The order $\varepsilon^{-3}$ for $G_2$ is Theorem~\ref{thm:B}; in its one-bit profile the
probability of absorption at a visit to level~$2$ is $p=\varepsilon/4$, which vanishes as $\varepsilon\to0$. The condition of
Theorem~\ref{if:thm} is sufficient; it does not select an interface in every game of the class.

\begin{example}[why off-plan labels are needed]\label{if:ex-offplan}
Let $G$ have the following rows at $s$ (labels of players $A,B,C$ in this order): $WWW$, $WQW$, $WWQ$ hold; $QWW$ crosses to $t$, where
every row is absorbed with payoff $(1,1,1)$; $QQW$ is absorbed with $(1,2,1)$, $QWQ$ with $(1,1,2)$, and $WQQ$ and $QQQ$ with $(0,1,1)$
(divide by $2$ for payoffs in $[0,1]$). Take modes $s,t$ and products at $s$ in which $A,B,C$ play $Q$ with probabilities $n^{-3}$,
$n^{-2}$, $n^{-2}$. The leaving law at $s$ tends to the point mass on $QWW$, $\psi=(1,1,1)$ at both modes, and every score is at most
$1+1/n$; this is the last case of Case~3c of Lemma~\ref{if:lem-program}. Consider instead products at $s$ that depend on the date only,
with probabilities $a_t,b_t,c_t$ of $Q$ at date $t$, under which the score of every label of every player is at most $1+\eta$ at every
date, and under which the payoff of $A$ is at least $1-\eta$, with $0<\eta\le1/16$. The scores of $Q$ for $B$ and $C$ are
$1+a(1-c)/(a+c-ac)$ and $1+a(1-b)/(a+b-ab)$, so $a(1-c)\le\eta(a+c-ac)$ and $a(1-b)\le\eta(a+b-ab)$ at every date. Player $A$ receives $0$
exactly at the rows $WQQ$ and $QQQ$ and $1$ at every other absorption, so $\sum_t\Pp(\text{live at }t)\,b_tc_t\le\eta$ and play leaves $s$
with probability at least $1-\eta$. Let $e_t=a_t+(1-a_t)b_tc_t$ be the leaving probability at date $t$. The dates with $b_tc_t>2\eta e_t$
carry total leaving probability $\sum\Pp(\text{live at }t)e_t<\sum_t\Pp(\text{live at }t)b_tc_t/(2\eta)\le\frac12$. At the other dates
$bc\le2\eta(a+bc)$, so $bc\le4\eta a$. Then $b$ and $c$ are not both above $\frac12$ (that would give $a>1/(16\eta)\ge1$). If $b\le\frac12$,
the second inequality gives $a\le4\eta b$, hence $c\le4\eta a/b\le16\eta^2$ (if $b=0$ then $a=0$ and $e=0$), and the first gives
$a\le2\eta c\le32\eta^3$; so $e\le a+bc\le2a\le64\eta^3$. The case $c\le\frac12$ is symmetric. These dates carry leaving probability at least
$\frac12-\eta$, so the expected number of dates is at least $(\frac12-\eta)/(64\eta^3)\ge1/(256\eta^3)$. Programs that keep the score bound for
every label at every date and give $A$ a payoff of at least $1-\eta$ thus need of order $\eta^{-3}$ dates per run, and with them the construction would give horizons of order
$\varepsilon^{-4}$. The program of Lemma~\ref{if:lem-program} lets $A$ play $Q$ with probability $\eta$ and makes $Q$ off-plan for $B$ and
$C$. A $Q$ of $B$ without a simultaneous $Q$ of $A$ gives the row $WQW$, which holds, and then $A$ and $C$ play $W$ at $s$ for ever, which
holds $B$ to $0$, its native at $s$; a simultaneous $Q$ of $A$ has probability $\eta$ and pays $B$ at most $2$. A run then lasts $1/\eta$
dates in expectation. The game also has the exact equilibrium in which all three players play $Q$ at $s$.
\end{example}

\begin{remark}[what is not claimed]\label{if:rem-scope}
Theorem~\ref{if:thm} is a sufficient condition for games with deterministic rows. It is not a bound for the class of Theorem~\ref{thm:A},
it does not bound the horizon of Theorem~\ref{thm:A}, and it does not make the general bound cubic. Whether a given game has a proper
interface is a separate question, and $G_2$ has none (Proposition~\ref{if:prop-g2}). The constants depend on the game and on the interface
and are not computed. The profile counts runs, so its controller has countably many modes; no bound on the size of a finite controller is
given. Rows with probabilities strictly between $0$ and $1$ are not treated, and no lower bound is given for any game that has a proper
interface.
\end{remark}
\providecommand{\Jab}{\mathsf J}
\providecommand{\dst}{d_*}

\section{An example: the absorption law of a discounted branch need not be kept}\label{ex:app}

A natural way to build a uniform $\varepsilon$-equilibrium is to take a branch of stationary discounted
equilibria and to play its products, or a rescaled version of them, on a faster calendar, keeping the law of the
absorbing outcome that the branch induces. This appendix gives a game of the class of Theorem~\ref{thm:A} in which
this cannot work for one branch: along it the probability that two players quit together tends to zero, while every
ordinary $10^{-9}$-equilibrium from $s$ makes two players quit together with probability above $10^{-5}$. That limits of
discounted equilibria need not describe the undiscounted equilibria of a non-zero-sum stochastic game is an old theme;
\hyperlink{cite.sorin1986}{Sorin} (\hyperlink{cite.sorin1986}{1986}) gave a two-player absorbing game in which the equilibrium payoffs of the discounted and of the
finitely repeated games reduce to one payoff vector, and the uniform equilibrium payoffs are disjoint from it. Here the payoffs agree, and the difference lies in the absorption law.

\subsection{The game}\label{ex:sec-game}

The game $H$ has three players, two live states $s$ and $t$, and the labels $W$ and $Q$ for every player at both states.
Let $\kappa=1/1000$. The rows are given in Table~\ref{ex:tab}. For each row the table gives the probabilities that play
stays at the current state (a hold), crosses to the other live state, or is absorbed, and the terminal vector $R(u,a)$
paid on absorption. A row with exactly one $Q$ is called the \emph{singleton} of the player who plays $Q$; a row with
at least two $Q$'s is \emph{joint}. Every joint row is absorbed with probability $1$.

\begin{table}[ht]
\centering
\caption{The game $H$ (with $\kappa=1/1000$): for each row, the probabilities of a hold, a cross and absorption, and the
terminal vector $R$ on absorption, in the order of players $1,2,3$.}\label{ex:tab}
\begin{tabular}{ccc}
\toprule
Labels of players $1,2,3$ & at $s$ & at $t$\\
\midrule
$W\,W\,W$ & hold & hold\\
$Q\,W\,W$ & absorbed; $(1,\tfrac{23}{20},\tfrac{19}{20})$ & cross $\kappa$, absorbed $1-\kappa$; $(1,\tfrac{1499}{999},\tfrac{3997}{2997})$\\
$W\,Q\,W$ & absorbed; $(\tfrac{19}{20},1,\tfrac{21}{20})$ & cross $\kappa$, absorbed $1-\kappa$; $(\tfrac{1999}{999},1,\tfrac{3997}{2997})$\\
$W\,W\,Q$ & cross $\tfrac12$, absorbed $\tfrac12$; $(\tfrac75,\tfrac15,1)$ & absorbed; $(\tfrac1{10},\tfrac1{10},1)$\\
$Q\,Q\,W$ & absorbed; $(1,1,1)$ & absorbed; $(1,1,4)$\\
$Q\,W\,Q$, $W\,Q\,Q$ & absorbed; $(1,1,1)$ & absorbed; $(1,1,1)$\\
$Q\,Q\,Q$ & absorbed; $(1,1,1)$ & absorbed; $(1,1,4)$\\
\bottomrule
\end{tabular}
\end{table}

At $t$ the singletons of players $1$ and $2$ pay $R=(1,1,1)+v/(1-\kappa)$ with $v=(0,\tfrac12,\tfrac13)$ and
$v=(1,0,\tfrac13)$, so the expected absorbed payoff of such a row, $(1-\kappa)R$, equals $(1-\kappa)(1,1,1)+v$. Table~\ref{ex:tab} is
the content of the data file \nolinkurl{discounted_branch_game.json} of Section~\ref{sec:code}. The collapsed kernels
have the positive entries $1$, $\tfrac12$, $\kappa$ and $1-\kappa$, so $\kappa(H)=1/1000$. Terminal payoffs lie in
$[\tfrac1{10},4]$; dividing them by $4$ places $H$ in the class of Theorem~\ref{thm:A} and divides every payoff, regret
and tolerance by $4$ (paragraph ``Scale'' of Section~\ref{sep:sec-payoffs}). Tolerances below are in the units of
Table~\ref{ex:tab}. We write $\dst=1-\kappa/2=1999/2000$.

A \emph{departure} is a date at which the realized row contains at least one $Q$. We write $\Jab$ for the event that
play is absorbed in a joint row (\emph{joint absorption}); since joint rows are absorbed with probability $1$, $\Jab$ is
the event that some date has at least two $Q$'s. For a profile $\sigma$ and a public history $h$ reached with positive
probability we write $F_i(h)=\E_\sigma[X_i\mid h]$ and $\pi(h)=\Pp_\sigma(\Jab\mid h)$; $h_0$ is the initial history at
$s$, and $h_n$ is the public history at date $n$ while play is live; once play is absorbed we put $F_i=X_i$ and
$\pi=\one_{\Jab}$.

\paragraph{Discounted equilibria.} For $\beta\in(0,1)$ the $\beta$-discounted payoff of player $i$ from $u$ is
$\E_\sigma[\beta^\tau X_i]$; since $X_i$ is paid in every round from round $\tau$ on, this is the normalized discounted
sum $(1-\beta)\sum_{m\ge0}\beta^m g_m$ of the stage payoffs $g_m$. This is $\beta$ times the $\beta$-discounted payoff $\E_\sigma[\beta^{\tau-1}X_i]$ of Section~\ref{cr:sec}, so the two
definitions have the same stationary equilibria. We write $d=(1-\beta)/\beta$, so $\beta=1/(1+d)$. A
\emph{stationary profile} $x$ plays a fixed product $x_u$ at every date at which the state is $u$; $x_{u,i}$ denotes the
probability that player $i$ plays $Q$ at $u$. It is a \emph{stationary $\beta$-discounted equilibrium} if from each
initial state no player can raise its $\beta$-discounted payoff by any strategy. Let $V_{u,i}$ be the
$\beta$-discounted payoff of $i$ from $u$ under $x$, and for a label $a$ of $i$ at $u$ let
\begin{equation}\label{ex:eq-phi}
\Phi_{u,i}(a)=\sum_{b:\,b_i=a}\ \prod_{j\ne i}x_{u,j}(b_j)\,\bigl[P(u\mid u,b)V_{u,i}+P(u'\mid u,b)V_{u',i}+e(u,b)R_i(u,b)\bigr],
\end{equation}
where $u'$ is the other live state. Then $V_{u,i}=\beta\sum_ax_{u,i}(a)\Phi_{u,i}(a)$, and $x$ is a stationary
$\beta$-discounted equilibrium if and only if $\beta\Phi_{u,i}(a)\le V_{u,i}$ for all $u$, $i$ and $a$: against stationary
peers, player $i$ faces a discounted Markov decision problem with two states, these inequalities say that $V_{\cdot,i}$
solves its Bellman optimality equation, and the solution of that equation is the optimal value (\hyperlink{cite.puterman1994}{Puterman}, \hyperlink{cite.puterman1994}{1994}).

\subsection{Statements}\label{ex:sec-statements}

\begin{proposition}\label{ex:prop}
In the game $H$:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item There are $d_0>0$ and analytic functions $z_{u,i}$ on $(-d_0,d_0)$, for the five pairs
$(u,i)\in\{(s,1),(s,2),(s,3),(t,1),(t,2)\}$, with $(z_{s,1},z_{s,2},z_{s,3})(0)=(100,120,35)$ and
$(z_{t,1},z_{t,2})(0)=(2,1)$, such that for every $\beta$ with $d=(1-\beta)/\beta\in(0,d_0)$ the stationary profile
$\sigma_\beta$ in which player~$3$ plays $W$ at $t$ and player $i$ plays $Q$ at $u$ with probability $d\,z_{u,i}(d)$ for
the five pairs is a stationary $\beta$-discounted equilibrium. As $\beta\to1$, $\sigma_\beta$ converges to the profile in
which all players play $W$ at both states, its discounted payoffs converge to $(1,1,1)$ at both states, and
$\Pp_{\sigma_\beta}(\Jab)\le6d\max_{u,i}z_{u,i}(d)\to0$ from either initial state.
\item Every profile $\sigma\in\Sh$ with ordinary regret $R(s;\sigma)\le10^{-9}$ satisfies $\Pp_\sigma(\Jab)>10^{-5}$ from
$s$. In particular this holds for every uniform $10^{-9}$-equilibrium from $s$, and in the game normalized by $4$ for
every ordinary or uniform $(10^{-9}/4)$-equilibrium.
\item The stationary profile in which all players play $Q$ at both states has horizon-$n$ regret $0$ from $s$ and from $t$
at every horizon $n\ge1$. It is a weak equilibrium: every unilateral deviation leaves the deviator's payoff unchanged.
\item Let $\delta=10^{-10}$ and let $H^\delta$ be the game $H$ with two changes: player~$3$'s payoff in the row $WWQ$ at $t$
is $1-\delta$, and in the row $QQQ$ at each state every player's payoff is raised by $\delta$. Let $H'$ have the
collapsed kernels of $H$ and terminal vectors within $r$ of those of $H^\delta$ in every coordinate.
(i) If $r\le10^{-10}$, every $\sigma\in\Sh$ with ordinary regret at most $5\cdot10^{-10}$ from $s$ in $H'$ satisfies
$\Pp_\sigma(\Jab)>10^{-5}$. (ii) If $r<\delta/2$, the profile of part~(c) has regret $0$ at every horizon in $H'$ and a
deviator who plays $W$ at date $0$ loses at least $\delta-2r>0$. (iii) There are $r_1>0$ and $d_1>0$ such that, if $r\le r_1$,
then for every $d\in(0,d_1)$ the game $H'$ has a stationary $\beta$-discounted equilibrium in which player~$3$ plays $W$
at $t$, the other five pairs play $Q$ with positive probabilities $d\,z'_{u,i}(d)$ with $z'$ bounded, and
$\Pp(\Jab)\le6d\max z'\to0$.
\end{enumerate}
\end{proposition}

\begin{corollary}\label{ex:cor}
Every $\sigma\in\Sh$ with $R(s;\sigma)\le10^{-9}$ reaches, with probability greater than $4\cdot10^{-6}$, a live public
history at which some player plays $Q$ with probability greater than $10^{-6}$.
\end{corollary}

\begin{remark}[what the example shows]\label{ex:rem-scope}
The example limits one method of proof: keeping the absorption law of a branch of stationary discounted equilibria while
playing it on a faster calendar. Along the branch of part~(a) the probability of joint absorption tends to zero, while by
part~(b) every profile with regret at most $10^{-9}$ absorbs jointly with probability above $10^{-5}$; in particular, for
small $d$ the profile $\sigma_\beta$ itself, played in the undiscounted game, is not an ordinary $10^{-9}$-equilibrium.
The limit payoff of the branch, $(1,1,1)$ from $s$, is the payoff of the exact equilibrium of part~(c), so the obstruction
concerns the absorption law, not the payoff. The example is not a lower bound on the horizon of $H$: by part~(c) the game
has a profile with regret $0$ at every horizon. The branch is one branch of stationary discounted equilibria among several:
for every $\beta\in(0,1)$ the three pure stationary profiles in which all players play $Q$ at $s$ and, at $t$, either all
players play $Q$, or only player~$1$, or only player~$2$ plays $Q$, are stationary $\beta$-discounted equilibria, and each
of them is absorbed jointly at date $0$ from $s$. Indeed, in all three $V_{s,i}=\beta$, and a deviator at $s$ meets a
joint row that pays it $1$, so $\beta\Phi_{s,i}=\beta=V_{s,i}$ for both labels. At $t$, if all play $Q$, a deviator meets a
row with two $Q$'s that pays it what $QQQ$ pays ($1$, $1$ or $4$). If only player~$1$ plays $Q$ at $t$, then
$V_{t,1}=\beta(1-\kappa+\kappa\beta)>0$, and $W$ gives player~$1$ the hold, worth $\beta V_{t,1}<V_{t,1}$; $Q$ gives
player~$2$ the row $QQW$, worth $\beta$, while $V_{t,2}=\beta(\tfrac{1499}{1000}+\kappa\beta)>\beta$; $Q$ gives player~$3$
the row $QWQ$, worth $\beta$, while $V_{t,3}=\beta(\tfrac{3997}{3000}+\kappa\beta)>\beta$. If only player~$2$ plays $Q$ at
$t$ the same computation applies with $V_{t,1}=\beta(\tfrac{1999}{1000}+\kappa\beta)$. Mixed stationary equilibria other
than $\sigma_\beta$ are not determined here. Finally, the limit of $\sigma_\beta$ plays $W$ at both states, so its
probability of crossing is $0$ at both states; the hypothesis of Theorem~\ref{cr:thm}, which asks for a sequence of
stationary discounted equilibria whose limit crosses with positive probability in both directions, fails along this
branch, and the example is consistent with that theorem.
\end{remark}

\subsection{Four lemmas}\label{ex:sec-lemmas}

\begin{lemma}\label{ex:lem-table}
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=2pt]
\item In every row in which player $i$ plays $Q$, play does not stay, is absorbed with probability at least $\tfrac12$,
and pays $i$ at least $1$ on absorption.
\item Under every profile and from every live public history, the expected number of departures at its date and at later
dates is at most $2$, and
the strategy of player $i$ that plays $Q$ at every date gives $i$ an eventual payoff of at least $1$. If the peers of $i$
play $W$ at every date, every strategy of $i$ gets at most $1$. Hence the native of every player (Lemma~\ref{poly:lem-natives}) equals $1$ at both states, in the units of
Table~\ref{ex:tab}.
\item The largest terminal payoff of player~$1$ is $\tfrac{1999}{999}=1+\tfrac1{1-\kappa}$, and that of player~$2$ is
$\tfrac{1499}{999}=1+\tfrac{1/2}{1-\kappa}$.
\item For every profile, every initial state and every $\rho\ge0$, the probability that $\Jab$ occurs before play first
reaches a live history at which some player plays $Q$ with probability greater than $\rho$ is at most $6\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (iii) are read off Table~\ref{ex:tab}. (ii) By (i), given the past, every departure is followed by absorption with
probability at least $\tfrac12$, so the probability of at least $k$ later departures is at most $2^{-(k-1)}$, and the
expected number is at most $\sum_{k\ge1}2^{-(k-1)}=2$. A player who always plays $Q$ makes every date a departure; play is
absorbed with probability $1$, and by (i) every absorption pays that player at least $1$. If the peers always play $W$,
only the rows $WWW$ and the singleton of $i$ occur, and every absorption in a singleton pays its player exactly $1$; a
play that is never absorbed pays $0$. (iv) At a live history at which the three players play $Q$ with probabilities
$p_1,p_2,p_3\le\rho$, and $p_1$ is the largest, the probability of at least two $Q$'s is at most
$p_1p_2+p_1p_3+p_2p_3\le3\rho\,p_1$, and $p_1$ is at most the probability of a departure. The probability in (iv) is
the expected number of dates, before the first history with a probability of $Q$ above $\rho$, at which at least two
players play $Q$; by the inequality just shown it is at most $3\rho$ times the expected number of departures, which is
at most $2$ by (ii).
\end{proof}

\begin{lemma}\label{ex:lem-tests}
Let $\sigma\in\Sh$ and $\varepsilon=R(s;\sigma)$. Then: (a) for every player $i$ and $\eta\in(0,1)$, the probability that
play reaches a live history $h$ with $F_i(h)<1-\eta$ is at most $\varepsilon/\eta$; (b) the probability that play is never
absorbed is at most $\varepsilon$; (c) for every $c>0$, the probability that play reaches a live history $h$ with
$\pi(h)>c$ is at most $\Pp_\sigma(\Jab)/c$; (d) $F_i(h_0)\ge1-\varepsilon$ for every $i$.
\end{lemma}

\begin{proof}
(a) Let $T$ be the first date at which the live history $h_T$ satisfies $F_i(h_T)<1-\eta$. Let player~$i$ follow
$\sigma_i$ before $T$ and play $Q$ at every date from $T$ on. The plays agree with honest play on $\{T=\infty\}$ and up to
$T$; on $\{T<\infty\}$ the deviation gives at least $1$ conditionally on $h_T$ (Lemma~\ref{ex:lem-table}(ii)), while
honest play gives $F_i(h_T)<1-\eta$. So the deviation gains at least $\eta\,\Pp_\sigma(T<\infty)$, which is at most
$\varepsilon$. (b) The conditional expectations $F_1(h_n)$ (equal to $X_1$ once play is absorbed) form a bounded
martingale, which converges almost surely to $X_1$. On the event that play is never absorbed $X_1=0$, so for every
$\eta<1$ that event is contained in the event of (a), and its probability is at most $\varepsilon/\eta$; let
$\eta\uparrow1$. (c) $\pi(h_n)$ is a nonnegative martingale with mean $\Pp_\sigma(\Jab)$; apply Doob's maximal
inequality. (d) $F_i(h_0)=\gamma^i(s;\sigma)$, and always playing $Q$ gives at least $1$.
\end{proof}

\begin{lemma}\label{ex:lem-occ}
Let $\sigma\in\Sh$ and let $h$ be a public history at $s$ with positive probability. In the continuation from $h$
under $\sigma$ let $N_j$ ($j=1,2,3$) be the expected number of dates at $s$ at which the singleton of $j$ is played, and
$m_j$ ($j=1,2$) that of dates at $t$ at which the singleton of $j$ is played; let $\ell_s$ and $\ell_t$ be the
probabilities of absorption in a joint row at $s$ and at $t$, $\ell_t^{12}\le\ell_t$ that of absorption in $QQW$ or
$QQQ$ at $t$, $\ell_3$ that of absorption in $WWQ$ at $t$, $\omega$ the probability that play is never absorbed and
$\omega_t\le\omega$ the probability that play is at $t$ from some date on and is never absorbed. Put $w_1=N_1$, $w_2=N_2$,
$w_3=\dst N_3$. Then
\begin{align}
&\tfrac12N_3=m_1+m_2+\ell_3+\ell_t+\omega_t,\label{ex:eq-entries}\\
&w_1+w_2+w_3=1-\omega+(1-\kappa)\omega_t-\ell_s-\kappa(\ell_3+\ell_t)\le1,\label{ex:eq-occ}
\end{align}
and, with $F_i=F_i(h)$,
\begin{align}
F_1-1&\le-\tfrac1{20}w_2+\tfrac{7}{10\dst}w_3,\label{ex:eq-F1}\\
F_2-1&\le\tfrac3{20}w_1-\tfrac{3}{20\dst}w_3,\label{ex:eq-F2}\\
F_3-1&\le-\tfrac1{20}w_1+\tfrac1{20}w_2+\tfrac{1}{6\dst}w_3+3\ell_t^{12}.\label{ex:eq-F3}
\end{align}
\end{lemma}

\begin{proof}
All the expectations are finite by Lemma~\ref{ex:lem-table}(ii). After $h$, play enters $t$ only by a cross of the
singleton of player~$3$ at $s$, which crosses with probability $\tfrac12$ given the past, so the expected number of entries
into $t$ is $\tfrac12N_3$. After an entry play stays at $t$ until the first date at $t$ whose row contains a $Q$; that
row ends the stay, since it is absorbed or, for the singletons of players $1$ and $2$, crosses. So every entry is followed
either by exactly one date at $t$ with a $Q$, counted in $m_1$, $m_2$, $\ell_3$ or $\ell_t$ (rows $WWQ$ and joint rows are
absorbed), or by staying at $t$ for ever; this is \eqref{ex:eq-entries}. Counting absorption at each kind of date,
\[
1-\omega=N_1+N_2+\tfrac12N_3+\ell_s+(1-\kappa)(m_1+m_2)+\ell_3+\ell_t,
\]
and substituting $m_1+m_2$ from \eqref{ex:eq-entries} gives the identity \eqref{ex:eq-occ}; it is at most $1$ because
$\omega_t\le\omega$.

For a row $a$ at $u$ let $n(u,a)$ be the expected number of dates, from $h$ on, with row $a$ at $u$, and
$S(u,a)=e(u,a)(R(u,a)-(1,1,1))$. Then $\E[X_i\mid h]=\sum n(u,a)e(u,a)R_i(u,a)$ and $1-\omega=\sum n(u,a)e(u,a)$, so
$F_i-1=-\omega+\sum_{u,a}n(u,a)S_i(u,a)$. By Table~\ref{ex:tab} the nonzero vectors $S$ are: at $s$,
$S(QWW)=(0,\tfrac3{20},-\tfrac1{20})$, $S(WQW)=(-\tfrac1{20},0,\tfrac1{20})$, $S(WWQ)=(\tfrac15,-\tfrac25,0)$; at $t$,
$S(QWW)=(0,\tfrac12,\tfrac13)$, $S(WQW)=(1,0,\tfrac13)$, $S(WWQ)=(-\tfrac9{10},-\tfrac9{10},0)$, $S(QQW)=S(QQQ)=(0,0,3)$.
Hence
\begin{align*}
F_1-1&=-\omega-\tfrac1{20}N_2+\tfrac15N_3+m_2-\tfrac9{10}\ell_3,\qquad
F_2-1=-\omega+\tfrac3{20}N_1-\tfrac25N_3+\tfrac12m_1-\tfrac9{10}\ell_3,\\
F_3-1&=-\omega-\tfrac1{20}N_1+\tfrac1{20}N_2+\tfrac13(m_1+m_2)+3\ell_t^{12}.
\end{align*}
Drop the nonpositive terms $-\omega$ and $-\tfrac9{10}\ell_3$, and use $m_1,m_2\le m_1+m_2\le\tfrac12N_3$ from
\eqref{ex:eq-entries}: $F_1-1\le-\tfrac1{20}w_2+\tfrac7{10}N_3$, $F_2-1\le\tfrac3{20}w_1-\tfrac3{20}N_3$ and
$F_3-1\le-\tfrac1{20}w_1+\tfrac1{20}w_2+\tfrac16N_3+3\ell_t^{12}$. Since $N_3=w_3/\dst$, these are
\eqref{ex:eq-F1}--\eqref{ex:eq-F3}.
\end{proof}

\begin{lemma}\label{ex:lem-receiver}
Let $\sigma\in\Sh$, $\eta,c\in(0,1)$, and let $h'$ be a public history at $t$ with positive probability such that
$F_1(h')\ge1-\eta$, $F_2(h')\ge1-\eta$ and $\pi(h')\le c$. Let $M$ be the probability that the first departure after $h'$
is the singleton of player~$1$ or of player~$2$. Then
\[
M\ge M_*(\eta,c):=\frac{\tfrac{27}{10}(1-c)-3\eta}{\tfrac{37}{10}+\tfrac{2\kappa}{1-\kappa}},
\]
and for every $\vartheta>0$ player~$3$ has a strategy that gives it, conditionally on $h'$ and against $\sigma_{-3}$, an
eventual payoff of at least $1+M/3-\vartheta$.
\end{lemma}

\begin{proof}
Until the first departure after $h'$ play stays at $t$. Let $L$, $Z$ and $O$ be the probabilities that the first departure
is the row $WWQ$, is a joint row, or never occurs; $M+L+Z+O=1$, and $Z\le\pi(h')\le c$ because joint rows are absorbed.
Consider $F_1+2F_2$ at $h'$. If the first departure is the singleton of player~$1$, it is absorbed with probability
$1-\kappa$ with $R_1+2R_2=3+\tfrac1{1-\kappa}$, and crosses with probability $\kappa$ to a history at $s$ at which
$F_1+2F_2\le3+\tfrac2{1-\kappa}$ by Lemma~\ref{ex:lem-table}(iii); the conditional expectation is at most
$4+\tfrac{2\kappa}{1-\kappa}$. The singleton of player~$2$ gives the same bound ($R_1+2R_2=3+\tfrac1{1-\kappa}$). The row
$WWQ$ gives $\tfrac3{10}$, every joint row at $t$ gives $3$, and no departure gives $0$. Hence
$3-3\eta\le(4+\tfrac{2\kappa}{1-\kappa})M+\tfrac3{10}L+3Z$, and subtracting $3=3(M+L+Z+O)$,
\[
-3\eta\le\bigl(1+\tfrac{2\kappa}{1-\kappa}\bigr)M-\tfrac{27}{10}L-3O\le\bigl(1+\tfrac{2\kappa}{1-\kappa}\bigr)M-\tfrac{27}{10}(1-M-Z).
\]
With $Z\le c$ this gives $M\ge M_*$.

For an integer $T\ge1$ let player~$3$ play as follows from $h'$: follow $\sigma_3$ while play is at $t$, no departure has
occurred after $h'$ and fewer than $T$ dates have passed; if $T$ dates pass without a departure, play $Q$ at every later
date; after a departure that leaves play live (a cross back to $s$), play $Q$ at every later date. Until the first
departure or the date $T$ the plays agree with honest play. Let $A_T$ be the event that the first departure occurs within
$T$ dates and is the singleton of player~$1$ or~$2$. On $A_T$ player~$3$ receives, in conditional expectation, at least
$(1-\kappa)\bigl(1+\tfrac{1/3}{1-\kappa}\bigr)+\kappa\cdot1=\tfrac43$ (after a cross it always plays $Q$ and gets at least
$1$ by Lemma~\ref{ex:lem-table}(ii)). If the first departure within $T$ dates is $WWQ$ or a joint row, player~$3$ receives
at least $1$; if there is none, it plays $Q$ from then on and receives at least $1$. So its payoff is at least
$1+\Pp(A_T)/3$. As $T\to\infty$, $\Pp(A_T)\uparrow M$; choose $T$ with $\Pp(A_T)\ge M-3\vartheta$.
\end{proof}

\subsection{Proof of part (b) and of the corollary}\label{ex:sec-proof-b}

Let $\sigma\in\Sh$ with $\varepsilon:=R(s;\sigma)\le10^{-9}$, and suppose $b:=\Pp_\sigma(\Jab)\le10^{-5}$. Put
$\eta=10^{-4}$, $c=3/1000$ and $\vartheta=10^{-4}$. All numbers below are evaluated at $\varepsilon=10^{-9}$ and
$b=10^{-5}$; every bound used is monotone in $\varepsilon$ and $b$ in the direction that makes this valid.

\emph{Step 1: many singletons of player~3 at the start.} Apply Lemma~\ref{ex:lem-occ} at $h_0$. By
Lemma~\ref{ex:lem-tests}(b) $\omega\le\varepsilon$, and $\ell_s+\ell_t\le b$, so \eqref{ex:eq-occ} gives
$w_1+w_2+w_3\ge L_0:=1-\varepsilon-b-\kappa$. By Lemma~\ref{ex:lem-tests}(d), $F_1(h_0),F_3(h_0)\ge1-\varepsilon$, and
$\ell_t^{12}\le b$. From \eqref{ex:eq-F1}, $\tfrac1{20}w_2\le\varepsilon+\tfrac7{10\dst}w_3$; from \eqref{ex:eq-F3},
$\tfrac1{20}w_1\le\varepsilon+\tfrac1{20}w_2+\tfrac1{6\dst}w_3+3b$. Adding $\tfrac1{20}(w_2+w_3)$ to the second
inequality and using the first twice,
\[
\tfrac1{20}L_0\le3\varepsilon+3b+\Bigl(\tfrac{7}{5\dst}+\tfrac1{20}+\tfrac1{6\dst}\Bigr)w_3,
\qquad\text{so}\qquad
N_3(h_0)\ge w_3\ge w_*:=\frac{L_0/20-3\varepsilon-3b}{\tfrac{7}{5\dst}+\tfrac1{20}+\tfrac1{6\dst}}>0.0308 .
\]

\emph{Step 2: good histories.} Call a live public history $h$ with positive probability \emph{good} if $F_i(h)\ge1-\eta$
for $i=1,2,3$ and $\pi(h)\le c$, and \emph{bad} otherwise. By Lemma~\ref{ex:lem-tests}(a),(c) the probability that play
reaches a bad history is at most $q:=3\varepsilon/\eta+b/c<0.003364$.

\emph{Step 3: player~3 gets little at a good history at $s$.} Let $h$ be a good history at $s$ and apply
Lemma~\ref{ex:lem-occ} at $h$. By \eqref{ex:eq-occ}, $w_1\le1-w_3$ and $w_2\le1-w_3$. From \eqref{ex:eq-F2} and
$F_2(h)\ge1-\eta$, $-\eta\le\tfrac3{20}(1-w_3)-\tfrac3{20\dst}w_3$, so
$w_3\le\bar w:=(\tfrac3{20}+\eta)/(\tfrac3{20}+\tfrac3{20\dst})<0.5003$. In \eqref{ex:eq-F3} drop $-\tfrac1{20}w_1$, use
$w_2\le1-w_3$, and $\ell_t^{12}\le\pi(h)\le c$ (joint absorption after $h$ is part of $\Jab$); since
$\tfrac1{6\dst}-\tfrac1{20}>0$,
\[
F_3(h)\le U_3:=1+\tfrac1{20}+\Bigl(\tfrac1{6\dst}-\tfrac1{20}\Bigr)\bar w+3c<1.1175 .
\]

\emph{Step 4: supporting histories.} Call a public history $h$ at $s$ with positive probability \emph{supporting} if $h$
is good, player~$3$ plays $Q$ at $h$ with positive probability, the probability $g(h)$ that player~$1$ or player~$2$ plays
$Q$ at $h$ is at most $\tfrac1{100}$, and the history $h'$ that follows $h$ when the row $WWQ$ is played and crosses to $t$
is good ($h'$ is determined by $h$ because rows and states are public, and it has positive probability). Let $K$ be the
expected number of dates at a supporting history at which the singleton of player~$3$ is played. Every date at $s$ with
that singleton belongs to one of four classes:
(A) dates at or after the first date $T_{\rm bad}$ at a bad history; by Lemma~\ref{ex:lem-table}(ii) their expected number
is at most $2\Pp(T_{\rm bad}<\infty)\le2q$;
(B) dates before $T_{\rm bad}$ whose history $h'$ is bad; given the past, the row crosses with probability $\tfrac12$, so
the expected number of such dates followed by a cross is half the expected number of such dates; after such a cross the
next history is $h'$, which is the first bad history of the play, so at most one such date per play is followed by a
cross, and only on plays that reach a bad history; hence the expected number of dates in (B) is at most $2q$;
(C) dates before $T_{\rm bad}$ at histories $h$ with $g(h)>\tfrac1{100}$; at such $h$ the singleton of player~$3$ has
probability $x_3(h)(1-g(h))\le100\,x_3(h)g(h)$, where $x_3(h)$ is player~$3$'s probability of $Q$, and by independence
$x_3(h)g(h)$ is the probability of a joint row at $h$; joint rows are absorbed, so summing over histories the expected
number is at most $100\,\Pp(\Jab)\le100b$;
(D) the other dates, which are at supporting histories.
Hence $K\ge N_3(h_0)-4q-100b>0.0164$. Let $T_{\rm sup}$ be the first date at a supporting history. Since at most $2$
departures follow it in expectation (Lemma~\ref{ex:lem-table}(ii)), $K\le2\Pp(T_{\rm sup}<\infty)$, so
$\Pp(T_{\rm sup}<\infty)\ge K/2>0.0082$.

\emph{Step 5: a profitable deviation of player~3.} Let player~$3$ follow $\sigma_3$ until $T_{\rm sup}$, play $Q$ at the
supporting history $h=h_{T_{\rm sup}}$, and, if play then crosses to $h'$, use from $h'$ the strategy of
Lemma~\ref{ex:lem-receiver} with $\vartheta=10^{-4}$; Lemma~\ref{ex:lem-receiver} applies because $h'$ is good, and gives
$M\ge M_*(\eta,c)>0.727$. At $h$, with probability $g(h)\le\tfrac1{100}$ a joint row is played, which pays player~$3$ the
amount $1$; otherwise the singleton of player~$3$ is played, which pays $1$ with probability $\tfrac12$ and leads to $h'$
with probability $\tfrac12$. The conditional payoff at $h$ is therefore at least
\[
g(h)+(1-g(h))\Bigl[\tfrac12+\tfrac12\bigl(1+\tfrac{M_*}3-\vartheta\bigr)\Bigr]\ge
D_3:=1+\tfrac{99}{100}\cdot\tfrac{M_*}6-\tfrac{\vartheta}2>1.1199 ,
\]
whereas honest play gives $F_3(h)\le U_3$ by Step~3. The plays agree before $T_{\rm sup}$ and on $\{T_{\rm sup}=\infty\}$,
so the deviation gains at least $\Pp(T_{\rm sup}<\infty)(D_3-U_3)>0.0082\cdot0.0024>1.9\cdot10^{-5}>\varepsilon$,
which contradicts $R(s;\sigma)=\varepsilon$. Hence $\Pp_\sigma(\Jab)>10^{-5}$.

A uniform $10^{-9}$-equilibrium from $s$ is an ordinary $10^{-9}$-equilibrium (the remark after
Lemma~\ref{sep:lem-identity}), and in the game normalized by $4$ all regrets are divided by $4$. This proves part~(b).

\begin{proof}[Proof of Corollary~\ref{ex:cor}]
By Lemma~\ref{ex:lem-table}(iv) with $\rho=10^{-6}$, $\Jab$ occurs before the first history with a probability of $Q$
above $\rho$ with probability at most $6\cdot10^{-6}$. So by part~(b) that history is reached with probability greater
than $10^{-5}-6\cdot10^{-6}=4\cdot10^{-6}$.
\end{proof}

\subsection{Proof of part (a)}\label{ex:sec-proof-a}

Write $p_{u,i}=d\,z_{u,i}$ for the five pairs of part~(a) and $p_{t,3}=0$. The unknowns are the six values $V_{u,i}$
and the five numbers $z_{u,i}$. For the five pairs we impose the equation for the label $Q$,
$(1+d)V_{u,i}=\Phi_{u,i}(Q)$; for all six pairs the equation for the label $W$, $(1+d)V_{u,i}=\Phi_{u,i}(W)$, divided by
$d$. In $\Phi_{u,i}(W)$ the term in which no peer plays $Q$ is $\prod_{j\ne i}(1-p_{u,j})\,V_{u,i}$; the number
$1-\prod_{j\ne i}(1-p_{u,j})$ and every other term carry a factor $d$, so $\bigl((1+d)V_{u,i}-\Phi_{u,i}(W)\bigr)/d$ is a
polynomial in $d$, the $V$'s and the $z$'s; for $d>0$ its vanishing is the equation for $W$. Explicitly, with
$g_s=1-(1-dz_{s,1})(1-dz_{s,2})$ and $\bar z_t=z_{t,1}(1-dz_{t,2})+z_{t,2}(1-dz_{t,1})$:
\begin{align*}
&(Q_{s,1}),(Q_{s,2}):\ (1+d)V_{s,i}=1;\qquad
(Q_{s,3}):\ (1+d)V_{s,3}=g_s+(1-g_s)\bigl(\tfrac12+\tfrac12V_{t,3}\bigr);\\
&(Q_{t,1}):\ (1+d)V_{t,1}=dz_{t,2}+(1-dz_{t,2})(1-\kappa+\kappa V_{s,1}),\ \text{and $(Q_{t,2})$ with $1,2$ exchanged};\\
&(G_{t,1}):\ V_{t,1}=z_{t,2}\bigl(2-\kappa+\kappa V_{s,1}-V_{t,1}\bigr);\qquad
(G_{t,2}):\ V_{t,2}=z_{t,1}\bigl(\tfrac32-\kappa+\kappa V_{s,2}-V_{t,2}\bigr);\\
&(G_{t,3}):\ V_{t,3}=\bar z_t\bigl(\tfrac43-\kappa+\kappa V_{s,3}-V_{t,3}\bigr)+dz_{t,1}z_{t,2}(4-V_{t,3});\\
&(G_{s,1}):\ V_{s,1}=z_{s,2}(1-dz_{s,3})(\tfrac{19}{20}-V_{s,1})+z_{s,3}(1-dz_{s,2})(\tfrac7{10}+\tfrac12V_{t,1}-V_{s,1})+dz_{s,2}z_{s,3}(1-V_{s,1});\\
&(G_{s,2}):\ V_{s,2}=z_{s,1}(1-dz_{s,3})(\tfrac{23}{20}-V_{s,2})+z_{s,3}(1-dz_{s,1})(\tfrac1{10}+\tfrac12V_{t,2}-V_{s,2})+dz_{s,1}z_{s,3}(1-V_{s,2});\\
&(G_{s,3}):\ V_{s,3}=z_{s,1}(1-dz_{s,2})(\tfrac{19}{20}-V_{s,3})+z_{s,2}(1-dz_{s,1})(\tfrac{21}{20}-V_{s,3})+dz_{s,1}z_{s,2}(1-V_{s,3}).
\end{align*}
(At $s$ every row in which player~$1$ or~$2$ plays $Q$ pays it $1$ and is absorbed. At $t$ the singleton of player~$2$
pays player~$1$ the amount $\kappa V_{s,1}+(1-\kappa)+1$ in expectation, the singleton of player~$1$ pays player~$2$ the
amount $\kappa V_{s,2}+(1-\kappa)+\tfrac12$, and each of these two singletons pays player~$3$ the amount
$\kappa V_{s,3}+(1-\kappa)+\tfrac13$.) Write $\Psi(y,d)=0$ for these eleven polynomial
equations, with the unknowns ordered as
$y=(V_{s,1},V_{s,2},V_{t,1},V_{t,2},z_{t,2},z_{t,1},V_{s,3},V_{t,3},z_{s,1},z_{s,2},z_{s,3})$ and the equations as
$(Q_{s,1},Q_{s,2},Q_{t,1},Q_{t,2},G_{t,1},G_{t,2},Q_{s,3},G_{t,3},G_{s,1},G_{s,2},G_{s,3})$, each written as left side minus
right side.

\emph{The solution at $d=0$.} The $Q$-equations give $V_{s,1}=V_{s,2}=V_{t,1}=V_{t,2}=1$ and $V_{s,3}=\tfrac12(1+V_{t,3})$.
Then $(G_{t,1})$ and $(G_{t,2})$ give $z_{t,2}=1$ and $z_{t,1}=2$, and $(G_{t,3})$ reads
$V_{t,3}=3(\tfrac43-\kappa+\tfrac\kappa2(1+V_{t,3})-V_{t,3})$, that is $(4-\tfrac{3\kappa}2)(V_{t,3}-1)=0$, so
$V_{t,3}=V_{s,3}=1$. Finally $(G_{s,1})$--$(G_{s,3})$ read $-\tfrac1{20}z_{s,2}+\tfrac15z_{s,3}=1$,
$\tfrac3{20}z_{s,1}-\tfrac25z_{s,3}=1$, $-\tfrac1{20}z_{s,1}+\tfrac1{20}z_{s,2}=1$, whose unique solution is
$(100,120,35)$. Call this point $y_0$.

\emph{The Jacobian at $(y_0,0)$.} All terms in which a $z$ is multiplied by $d$ have zero derivative at $d=0$. Hence the
derivative $D_y\Psi(y_0,0)$ is block lower triangular for the order above: $(Q_{s,1})$, $(Q_{s,2})$ contain only their
own $V$ with coefficient $1$; $(Q_{t,i})$ contains $V_{t,i}$ with coefficient $1$ and $V_{s,i}$; $(G_{t,1})$ has coefficient
$-1$ on $z_{t,2}$ and $(G_{t,2})$ coefficient $-\tfrac12$ on $z_{t,1}$, besides earlier unknowns; the pair
$(Q_{s,3},G_{t,3})$ involves $(V_{s,3},V_{t,3})$ through the block $\bigl(\begin{smallmatrix}1&-1/2\\-3\kappa&4\end{smallmatrix}\bigr)$
and otherwise only $z_{t,1},z_{t,2}$; and $(G_{s,1},G_{s,2},G_{s,3})$ involve $(z_{s,1},z_{s,2},z_{s,3})$ through the block
$\Bigl(\begin{smallmatrix}0&1/20&-1/5\\-3/20&0&2/5\\1/20&-1/20&0\end{smallmatrix}\Bigr)$, of determinant $-\tfrac1{2000}$,
and otherwise only earlier unknowns. So
\[
\det D_y\Psi(y_0,0)=(-1)\cdot\bigl(-\tfrac12\bigr)\cdot\bigl(4-\tfrac{3\kappa}2\bigr)\cdot\bigl(-\tfrac1{2000}\bigr)
=-\frac{7997}{8\,000\,000}\ne0 .
\]

\emph{First order.} By the implicit function theorem there are $d_0>0$ and an analytic solution $y(d)$ of $\Psi(y,d)=0$
on $(-d_0,d_0)$ with $y(0)=y_0$. Differentiating at $d=0$: $(Q_{s,1})$ gives $V'_{s,1}(0)=-1$; $(Q_{t,1})$ gives
$1+V'_{t,1}=\kappa V'_{s,1}$, so $V'_{t,1}(0)=-1-\kappa$, and likewise $V'_{t,2}(0)=-1-\kappa$; $(G_{t,1})$ gives
$V'_{t,1}=z'_{t,2}+(\kappa V'_{s,1}-V'_{t,1})$, so $z'_{t,2}(0)=-2-\kappa$; $(G_{t,2})$ gives $z'_{t,1}(0)=-6-2\kappa$;
$(Q_{s,3})$ gives $V'_{s,3}(0)=\tfrac12V'_{t,3}(0)-1$; and $(G_{t,3})$ gives
$V'_{t,3}=\tfrac13(z'_{t,1}+z'_{t,2}-4)+3(\kappa V'_{s,3}-V'_{t,3})+6$, that is
\[
\bigl(4-\tfrac{3\kappa}2\bigr)V'_{t,3}(0)=2-4\kappa,\qquad V'_{t,3}(0)=\tfrac{3992}{7997}.
\]

\emph{The equilibrium.} Shrinking $d_0$, for $d\in(0,d_0)$ all $z_{u,i}(d)$ are positive and $d\,z_{u,i}(d)<1$. For each of
the five pairs the two equations give $\beta\Phi_{u,i}(Q)=\beta\Phi_{u,i}(W)=V_{u,i}$; for player~$3$ at $t$,
$\beta\Phi_{t,3}(W)=V_{t,3}$. These are the linear equations $V_{u,i}=\beta\sum_ax_{u,i}(a)\Phi_{u,i}(a)$, whose solution is
unique, so the $V$'s are the discounted payoffs of $\sigma_\beta$. It remains to show $\beta\Phi_{t,3}(Q)<V_{t,3}$. Every row
in which player~$3$ plays $Q$ at $t$ pays it $1$, except $QQQ$, which pays $4$; so
$\beta\Phi_{t,3}(Q)=(1+3d^2z_{t,1}z_{t,2})/(1+d)$. The function $V_{t,3}(d)-(1+3d^2z_{t,1}z_{t,2})/(1+d)$ vanishes at
$d=0$ and has derivative $V'_{t,3}(0)+1=\tfrac{11989}{7997}>0$ there, so it is positive on $(0,d_0)$ after shrinking $d_0$.
By the criterion of Section~\ref{ex:sec-game}, $\sigma_\beta$ is a stationary $\beta$-discounted equilibrium. As $d\to0$,
$d\,z(d)\to0$ and $V(d)\to(1,\dots,1)$. Finally, no player ever plays $Q$ with probability above
$\rho=d\max z(d)$, so Lemma~\ref{ex:lem-table}(iv) gives $\Pp_{\sigma_\beta}(\Jab)\le6d\max z(d)$.

\subsection{Proofs of parts (c) and (d)}\label{ex:sec-proof-cd}

\emph{Part (c).} When all players play $Q$, play is absorbed at date $0$ from either state. A unilateral deviation at
date $0$ produces a row with exactly two $Q$'s, also absorbed at date $0$, which pays the deviator $1$ at $s$ (as does
$QQQ$), $1$ at $t$ if the deviator is player~$1$ or~$2$ (as does $QQQ$), and $4$ at $t$ if it is player~$3$ (as does
$QQQ$); later choices do not matter. So both profiles give $\tau=1$ and the same $X_i$, and
$\gamma^i_n=(1-1/n)X_i$ is unchanged for every $n\ge1$.

\emph{Part (d)(i).} If two games have the same collapsed kernels, then for every strategy profile they induce the same
distribution of plays, and if their terminal vectors differ by at most $r'$ in every coordinate, every player's eventual
payoff differs by at most $r'$. So the ordinary regret of a profile in one game is at most its ordinary regret in the
other plus $2r'$; and $\Jab$ is the same event in both. The game $H'$ is within $r'=\delta+r\le2\cdot10^{-10}$ of $H$, so
$R(s;\sigma)\le5\cdot10^{-10}$ in $H'$ implies $R(s;\sigma)\le9\cdot10^{-10}$ in $H$, and part~(b) applies.

\emph{Part (d)(ii).} In $H^\delta$ the row $QQQ$ pays each player $\delta$ more than the row in which that player alone
plays $W$; in $H'$ the difference is at least $\delta-2r>0$. The argument of part~(c) then shows that a deviator who
plays $W$ at date $0$ loses at least $\delta-2r$ and that the regret is $0$ at every horizon.

\emph{Part (d)(iii).} Regard the terminal vectors as parameters $\theta$ and write $\Psi(y,d,\theta)=0$ for the eleven
equations of part~(a), built in the same way from \eqref{ex:eq-phi} for the game with terminal vectors $\theta$ and the
kernels of $H$; it is polynomial in $(y,d,\theta)$. At $d=0$, and also after differentiation in $y$ at $d=0$, the system
involves the terminal vectors only through the singletons of players $1$ and $2$ at both states and the singleton of
player~$3$ at $s$: in the $Q$-equations every row with two or more $Q$'s carries a factor $d$; in the $G$-equations only
the terms of a single quitting peer survive at $d=0$, and the singleton of player~$3$ at $t$ carries the factor $p_{t,3}=0$.
These rows are the same in $H$ and $H^\delta$. So $\Psi(y_0,0,\theta^\delta)=0$ for the vector $\theta^\delta$
of $H^\delta$, and $D_y\Psi(y_0,0,\theta^\delta)=D_y\Psi(y_0,0,\theta^H)$ is invertible. The implicit function theorem gives a
neighbourhood $(-d_1,d_1)\times\{\theta:\|\theta-\theta^\delta\|_\infty\le r_1\}$ and an analytic solution $y(d,\theta)$
with $y(0,\theta^\delta)=y_0$; shrinking it, all $z_{u,i}$ are positive and bounded. For player~$3$ at $t$ the function
$f(d,\theta)=V_{t,3}(d,\theta)-\beta\Phi_{t,3}(Q)$ is continuous, and at $(0,\theta^\delta)$ it equals
$1-(1-\delta)=\delta>0$, since at $d=0$ the label $Q$ of player~$3$ at $t$ gives the payoff of $WWQ$. Shrinking the
neighbourhood once more, $f>0$ on it, and the argument of part~(a) gives the equilibrium and the bound on $\Pp(\Jab)$.
For the table $H$ itself the corresponding difference is $0$ at $d=0$; this is why the neighbourhood is taken around
$H^\delta$: raising player~$3$'s payoff in $WWQ$ at $t$ by any amount makes $Q$ better than $W$ for player~$3$ at $t$ for all
small $d$, and the profile of part~(a) is then no longer an equilibrium.

\paragraph{Program.} The program \nolinkurl{check_discounted_branch_example.py} of Section~\ref{sec:code} checks in exact
rational arithmetic the rows of Table~\ref{ex:tab} against their rules, $\kappa(H)$, the range of the payoffs and the natives,
the profile of part~(c), the solution $y_0$, the block form and the determinant of $D_y\Psi(y_0,0)$, the first-order
coefficients, the vectors $S$ and the weighted payoffs used in Lemmas~\ref{ex:lem-occ} and~\ref{ex:lem-receiver}, every
numerical constant of Steps~1 to~5, and the three pure stationary equilibria of Remark~\ref{ex:rem-scope} at
$\beta=\tfrac{99}{100},\tfrac{999}{1000},\tfrac{9999}{10000}$. It solves no equation at $d>0$; the existence of the branch is
the implicit function argument above.
\section{The lower bound for the game \texorpdfstring{$G_2^+$}{G\_2+}}\label{cu:app}

Throughout this appendix the game is $G_2^+$ of Definition~\ref{cu:def-game}, $L=16$, $\xi=\frac14$, $\chi=2^{-17}$,
players are indexed modulo $3$, and we put
\[
q_0=\frac{\xi}{64\cdot17}=\frac1{4352},\qquad \delta_0=\frac{\xi}{16}=\frac1{64},\qquad
\nu=\frac34(1-\xi)q_0=\frac{9}{69632}.
\]
Dates, $\tau$ and $X_i$ are as in Section~\ref{sep:sec-payoffs}. A live public history $h$ has a \emph{date} $d(h)$, the
number of rows played before it, and a current live state. For a profile $\sigma$ (called honest) and a live history $h$
with $\Pp(h)>0$, $p_i(h)$ is the honest probability that player $i$ plays $Q$ at $h$, $\bar p(h)=\max_ip_i(h)$, $u_2(h)$ and
$u_3(h)$ are the honest probabilities that exactly two, respectively three, players play $Q$ at $h$, and
$\ell(h)=u_2(h)+u_3(h)$. Conditional probabilities and expectations given $h$ refer to honest play from $h$ unless a
deviation is named. A history $h'$ \emph{follows} $h$ if $h$ is a prefix of $h'$ (also $h'=h$).

\subsection{Security and one date}

\begin{lemma}[security]\label{cu:lem-security}
Let $\delta\in(0,\frac12]$ and let $\varsigma^\delta_i$ be the strategy of player $i$ that plays $Q$ with probability
$\delta^2$ at every date at which play is at $s$ and with probability $\delta$ at every date at which play is at $t$, with a
fresh draw at each date. Against any play of the peers, history dependent and possibly correlated between them, and from
any live history:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item play is absorbed almost surely, and the expected number of rows played until and including the absorbing one is at
  most $2\delta^{-3}$;
\item the expected terminal payoff of $i$ is at least $L-5\delta$;
\item consequently the natives of Lemma~\ref{poly:lem-natives}, in the units of Table~\ref{cu:tab-game}, are $m_i(s)=m_i(t)=L$; for every profile and every live history $h$ the supremum of $i$'s conditional
  ordinary payoff from $h$ is at least $L$; and for every $H\ge1$ the supremum over strategies of $i$ of
  $\E[X_i(1-\tau/H)^+\mid h]$ is at least $L-5\delta-17\bigl(d(h)+2\delta^{-3}\bigr)/H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Cover the dates from the given history on by consecutive blocks of two dates. If a block starts at $t$, a $Q$ of $i$
at its first date is absorbed whatever the peers do; if it starts at $s$, a $Q$ of $i$ at its first date is absorbed or
crosses to $t$, where a $Q$ of $i$ at the second date is absorbed. So each block ends with absorption with conditional
probability at least $\delta^2\cdot\delta=\delta^3$, given the past, since $i$'s draws are fresh. The number of blocks is
dominated by a geometric variable with mean $\delta^{-3}$, which gives (a).

(b) Player $i$ receives less than $L$ only in the pair stop $\{i-1,i\}$, where it receives $L-2$; every other absorption
pays $i$ at least $L$ (a singleton stop $L$, the pair stop $\{i,i+1\}$ $L+1$, the pair stop of the two peers $L+\xi$,
the triple stop $L+\chi$). Since a $Q$ of $i$ at $t$ is absorbed, $\delta$ times the expected number of dates at $t$ is
the probability that play is absorbed by a $Q$ of $i$ at $t$, so the expected number of dates at $t$ is at most
$1/\delta$. At a date at $s$, given the past, let $e$ be the probability that exactly one peer plays $Q$; the draw of $i$
is independent of the peers' current labels given the past, so $i$ plays $Q$ together with exactly one peer with
probability $\delta^2e$, and $i$ plays $W$ while exactly one peer plays $Q$ with probability $(1-\delta^2)e$; in the latter
event play crosses to $t$. Summing over dates, the probability that $i$ plays $Q$ at $s$ together with exactly one peer
is $\delta^2/(1-\delta^2)$ times the expected number of such crossings, hence at most
$\delta^2(1-\delta^2)^{-1}\delta^{-1}\le\frac43\delta$. At a date at $t$ at which exactly one peer plays $Q$ play is
absorbed whatever $i$ does, so the sum over dates of the probabilities of these events is at most $1$, and $i$ plays $Q$
at such a date with probability at most $\delta$. The expected loss below $L$ is therefore at most
$2(\frac43\delta+\delta)\le5\delta$, and play is absorbed almost surely by (a).

(c) By (b), against every profile of the peers player $i$ can secure $L-5\delta$ for every $\delta$, from every live
history; against the peers who play $W$ at every date, every absorption pays $i$ exactly $L$ (a singleton stop of $i$ at
$t$) and a play that is never absorbed pays $0$, so $i$ obtains at most $L$. This gives the second claim. For the natives: by Lemma~\ref{poly:lem-natives}, against the peer products $y^i$ of that lemma every strategy of $i$ obtains at most $m_i(u)$ from $u$, while $\varsigma^\delta_i$ obtains at least $L-5\delta$, so $m_i(u)\ge L$. Conversely $(L,L)$ is a fixed point of the operator $T_i$ of that lemma: if $i$ plays $W$, an absorption pays $i$ either $L$ or $L+\xi$ and a live outcome is scored $L$, so the maximum over $i$'s labels is at least $L$ against every peer product, and against the peers' labels $W,W$ both labels of $i$ are scored exactly $L$. Since $m_i$ is the least nonnegative fixed point of $T_i$, $m_i\le L$.
For the last claim let $i$ use $\varsigma^\delta_i$ from $h$. With $k$ the number of rows played from $h$ until and
including the absorbing one, $\tau=d(h)+k$, and $X_i\le17$, so
$\E[X_i(1-\tau/H)^+\mid h]\ge\E[X_i\mid h]-17\E[\tau\mid h]/H\ge L-5\delta-17(d(h)+2\delta^{-3})/H$ by (a) and (b).
\end{proof}

\begin{lemma}[one date]\label{cu:lem-onedate}
Let $h$ be a live history and let the peers of $i$ play $Q$ independently with probabilities $p_{i+1}$ and $p_{i-1}$. If $i$
plays $Q$ at $h$ and every live outcome is credited with the value $L$, the expected payoff of $i$ is
\[
L+p_{i+1}-2p_{i-1}+(1+\chi)p_{i+1}p_{i-1}.
\]
If $i$ plays $W$, every absorption at the date of $h$ pays $i$ either $L$ (a singleton stop of a peer) or $L+\xi$ (the pair
stop of the two peers).
\end{lemma}

\begin{proof}
If $i$ plays $Q$: only $i+1$ joins with probability $p_{i+1}(1-p_{i-1})$ (payoff $L+1$), only $i-1$ joins with
probability $p_{i-1}(1-p_{i+1})$ (payoff $L-2$, as $i$ is the second player of the pair $\{i-1,i\}$), both join with
probability $p_{i+1}p_{i-1}$ (payoff $L+\chi$), and otherwise play crosses to $t$ or is stopped by $i$'s singleton (credited
or paid $L$). After subtraction of $L$ the expectation is
$p_{i+1}(1-p_{i-1})-2p_{i-1}(1-p_{i+1})+\chi p_{i+1}p_{i-1}=p_{i+1}-2p_{i-1}+(1+\chi)p_{i+1}p_{i-1}$. If $i$ plays $W$, an absorption at this date is a singleton stop of a peer at
$t$ or the pair stop of the two peers, in which $i$ is the third player.
\end{proof}

\subsection{Values at a long horizon}

Fix a profile $\sigma\in\Sh$, an initial live state and a horizon $H\ge2$. For absorption at the date $\theta$ put
$w(\theta)=\bigl(1-(\theta+1)/H\bigr)^+$, so that the horizon-$H$ average is $X_iw(\theta)$. For a live history $h$ with
$\Pp(h)>0$ let
\[
Y_i(h)=\E\bigl[X_i(1-\tau/H)^+\mid h\bigr],\qquad
B_i(h)=\sup_{\sigma'_i}\E_{\sigma'_i,\sigma_{-i}}\bigl[X_i(1-\tau/H)^+\mid h\bigr],
\]
and $Z_i(h)=B_i(h)-Y_i(h)\ge0$,
the supremum running over the strategies of $i$ from $h$ on, the peers following $\sigma$. The same formulas define $Y_i(h)$, $B_i(h)$ and $Z_i(h)$ at a live history $h$ with $\Pp(h)=0$, for play started at $h$ with the prescriptions of $\sigma$, which are defined at every public history; such histories occur below as successors of a label of honest probability zero, in $S^a_i$ and in the use of Lemma~\ref{cu:lem-security}(c). At an absorbed history with
absorption at the date $\theta$ and terminal vector $x$ put $Y_i=B_i=w(\theta)x_i$. In this appendix $Y_i$, $B_i$ and $Z_i$
denote these horizon-$H$ quantities, not the ordinary ones of Section~\ref{sec:fixed}, except in the proof of
Theorem~\ref{cu:thm}(d). By definition $R_H(\sigma)=\max_iZ_i(h_\emptyset)$, where $h_\emptyset$ is the initial history.
For a label $a$ of $i$ let $S^a_i(h)$ be the expectation of $B_i(h')$, where $h'$ is the next history (live or absorbed)
when $i$ plays $a$ at $h$ and the peers follow $\sigma$, and let $p^a_i(h)$ be the honest probability of $a$.

\begin{lemma}[values]\label{cu:lem-values}
For every live history $h$ with $\Pp(h)>0$ and every player $i$:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $B_i(h)=\max_aS^a_i(h)$, and the residual $\varrho_i(h)=B_i(h)-\E[B_i(h')\mid h]$, where $h'$ is the honest
  successor, equals $\sum_ap^a_i(h)\bigl(B_i(h)-S^a_i(h)\bigr)\ge0$;
\item $\varrho_i(h)\le Z_i(h)$;
\item for every $b>0$, the conditional probability given $h$ that $Z_i(h'')>b$ at some live history $h''$ following $h$
  is at most $Z_i(h)/b$;
\item the conditional expectation given $h$ of the sum of $\varrho_i$ over the live histories that follow $h$ on the play
  is at most $Z_i(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Step~1 of the proof of Lemma~\ref{sep:lem-decisive}, with the payoff $X_i(1-\tau/H)^+$ in place of $X_i$: combining
near-optimal continuations at the finitely many next histories gives $B_i=\max_aS^a_i$, and the honest successor is
reached through the label $a$ with probability $p^a_i(h)$. Under honest play $Y_i$ is a martingale (tower property), so
$\E[B_i(h')\mid h]\ge\E[Y_i(h')\mid h]=Y_i(h)$, which gives (b). By (a), $B_i$ is a supermartingale under honest play, so
$Z_i=B_i-Y_i$ is a nonnegative supermartingale. At a live history of date at least $H-1$ every later absorption has weight
$0$, so $B_i=Y_i=0$ there; hence the process stopped at absorption or at the date $\max\{d(h),H-1\}$ has $B_i=Y_i$ at the
end. Doob's maximal inequality for the nonnegative supermartingale $Z_i$ gives (c). Telescoping $\varrho_i$ from $h$ to
the end gives $\E[\sum\varrho_i\mid h]=B_i(h)-\E[B_i(\text{end})\mid h]=B_i(h)-\E[Y_i(\text{end})\mid h]=Z_i(h)$, which
gives (d).
\end{proof}

\begin{lemma}[joint stops at a calm history]\label{cu:lem-joint}
Let $h$ be a live history, and suppose that an absorption at the date of $h$ with terminal vector $x$ gives player $j$ the
value $wx_j$ for a number $w\in[\frac12,1]$ that does not depend on $j$ or $x$, that the values $B_j$ at all live successors
of $h$ lie in $[0,17]$, and that $\varrho_j(h)\le\delta_0$ for $j=1,2,3$. Then some player $j$ has $p_j(h)\le1-q_0$,
\[
q_0u_3(h)\le(1-q_0)u_2(h),\qquad\text{and}\qquad (1-\xi)u_2(h)-3\chi u_3(h)\ \ge\ \nu\,\ell(h).
\]
The hypothesis on $w$ holds with $w=w(d(h))$ when $d(h)+1\le H/2$, and with $w=1$ for the ordinary values used in the proof
of Theorem~\ref{cu:thm}(d).
\end{lemma}

\begin{proof}
Suppose $p_j(h)>1-q_0$ for every $j$, and fix a player $i$. The two peers of $i$ both play $Q$ with probability at least
$(1-q_0)^2\ge1-2q_0$. Given that they do, play is absorbed at this date whatever $i$ does: if $i$ plays $W$ the pair stop of
the peers gives $i$ the value $w(L+\xi)$, and if $i$ plays $Q$ the triple stop gives $w(L+\chi)$. Given any other labels of
the peers, the values of $W$ and of $Q$ lie in $[0,17]$. Hence
$S^W_i(h)-S^Q_i(h)\ge(1-2q_0)\frac12(\xi-\chi)-2q_0\cdot17$, and by Lemma~\ref{cu:lem-values}(a)
\[
\begin{aligned}
\varrho_i(h)&\ \ge\ p_i(h)\bigl(B_i(h)-S^Q_i(h)\bigr)\ \ge\ p_i(h)\bigl(S^W_i(h)-S^Q_i(h)\bigr)\\
&\ >\ (1-q_0)\Bigl[(1-2q_0)\frac{\xi-\chi}2-34q_0\Bigr]\ >\ \frac1{64}=\delta_0 ;
\end{aligned}
\]
the last inequality holds because $34q_0=\frac1{128}$ and $(1-q_0)\bigl[(1-2q_0)\frac{\xi-\chi}2-\frac1{128}\bigr]>
0.99\,(0.99\cdot0.12-0.008)>0.1$. This contradicts the hypothesis, so some $j$ has $p_j(h)\le1-q_0$. Let $k,l$ be the
other two players. Then $u_3=p_jp_kp_l\le(1-q_0)p_kp_l$ and $u_2\ge(1-p_j)p_kp_l\ge q_0p_kp_l$, which gives the first
inequality. For the second,
\[
(1-\xi)u_2-3\chi u_3-\nu(u_2+u_3)=(1-\xi-\nu)u_2-(3\chi+\nu)u_3\ \ge\ \Bigl[(1-\xi-\nu)-(3\chi+\nu)\frac{1-q_0}{q_0}\Bigr]u_2,
\]
and the bracket is at least $\frac34-\nu-\frac{3\chi}{q_0}-\frac{\nu}{q_0}=\frac34-\nu-\frac{51}{512}-\frac9{16}
=\frac{45}{512}-\nu>0$.
\end{proof}

\begin{lemma}[budget]\label{cu:lem-budget}
Let $K\ge1$, $\eta\in(0,\frac12]$, and let $h_0$ be a live history with $\Pp(h_0)>0$, date $d_0$ and $Z_j(h_0)\le K\eta$ for
$j=1,2,3$, and suppose $H\ge(d_0+\eta^{-3})/\eta$. Let $A$ be the event of a joint stop at a date $\theta$ with
$\theta+1\le H/2$, and $\bar A$ the event that play is not absorbed at any date $\theta$ with $\theta+1\le H/2$. Then
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $L-(39+K)\eta\le Y_j(h_0)\le L+(78+3K)\eta$ for every $j$;
\item $\Pp(A\cup\bar A\mid h_0)\le c_1(K)\eta$, where $c_1(K)=192K+(2/\nu)(117+4K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{cu:lem-security}(c) with $\delta=\eta$, and $17(d_0+2\eta^{-3})\le34(d_0+\eta^{-3})\le34\eta H$,
\[
Y_j(h_0)\ \ge\ B_j(h_0)-K\eta\ \ge\ L-5\eta-34\eta-K\eta=L-(39+K)\eta .
\]
Call a live history $h$ following $h_0$ \emph{calm} if $d(h)+1\le H/2$ and $Z_j(h')\le\delta_0$ for all $j$ and all
histories $h'$ that follow $h_0$ and of which $h$ is a continuation (including $h_0$ and $h$). Let $\mathcal E$ be the
event that the play reaches a live history $h$ following $h_0$ with $d(h)+1\le H/2$ and $Z_j(h)>\delta_0$ for some $j$. By
Lemma~\ref{cu:lem-values}(c), $\Pp(\mathcal E\mid h_0)\le3K\eta/\delta_0=192K\eta$.

Define the loss $\Lambda=3L-w(\theta)\sum_jX_j$ if play is absorbed at the date $\theta$, and $\Lambda=3L$ if play is never
absorbed; then $\E[\Lambda\mid h_0]=3L-\sum_jY_j(h_0)$. We bound $\Lambda$ from below on four disjoint events. Always
$\Lambda\ge3L-(3L+3\chi)=-3\chi$, which we use on $\mathcal E$. A singleton stop has $\sum_jX_j=3L$ and $\Lambda\ge0$. On
$\bar A$ either play is never absorbed ($\Lambda=3L$) or it is absorbed at a date $\theta$ with $w(\theta)<\frac12$, and
then $\Lambda\ge3L-\frac12(3L+3\chi)\ge23$. On $A\setminus\mathcal E$ the joint stop occurs at a calm history $h$; at such
an $h$, by Lemma~\ref{cu:lem-values}(b) $\varrho_j(h)\le Z_j(h)\le\delta_0$, and Lemma~\ref{cu:lem-joint} applies with
$w=w(d(h))\ge\frac12$. A pair stop at $h$ has $\Lambda=3L(1-w)+w(1-\xi)\ge w(1-\xi)$ and the triple stop has
$\Lambda=3L(1-w)-3\chi w\ge-3\chi w$, so the conditional expectation of $\Lambda\one\{\text{joint stop at }h\}$ given $h$ is
at least $w\bigl[(1-\xi)u_2(h)-3\chi u_3(h)\bigr]\ge w\nu\ell(h)\ge\frac\nu2\ell(h)$. The events ``joint stop at $h$'' for
distinct calm $h$ are disjoint and their union is $A\setminus\mathcal E$, so
$\E[\Lambda\one_{A\setminus\mathcal E}\mid h_0]\ge\frac\nu2\Pp(A\setminus\mathcal E\mid h_0)$. Adding up,
\[
3L-\sum_jY_j(h_0)\ \ge\ -3\chi\cdot192K\eta+\frac\nu2\,\Pp(A\setminus\mathcal E\mid h_0)+23\,\Pp(\bar A\setminus\mathcal E\mid h_0).
\]
Since $576\chi<1$, this gives $\sum_jY_j(h_0)\le3L+K\eta$, and with the lower bounds for the two other players,
$Y_j(h_0)\le3L+K\eta-2(L-(39+K)\eta)=L+(78+3K)\eta$; this proves (a). Since $\nu/2<23$ and
$3L-\sum_jY_j(h_0)\le3(39+K)\eta$,
$\Pp(A\cup\bar A\mid h_0)\le\Pp(\mathcal E\mid h_0)+\frac2\nu\bigl(3(39+K)\eta+K\eta\bigr)=c_1(K)\eta$.
\end{proof}

\subsection{A delay window}

\begin{lemma}[delay window]\label{cu:lem-window}
Let $K\ge1$, $K'=48K$, $c_2=117+4K'$ and $c_1=c_1(K)$. Choose $c_0\in(0,1]$ with
$1152c_2^2c_0+3\sqrt8\sqrt{48c_1c_2c_0}\le\frac14$, and then $\eta_1\in(0,\frac12]$ such that
$\eta+3\sqrt8\sqrt{c_0c_1\eta}\le24c_2c_0$ and $c_1\eta\le\frac1{16}$ for $\eta\le\eta_1$. Let $\eta\in(0,\eta_1]$,
$D=\lfloor c_0\eta^{-2}\rfloor$, $N\ge1$, $H\ge(N+D+\eta^{-3})/\eta$, and let $h_0$ be a live history with $\Pp(h_0)>0$,
date $d_0\le N$ and $Z_j(h_0)\le K\eta$ for $j=1,2,3$. Let $k$ be the number of rows played from $h_0$ on until and
including the absorbing one ($k=\infty$ if play is never absorbed). Then, given $h_0$, with probability at least $\frac12$
play is absorbed at a date $\theta$ with $\theta+1\le H/2$ and $k>D$.
\end{lemma}

\begin{proof}
The \emph{window} consists of the dates $d_0,\dots,d_0+D-1$. Call a live history $h$ following $h_0$ with date in the
window \emph{retained} if $Z_j(h')\le K'\eta$ for all $j$ and all histories $h'$ from $h_0$ to $h$. By
Lemma~\ref{cu:lem-values}(c) the play reaches a live history in the window that is not retained with conditional
probability at most $3K\eta/(K'\eta)=\frac1{16}$. Note $\eta\le\frac12$ gives $H\ge2(N+D+\eta^{-3})\ge2(N+D+1)$, so every
date $\theta$ in the window has $\theta+1\le H/2$.

\emph{Rates at retained histories.} Let $h$ be retained, of date $d\le N+D-1$, and let $i$ be a player. Lemma~\ref{cu:lem-budget}(a)
with $K'$ at $h$ (its hypothesis holds since $d\le N+D$) gives $Y_i(h)\le L+(78+3K')\eta$, so
$B_i(h)\le L+(78+4K')\eta$. Let $i$ play $Q$ at $h$. An absorption at the date $d$ with terminal vector $x$ gives the
value $w(d)x_i\ge x_i-17(d+1)/H\ge x_i-17\eta$, since $d+1\le N+D\le\eta H$. If play crosses to $t$, the next history has
date $d+1$ and, by Lemma~\ref{cu:lem-security}(c) with $\delta=\eta$, a value $B_i\ge L-5\eta-17(d+1+2\eta^{-3})/H\ge
L-39\eta$. By Lemma~\ref{cu:lem-onedate},
$S^Q_i(h)\ge L+p_{i+1}-2p_{i-1}+(1+\chi)p_{i+1}p_{i-1}-39\eta\ge L+p_{i+1}-2p_{i-1}-39\eta$, where $p_j=p_j(h)$. As
$S^Q_i(h)\le B_i(h)$,
\[
p_{i+1}(h)\le2p_{i-1}(h)+c_2\eta\qquad\text{for every }i .
\]
Applying this to $i=x-1$ and to $i=x$ gives $p_x\le2p_{x+1}+c_2\eta$ and $p_{x+1}\le2p_{x-1}+c_2\eta$, so
$p_x\le2p_{x+1}+c_2\eta$ and $p_x\le4p_{x-1}+3c_2\eta$ for every $x$. If $\bar p(h)\ge8c_2\eta$, then every player has
$p_j(h)\ge(\bar p(h)-3c_2\eta)/4\ge5\bar p(h)/32\ge \bar p(h)/8$, and a player $x$ with $p_x(h)=\bar p(h)$ and any other player both play $Q$ with
probability at least $\bar p(h)^2/8$, so $\ell(h)\ge \bar p(h)^2/8$. In all cases
\[
\bar p(h)\le8c_2\eta+\sqrt{8\ell(h)} .
\]

\emph{Occupation.} Let $V_s$ and $V_t$ be the expected numbers of retained histories at $s$ and at $t$ on the play (at most
one per date), $J_s$ and $J_t$ the sums of $\Pp(h\mid h_0)\ell(h)$ over the retained histories $h$ at $s$ and at $t$,
$F_{st}$ the expected number of crossings from retained histories at $s$, and $F_t$ the probability of absorption at a
retained history at $t$. Joint stops at distinct histories are disjoint events, and retained histories have dates
$\theta$ with $\theta+1\le H/2$, so $J_s+J_t\le\Pp(A\mid h_0)\le c_1\eta$ by Lemma~\ref{cu:lem-budget}(b) with $K$ at
$h_0$. At a retained history the probability of a crossing (at $s$) or of an absorption (at $t$) is at most the
probability that some player plays $Q$, which is at most $\sum_jp_j(h)\le3\bar p(h)$. With the bound on $\bar p(h)$ and the Cauchy--Schwarz
inequality $\sum\Pp(h\mid h_0)\sqrt{\ell(h)}\le(\sum\Pp(h\mid h_0))^{1/2}(\sum\Pp(h\mid h_0)\ell(h))^{1/2}$,
\[
F_{st}\le24c_2\eta V_s+3\sqrt8\sqrt{V_sJ_s},\qquad F_t\le24c_2\eta V_t+3\sqrt8\sqrt{V_tJ_t}.
\]
Further $V_s\le D\le c_0\eta^{-2}$, and $V_t\le1+F_{st}$: from $t$ play crosses to $s$ or is absorbed, so a retained
history at $t$ other than $h_0$ has as its last prefix a retained history at $s$ from which play crossed. Hence
$\eta V_t\le\eta+24c_2c_0+3\sqrt8\sqrt{c_0c_1\eta}\le48c_2c_0$, and
$F_t\le24c_2\cdot48c_2c_0+3\sqrt8\sqrt{48c_1c_2c_0}\le\frac14$ by the choice of $c_0$.

\emph{Conclusion.} If $k\le D$, play is absorbed at a date in the window. Then either the play reached a live history in
the window that is not retained (probability at most $\frac1{16}$), or the absorption occurs at a retained history: at
$s$ it is a joint stop, since a single $Q$ crosses to $t$ (probability at most $J_s\le c_1\eta$), and at $t$ its
probability is at most $F_t\le\frac14$. With $\Pp(\bar A\mid h_0)\le c_1\eta$ from Lemma~\ref{cu:lem-budget}(b), the
conditional probability that play is absorbed at a date $\theta$ with $\theta+1\le H/2$ and $k>D$ is at least
$1-\frac1{16}-\frac14-2c_1\eta\ge1-\frac1{16}-\frac14-\frac18>\frac12$.
\end{proof}

\begin{lemma}[weights]\label{cu:lem-weights}
Let $v\ge0$, $m'\ge1$ and $H$ be numbers with $v+m'\le H$ and $2m'\le H$, and for $r\ge0$ put
$f(r)=\bigl(1-(v+r)/H\bigr)^+-(1-r/m')^+$. Then $f(r)\ge-v/H$ for every $r\ge0$, and
$f(r)\ge\frac12\min\{D'/m',1\}-v/H$ whenever $r\ge D'\ge0$ and $v+r\le H/2$.
\end{lemma}

\begin{proof}
If $r\ge m'$, then $f(r)=(1-(v+r)/H)^+\ge0$, and $f(r)\ge\frac12$ if also $v+r\le H/2$. If $r<m'$, then $v+r<v+m'\le H$
and $f(r)=r(1/m'-1/H)-v/H\ge-v/H$; if moreover $r\ge D'$, then $f(r)\ge D'(1/m'-1/H)-v/H\ge D'/(2m')-v/H$ because $2m'\le
H$.
\end{proof}

\subsection{Proof of Theorem~\ref{cu:thm}(b)--(d)}

\begin{proof}[Proof of Theorem~\ref{cu:thm}(b)]
\emph{Constants.} Let $K=32$, and let $c_1(1)$ be as in Lemma~\ref{cu:lem-budget} and $c_0$, $\eta_1$ as in
Lemma~\ref{cu:lem-window} for $K=32$. Put $a=\min\{1,(c_0/458)^{1/3}\}$, and choose $N_0\ge268^3+1$ so large that for
$N\ge N_0$ the number $\eta=aN^{-1/3}$ satisfies $\eta\le\min\{\eta_1,\frac1{10}\}$ and $c_1(1)\eta\le\frac1{20}$, that
$N\ge100$, and that $N^{2/3}>80a^2/c_0$. All these constants are absolute numbers.

Let $N\ge N_0$, $\eta=aN^{-1/3}$, $H=\lceil(N+2\eta^{-3})/\eta\rceil$, $D=\lfloor c_0\eta^{-2}\rfloor$, and let $\sigma\in\Sh$
satisfy $R_N(\sigma)\le\eta$, $R_{2N}(\sigma)\le\eta$ and $R_H(\sigma)\le\eta$ from the initial state $u$. We derive a
contradiction. Since $c_0\le1$ and $\eta\le1$, $D\le\eta^{-3}$, so $H\ge(N+D+\eta^{-3})/\eta$; also $H\ge N/\eta\ge10N$.
The values $Y_j,B_j,Z_j$ are those of horizon $H$, and $Z_j(h_\emptyset)\le R_H(\sigma)\le\eta$ for every $j$.

\emph{Step 1 (early absorption).} The deviation of player~$1$ that plays $Q$ at the dates $0$ and $1$ is absorbed by date
$1$ (a $Q$ at $t$ is absorbed, and a $Q$ at $s$ is absorbed or crosses to $t$) with payoff at least $14$, so its
horizon-$N$ average is at least $14(1-2/N)$. Hence $\gamma^1_N(\sigma)\ge14(1-2/N)-\eta$. Since $X_1(1-\tau/N)^+$ vanishes
unless $\tau<N$ and is at most $17$, $\Pp(\tau<N)\ge(14(1-2/N)-\eta)/17\ge\frac45$, using $N\ge100$ and $\eta\le\frac1{10}$.

\emph{Step 2 (a singleton stop).} An absorption is a joint stop or a singleton stop at $t$, since a single $Q$ at $s$
crosses to $t$. If $\tau<N$, the date $\theta=\tau-1$ of absorption satisfies $\theta+1\le N\le H/2$. By
Lemma~\ref{cu:lem-budget}(b) at $h_\emptyset$ with $K=1$ (its hypothesis is $H\ge\eta^{-3}/\eta$), a joint stop at such a
date has probability at most $c_1(1)\eta\le\frac1{20}$. So a singleton stop at a date $\theta\le N-2$ has probability at
least $\frac45-\frac1{20}=\frac34$, and some player $i$ makes a singleton stop at a date $\theta\le N-2$ with probability at
least $\frac14$. Fix this $i$.

\emph{Step 3 (triggers).} Call a live history $h$ a \emph{trigger} if it is at $t$, $d(h)\le N-2$, $Z_j(h')\le K\eta$ for all
$j$ and all prefixes $h'$ of $h$ (including $h$), and $S^Q_i(h)\ge B_i(h)-K\eta$. These are properties of $h$ under the fixed
profile; the set of triggers is a set of public histories, and no mixed action is observed. By
Lemma~\ref{cu:lem-values}(c) the play reaches a history with $Z_j>K\eta$ for some $j$ with probability at most $3/K$. By
Lemma~\ref{cu:lem-values}(a),(d), $\varrho_i(h)\ge p^Q_i(h)(B_i(h)-S^Q_i(h))$, so the probability that $i$ plays $Q$ at a
history with $S^Q_i<B_i-K\eta$ is at most $\E\sum\varrho_i/(K\eta)\le Z_i(h_\emptyset)/(K\eta)\le1/K$. A singleton stop of
$i$ at a date $\theta\le N-2$ outside these two events occurs at a trigger, so the honest probability $\pi$ that the play
reaches a trigger satisfies $\pi\ge\frac14-\frac4K=\frac18$. Let $\sigma'_i$ follow $\sigma_i$ until the first trigger on
the play and play $Q$ there; at $t$ a $Q$ is absorbed whatever the peers do. This is a strategy of the public history.

\emph{Step 4 (the horizon $2N$).} Up to the first trigger the plays under $\sigma$ and under $(\sigma'_i,\sigma_{-i})$
have the same law, and if no trigger is reached they coincide. Let $h$ be a trigger reached first, of date $a_h\le N-2$,
and put $m'=2N-a_h\in[N+2,2N]$. Let $X^{\rm dev}$ be the terminal payoff of $i$ when it plays $Q$ at $h$, and let $r$ be
the number of rows played under honest play from $h$ until and including the absorbing one, so that honest play has
$\tau=a_h+r$. The deviation's horizon-$2N$ average is $X^{\rm dev}(m'-1)/(2N)$, the honest one is $X_i(m'-r)^+/(2N)$, and
\[
\E[X^{\rm dev}\mid h]\ \ge\ S^Q_i(h)\ \ge\ B_i(h)-K\eta\ \ge\ Y_i(h)-K\eta=\E\bigl[X_i(1-(a_h+r)/H)^+\mid h\bigr]-K\eta,
\]
since $S^Q_i(h)$ is $\E[X^{\rm dev}\mid h]$ multiplied by $w(a_h)\le1$. With $X^{\rm dev}\le17$, the gain $G(h)$ of the
deviation at $h$ in horizon-$2N$ average satisfies
\[
2N\,G(h)\ \ge\ m'\,\E[X_if(r)\mid h]-m'K\eta-17,\qquad f(r)=\bigl(1-(a_h+r)/H\bigr)^+-(1-r/m')^+ .
\]
Lemma~\ref{cu:lem-weights} applies with $v=a_h$, since $a_h+m'=2N\le H$ and $2m'\le4N\le H$. The trigger satisfies the
hypotheses of Lemma~\ref{cu:lem-window} with $K=32$ (date at most $N$, all $Z_j\le K\eta$, $\eta\le\eta_1$,
$H\ge(N+D+\eta^{-3})/\eta$), so with conditional probability at least $\frac12$ play is absorbed with $r>D$ and
$a_h+r\le H/2$; on this event $X_i\ge14$ and $f(r)\ge\frac12\min\{D/m',1\}-a_h/H$. Elsewhere $X_if(r)\ge-17a_h/H$, also on a
play that is never absorbed, where $X_i=0$. Hence $\E[X_if(r)\mid h]\ge\frac72\min\{D/m',1\}-17a_h/H$, and since
$m'\min\{D/m',1\}=\min\{D,m'\}\ge\min\{D,N\}$, $m'\le2N$ and $17a_h/H\le17N/H\le17\eta$,
\[
G(h)\ \ge\ \frac{7\min\{D,N\}}{4N}-(17+K)\eta-\frac{17}{2N}.
\]
Summing over first triggers, with $\Pp(\text{a trigger is reached})\ge\frac18$,
\[
\eta\ \ge\ R_{2N}(\sigma)\ \ge\ \gamma^i_{2N}(\sigma'_i,\sigma_{-i})-\gamma^i_{2N}(\sigma)\ \ge\
\frac{7\min\{D,N\}}{32N}-(17+K)\eta-\frac{17}{2N},
\]
that is, with $K=32$, $\min\{D,N\}\le\frac{32}7(50\eta N+\frac{17}2)\le229\eta N+39$.

\emph{Step 5 (contradiction).} Here $\eta N=aN^{2/3}$ and $D\ge c_0a^{-2}N^{2/3}-1$. If $D\ge N$, then
$N\le229aN^{2/3}+39\le268N^{2/3}$ (as $a\le1$), which is false for $N>268^3$. If $D<N$, then
$c_0a^{-2}N^{2/3}-1\le229aN^{2/3}+39$; since $a^3\le c_0/458$ gives $229a\le\frac12c_0a^{-2}$, this yields
$\frac12c_0a^{-2}N^{2/3}\le40$, which is false for $N^{2/3}>80a^2/c_0$. Both cases contradict the choice of $N_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cu:thm}(c)]
The upper bound is part~(a): $\varepsilon_0\le1$ since $a\le1$, and every integer $n\ge\frac{2048}{3}\varepsilon^{-3}$ has $R_n(u;\beta)\le\varepsilon$, so $N(u;\beta,\varepsilon)\le\lceil\frac{2048}{3}\varepsilon^{-3}\rceil$. Let $\varepsilon\in(0,\varepsilon_0]$ and $\sigma\in\Sh$ with $N(u;\sigma,\varepsilon)<\infty$,
and put $N=\max\{N(u;\sigma,\varepsilon),N_0\}$. The regrets of $\sigma$ at $N$, $2N$ and $H$ are at most $\varepsilon$, so by
part~(b) $aN^{-1/3}<\varepsilon$, that is $N>a^3\varepsilon^{-3}$. If $N=N_0$ this reads $N_0>a^3\varepsilon^{-3}\ge
a^3\varepsilon_0^{-3}=N_0$, which is impossible; so $N(u;\sigma,\varepsilon)=N>a^3\varepsilon^{-3}$. This holds for every
$\sigma\in\Sh$, so $\Nh(u;\varepsilon)\ge a^3\varepsilon^{-3}$. For an independent profile with private seeds or private
memory, Lemma~\ref{sep:lem-kuhn} gives a profile of $\Sh$ with the same horizon-$n$ payoffs for every deviation and every
$n$, hence the same regrets, so parts~(b) and~(c) apply to it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cu:thm}(d)]
In this proof $Y_i$, $B_i$, $Z_i$, $S^a_i$ and $\varrho_i$ are the ordinary quantities of Section~\ref{sec:fixed} and of
Step~1 of the proof of Lemma~\ref{sep:lem-decisive}: $B_i=\max_aS^a_i$, $\varrho_i\ge0$, $Z_i$ is a nonnegative
supermartingale under honest play, and $\varrho_i\le Z_i$ as in Lemma~\ref{cu:lem-values}(b). Let $\sigma\in\Sh$ be an
ordinary $\varepsilon$-equilibrium from $u$; then $Z_j(h_\emptyset)\le\varepsilon$ for every $j$. By
Lemma~\ref{cu:lem-security}(c), $B_i(h_\emptyset)\ge L$, so $\gamma^i(u;\sigma)=Y_i(h_\emptyset)\ge L-\varepsilon$. Let
$\mathcal E$ be the event that the play reaches a live history with $Z_j>\delta_0$ for some $j$; by Doob's maximal
inequality $\Pp(\mathcal E)\le3\varepsilon/\delta_0=192\varepsilon$. Let $\Lambda=3L-\sum_jX_j$ (so $\Lambda=3L$ on a play
that is never absorbed); then $\E\Lambda=3L-\sum_jY_j(h_\emptyset)$. On $\mathcal E$, $\Lambda\ge-3\chi$; a singleton
stop has $\Lambda=0$; a play that is never absorbed has $\Lambda=3L>0$; outside $\mathcal E$ a joint stop occurs at a live history $h$ at which all $Z_j(h)\le\delta_0$, hence
all $\varrho_j(h)\le\delta_0$, and Lemma~\ref{cu:lem-joint} with $w=1$ gives
$\E[\Lambda\one\{\text{joint stop at }h\}\mid h]=(1-\xi)u_2(h)-3\chi u_3(h)\ge0$; summing over the live histories $h$ at which, and at all of whose prefixes, $Z_j\le\delta_0$ for all $j$, as in the proof of Lemma~\ref{cu:lem-budget}, the joint stops outside $\mathcal E$ contribute a nonnegative amount to $\E\Lambda$. Hence
$3L-\sum_jY_j(h_\emptyset)\ge-3\chi\cdot192\varepsilon$, and
$\gamma^i(u;\sigma)\le3L+576\chi\varepsilon-2(L-\varepsilon)\le L+3\varepsilon$. The triple stop pays $L+\chi$ to every
player by Definition~\ref{cu:def-game}.
\end{proof}

\section{Proofs for Section~\ref{wg:sec}}\label{wg:app}

Throughout, $G$ is a game of Section~\ref{wg:sec}: three players, a finite set $S$ of live states, two labels for every
player at every live state, terminal payoffs in $[0,1]^3$. For a product $x$ at $u$ (independent mixed actions of the
three players) we write $e(u,x)$, $g(u,x)$ and $P(v\mid u,x)$ for the expectations of $e(u,a)$, $g(u,a)$ and
$P(v\mid u,a)$ when the row $a$ is drawn from $x$; they are affine in the mixed action of each player. For a player $i$,
a label $b$ of $i$ and a product $x$, the product in which $i$ plays $b$ and the others play $x_{-i}$ is written
$(b,x_{-i})$. The number $\kappa_0(G)$ is that of Section~\ref{sep:sec-games}, the least positive absorption probability
of a row ($\kappa_0(G)=1$ if no row can be absorbed); it is at least $\kappa(G)$. Lemma~\ref{poly:lem-natives} is used for games with any finite
number of live states and any finite sets of labels, as explained in Section~\ref{wg:sec}; we use it also for the games
$G^B$ defined below, whose ``terminal payoffs'' are means in $[0,1]^3$ as well.

\subsection{States with native zero, and the game cut at a set of states}\label{wg:app-stopped}

\begin{lemma}[native zero]\label{wg:lem-zero}
Assume the weighted native condition, and let $m(u)=0$. Then for every row $a$ at $u$, $g(u,a)=0$ and $m(v)=0$ for every
$v$ with $P(v\mid u,a)>0$. Hence, from a state with native $0$, play under every profile only visits states with native
$0$ and every absorption pays $0$.
\end{lemma}

\begin{proof}
With $m(u)=0$, \eqref{wg:eq-cond} reads $w_u\cdot\bigl(g(u,a)+\sum_vP(v\mid u,a)m(v)\bigr)\le0$; every term is a
nonnegative vector and $w_u$ has positive entries, so every term vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wg:thm}(a)]
Every state has native $0$; apply Lemma~\ref{wg:lem-zero}. Plays that are never absorbed pay $0$ as well.
\end{proof}

\begin{definition}[the game cut at $B$]\label{wg:def-stopped}
Let $B\subseteq S$ be nonempty. The game $G^B$ has live states $B$ and the labels of $G$. When row $a$ is played at
$u\in B$, play moves to $v\in B$ with probability $P(v\mid u,a)$; with the remaining probability
\[
e^B(u,a)=e(u,a)+\sum_{v\notin B}P(v\mid u,a)
\]
the game $G^B$ \emph{ends}, and the expected payoff from ending is
\[
g^B(u,a)=g(u,a)+\sum_{v\notin B}P(v\mid u,a)\,m(v).
\]
So $G^B$ ends at absorption in $G$ and at the first move to a live state $v\notin B$, which is valued at $m(v)$; this
value is part of the analysis and is never paid. A play of $G^B$ that never ends pays $0$.
\end{definition}

The ending probability $e^B$ is the analogue of $e$; to keep them apart, a row with $e^B(u,a)=0$ is said to \emph{not end}
(it is never absorbed and stays in $B$), and a row with $e(u,a)=0$ is said to be \emph{never absorbed}. Since $0\le
g^B\le e^B(1,1,1)$, the game $G^B$ is a game of the same kind with $|B|$ live states, and
Lemma~\ref{poly:lem-natives} applies to it; let $m^B_i$ be its natives.

\begin{lemma}[natives of the cut game]\label{wg:lem-stopped}
For every nonempty $B\subseteq S$, every $u\in B$ and every player $i$: $m^B_i(u)=m_i(u)$. Moreover, if from some date on
the peers of $i$ play the products $y^i$ of $G$ at every state, then from a state $w\in B$ every strategy of $i$ obtains in
$G^B$ at most $m_i(w)$.
\end{lemma}

\begin{proof}
Write $T_i$ and $T^B_i$ for the operators of Lemma~\ref{poly:lem-natives} in $G$ and $G^B$. For $z$ on $B$ let $z\oplus m_i$
be the function on $S$ equal to $z$ on $B$ and to $m_i$ off $B$. Directly from the definitions,
$T^B_iz=(T_i(z\oplus m_i))|_B$. Since $m_i=T_im_i$, the restriction $m_i|_B$ is a nonnegative fixed point of $T^B_i$, so
$m^B_i\le m_i|_B$. Conversely let $z=m^B_i\oplus m_i$. On $B$, $T_iz=T^B_im^B_i=m^B_i=z$. Off $B$, $z\le m_i$ by what was
just shown, so $T_iz\le T_im_i=m_i=z$ by monotonicity. Hence $T_iz\le z$, $z\ge0$, and $T_i^k0\le T_i^kz\le z$ for all
$k$, so $m_i\le z$; on $B$ this is $m_i\le m^B_i$. For the second statement: against $y^i(w)$ every label of $i$ at $w\in
B$ satisfies $g_i+\sum_{v\in S}P(v)m_i(v)\le m_i(w)$ in $G$ (Lemma~\ref{poly:lem-natives}), which is
$g^B_i+\sum_{v\in B}P(v)m_i(v)\le m_i(w)$ in $G^B$; so $m_i$ on $B$, followed by the realized ending payoff, is a
nonnegative supermartingale under every strategy of $i$, and plays that never end pay $0$.
\end{proof}

We also use the following consequence of Lemma~\ref{poly:lem-natives} for $G^B$: if two peers who randomize independently
are such that every strategy of $i$ obtains at most $U$ from $u$ in $G^B$, then $m^B_i(u)\le U$.

\subsection{A component with one native vector}\label{wg:app-block}

In this subsection $B$ is a strongly connected component of $\Gamma(G)$ with $k$ states and common native vector $\bar m\ne0$
(the edges of $\Gamma(G)$ join states with equal natives), and $G$ satisfies the weighted native condition. All
quantities $e^B$, $g^B$ refer to $G^B$, and we drop the index $B$ when no confusion is possible. For $u\in B$ and every row
$a$, the moves to $v\in B$ are valued at $m(v)=\bar m$ and the moves out of $B$ are part of $g^B$, so \eqref{wg:eq-cond} becomes
\begin{equation}\label{wg:eq-inside}
w_u\cdot\bigl(g^B(u,a)-e^B(u,a)\,\bar m\bigr)\le0\qquad\text{for every row $a$ at $u\in B$,}
\end{equation}
and by linearity the same holds for every product. For a product $x$ at $u$, a player $i$ and a label $b$ of $i$, the
\emph{score} and the \emph{ending probability} of $b$ against $x$ are
\[
c_i(u,b;x)=g^B_i(u,(b,x_{-i}))-e^B(u,(b,x_{-i}))\,\bar m_i,\qquad h_i(u,b;x)=e^B(u,(b,x_{-i})).
\]
Since $0\le g^B_i\le e^B$ and $0\le \bar m_i\le1$, $|c_i|\le h_i\le1$, and changing the mixed action of one peer by $\delta$ in
total variation changes $c_i$ by at most $2\delta$.

\begin{lemma}[one date]\label{wg:lem-onedate}
For every $u\in B$, every player $i$ and every product $x$ at $u$, $\max_bc_i(u,b;x)\ge0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{wg:lem-stopped}, $m^B_i=\bar m_i$ on $B$, and $m^B_i=T^B_im^B_i$. So for every product $x_{-i}$ of the peers,
$\max_b[g^B_i(u,(b,x_{-i}))+(1-e^B(u,(b,x_{-i})))\bar m_i]\ge \bar m_i$, which is the claim.
\end{proof}

\paragraph{Equilibria of one-date games.} For $\eta\in(0,1)$ and $u\in B$ let $x^\eta(u)$ be a Nash equilibrium of the
finite one-date game at $u$ in which row $a$ pays $g^B(u,a)+(1-e^B(u,a))(\bar m-\eta\one)$, with $\one=(1,1,1)$. Put
$\Delta(x)=g^B(u,x)-e^B(u,x)(\bar m-\eta\one)$. Equilibrium means that for every $i$ every label $b$ in the support of $x^\eta_i(u)$
has $c_i(u,b;x^\eta)+\eta h_i(u,b;x^\eta)=\Delta_i(x^\eta)$, and every other label has a value at most $\Delta_i(x^\eta)$.

\begin{lemma}[one-date equilibria]\label{wg:lem-local}
For every $u\in B$, $\eta\in(0,1)$ and $i$, with $x=x^\eta(u)$ and $\bar w_u=\max_i\sum_jw_{u,j}/w_{u,i}$:
\[
0\le \Delta_i(x)\le \bar w_u\,\eta\,e^B(u,x).
\]
\end{lemma}

\begin{proof}
$\Delta_i(x)=\max_b[c_i(u,b;x)+\eta h_i(u,b;x)]\ge\max_bc_i(u,b;x)\ge0$ by Lemma~\ref{wg:lem-onedate}. By~\eqref{wg:eq-inside}
for the product $x$, $w_u\cdot(\Delta(x)-\eta e^B(u,x)\one)\le0$, so $w_{u,i}\Delta_i\le w_u\cdot \Delta\le\eta e^B(u,x)\sum_jw_{u,j}$.
\end{proof}

\paragraph{Limits.} Fix $u\in B$. If $e^B(u,x^\eta(u))>0$ for all $\eta\in(0,1)$, choose a sequence
$\eta_n\downarrow0$ along which $x^{\eta_n}(u)$ converges to a product $x^*$ and all the ratios used below converge
(finitely many quantities in compact sets); all limits below are along this sequence. A label of a player is
\emph{retained} if $x^*$ gives it positive probability. With two labels, a player either has two retained labels (it is
\emph{mixed} in the limit) or has one retained label, $\mathrm{in}_j$, and one \emph{outside} label $\mathrm{out}_j$. For a
row $a$ let $O(a)$ be the set of players who play an outside label in $a$. For a set $S'$ of players let
$e_{S'}=\sum_{a:O(a)=S'}x^{\eta}(a)e^B(u,a)$ and $g_{S'}=\sum_{a:O(a)=S'}x^\eta(a)g^B(u,a)$, so that
$e^B(u,x^\eta)=\sum_{S'}e_{S'}$. Along the sequence let $\lambda_{S'}=\lim e_{S'}/e^B(u,x^\eta)$; $S'$ is \emph{material}
if $\lambda_{S'}>0$, and then $V_{S'}=\lim g_{S'}/e_{S'}\in[0,1]^3$. The rows with $O(a)=\emptyset$ have positive limit
probability; if $e^B(u,x^*)=0$ they do not end, so $\emptyset$ is not material, and $\sum_{S'}\lambda_{S'}=1$.

\begin{lemma}[material sets]\label{wg:lem-material}
Assume $e^B(u,x^\eta(u))>0$ along the sequence and $e^B(u,x^*)=0$.
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item If $S'$ is material and $S''\subsetneq S'$, then every row in which the players of $S''$ play their outside
  labels and all other players play retained labels does not end; in particular $e_{S''}=0$.
\item $\sum_{S'\text{ material}}\lambda_{S'}V_{S'}=\bar m$.
\item For every player $j$ with an outside label, $\sum_{S'\ni j\text{ material}}\lambda_{S'}(V_{S',j}-\bar m_j)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $x=x^\eta(u)$ and $e=e^B(u,x)$. (a) The players of $S'\setminus S''$ have outside labels. Suppose a row
$a'$ with $O(a')=S''$ ends with probability $e^B(u,a')>0$, and let $\rho$ be the labels in $a'$ of the players outside
$S'$ (all retained). Then $e_{S''}\ge x(a')e^B(u,a')$, and $x(a')=x(\rho)\prod_{j\in S''}x_j(\mathrm{out}_j)\prod_{j\in
S'\setminus S''}x_j(\mathrm{in}_j)$, where $x(\rho)$ tends to the positive limit probability of $\rho$. On the other hand
$e_{S'}\le\prod_{j\in S'}x_j(\mathrm{out}_j)$. Hence
\[
\frac{e_{S''}}{e_{S'}}\ \ge\ e^B(u,a')\,x(\rho)\prod_{j\in S'\setminus S''}\frac{x_j(\mathrm{in}_j)}{x_j(\mathrm{out}_j)}\ \to\ \infty ,
\]
since each factor $x_j(\mathrm{in}_j)/x_j(\mathrm{out}_j)$ tends to infinity. As $e_{S'}/e\to\lambda_{S'}>0$, this gives
$e_{S''}/e\to\infty$, which is impossible because $e_{S''}\le e$.
(b) For a set $S'$ that is not material, $g_{S'}\le e_{S'}(1,1,1)$ and $e_{S'}/e\to0$. Hence $g^B(u,x)/e\to\sum_{\rm
material}\lambda_{S'}V_{S'}$, while $g^B(u,x)/e=\bar m-\eta\one+\Delta(x)/e\to \bar m$ by Lemma~\ref{wg:lem-local}.
(c) Passing to a subsequence, either $x^\eta_j(\mathrm{out}_j)=0$ for all $\eta$ of the sequence or for none. In the first case no set containing $j$ has $e_{S'}>0$ and the sum is empty. Otherwise
$\mathrm{out}_j$ is in the support of $x_j$, so $g^B_j(u,(\mathrm{out}_j,x_{-j}))-e^B(u,(\mathrm{out}_j,x_{-j}))(\bar m_j-\eta)
=\Delta_j(x)$. Multiply by $x_j(\mathrm{out}_j)$: the left side becomes $\sum_{S'\ni j}(g_{S',j}-e_{S'}(\bar m_j-\eta))$. Divide by
$e$ and let $\eta\to0$; the right side tends to $0$ by Lemma~\ref{wg:lem-local}, and the sets that are not material
contribute $0$ in the limit.
\end{proof}

\paragraph{Quiet corners and the kinds of states.} A \emph{quiet corner} at $u$ is a row $r$ such that $r$ and the three
rows obtained from $r$ by changing the label of one player do not end. We assign to every $u\in B$ a \emph{kind}, a
\emph{base product} and, for small $p>0$, an \emph{honest product} $x^p(u)$, by the first of the following rules that
applies.
\begin{enumerate}[label=(K\arabic*),itemsep=1pt,topsep=2pt]
\item \emph{Quiet corner.} $u$ has a quiet corner $r$: $u$ is a routing state with base product the row $r$.
\item \emph{Frozen product.} $e^B(u,x^{\eta}(u))=0$ for some $\eta$; fix one such $\eta=\eta_u$: $u$ is a routing state
  with base product $f(u)=x^{\eta_u}(u)$.
\item \emph{Fixed product.} Otherwise $e^B(u,x^\eta(u))>0$ for all small $\eta$; take the limit $x^*$ above. If
  $e^B(u,x^*)>0$: $u$ is productive of fixed kind, with $x^p(u)=x^*$ for all $p$.
\item \emph{Pair.} Otherwise $e^B(u,x^*)=0$, and (Lemma~\ref{wg:lem-kinds}) all players have outside labels and the
  material sets are one pair $\{j,j'\}$ and possibly the singleton of the third player $l$: $u$ is productive of pair
  kind; in $x^p(u)$ the players $j$ and $j'$ play $\mathrm{out}_j$, $\mathrm{out}_{j'}$ with probability $p$ each, and $l$
  plays $\mathrm{in}_l$.
\item \emph{Singletons.} Otherwise (Lemma~\ref{wg:lem-kinds}) all material sets are singletons $\{j\}$, $j\in J$; for
  $j\in J$ put $\bar e_j=e^B(u,(\mathrm{out}_j,x^*_{-j}))$ and $\pi_j=\lambda_{\{j\}}/\bar e_j$: $u$ is productive of singleton
  kind; in $x^p(u)$ each $j\in J$ plays $\mathrm{out}_j$ with probability $p\pi_j$ and $\mathrm{in}_j$ otherwise, the
  other players with an outside label play their retained label, and the mixed players play $x^*_j$.
\end{enumerate}
At a routing state the honest product is the base product, except that one player may play one extra label with
probability $p$ (Lemma~\ref{wg:lem-route}). In (K5) the leftover outside labels have probability $0$.

\begin{lemma}[the kinds]\label{wg:lem-kinds}
The case distinctions in (K4) and (K5) are exhaustive, and $\bar e_j>0$ and $x^\eta_j(\mathrm{out}_j)/e^B(u,x^\eta)\to\pi_j$
for $j\in J$ in (K5). In (K4), the row $\bar a$ in which $j,j'$ play their outside labels and $l$ plays $\mathrm{in}_l$ has
$e^B(u,\bar a)>0$ and $g^B(u,\bar a)=e^B(u,\bar a)\bar m$, and every other row with $j,j'$ free and $l$ at $\mathrm{in}_l$ does
not end; if the singleton $\{l\}$ is material, $V_{\{l\}}=\bar m$. In (K5), $V_{\{j\},j}=\bar m_j$, that is
$c_j(u,\mathrm{out}_j;x^*)=0$, for $j\in J$.
\end{lemma}

\begin{proof}
In (K4) and (K5), $u$ has no quiet corner, $e^B(u,x^\eta)>0$ along the sequence and $e^B(u,x^*)=0$, so every row with only
retained labels does not end. Some set is material, and a material set consists of players with outside labels.

\emph{No material triple, no two material pairs, no material pair with a mixed third player.} If $\{1,2,3\}$ is material,
the row of retained labels $(\mathrm{in}_1,\mathrm{in}_2,\mathrm{in}_3)$ and its three neighbours, which have one outside
label, do not end by Lemma~\ref{wg:lem-material}(a): a quiet corner. If two pairs are material, all three players have
outside labels, every singleton is a proper subset of one of the pairs, and the same row is a quiet corner. If $\{j,j'\}$
is material and $l$ is mixed, let $b$ be a label of $l$; the row $(\mathrm{in}_j,\mathrm{in}_{j'},b)$ does not end (all
labels retained), its neighbours in the directions $j$ and $j'$ do not end by Lemma~\ref{wg:lem-material}(a), and its
neighbour in the direction $l$ has only retained labels: a quiet corner. All three are excluded.

\emph{One material pair.} So if a pair $\{j,j'\}$ is material, $l$ has an outside label, no other pair and not the triple
is material, and $\{j\}$, $\{j'\}$ are not material by Lemma~\ref{wg:lem-material}(a); the material sets are $\{j,j'\}$
and possibly $\{l\}$. By Lemma~\ref{wg:lem-material}(c) for $j$ and $j'$, $V_{\{j,j'\},j}=\bar m_j$ and
$V_{\{j,j'\},j'}=\bar m_{j'}$. If $\{l\}$ is material, (c) for $l$ gives $V_{\{l\},l}=\bar m_l$, and (b) in the coordinates $j,j'$
gives $\lambda_{\{l\}}(V_{\{l\},j}-\bar m_j)=0$, so $V_{\{l\}}=\bar m$. Then (b) in the coordinate $l$ gives
$V_{\{j,j'\},l}=\bar m_l$. The only row with $O(a)=\{j,j'\}$ is $\bar a$, so $V_{\{j,j'\}}=g^B(u,\bar a)/e^B(u,\bar
a)=\bar m$, and $e^B(u,\bar a)>0$ because $\{j,j'\}$ is material. The rows $(\mathrm{out}_j,\mathrm{in}_{j'},\mathrm{in}_l)$ and
$(\mathrm{in}_j,\mathrm{out}_{j'},\mathrm{in}_l)$ do not end by Lemma~\ref{wg:lem-material}(a), and
$(\mathrm{in}_j,\mathrm{in}_{j'},\mathrm{in}_l)$ has only retained labels.

\emph{Only singletons.} Otherwise every material set is a singleton. For $j\in J$, $e_{\{j\}}=x^\eta_j(\mathrm{out}_j)E_j$,
where $E_j$ is the expectation of $e^B(u,(\mathrm{out}_j,\rho))$ over the retained labels $\rho$ of the others drawn
from $x^\eta$; $E_j\to \bar e_j$. If $\bar e_j=0$, then $e^B(u,(\mathrm{out}_j,\rho))=0$ for every retained $\rho$ and
$e_{\{j\}}=0$, contradicting materiality. So $\bar e_j>0$, and $x^\eta_j(\mathrm{out}_j)/e^B(u,x^\eta)\to\lambda_{\{j\}}/\bar e_j$.
Finally $V_{\{j\}}=g^B(u,(\mathrm{out}_j,x^*_{-j}))/\bar e_j$, and Lemma~\ref{wg:lem-material}(c) gives $V_{\{j\},j}=\bar m_j$.
\end{proof}

For $u\in B$ and a player $i$, a label of $i$ is \emph{prescribed} at $u$ if $x^p_i(u)$ gives it positive probability. We
write $c_i(u,b)=c_i(u,b;x^p(u))$ and $h_i(u,b)=h_i(u,b;x^p(u))$.

\begin{lemma}[scores at productive states]\label{wg:lem-scores}
There are $C,c_0>0$ and $p_0>0$ such that for every productive state $u$, every $p\in(0,p_0]$ and every player $i$:
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=2pt]
\item every prescribed label $b$ has $|c_i(u,b)|\le Cp\,h_i(u,b)$;
\item every label $b$ that is not prescribed has $c_i(u,b)\le Cp$;
\item $e^B(u,x^p(u))\ge c_0p$ at states of fixed and singleton kind, and $e^B(u,x^p(u))\ge c_0p^2$ at states of pair kind.
\end{enumerate}
\end{lemma}

\begin{proof}
For a label $b$ that is not retained, the equilibrium inequality at $x^{\eta}$ gives
$c_i(u,b;x^\eta)+\eta h_i(u,b;x^\eta)\le \Delta_i(x^\eta)$, and in the limit $c_i(u,b;x^*)\le0$, by Lemma~\ref{wg:lem-local}.

\emph{Fixed kind.} For a retained label $b$ of $i$, $c_i(u,b;x^\eta)+\eta h_i=\Delta_i(x^\eta)\to0$, so $c_i(u,b;x^*)=0$; the
prescribed labels are the retained ones, so (i) holds with $c_i=0$, and (ii) is the inequality just shown;
$e^B(u,x^*)>0$ gives (iii).

\emph{Pair kind.} By Lemma~\ref{wg:lem-kinds}, against $x^p$ every row that can end is $\bar a$, with conditional payoff
$\bar m$. So for every label $b$ of $j$ or $j'$, and for $\mathrm{in}_l$, $c=e^B(u,\bar a)\cdot\Pp(\bar a\mid b)(\bar m-\bar m)=0$: (i)
holds with $c=0$. The only label that is not prescribed is $\mathrm{out}_l$; since $x^p_{-l}$ differs from $x^*_{-l}$ by
$p$ in each of two peers, $c_l(u,\mathrm{out}_l)\le c_l(u,\mathrm{out}_l;x^*)+4p\le4p$. The ending probability is
$p^2e^B(u,\bar a)$.

\emph{Singleton kind.} (ii): a label that is not prescribed is an outside label $\mathrm{out}_i$ with $i\notin J$, and
$x^p_{-i}$ differs from $x^*_{-i}$ by at most $p\pi_j$ in each peer $j\in J$, so $c_i(u,\mathrm{out}_i)\le
2p\sum_j\pi_j$. (iii): if $j\in J$ plays $\mathrm{out}_j$, the others play $x^p_{-j}$, whose distance from $x^*_{-j}$
is $O(p)$, so the ending probability is at least $p\pi_j(\bar e_j-O(p))\ge p\pi_j\bar e_j/2$ for small $p$.

(i) for the label $\mathrm{out}_j$ of an owner $j\in J$: $c_j(u,\mathrm{out}_j;x^*)=0$ by Lemma~\ref{wg:lem-kinds}, so
$|c_j(u,\mathrm{out}_j)|=O(p)$, while $h_j(u,\mathrm{out}_j)\ge \bar e_j-O(p)\ge \bar e_j/2$.

(i) for a retained label $b$ of a player $i$ (this includes $\mathrm{in}_j$ for $j\in J$). Let $J_i=J\setminus\{i\}$. Expanding
in the independent labels of the owners in $J_i$ (every other peer plays its limit action),
\[
c_i(u,b)=\sum_{T\subseteq J_i}\ \prod_{j\in T}p\pi_j\prod_{j\in J_i\setminus T}(1-p\pi_j)\ c_i\bigl(u,b;(\mathrm{out}_T,x^*_{-T})\bigr),
\]
where $(\mathrm{out}_T,x^*_{-T})$ is $x^*$ with the players of $T$ at their outside labels. The term $T=\emptyset$
vanishes (all labels retained), so $c_i(u,b)=p\sum_{j\in J_i}\pi_jc_i(u,b;(\mathrm{out}_j,x^*_{-j}))+O(p^2)$. We claim
that the coefficient of $p$ vanishes. Indeed $b$ is in the support of $x^\eta_i$ along the sequence, so
$c_i(u,b;x^\eta)+\eta h_i(u,b;x^\eta)=\Delta_i(x^\eta)$. Divide by $e=e^B(u,x^\eta)$ and sort the rows $(b,\rho)$ by
$O(b,\rho)$, which does not contain $i$. For each row $|g^B_i-e^B(\bar m_i-\eta)|\le2e^B$, and the rows with
$O(b,\rho)=S'$ carry at most $e_{S'}/x^\eta_i(b)$ of ending probability, where $x^\eta_i(b)$ has a positive limit; so
the sets $S'$ that are not material contribute $0$ in the limit. The material sets not containing $i$ are the singletons
$\{j\}$, $j\in J_i$, whose contribution is $x^\eta_j(\mathrm{out}_j)/e$ times a quantity that tends to
$c_i(u,b;(\mathrm{out}_j,x^*_{-j}))$. By Lemmas~\ref{wg:lem-kinds} and~\ref{wg:lem-local} the limit is
$\sum_{j\in J_i}\pi_jc_i(u,b;(\mathrm{out}_j,x^*_{-j}))=\lim \Delta_i/e=0$. Hence $c_i(u,b)=O(p^2)$.

If $h_i(u,b;(\mathrm{out}_j,x^*_{-j}))>0$ for some $j\in J_i$, then
\[
 h_i(u,b)\ \ge\ p\pi_j\prod_{j'\in J_i\setminus\{j\}}(1-p\pi_{j'})\,h_i\bigl(u,b;(\mathrm{out}_j,x^*_{-j})\bigr)\ \ge\ c'p
\]
(all terms of the expansion of $h_i$ are nonnegative), and $|c_i(u,b)|=O(p^2)\le Cp\,h_i(u,b)$. Otherwise every row
$(b,\mathrm{out}_j,\rho)$ with $j\in J_i$ and $\rho$ retained does not end. If $|J_i|\le1$, every row that $x^p$ can produce
together with $b$ has at most one outside label, of an owner in $J_i$, and the others retained; so none ends,
$c_i(u,b)=h_i(u,b)=0$. If $|J_i|=2$, the two peers $j,j'$ of $i$ are owners and have outside labels. If $i$ had an outside
label, $b=\mathrm{in}_i$ and $\bar e_j=e^B(u,(\mathrm{in}_i,\mathrm{out}_j,\mathrm{in}_{j'}))=0$, which contradicts
Lemma~\ref{wg:lem-kinds}; so $i$ is mixed, and $(b,\mathrm{in}_j,\mathrm{in}_{j'})$ is a quiet corner (its neighbours in the
directions $j,j'$ do not end by assumption, the neighbour in the direction $i$ has only retained labels), which is
excluded at a productive state. The finitely many states and labels give common constants.
\end{proof}

\paragraph{Allowed moves.} Let $u$ be a routing state with base product $f(u)$ (a row in (K1)). A state $v\in B$, $v\ne u$,
is reached by an \emph{allowed move} from $u$ if either some row $a$ with $f(u)(a)>0$ has $P(v\mid u,a)>0$, or for some
player $j$ and label $b$ of $j$ with $e^B(u,(b,f_{-j}(u)))=0$, some row $(b,\rho)$ with $f_{-j}(u)(\rho)>0$ has
$P(v\mid u,(b,\rho))>0$. In (K1) all four rows of the quiet corner qualify, and in (K2) every row in the support of
$f(u)$ does not end, since $e^B(u,f(u))=0$. For $u$ of kind (K2) and every player $i$ and label $b$, the equilibrium
inequality with $\Delta(f(u))=0$ gives
\begin{equation}\label{wg:eq-frozen}
g^B_i(u,(b,f_{-i}(u)))\le e^B(u,(b,f_{-i}(u)))\,(\bar m_i-\eta_u).
\end{equation}

\begin{lemma}[routing]\label{wg:lem-route}
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item For every nonempty set $\mathcal D$ of routing states, some $u\in \mathcal D$ has an allowed move to a state of $B\setminus \mathcal D$.
  In particular $B$ has a productive state.
\item If $B$ has exactly one productive state $u^*$ and $u^*$ is of pair kind, with pair $\{j,j'\}$ and third player $l$,
  then $\bar m_j=\bar m_{j'}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that no state of $\mathcal D$ has an allowed move out of $\mathcal D$. Fix a player $i$ with $\bar m_i>0$ (it exists since
$\bar m\ne0$ and $\bar m\ge0$). Let $q^*=\max(\bar m_i-\eta_u)$ over the states of $\mathcal D$ of kind (K2) ($q^*=0$ if there is none), let
$\alpha>0$ be the least positive value of $e^B(u,(b,f_{-i}(u)))$ over $u\in \mathcal D$ and labels $b$ of $i$ ($\alpha=1$ if there
is none), and choose $U$ with $\max(q^*,0)<U<\bar m_i$ and $\alpha(U-q^*)\ge \bar m_i-U$. Let the peers of $i$ play $f_{-i}(u)$ at
every $u\in \mathcal D$ until the first date at which play is at a state of $B\setminus \mathcal D$, and the products $y^i$ of $G$ from
that date on. Fix $u\in \mathcal D$ and a label $b$ of $i$, write $e,g$ for $e^B,g^B_i$ at $(b,f_{-i}(u))$ and $\beta$ for the
probability of a move to $B\setminus \mathcal D$. If $e=0$, the label $b$ (in the support of $f_i(u)$ or not) gives allowed moves
only, so $\beta=0$, and $g=0$. If $e>0$, then $e\ge\alpha$ and $u$ is of kind (K2) (in (K1) both labels of $i$ give rows
of the quiet corner), so $g\le eq^*$ by~\eqref{wg:eq-frozen}. In both cases
\[
g+\beta \bar m_i+(1-e-\beta)U-U\ \le\ e(q^*-U)+\beta(\bar m_i-U)\ \le\ 0 .
\]
So the process equal to $U$ while play is in $\mathcal D$ before reaching $B\setminus \mathcal D$, to $\bar m_i$ from the first arrival in
$B\setminus \mathcal D$, and to the ending payoff once $G^B$ ends before that arrival, is a nonnegative supermartingale under
every strategy of $i$. After the arrival, $i$ obtains at most $\bar m_i$ by Lemma~\ref{wg:lem-stopped}, and plays that never end
pay $0\le U$. By optional stopping at bounded times and the limit, every strategy of $i$ obtains at most $U<\bar m_i$ from every
$u\in \mathcal D$, so $m^B_i(u)\le U<\bar m_i=m^B_i(u)$, a contradiction. If $\mathcal D=B$ the same argument applies with no arrival
possible; hence $B$ is not made of routing states only.

(b) Suppose $\bar m_j>0$. Let the peers of $j$ play $(\mathrm{in}_{j'},\mathrm{in}_l)$ at $u^*$ and $f_{-j}(u)$ at every routing
state $u$, at every date. By Lemma~\ref{wg:lem-kinds}, both labels of $j$ give rows at $u^*$ that do not end. Repeat the
argument of (a) with $\mathcal D=B$, the player $j$ and $u^*$ counted with the states of kind (K1): every label of $j$ at every state
satisfies $g-eU\le e(q^*-U)\le0$, so $j$ obtains at most $U<\bar m_j=m^B_j$, a contradiction. The same holds for $j'$.
\end{proof}

\paragraph{The honest products.} Fix, by Lemma~\ref{wg:lem-route}(a) applied to the sets of routing states that are not
yet ranked, a rank $r(u)\ge1$ and an allowed move from each routing state $u$ to a state $\nu(u)$ with $r(\nu(u))=r(u)-1$,
where productive states have rank $0$; then $r(u)$ is at most the number of routing states. At a routing state the honest
product $x^p(u)$ is the base product if the move to $\nu(u)$ uses a row in its support, and otherwise the base product in
which the player $j$ of that move plays its label $b$ with probability $p$. If $B$ has exactly one productive state $u^*$
and it is of pair kind, then by Lemma~\ref{wg:lem-route}(b) $\bar m_j=\bar m_{j'}=0$, and we replace $x^p(u^*)$ by the product in
which $j$ plays $\mathrm{out}_j$ with probability $1$, $j'$ plays $\mathrm{out}_{j'}$ with probability $p$, and $l$ plays
$\mathrm{in}_l$.

\begin{lemma}[scores everywhere]\label{wg:lem-allscores}
With these products, statements (i) and (ii) of Lemma~\ref{wg:lem-scores} hold at every state of $B$, and at every
routing state every prescribed label $b$ has $c_i(u,b)=h_i(u,b)=0$. The probability of the move to $\nu(u)$ is at least
$c_0p$ at every routing state, and the ending probability at the modified state $u^*$ is at least $c_0p$.
\end{lemma}

\begin{proof}
\emph{Routing states.} Every row that the honest product can produce is in the support of $f(u)$ or is a row $(b,\rho)$
of the extra label against the support of $f_{-j}(u)$; none of them ends. A prescribed label of $i$ produces only such
rows, so $c_i=h_i=0$. A label of $i$ that is not prescribed has, against the base peers, score at most $0$
by~\eqref{wg:eq-frozen} in (K2), and score $0$ in (K1) (the neighbour of the corner does not end); the extra label of one
peer changes the score by at most $2p$. The move to $\nu(u)$ has probability at least a positive constant, or at least
$p\,f_{-j}(u)(\rho)P(\nu(u)\mid u,(b,\rho))$.

\emph{The modified state $u^*$.} Against it, the rows that can end are $\bar a$ (Lemma~\ref{wg:lem-kinds}), with
conditional payoff $\bar m$, so every label of $j$ and $j'$ and the label $\mathrm{in}_l$ has score $0$. The label
$\mathrm{out}_l$ is not prescribed; by~\eqref{wg:eq-inside} with $\bar m_j=\bar m_{j'}=0$, $w_{u^*,j}g^B_j+w_{u^*,j'}g^B_{j'}+
w_{u^*,l}(g^B_l-e^B\bar m_l)\le0$ for every row, and $g^B\ge0$, so $g^B_l-e^B\bar m_l\le0$ for every row and $c_l\le0$. The label
$\mathrm{in}_j$ is not prescribed and has score $0$. The ending probability is $p\,e^B(u^*,\bar a)$.
\end{proof}

\begin{lemma}[a component]\label{wg:lem-block}
There are $p_B>0$ and $C_B$ such that for every $p\in(0,p_B]$ the products $x^p(u)$, $u\in B$, have the following
properties. Consider play in $G$ from $u\in B$ in which, until the first date $\theta$ at which play is absorbed or at a
state outside $B$, the players use $x^p(\text{current state})$, and the first player who plays a label that is not
prescribed (the one with the smallest index, if several) is \emph{named}: from the next date on, the other two play the products $y^i$ of the named player $i$ for ever.
Define a vector $\Phi$ on plays: if play is absorbed at a date before $\theta$ and no player has been named, $\Phi$ is the
terminal payoff; if play is at $v\notin B$ at date $\theta$ and no player has been named, $\Phi=m(v)$; if player $i$ is
named and the row of the naming date is absorbed, $\Phi_i$ is $i$'s terminal payoff, and if it leads to the live state
$v$, $\Phi_i=m_i(v)$; on plays that are never absorbed, stay in $B$ and name no player, $\Phi=0$.
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item Under honest play $\E\theta\le C_Bp^{-k}$ and $|\E\Phi_i-\bar m_i|\le C_Bp$ for every $i$.
\item For every player $i$ and every strategy of $i$, the others playing as described, $\E\Phi_i\le \bar m_i+C_Bp$.
\end{enumerate}
After naming, every strategy of the named player $i$ obtains in $G$ at most $m_i(v)$ in expectation from the state $v$
reached (Lemma~\ref{poly:lem-natives}).
\end{lemma}

\begin{proof}
\emph{Time.} The honest products depend only on the current state, and every honest row at a routing state does not end.
From a routing state $u$, the event that play follows $u,\nu(u),\nu(\nu(u)),\dots$ for $r(u)$ dates and then ends at the
productive state reached has probability at least $(c_0p)^{r(u)}$ times the ending probability there. If $B$ has at least
two productive states, $r(u)\le k-2$ and the ending probability is at least $c_0p^2$; if it has one, $r(u)\le k-1$ and
the ending probability is at least $c_0p$ (Lemmas~\ref{wg:lem-scores} and~\ref{wg:lem-allscores}). In both cases, from
every state, $G^B$ ends within the next $k$ dates with probability at least $c_0^kp^k$, whatever happened before; so
$\theta$ is dominated by $k$ times a geometric variable with mean $c_0^{-k}p^{-k}$.

\emph{Scores.} Fix $i$ and a strategy of $i$. Let $\nu_i$ be the date at which $i$ is named ($\infty$ if never), and let
$Z_t=\bar m_i$ while play is live in $B$ at date $t<\min(\theta,\nu_i)$. Given the history at such a date, $i$'s label $b$ and
the peers' labels are drawn independently, the peers from $x^p_{-i}(u_t)$. If $b$ is prescribed, the expected value of the
next $Z$ (equal to the ending payoff if $G^B$ ends, to $\bar m_i$ otherwise) minus $\bar m_i$ is $c_i(u_t,b)$, and $G^B$ ends with
probability $h_i(u_t,b)$. If $b$ is not prescribed, $i$ is named, and by the last statement of the lemma and the definition
of $\Phi$, $\E[\Phi_i\mid\text{history},b]\le g^B_i+\textstyle\sum_{v\in B}P(v)\bar m_i=\bar m_i+c_i(u_t,b)\le \bar m_i+Cp$. Summing over dates,
\[
\E\Phi_i\ \le\ \bar m_i+\E\sum_{t<\min(\theta,\nu_i)}\bigl(Cp\,h_i(u_t,b_t)\bigr)+Cp\,\Pp(\nu_i<\infty)\ \le\ \bar m_i+2Cp,
\]
because the expected sum of the ending probabilities over the dates before $\min(\theta,\nu_i)$ is the probability that
$G^B$ ends before naming, at most $1$. To make the summation rigorous, stop at a date $T$: the identity holds for
$\min(\theta,\nu_i,T)$ with $Z\ge0$, the terms after $T$ are nonnegative, and plays that never end and name no one have
$\Phi_i=0$; let $T\to\infty$. This is (b), with $C$ from Lemmas~\ref{wg:lem-scores} and~\ref{wg:lem-allscores}. Under
honest play no one is named; the same identity with $|c_i|\le Cph_i$ for the labels drawn by $i$ gives
$|\E Z_{\min(\theta,T)}-\bar m_i|\le Cp$, and since $\theta<\infty$ almost surely and $Z$ is bounded,
$|\E\Phi_i-\bar m_i|\le Cp$. This is (a).
\end{proof}

\subsection{Proof of Theorem~\ref{wg:thm}(b)}\label{wg:app-thm}

Let $S_0$ be the set of states with native $0$, and $B_1,\dots,B_\ell$ the strongly connected components of $\Gamma(G)$;
they partition $S\setminus S_0$, each has at most $\Upsilon$ states, and each has a common native vector. By
Lemma~\ref{wg:lem-zero}, play that enters $S_0$ stays there and every later absorption pays $0$. Let $p_*=\min_Bp_B$ and
$C_*=\max_BC_B$ (Lemma~\ref{wg:lem-block}), and let $\delta_G>0$ be the least distance between two different native
vectors (the vector $0$ included).

\emph{The profile.} Fix $\varepsilon$ and an initial live state $u_0$; if $u_0\in S_0$, any profile does (every play pays
$0$ and $m(u_0)=0$). An \emph{episode} begins at date $0$ and at every date at which play arrives at a state of a component
from a state outside that component; it ends at the next such date, at absorption, or at arrival in $S_0$. In the $j$-th
episode, in the component $B$, the players use $x^{p_j}_B$ of Lemma~\ref{wg:lem-block} with $p_j=c\varepsilon/(j+1)^2$,
where $c=\min\{p_*,1/(6C_*)\}$. In $S_0$ every player plays a fixed label. The first player who, at a state of a component, plays a label that is not prescribed (the one with the smallest
index, if several do so at the same date) is named, and from the next date on the other two play the products $y^i$ for ever. This is a profile of $\Sh$. We take
$\varepsilon_G\le1$, so that $p_j\le p_*$.

\emph{Deviations.} Fix $i$ and a strategy of $i$. Let $M_j$ be $m_i$ at the state at which the $j$-th episode begins, on
the event $A_j$ that it begins and no one has been named; let $\Phi^{(j)}_i$ be the value $\Phi_i$ of
Lemma~\ref{wg:lem-block} for this episode. Applying Lemma~\ref{wg:lem-block}(b) to the continuation after the beginning of
the episode, $\E[\Phi^{(j)}_i\one_{A_j}]\le\E[M_j\one_{A_j}]+C_*p_j$. On $A_j$, $\Phi^{(j)}_i$ is $i$'s terminal payoff if
the episode ends with absorption, $m_i(v)\ge$ the expected payoff of $i$ from the state $v$ reached after naming, $m_i(v)=0$
at an arrival in $S_0$, $0$ on plays that stay in the component for ever, and $M_{j+1}$ if the next episode begins. Let
$F_j\subseteq A_j$ be the event that the play's payoff is decided in episode $j$ (every case but the last). Then, with $X_i$
the payoff of $i$,
\[
\E[X_i\one_{F_j}]+\E[M_{j+1}\one_{A_{j+1}}]\ \le\ \E[\Phi^{(j)}_i\one_{A_j}]\ \le\ \E[M_j\one_{A_j}]+C_*p_j .
\]
Summing over $j\le J$ and using $M\ge0$, $\sum_{j\le J}\E[X_i\one_{F_j}]\le m_i(u_0)+C_*\sum_jp_j\le m_i(u_0)+C_*c\varepsilon$.
On plays outside every $F_j$ infinitely many episodes begin, so play is never absorbed and $X_i=0$. Hence
$\gamma^i(u_0;\sigma'_i,\sigma_{-i})\le m_i(u_0)+C_*c\varepsilon$.

\emph{Honest payoffs and the number of episodes.} Under honest play no one is named, every episode ends almost surely
(Lemma~\ref{wg:lem-block}(a)), and the same telescoping with the two-sided bound of Lemma~\ref{wg:lem-block}(a) gives
$|\sum_{j\le J}\E[X_i\one_{F_j}]+\E[M_{J+1}\one_{A_{J+1}}]-m_i(u_0)|\le C_*c\varepsilon$; the middle term tends to $0$ once
we know that the number of episodes is finite almost surely, and then $|\gamma^i(u_0;\sigma)-m_i(u_0)|\le C_*c\varepsilon$.
Let $Y^{(j)}$ be the vector $\Phi$ of the $j$-th episode and $\bar m^{(j)}$ the native vector of its component. By
Lemma~\ref{wg:lem-block}(a), $|\E[Y^{(j)}\mid\text{beginning}]-\bar m^{(j)}|\le\sqrt3\,C_*p_j$, so
\begin{align*}
\E\bigl[|Y^{(j)}|^2-|\bar m^{(j)}|^2\bigm|\text{beginning}\bigr]&=\E\bigl[|Y^{(j)}-\bar m^{(j)}|^2\bigm|\text{beginning}\bigr]\\
&\qquad+2\bar m^{(j)}\cdot\bigl(\E[Y^{(j)}\mid\text{beginning}]-\bar m^{(j)}\bigr)\\
&\ge\E\bigl[|Y^{(j)}-\bar m^{(j)}|^2\bigm|\text{beginning}\bigr]-6C_*p_j .
\end{align*}
If the episode ends at a state with a native vector different from $\bar m^{(j)}$ (in $S_0$ or in a component with another native
vector), $|Y^{(j)}-\bar m^{(j)}|^2\ge\delta_G^2$. Since $Y^{(j)}=\bar m^{(j+1)}$ when the next episode begins, the sum of $|Y^{(j)}|^2-|\bar m^{(j)}|^2$ over
the episodes $j$ from a given one $j_0$ up to any index $J$, among those that begin, telescopes to $|Y^{(j_1)}|^2\le3$,
where $j_1$ is the last of them, minus $|\bar m^{(j_0)}|^2$; we take expectations with the inequality above and let $J\to\infty$ (monotone convergence).
So, from the beginning of any episode, the expected number $N_1$ of later episode changes to a different native vector is
at most $(3+6C_*c\varepsilon)/\delta_G^2\le4/\delta_G^2$, since $6C_*c\le1$ and $\varepsilon\le1$. Every other change of episode is a move from $u\in
B$ to $v\in B'\ne B$ with $m(u)=m(v)$, by a row with $e(u,a)>0$ or by a row with $e(u,a)=0$. Rows of the first kind are
absorbed with probability at least $\kappa_0(G)$ each time they are played, so the expected number $N_2$ of dates at which
one is played is at most $1/\kappa_0(G)$. A move of the second kind is an edge of $\Gamma(G)$ between two components, that
is, an edge of the graph of components, which has no cycle; so at most $\ell-1$ such changes occur in a row, and the number
of changes of episode is at most $\ell(N_1+N_2)+\ell-1$. Its conditional expectation from the beginning of any episode is
at most a constant $E_G$, which we take to be a positive integer; by Markov's inequality, from the beginning of any episode, the probability that $2E_G+1$ further
episodes begin is at most $\frac12$. Hence the probability that the $j$-th episode begins is at most
$2^{-\lfloor(j-1)/(2E_G+1)\rfloor}$, and the number of episodes is finite almost surely.

\emph{Time.} Only dates spent in components before absorption can precede an absorption with positive payoff, so
$\E[X_i\tau]$ is at most the expected number of such dates, which is at most
$\sum_j\Pp(\text{episode $j$ begins})\,C_*p_j^{-\Upsilon}\le C_*\sum_j2^{-\lfloor(j-1)/(2E_G+1)\rfloor}(j+1)^{2\Upsilon}(c\varepsilon)^{-\Upsilon}=C'\varepsilon^{-\Upsilon}$,
by Lemma~\ref{wg:lem-block}(a) and $|B|\le\Upsilon$.

\emph{Horizons.} Since $2C_*c\le\frac13$, the ordinary regret is at most $2C_*c\varepsilon\le\varepsilon/2$
and $|\gamma^i(u_0;\sigma)-m_i(u_0)|\le\varepsilon/2$. By Lemma~\ref{sep:lem-identity},
$R_n(u_0;\sigma)\le\varepsilon/2+C'\varepsilon^{-\Upsilon}/n$ and $|\gamma^i_n(u_0;\sigma)-m_i(u_0)|\le\varepsilon/2+C'\varepsilon^{-\Upsilon}/n$,
both at most $\varepsilon$ for $n\ge2C'\varepsilon^{-(\Upsilon+1)}$. This proves Theorem~\ref{wg:thm}(b) with
$C_G=2C'$ and $\varepsilon_G$ the bound needed above.\qed

\paragraph{The examples of Remark~\ref{wg:rem-sharp}.} In $G_k$ and in every reset-DAG game every native equals $16$ at
every live state: a player obtains at least $16-O(\delta)$ against any peers by Lemmas~\ref{sep:lem-security}
and~\ref{dag:lem-security}, and if the peers play $W$ at every date, the player's only absorbing rows are its own singleton
stops, which pay $16$. The all-$W$ row and the singleton advances are never absorbed and lead to states with the same
native; a singleton stop pays $(16,16,16)$; a pair stop pays $(17,14,16)$ in some order and the triple stop $(15,15,15)$.
So with all weights $1$ the left side of~\eqref{wg:eq-cond} is $0$, $0$, $-1$ or $-3$. The edges of $\Gamma$ are the resets
to the root and the singleton advances, and the stated components follow.

\subsection{The game \texorpdfstring{$G_{\rm w}$}{G\_w}: proof of Proposition~\ref{wg:prop-example}}\label{wg:app-example}

We work in the units of the payoffs of $G_{\rm w}$; players are indexed modulo $3$.

\begin{lemma}[natives of $G_{\rm w}$]\label{wg:lem-example-natives}
$m(s)=(16,16,16)$ and $m(t)=(15,16,17)$. Moreover, for every $\delta\in(0,1]$ the strategy of $i$ that plays $Q$ with
probability $\delta$ at every date at $s$ (and $W$ at $t$) obtains, against any play of the peers, at least $16-4\delta$
from $s$ and $m_i(t)-2\delta$ from $t$.
\end{lemma}

\begin{proof}
Value $s$ at $16$ and $t$ at $m_i(t)$ for player $i$. At $s$, against every row of the peers, $W$ gives exactly $16$: an
absorption with $i$ at $W$ is a singleton stop of a peer or the pair of the two peers, in which $i$ is the third player.
The label $Q$ gives $16$ if both peers play $W$, $17$ if only $i+1$ plays $Q$, $14$ if only $i-1$ does, and
$\frac12(15,14,13)_i+\frac12m_i(t)=15$ if both do. At $t$ every row gives $\frac12(14,16,18)_i+\frac12\cdot16=m_i(t)$. So
for each player these values form a fixed point of the operator $T_i$ of Lemma~\ref{poly:lem-natives} (the minimum over
peer products is attained when both peers play $W$, and $W$ always gives the value), and $m_i$ is at most this fixed
point. For the lower bound, against any peers the strategy of the lemma loses relative to these values only at a date at
$s$ at which $i$ and some peer play $Q$, and loses at most $2$ there. Given the past, $i$'s draw is independent of the
peers' draws, so the expected number of such dates is $\delta$ times the expected number of dates at $s$ at which some
peer plays $Q$. At each of the latter, play is absorbed with probability at least $\frac12$ (a singleton or pair is
absorbed; the triple with probability $\frac12$), so their expected number is at most $2$, and the loss at most $4\delta$.
Play is absorbed almost surely, since every date at $s$ is absorbed with probability at least $\delta/2$ and every date
at $t$ with probability $\frac12$. From $t$, the first date gives $\frac12(14,16,18)_i$ and a move to $s$ with probability
$\frac12$, hence at least $m_i(t)-2\delta$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{wg:prop-example}(a)]
The natives are Lemma~\ref{wg:lem-example-natives}. With all weights $1$, the left side of~\eqref{wg:eq-cond} at $s$ is
the sum of the values in its proof minus $48$: $0$ for all $W$ and for one $Q$, $47-48=-1$ for a pair and $45-48=-3$ for
three $Q$'s; at $t$ it is $0$. The only row that is never absorbed is all-$W$ at $s$, which stays at $s$; so $\Gamma(G_{\rm
w})$ has the edge $s\to s$ only, $\Upsilon(G_{\rm w})=1$, and no row that is never absorbed moves to another live state, so no set is closed
in the sense of Definition~\ref{qd:def-class}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{wg:prop-example}(b)]
Let $p=\varepsilon/2$, let player~$1$ play $Q$ with probability $p$ at $s$, and let all other labels be $W$. The profile is
stationary. Honest play from $s$ is absorbed at each date with probability $p$, with payoff $(16,16,16)$, so $\E\tau=1/p$;
from $t$ it pays $\frac12(14,16,18)+\frac12(16,16,16)=m(t)$ and $\E\tau=1+1/(2p)$. Deviations: by the values of the proof
of Lemma~\ref{wg:lem-example-natives}, the value of $W$ at $s$ is $16$ for every player. For player~$1$ the peers play $W$,
so $Q$ gives $16$. For player~$2$, $Q$ gives $16$ unless player~$1$ also plays $Q$, which gives $14$. For player~$3$, $Q$
gives $16+p$ (the pair $\{3,1\}$ pays $17$ to player~$3$), and $Q$ at $s$ ends play for player~$3$ whatever happens. At $t$
the labels do not matter. Since the value process is a nonnegative supermartingale for players $1,2$ and gains at most
$p$ once for player~$3$, every deviation obtains at most $m_i(u)+p$ from $s$ and $m_i(t)+p/2$ from $t$, and the honest
payoffs equal the natives: the ordinary regret is at most $p=\varepsilon/2$. By Lemma~\ref{sep:lem-identity},
$R_n\le p+18\,\E\tau/n$. From $s$ this is at most $\varepsilon$ for $n\ge72\varepsilon^{-2}$; from $t$,
$p/2+18(1+1/\varepsilon)/n\le\varepsilon$ for $n\ge48\varepsilon^{-2}$ when $\varepsilon\le1$.
\end{proof}

\paragraph{Notation for the lower bound.} For a profile $\sigma$, called honest, and a live public history $h$ we use
$Y_i(h)$, $B_i(h)$ and $Z_i(h)=B_i(h)-Y_i(h)\ge0$ as in Section~\ref{sec:fixed}; at a history ending at $s$,
$p_i(h)$ is the honest probability that $i$ plays $Q$ and $\bar p(h)=\max_ip_i(h)$ (written $m(h)$ in Section~\ref{sec:fixed};
here $m$ is the native). A date at $s$ at which at least two players
play $Q$ is a \emph{joint date}.

\begin{lemma}[budgets in $G_{\rm w}$]\label{wg:lem-example-budget}
For every profile and every live history $h$: $B_i(h)\ge m_i(\text{state of }h)$; if $h$ ends at $s$,
$B_i(h)\ge16+p_{i+1}(h)-2p_{i-1}(h)$; and $\sum_jY_j(h)\le48$. If $\sigma$ is an ordinary $\eta$-equilibrium from $s$, then
the expected number of joint dates is at most $3\eta$ and the probability that play is never absorbed is at most $\eta/16$.
\end{lemma}

\begin{proof}
The first bound is Lemma~\ref{wg:lem-example-natives} applied from $h$. For the second, let $i$ play $Q$ at $h$ and then the
strategy of Lemma~\ref{wg:lem-example-natives}: with the values of its proof the expected value of the date is
$16(1-p_+)(1-p_-)+17p_+(1-p_-)+14p_-(1-p_+)+15p_+p_-=16+p_+-2p_-$, where $p_\pm=p_{i\pm1}(h)$, and the continuation from $t$
loses at most $2\delta$; let $\delta\to0$. Every terminal payoff vector sums to at most $48$. Let $\Sigma_t$ be $48$ while
play is live at date $t$ and the sum of the terminal payoffs after absorption. Under honest play its expected change at a
date at $s$ is $-\Pp(\text{pair})-3\Pp(\text{three }Q)$, at most minus the probability of a joint date, and it is $0$ at a
date at $t$ (both outcomes have sum $48$). Hence $48-\E[\text{number of joint dates}]-48\,\Pp(\text{never absorbed})\ge
\sum_jY_j(s)\ge3(16-\eta)$, using $Y_j(s)\ge B_j(s)-\eta\ge16-\eta$.
\end{proof}

\begin{lemma}[good histories in $G_{\rm w}$]\label{wg:lem-example-good}
Let $\sigma\in\Sh$ be an ordinary $\eta$-equilibrium from $s$ and $K\ge1$. Call a history \emph{bad} if at it or at one
of its prefixes $Z_i>K\eta$ for some player $i$, and \emph{good} otherwise. The honest probability of reaching a bad
history is at most $3/K$. At every history $h$ ending at $s$ with $Z_i(h)\le K\eta$ for all $i$:
(a) $16-K\eta\le Y_i(h)\le16+2K\eta$; (b) $p_{i+1}(h)-2p_{i-1}(h)\le3K\eta$; (c) $\bar p(h)\le4\min_ip_i(h)+9K\eta$;
(d) if $\bar p(h)\ge18K\eta$, then $\min_ip_i(h)\ge\bar p(h)/8$ and $h$ is a joint date with probability at least $\bar p(h)^2/8$.
Moreover $\sum\Pp(h)\bar p(h)^2\le24\eta$, the sum running over the good histories $h$ ending at $s$ with $\bar p(h)\ge18K\eta$.
\end{lemma}

\begin{proof}
For a player $i$ let $F_i$ be the first history on the play with $Z_i>K\eta$. Let $i$ follow $\sigma_i$ until $F_i$ and,
from $F_i$ on, a strategy whose conditional payoff is within $\zeta$ of $B_i(F_i)$ (there are countably many histories,
so these choices can be combined). The gain of this deviation is at least $(K\eta-\zeta)\Pp(F_i\text{ is reached})$ and
at most $\eta$; letting $\zeta\to0$ gives $\Pp(F_i\text{ is reached})\le1/K$, and the union over $i$ gives $3/K$. Let
$h$ end at $s$ with $Z_i(h)\le K\eta$ for all $i$. (a) By Lemma~\ref{wg:lem-example-budget}, $Y_i(h)\ge B_i(h)-K\eta\ge
16-K\eta$, and $Y_i(h)\le48-\sum_{j\ne i}Y_j(h)\le16+2K\eta$. (b) By Lemma~\ref{wg:lem-example-budget},
$16+p_{i+1}-2p_{i-1}\le B_i(h)\le Y_i(h)+K\eta\le16+3K\eta$. (c) By (b), $p_{i+1}\le2p_{i-1}+3K\eta$ for every $i$;
applying this twice along the cycle gives $p_x\le4p_z+9K\eta$ for any two players $x,z$. (d) If $\bar p\ge18K\eta$, (c) gives
$\min_ip_i\ge(\bar p-9K\eta)/4\ge \bar p/8$, and a player with $p_x=\bar p$ and a second player both play $Q$ with probability at least
$\bar p\cdot \bar p/8$. For the last claim, by (d) the sum of $\Pp(h)\bar p(h)^2/8$ over these histories is at most the expected number
of joint dates, which is at most $3\eta$ by Lemma~\ref{wg:lem-example-budget}.
\end{proof}

\begin{lemma}[delay in $G_{\rm w}$]\label{wg:lem-example-delay}
Let $K=128$, $A_0=54K$, $B_0=3\sqrt{24}$, and $c_2>0$ with $A_0c_2+B_0\sqrt{c_2}\le\frac14$. For every $\eta\in(0,\frac1{60}]$ and every
$\sigma\in\Sh$ that is an ordinary $\eta$-equilibrium from $s$ (at any date), with $T=\lfloor c_2/\eta\rfloor$,
$\Pp_\sigma(\tau\le T)\le\frac13$ and $\Pp_\sigma(T<\tau<\infty)\ge\frac12$.
\end{lemma}

\begin{proof}
If no joint date occurs, play never reaches $t$, and every absorption is a singleton $Q$ at $s$. So $\tau\le T$ requires a
joint date (probability at most $3\eta$), a bad history (at most $3/K$), or a singleton at a good history ending at $s$ at a
date $t\le T-1$. At a good $h$ ending at $s$ a singleton occurs with probability at most $\sum_ip_i(h)\le3\bar p(h)$. Let $\mathcal H$ be
the set of good histories ending at $s$ at dates $t\le T-1$; on each play at most one of them has a given date, so
$\sum_{h\in\mathcal H}\Pp(h)\le T$. Splitting at $\bar p=18K\eta$ and applying the Cauchy--Schwarz inequality and
Lemma~\ref{wg:lem-example-good} to the second part, the expected number of these singletons is at most
\begin{align*}
&3\cdot18K\eta\,T+3\Bigl(\sum_{h\in\mathcal H,\ \bar p(h)\ge18K\eta}\Pp(h)\Bigr)^{1/2}\Bigl(\sum_{h\in\mathcal H,\ \bar p(h)\ge18K\eta}\Pp(h)\bar p(h)^2\Bigr)^{1/2}\\
&\qquad\le A_0\eta T+3\sqrt T\sqrt{24\eta}=A_0\eta T+B_0\sqrt{\eta T},
\end{align*}
which is at most $A_0c_2+B_0\sqrt{c_2}\le\frac14$, since $\eta T\le c_2$. Since $3\eta\le\frac1{20}$ and
$3/128<\frac1{40}$, $\Pp(\tau\le T)\le\frac13$; with $\Pp(\text{never absorbed})\le\eta/16$,
$\Pp(T<\tau<\infty)\ge\frac12$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{wg:prop-example}(c)]
\emph{From $s$.} Let $\sigma\in\Sh$ have $R_n(\sigma)\le\varepsilon$ for all $n\ge N$, put $N'=\max(N,100)$, and let
$\varepsilon\le\varepsilon_1$, where $\varepsilon_1\le1/3600$ and $40\varepsilon_1\le\frac1{60}$. By
Lemma~\ref{sep:lem-identity}, $\sigma$ is an ordinary $\varepsilon$-equilibrium.

\emph{Step 0.} The deviation ``always $Q$'' is absorbed at every date with probability at least $\frac12$, with payoff at
least $13$, so $\E\tau\le2$ and its horizon-$N'$ average is at least $13(1-2/N')\ge12.74$. Hence $\gamma^i_{N'}(\sigma)\ge
12.7$, and since payoffs are at most $18$, $\Pp(\tau<N')\ge0.7$. If no joint date occurs, every absorption is a singleton
$Q$ at $s$; so some player $i$ is absorbed by its own singleton $Q$ at a date before $N'$ with probability at least
$(0.7-3\varepsilon)/3\ge\frac15$. Fix this $i$.

\emph{Step 1.} We take $C=40$. For a live history $h$, a player $j$ and a label $a$ of $j$, let $S^a_j(h)$ be the
expectation of $B_j$ at the next history (the realized terminal payoff if play is absorbed) when $j$ plays $a$ at $h$
and the peers follow $\sigma$. Combining countably many near-optimal continuations gives $B_j(h)=\max_aS^a_j(h)$, so the
honest one-date residual $\varrho_j(h)=B_j(h)-\E_hB_j(h')=\sum_ap^a_j(h)\bigl(B_j(h)-S^a_j(h)\bigr)$, where $p^a_j(h)$ is
the honest probability of $a$, is nonnegative. Thus $B_j$ is a supermartingale and $Y_j$ a martingale under honest play,
and $Z_j=B_j-Y_j$ is a nonnegative supermartingale with $Z_j$ at the root at most $\varepsilon$. Telescoping up to any
date $T$ and using $\E B_j(h_T)\ge\E Y_j(h_T)=Y_j(\text{root})$ gives $\E\sum_{t<T}\varrho_j(h_t)\le\varepsilon$. By the
maximal inequality for nonnegative supermartingales, the honest probability that some $Z_j$ ever exceeds $C\varepsilon$
is at most $3/C$; and since $\varrho_i(h)\ge p^Q_i(h)\bigl(B_i(h)-S^Q_i(h)\bigr)$, the expected number of dates at which
$i$ plays $Q$ at a history with $S^Q_i(h)<B_i(h)-C\varepsilon$ is at most $1/C$. Let $q(h)$ be the probability that at least one peer of $i$
plays $Q$ at $h$. The expected number of dates at which $i$ plays $Q$ at a history with $q(h)>\sqrt\varepsilon$ is at most
$\varepsilon^{-1/2}\sum_h\Pp(h)p_i(h)q(h)\le\varepsilon^{-1/2}\cdot3\varepsilon=3\sqrt\varepsilon$, since $p_i(h)q(h)$ is
the probability that $h$ is a joint date in which $i$ plays $Q$.

\emph{Step 2 (trigger).} A \emph{trigger} is a history $h$ ending at $s$ at a date before $N'$ with $Z_j(h)\le C\varepsilon$
for all $j$, $S^Q_i(h)\ge B_i(h)-C\varepsilon$ and $q(h)\le\sqrt\varepsilon$. By Steps~0 and~1 the honest probability
$\pi$ of reaching a trigger is at least $\frac15-\frac4C-3\sqrt\varepsilon\ge\frac1{20}$. The deviation of $i$ follows
$\sigma_i$ until the first trigger, plays $Q$ there, and then plays $W$. At a trigger both peers play $Q$ with probability
$p_{i+1}p_{i-1}\le q(h)^2\le\varepsilon$; otherwise $Q$ is absorbed at that date. Let $A(h)$ be the expected terminal
payoff of $i$ from absorption at the trigger date. Since the move to $t$ has probability at most $\varepsilon/2$ and
$B_i\le18$, $A(h)\ge S^Q_i(h)-9\varepsilon\ge Y_i(h)-(C+9)\varepsilon$.

\emph{Step 3 (one horizon).} Use the horizon $2N'$, and let $\mu=2N'-v\in[N'+1,2N']$ be the number of rounds left at a trigger
at date $v$. Over them the deviation receives at least $A(h)(\mu-1)$, and honest play receives
$\mu Y_i(h)-\E_h[X_i\min(\tau_h,\mu)]$, where $\tau_h$ counts unpaid rounds from $h$. Before the trigger the plays coincide.
So
\[
2N'\varepsilon\ \ge\ \E\Bigl[\one_{\rm trig}\bigl(\E_h[X_i\min(\tau_h,\mu)]-(C+9)\varepsilon\cdot2N'-18\bigr)\Bigr],
\]
and $\E[\one_{\rm trig}\E_h[X_i\min(\tau_h,\mu)]]\le100\varepsilon N'+18$.

\emph{Step 4.} At a trigger all $Z_j(h)\le C\varepsilon$, so the continuation of $\sigma$ is an ordinary
$C\varepsilon$-equilibrium from $s$ and lies in $\Sh$. By Lemma~\ref{wg:lem-example-delay} with $\eta=C\varepsilon$, it is
absorbed after more than $T_*=\lfloor c_2/(C\varepsilon)\rfloor$ rounds with probability at least $\frac12$, with $X_i\ge13$.
Since $\mu>N'$, $\E_h[X_i\min(\tau_h,\mu)]\ge6.5\min(T_*,N')$, and with $\pi\ge\frac1{20}$,
$0.325\min(T_*,N')\le100\varepsilon N'+18$. If $N'\le T_*$ this gives $0.225N'\le18$, impossible for $N'\ge100$. Hence
$N'>T_*$ and $N'\ge(0.325\,T_*-18)/(100\varepsilon)$, which is at least $c_1\varepsilon^{-2}$ for small $\varepsilon$,
with $c_1>0$ depending on $c_2$ only; for small $\varepsilon$ this exceeds $100$, so $N\ge c_1\varepsilon^{-2}$.

\emph{From $t$.} Let $\sigma\in\Sh$ have $R_n(t;\sigma)\le\varepsilon$ for all $n\ge N$. At date $0$ the eight rows have
total probability $1$, so some row has probability at least $\frac18$, and the public history $h_1$ consisting of this row
and the move to $s$ has probability at least $\frac1{16}$. A deviation of $i$ that changes nothing before $h_1$ and plays
any strategy after $h_1$ gains, at horizon $n+1$, exactly $\Pp(h_1)\frac n{n+1}$ times its gain at horizon $n$ in the
continuation of $\sigma$ after $h_1$, viewed as a profile from $s$ (the round of date $0$ is unpaid, and
$(1-(1+\tau')/(n+1))^+=\frac n{n+1}(1-\tau'/n)^+$). So the continuation, a profile of $\Sh$, has regret at most
$32\varepsilon$ at every horizon $n\ge\max(1,N-1)$ from $s$, and the bound from $s$ at tolerance $32\varepsilon$ gives
$N\ge c_1(32\varepsilon)^{-2}$ for small $\varepsilon$. Explicitly: $T_*\ge c_2/(40\varepsilon)-1$ gives
$N'\ge13c_2/(160000\,\varepsilon^2)-0.18325/\varepsilon$, so $c_1=13c_2/320000$ serves for
$\varepsilon\le\varepsilon_2=\min\{1/3600,\ 13c_2/58640,\ (c_1/200)^{1/2}\}$, where $c_1\varepsilon^{-2}\ge200$ gives
$N'>100$ and hence $N'=N$; part~(c) holds with the constant $c_1/1024$ and with $\varepsilon_0=\varepsilon_2/32$, from
both initial states. Lemma~\ref{sep:lem-kuhn} extends both bounds to profiles with
private seeds and private memory.
\end{proof}

\section{Certified intervals for the least regret from a given horizon}\label{fc:app}

This appendix concerns one fixed game, one initial live state $u$ and one horizon $N$, and the least number
$\rho(u;N)$ such that some independent profile has regret at most $\rho(u;N)$ at every horizon $n\ge N$. We show that
for rational data $\rho(u;N)$ can be enclosed in intervals with rational end points of any prescribed width, each end
point established by a finite exact computation: a lower end point by real quantifier elimination over finitely many
horizons, and an upper end point by a finite public controller with rational rows whose regret is bounded at
\emph{every} horizon $n\ge N$, with the same $N$. The games of this appendix are wider than those of
Section~\ref{sec:model}: any finite numbers of players, live states and labels, and terminal payoffs of either sign.
The limits are these. The intervals have any prescribed width, but the procedure does not decide whether $\rho(u;N)$
equals a given number. No bound is given on the number of horizons, on the number of modes, on the length of the
computation or on its running time, and the procedure is not an efficient algorithm. Nothing is said about how
$\rho(u;N)$ depends on $N$ or on a tolerance: there is no horizon bound here, and in particular no polynomial horizon
theorem for signed payoffs. No result of the other sections rests on this appendix; in particular none of the lower
bounds of the paper does, and none of Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C} is extended by it to signed
payoffs or to larger games.

Three tools of the proof, the punishment of one player by independent opponents with a finite public controller
(Lemma~\ref{fc:lem-punish}), the attribution of a rare public history to a deviator (Lemma~\ref{fc:lem-attr}), and
continuations that never absorb, built from limits of prescribed products (Lemmas~\ref{fc:lem-limit}
and~\ref{fc:lem-rest}), as well as the evaluation of a finite public controller by absorbing Markov chains and the
passage to rational rows with the same supports (Lemma~\ref{fc:lem-eval}(a),(e)), together with the set of states from
which play can be kept live forever and the ranks used in the proof of Lemma~\ref{fc:lem-eval}(b), are taken from the
paper of \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}), where they serve to approximate eventual payoffs and best-response values of
a given profile. We include proofs in the form needed here, except for the punishment and the attribution, for which we
refer to that paper. The attribution goes back to \hyperlink{cite.alon2024}{Alon et~al.} (\hyperlink{cite.alon2024}{2024}); the rule of \hyperlink{cite.atashbar2026deviator}{Atashbar} (\hyperlink{cite.atashbar2026deviator}{2026f}), which
splits a likelihood ratio into one account per player, also gives Lemma~\ref{fc:lem-attr}. What is added
here is the passage from eventual best-response values to the regret at every horizon $n\ge N$ with $N$ fixed: the
lower family of Proposition~\ref{fc:prop-lower}, the bound on the time spent at states of negative value
(Lemma~\ref{fc:lem-eval}(b),(c)), and a construction whose continuations are chosen before the switching date
(Theorem~\ref{fc:thm}).

\subsection{The games of this appendix}\label{fc:sec-model}

A game has a finite set $I$ of players, a finite set $\mathcal L$ of live states and, at each $u\in\mathcal L$, finite
sets $A_j(u)$ of labels; rows, products, the absorption probability $e(u,a)$, the mean terminal vector $R(u,a)$ (when
$e(u,a)>0$) and the transition probabilities $P(w\mid u,a)$, with $\sum_wP(w\mid u,a)+e(u,a)=1$, are as in
Section~\ref{sep:sec-games}, except that $R(u,a)\in[-1,1]^I$. As there, a lottery of terminal vectors is replaced by
its mean, so the terminal vector $X$ after absorption by the row $a$ at $u$ is $R(u,a)$. Payoffs are zero before absorption and on plays that are
never absorbed; after absorption with terminal vector $X$, the vector $X$ is paid in every later round. Observation,
public histories, behavioral strategies, profiles of $\Sh$, finite public controllers and unilateral deviations are as
in Sections~\ref{sep:sec-games} and~\ref{sep:sec-strategies}; $\tau$, $\gamma^i_n(u;\sigma)$, $\gamma^i(u;\sigma)$ and
the horizon-$n$ regret $R_n(u;\sigma)$ are as in Section~\ref{sep:sec-payoffs} and Definition~\ref{sep:def-regret}. The
payoff of round $t$ (played at date $t$) is $X_i\one\{\tau\le t\}$, so that
$n\gamma^i_n(u;\sigma)=\sum_{t<n}\E_\sigma[X_i\one\{\tau\le t\}]$. The identity of Lemma~\ref{sep:lem-identity},
$n(\gamma^i-\gamma^i_n)=\E_\sigma[X_i\min(n,\tau)]$, holds for every sign of the payoffs (its proof uses the sign only
for the inequality $\ge0$); the inequality fails for signed payoffs (Example~\ref{fc:ex}). The proof of
Lemma~\ref{sep:lem-kuhn} uses only that every player observes all realized labels and states, so it applies to these
games: private seeds add nothing, and every strategy of a deviator may be replaced by a behavioral strategy of the
public history. Every game of the class of Theorem~\ref{thm:A} is a game of this appendix, and so is $G_k$ after
division of its payoffs by $17$ (Section~\ref{sep:sec-payoffs}, paragraph ``Scale'').

\begin{definition}\label{fc:def-rho}
For a live state $u$ and integers $H\ge N\ge1$ let
\[
 \rho(u;N)=\inf_{\sigma\in\Sh}\ \sup_{n\ge N}R_n(u;\sigma),\qquad
 \rho_H(u;N)=\inf_{\sigma\in\Sh}\ \max_{N\le n\le H}R_n(u;\sigma).
\]
\end{definition}

For a live public history $h$ let $s(h)$ be its current live state; $h_t$ is the public history up to date $t$ and
$w_t=s(h_t)$ the live state at date $t$ (while play is live). For a
profile $\sigma\in\Sh$, a player $i$ and a live public history $h$, let $Y_i(h)$ be the honest conditional
eventual payoff of $i$ after $h$ and $B_i(h)$ the supremum of the conditional eventual payoff of $i$ after $h$ over all
strategies of $i$ from $h$ on, the peers following $\sigma$, as in Section~\ref{sec:fixed}; after absorption both equal
the realized $X_i$. For a player $i$ and a live state $w$, the \emph{independent min-max value}
\[
 v_i(w)=\inf_{\sigma_{-i}}\ \sup_{\sigma'_i}\ \E^w_{\sigma'_i,\sigma_{-i}}\bigl[X_i\one\{\tau<\infty\}\bigr]
\]
is the infimum over profiles of the players other than $i$ (independent behavioral strategies of the public history, in
the game started at $w$) of the best eventual payoff of $i$. For the games of the class of Theorem~\ref{thm:A}, $v_i$
equals the native $m_i$: by Lemma~\ref{poly:lem-natives} the stationary products named there hold $i$ to $m_i$, so
$v_i\le m_i$; and $v_i$ is a nonnegative solution of $v_i\ge T_iv_i$ with the operator $T_i$ of that lemma (shown after
Lemma~\ref{fc:lem-punish}), hence $v_i\ge\lim_kT_i^k0=m_i$ by monotonicity of $T_i$.

Let $\hat\sigma$ be a finite public controller with modes $K$. Its \emph{augmented states} are the pairs $z=(w,k)$ of a
live state and a mode; $Z=\mathcal L\times K$. For a player $i$, the \emph{decision problem of $i$ against
$\hat\sigma$} is the Markov decision problem on $Z$ in which, at $z=(w,k)$, player $i$ chooses a label $a_i$, the
others draw their labels from their rows of $\hat\sigma$ at $(w,k)$, and the next augmented state follows the kernel
and the update map of $\hat\sigma$. Write $\hat P_i(z'\mid z,a_i)$ and $\hat e_i(z,a_i)$ for its transition and
absorption probabilities, $\hat g_i(z,a_i)$ for the expected terminal payoff of $i$ from absorption at that date, and
$q_i(\hat\sigma)$ for the least positive number among all $\hat P_i(z'\mid z,a_i)$ and $\hat e_i(z,a_i)$. Let
$b_i(z)$ be the supremum, over all strategies of $i$, of the eventual payoff of $i$ when play starts at $z$, and
$Y_i(z)$ the honest eventual payoff from $z$. With $z_0$ the initial augmented state put
\[
 \Delta(\hat\sigma)=\max_i\bigl(b_i(z_0)-Y_i(z_0)\bigr),\qquad
 c(\hat\sigma)=\max_i|Z|\,q_i(\hat\sigma)^{-|Z|}+\max_i\E_{\hat\sigma}\bigl[|X_i|\,\tau\,;\,\tau<\infty\bigr].
\]

\subsection{Statements}\label{fc:sec-statements}

\begin{proposition}[lower end points]\label{fc:prop-lower}
Let $u$ be a live state and $N\ge1$.
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item For every $H\ge N$ the infimum defining $\rho_H(u;N)$ is a minimum over the finite product of simplices of the
rows at public histories of length less than $H$; $\rho_H(u;N)$ is nondecreasing in $H$ and $\rho_H(u;N)\le\rho(u;N)$.
\item $\rho(u;N)=\lim_{H\to\infty}\rho_H(u;N)$, and the infimum defining $\rho(u;N)$ is attained by some $\sigma\in\Sh$.
\item If the data $e$, $R$, $P$ are rational, then for every $H$ and every rational $a$ the inequality
$\rho_H(u;N)>a$ is decided by a finite computation (real quantifier elimination), and $\rho_H(u;N)$ is a real algebraic
number.
\item For every $\varepsilon\ge0$, some $\sigma\in\Sh$ has $R_n(u;\sigma)\le\varepsilon$ at every $n\ge N$ if and only if
$\rho(u;N)\le\varepsilon$. In particular $\Nh(u;\varepsilon)=\min\{N\ge1:\rho(u;N)\le\varepsilon\}$ for the games of
Section~\ref{sec:model}.
\end{enumerate}
\end{proposition}

\begin{lemma}[finite public controllers]\label{fc:lem-eval}
Let $\hat\sigma$ be a finite public controller, started at $u$ in its initial mode, and $i$ a player.
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item There is a map $d$ from $Z$ to labels of $i$ such that playing $d(z)$ at the current augmented state $z$ attains
$b_i(z)$ from every $z$. For every such map the eventual payoffs are the solution of a linear system: they vanish at the
augmented states from which absorption cannot be reached, and on the others they solve $(\mathrm{Id}-\Theta)y=r$ with an
invertible matrix $\mathrm{Id}-\Theta$. The same holds for $Y_i$ and for $\E_{\hat\sigma}[|X_i|\tau;\tau<\infty]$.
\item (Occupation bound.) From every augmented state and under every strategy of $i$, the expected number of dates at which play is live at an augmented
state $z$ with $b_i(z)<0$ is at most $|Z|\,q_i(\hat\sigma)^{-|Z|}$.
\item For every $n\ge1$ and every strategy $\sigma'_i$ of $i$,
\[
 \gamma^i_n(u;\sigma'_i,\hat\sigma_{-i})\le b_i(z_0)+\frac{|Z|\,q_i(\hat\sigma)^{-|Z|}}n,\qquad
 \gamma^i_n(u;\hat\sigma)\ge Y_i(z_0)-\frac{\E_{\hat\sigma}[|X_i|\tau;\tau<\infty]}n,
\]
and hence $R_n(u;\hat\sigma)\le\Delta(\hat\sigma)+c(\hat\sigma)/n$.
\item $R_n(u;\hat\sigma)\to\Delta(\hat\sigma)$ as $n\to\infty$. For $T\ge N$ put
\[
 \mathrm{cert}_T(\hat\sigma)=\max\Bigl\{\max_{N\le n\le T}R_n(u;\hat\sigma),\ \Delta(\hat\sigma)+\frac{c(\hat\sigma)}T\Bigr\}.
\]
Then $\sup_{n\ge N}R_n(u;\hat\sigma)\le\mathrm{cert}_T(\hat\sigma)$ for every $T\ge N$, and
$\mathrm{cert}_T(\hat\sigma)\to\sup_{n\ge N}R_n(u;\hat\sigma)$ as $T\to\infty$. If the data and the rows are rational,
every quantity in $\mathrm{cert}_T(\hat\sigma)$ is a rational number computed by finitely many exact operations.
\item If the rows of $\hat\sigma$ are changed without changing their supports (modes, initial mode and update map kept),
then for each fixed $T$ the number $\mathrm{cert}_T$ changes continuously.
\end{enumerate}
If all terminal payoffs are nonnegative, then $b_i\ge0$, the set in (b) is empty, and the first term of $c(\hat\sigma)$
may be omitted; this is Lemma~\ref{sep:lem-identity}.
\end{lemma}

\begin{theorem}[upper end points at the same horizon]\label{fc:thm}
Let $u$ be a live state, $N\ge1$ and $\eta>0$. There is a finite public controller $\hat\sigma$ with
\[
 \sup_{n\ge N}R_n(u;\hat\sigma)\le\rho(u;N)+\eta .
\]
If the data $e$, $R$, $P$ are rational, $\hat\sigma$ can be chosen with rational rows and a $T\ge N$ such that
$\mathrm{cert}_T(\hat\sigma)<\rho(u;N)+\eta$.
\end{theorem}

\begin{corollary}[certified intervals]\label{fc:cor}
Suppose that the data $e$, $R$, $P$ are rational. There is a procedure that, given a live state $u$, an integer
$N\ge1$ and a rational $\omega>0$, stops after finitely many exact operations and returns rationals $\ell\le\bar\ell$ with
$\bar\ell-\ell<\omega$ and $\ell<\rho(u;N)<\bar\ell$. In particular each of the inequalities $\rho(u;N)>a$ and $\rho(u;N)<a$, for
rational $a$, is confirmed by a finite computation whenever it holds; for the games of Section~\ref{sec:model} with
rational data and rational $\varepsilon$, so is $\Nh(u;\varepsilon)>N$ whenever $\rho(u;N)>\varepsilon$, and
$\Nh(u;\varepsilon)\le N$ whenever $\rho(u;N)<\varepsilon$.
\end{corollary}

\begin{remark}[what is not claimed]\label{fc:rem-limits}
The procedure of Corollary~\ref{fc:cor} returns intervals of any prescribed width; it does not decide whether
$\rho(u;N)=a$, nor whether $\Nh(u;\varepsilon)\le N$ when $\rho(u;N)=\varepsilon$. No bound is given on the $H$ of
Proposition~\ref{fc:prop-lower}, on the number of modes of the controller of Theorem~\ref{fc:thm}, on the $T$ of
Lemma~\ref{fc:lem-eval}(d) or on the running time; quantifier elimination is used only as a finite exact method, and
the number of its variables can grow exponentially with $H$. The appendix gives no bound on $\Nh(u;\varepsilon)$ in terms
of $\varepsilon$, no polynomial horizon theorem for signed payoffs or for games outside Section~\ref{sec:model}, and
none of the constants $C$, $D$, $c_k$, $C_k$, $C_G$ of the paper. Correlated profiles are not considered. No program
of Section~\ref{sec:code} carries out the procedure.
\end{remark}

\begin{remark}[how loose the occupation constant can be]\label{fc:rem-loose}
The constant $|Z|\,q_i(\hat\sigma)^{-|Z|}$ of Lemma~\ref{fc:lem-eval}(b) grows exponentially with the number of
augmented states and is in general far from the true occupation. It is attained in Example~\ref{fc:ex}, but adding to
that controller modes that are never reached multiplies $|Z|$ without changing any payoff, so the constant can exceed
the true occupation by any factor. Since $\mathrm{cert}_T$ approaches the worst regret only at the rate
$c(\hat\sigma)/T$, a very large $T$ may be needed before the upper end point is close to the regret of the controller.
\end{remark}

\begin{remark}[where the sign of the payoffs enters]\label{fc:rem-sign}
With signed payoffs a deviator can delay a negative payoff and gain at finite horizons (Example~\ref{fc:ex}); this is
controlled by the occupation bound of Lemma~\ref{fc:lem-eval}(b), and the honest side by the moment
$\E[|X_i|\tau;\tau<\infty]$. At states where its min-max value is below $-\xi/2$, a player is punished by blocks of a
history-dependent profile (in the proof of the lemma of \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}) cited for
Lemma~\ref{fc:lem-punish}); in the class of Theorem~\ref{thm:A} the stationary products of
Lemma~\ref{poly:lem-natives} suffice. The continuations that never absorb use only that such plays pay zero.
\end{remark}

\begin{example}\label{fc:ex}
(a) One live state $w$ at which every player has a single label; the row is absorbed with probability $1/2$ with
terminal payoff $-1$ to player $1$, and otherwise holds. Play is absorbed with probability one, so $b_1=Y_1=-1$. Play is
live at date $t$ with probability $2^{-t}$, so the round at date $t$ pays $-(1-2^{-t})$ and
\[
 \gamma^1_n=-\frac1n\sum_{t=0}^{n-1}\bigl(1-2^{-t}\bigr)=-1+\frac{2(1-2^{-n})}n>-1=\gamma^1
\]
for every $n$, so the inequality of Lemma~\ref{sep:lem-identity} fails. The expected number of live dates is
$\sum_t2^{-t}=2=|Z|\,q^{-|Z|}$ with $|Z|=1$ and $q=1/2$: the occupation bound is attained.

(b) As in (a), but player $1$ has two labels, absorbed with probabilities $1/3$ and $2/3$ (terminal payoff $-1$ to
player $1$ in both cases). Then $b_1=-1$, $q_1=1/3$, $|Z|=1$. Let $V_k$ be the best total payoff of player $1$ over $k$
rounds; $V_0=0$ and $V_k=\max_p[(1-p)V_{k-1}-p(k-1)]$ over $p\in\{1/3,2/3\}$. The difference of the two terms is
$(V_{k-1}+k-1)/3\ge0$, because $V_{k-1}\ge-(k-2)^+$; so the label with probability $1/3$ is optimal at every horizon,
and $V_n=-\sum_{t<n}(1-(2/3)^t)$. Hence the best average over $n$ rounds is $-1+3(1-(2/3)^n)/n$: it exceeds $b_1$ at
every $n$, by less than $|Z|q_1^{-|Z|}/n=3/n$, and $n$ times the excess tends to $3$.
\end{example}

\subsection{Proof of Proposition~\ref{fc:prop-lower}}\label{fc:sec-lower}

(a) Fix $n$ and $\sigma\in\Sh$. The first $n$ rounds use only the rows at public histories of length less than $n$, so
$\gamma^i_n(u;\sigma)$ is a polynomial in these finitely many rows. By the remark on Lemma~\ref{sep:lem-kuhn} above, the
supremum over strategies of $i$ may be taken over behavioral strategies of $i$; for these, $\gamma^i_n(u;\sigma'_i,
\sigma_{-i})$ is affine in the row of $i$ at each public history of length less than $n$ separately, so its supremum is
attained by a pure strategy, that is, by a choice of one label at each such history. There are finitely many pure
strategies, so $R_n(u;\sigma)$ is the maximum over $i$ and over pure strategies of $i$ of finitely many polynomials in
the rows of $\sigma$ at histories of length less than $n$; it is continuous. There are finitely many public histories of
length less than $H$, so $F_H(\sigma)=\max_{N\le n\le H}R_n(u;\sigma)$ is a continuous function on a finite product of
simplices, and its infimum is a minimum. $F_{H+1}\ge F_H$ gives monotonicity, and $\sup_{n\ge N}R_n\ge F_H$ gives
$\rho_H(u;N)\le\rho(u;N)$.

(b) Let $\bar\rho=\lim_H\rho_H(u;N)\le\rho(u;N)$. Consider the product $\mathcal S$ of the simplices of rows at all public
histories, with the product topology; it is compact, since there are countably many histories. For $H\ge N$ the set
$\Phi_H=\{\sigma\in\mathcal S:F_H(\sigma)\le\bar\rho\}$ is closed, because $F_H$ depends continuously on finitely many
coordinates, and it is nonempty, because a minimizer of $F_H$ has $F_H=\rho_H(u;N)\le\bar\rho$. Since $F_{H+1}\ge F_H$,
$\Phi_{H+1}\subseteq\Phi_H$. By compactness the intersection of all $\Phi_H$ contains some $\sigma^*$. Then
$R_n(u;\sigma^*)\le\bar\rho$ for every $n\ge N$, so $\rho(u;N)\le\bar\rho$; hence $\rho(u;N)=\bar\rho$ and $\sigma^*$
attains the infimum.

(c) With rational data, every polynomial in (a) has rational coefficients. The inequality $\rho_H(u;N)>a$ holds if and
only if, for every point of the finite product of simplices, some $n\in\{N,\dots,H\}$, some player and some pure
strategy of that player give a gain larger than $a$. This is a first-order sentence over the real numbers with rational
coefficients, and its truth is decided by quantifier elimination (\hyperlink{cite.bcr1998}{Bochnak et~al.}, \hyperlink{cite.bcr1998}{1998}). The set of $y$ with
$y=\rho_H(u;N)$ is defined by such a formula, so it is a semialgebraic subset of $\R$ defined over the rationals with one
point, which is a real algebraic number.

(d) If $\rho(u;N)\le\varepsilon$, the profile $\sigma^*$ of (b) has regret at most $\varepsilon$ at every $n\ge N$; the
converse is the definition of $\rho$. For the games of Section~\ref{sec:model}, $\Nh(u;\varepsilon)$ is the least $N$
for which such a profile exists. \qed

\subsection{Proof of Lemma~\ref{fc:lem-eval}}\label{fc:sec-eval}

Throughout, $\hat\sigma$ and $i$ are fixed, and by Lemma~\ref{sep:lem-kuhn} strategies of $i$ are behavioral. After a
public history $h$, the rows of the others depend only on the augmented state $z(h)$, so the conditional law of the
rest of the play given $h$ depends on $h$ only through $z(h)$ and the continuation of the strategy of $i$.

\emph{Bellman inequality.} For every $z$ and label $a_i$,
\begin{equation}\label{fc:eq-bellman}
 b_i(z)\ \ge\ \hat g_i(z,a_i)+\sum_{z'}\hat P_i(z'\mid z,a_i)\,b_i(z'):
\end{equation}
let $i$ play $a_i$ and then, at each of the finitely many next augmented states $z'$, a strategy with eventual payoff at
least $b_i(z')-\iota$; $\iota>0$ is arbitrary. Let $z_t$ be the augmented state at date $t$ (while play is live).
Consequently, under every strategy of $i$ the process
$S_t=X_i\one\{\tau\le t\}+b_i(z_t)\one\{\tau>t\}$ is a supermartingale: on $\{\tau\le t\}$, $S_{t+1}=S_t$; on
$\{\tau>t\}$, given the history up to date $t$, the label of $i$ is drawn independently of the current labels of the
others, and averaging \eqref{fc:eq-bellman} over it gives $\E[S_{t+1}\mid\text{history}]\le S_t$.

(a) For $0<\beta<1$ consider the payoff $\beta^{\tau-1}X_i\one\{\tau<\infty\}$. Its best value $W_\beta$ is the fixed
point of the contraction $w\mapsto\max_{a_i}[\hat g_i(\cdot,a_i)+\beta\sum_{z'}\hat P_i(z'\mid\cdot,a_i)w(z')]$, and a
map $d_\beta$ choosing a maximizing label at every $z$ attains it from every $z$ (\hyperlink{cite.puterman1994}{Puterman}, \hyperlink{cite.puterman1994}{1994}). There are
finitely many maps, so one map $d$ equals $d_\beta$ along a sequence $\beta\uparrow1$. For every strategy $\pi$ of $i$
and every $z$, the discounted payoff of $\pi$ is at most that of $d$ along this sequence, and both converge to the
eventual payoffs by bounded convergence (the payoffs lie in $[-1,1]$ and $\beta^{\tau-1}\to1$ on $\{\tau<\infty\}$).
Hence $d$ attains $b_i(z)$ from every $z$; this holds for every sign of the payoffs. Fix a map $d$ and consider the
Markov chain on $Z$ and absorption that it induces with the rows of $\hat\sigma$. From an augmented state from which
absorption cannot be reached, play is never absorbed and the eventual payoff is $0$. From each of the other states there
is a path of positive probability to absorption of length at most $|Z|$ that avoids the first kind, so the chain
restricted to these states, with matrix $\Theta$, leaves them within $|Z|$ steps with probability bounded away from
zero; the spectral radius of $\Theta$ is less than one, $\mathrm{Id}-\Theta$ is invertible, and the eventual payoffs
solve $(\mathrm{Id}-\Theta)y=r$, with $r(z)=\hat g_i(z,d(z))$. The same argument applies to the honest chain, which
gives $Y_i$, and to the honest chain with $|X_i|$ in place of $X_i$, which gives $g(z)=\E_z[|X_i|;\tau<\infty]$. Since
$\tau=1+\tau'$ on a live move, with $\tau'$ the number of unpaid rounds counted from the next date, the moment
$\mu(z)=\E_z[|X_i|\tau;\tau<\infty]$ solves $\mu=g+\Theta\mu$ on the states from which absorption can be reached and
vanishes on the others.

(b) Let $Z^*$ be the largest set of augmented states such that every $z\in Z^*$ has a label $a_i$ with
$\hat e_i(z,a_i)=0$ and $\hat P_i(Z^*\mid z,a_i)=1$; it exists because a union of such sets is such a set, and it is
obtained from $Z_0=Z$ by $Z_{m+1}=\{z\in Z_m:\exists a_i,\ \hat e_i(z,a_i)=0,\ \hat P_i(Z_m\mid z,a_i)=1\}$, which
becomes constant after at most $|Z|$ steps. From $z\in Z^*$ player $i$ can keep play live forever, so $b_i(z)\ge0$.
Hence every $z$ with $b_i(z)<0$ lies outside $Z^*$ and has a rank $\ell(z)=\min\{m:z\notin Z_m\}\le|Z|$. We claim that
from a state of rank $\ell$, whatever $i$ does, play is absorbed within $\ell$ dates with probability at least
$q^\ell$, $q=q_i(\hat\sigma)$. For $\ell=1$, every label $a_i$ has $\hat e_i(z,a_i)>0$ (since $\hat P_i(Z_0\mid z,a_i)
=1-\hat e_i(z,a_i)$), hence $\hat e_i(z,a_i)\ge q$, and so does every mixture. For $\ell>1$, every label either is
absorbed or moves to a state of rank less than $\ell$ with probability at least $q$, and from there play is absorbed
within $\ell-1$ further dates with probability at least $q^{\ell-1}$, whatever $i$ does, by induction. Now let
$\vartheta_1$ be the first date at which play is live at a state with $b_i<0$, and $\vartheta_{k+1}$ the first such date
not before $\vartheta_k+|Z|$. Given the history up to $\vartheta_k<\infty$, play is absorbed before $\vartheta_k+|Z|$
with probability at least $q^{|Z|}$, so $\Pp(\vartheta_k<\infty)\le(1-q^{|Z|})^{k-1}$ and the expected number of
indices $k$ with $\vartheta_k<\infty$ is at most $q^{-|Z|}$. Every date at which play is live at a state with $b_i<0$ lies
in one of the intervals $[\vartheta_k,\vartheta_k+|Z|)$, which gives the bound $|Z|q^{-|Z|}$.

(c) Since $S_t$ is a supermartingale, $\E[S_t]\le b_i(z_0)$, and since $b_i\ge-1$,
\[
 \E\bigl[X_i\one\{\tau\le t\}\bigr]=\E[S_t]-\E\bigl[b_i(z_t);\tau>t\bigr]
 \le b_i(z_0)+\Pp\bigl(\tau>t,\ b_i(z_t)<0\bigr).
\]
Summing over $t<n$ and using (b) gives the first inequality. The identity of Lemma~\ref{sep:lem-identity} gives
$n(Y_i(z_0)-\gamma^i_n(u;\hat\sigma))=\E_{\hat\sigma}[X_i\min(n,\tau)]\le\E_{\hat\sigma}[|X_i|\tau;\tau<\infty]$,
which is the second. Subtracting gives $R_n(u;\hat\sigma)\le\Delta(\hat\sigma)+c(\hat\sigma)/n$.

(d) Let $d$ be a map as in (a) for a player $i$ that attains $\Delta(\hat\sigma)$. By bounded convergence
$\gamma^i_n(u;d,\hat\sigma_{-i})\to b_i(z_0)$ and $\gamma^i_n(u;\hat\sigma)\to Y_i(z_0)$, so
$\liminf_nR_n(u;\hat\sigma)\ge\Delta(\hat\sigma)$; with (c), $R_n(u;\hat\sigma)\to\Delta(\hat\sigma)$. Let
$W=\sup_{n\ge N}R_n(u;\hat\sigma)$. For $n\le T$ the term $R_n$ appears in $\mathrm{cert}_T$, and for $n>T$,
$R_n\le\Delta+c/n<\Delta+c/T$ by (c); so $W\le\mathrm{cert}_T$. As $T\to\infty$, $\mathrm{cert}_T$ tends to
$\max\{W,\Delta\}=W$, since $\Delta=\lim_nR_n\le W$. For the exact computation: the best total payoff of $i$ over the
first $n$ rounds from $z$ is $V_n(z)$, where $V_0=0$ and
$V_k(z)=\max_{a_i}\bigl[(k-1)\hat g_i(z,a_i)+\sum_{z'}\hat P_i(z'\mid z,a_i)V_{k-1}(z')\bigr]$, because the rows of the
others depend only on the augmented state and absorption at the current date pays in each of the $k-1$ later rounds;
the honest total is obtained in the same way with the rows of $i$ in place of the maximum. So $R_n(u;\hat\sigma)$ for
$n\le T$ is computed exactly in rational arithmetic, $b_i$, $Y_i$ and the moment are rational by (a) (with the finitely
many maps $d$ enumerated), and $q_i(\hat\sigma)$ is one of the rational transition probabilities.

(e) With supports fixed, every probability $\hat P_i$, $\hat e_i$ is a polynomial in the rows that is positive exactly
where it was positive; so for each map $d$ the set of states from which absorption can be reached does not change, and
the values in (a) are rational functions of the rows whose denominators $\det(\mathrm{Id}-\Theta)$ do not vanish. Thus
$b_i(z_0)=\max_dy^d(z_0)$, $Y_i(z_0)$, the moment, $q_i(\hat\sigma)>0$, and the finitely many $R_n$, $n\le T$, are
continuous, and so is $\mathrm{cert}_T$. This passage to rows with the same supports is taken from
\hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}). \qed

\subsection{Three tools}\label{fc:sec-tools}

The following four lemmas are taken from \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}), in the form needed here (payoff zero on
plays that are never absorbed, payoffs in $[-1,1]$). Lemma~\ref{fc:lem-punish} is its lemma on finite independent
punishment, and Lemma~\ref{fc:lem-attr} follows from its lemma on deterministic attribution, which goes back to
\hyperlink{cite.alon2024}{Alon et~al.} (\hyperlink{cite.alon2024}{2024}); for these two we refer to that paper for the proofs. Lemma~\ref{fc:lem-limit} collects its lemmas on
continuation values, on their supermartingale property and on typical paths, with an inequality from the proof of its
lemma on safe continuations; Lemma~\ref{fc:lem-rest} is that lemma on safe continuations, stated for a pair
$(F,\beta)$ instead of a path of a given profile. We include the proofs of these two.

\begin{lemma}[punishment by independent opponents]\label{fc:lem-punish}
For every player $j$ and every $\xi>0$ there is a finite public controller $\Pi_j$ for the players other than $j$ (a finite public controller whose rows of $j$ are left unspecified; when it is used as part of a controller of all players, $j$ is given one fixed label at every mode and state), with
a start mode, such that, started at any live state $w$ in that mode, every strategy of $j$ gives $j$ an eventual payoff
of at most $v_j(w)+\xi$. Its rows are independent mixed actions.
\end{lemma}

\begin{proof}
This is the lemma on finite independent punishment of \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}), for payoff $0$ on plays that
are never absorbed and payoffs in $[-1,1]$; its proof uses blocks of a history-dependent profile at the states where
$v_j<-\xi/2$.
\end{proof}

We use one inequality from that proof. For a function $f$ on $\mathcal L$ let
\[
 (Tf)(w)=\min_p\max_{a_j}\E\bigl[X_j\one\{\text{absorbed}\}+f(w')\one\{\text{live}\}\bigm|w,a_j,p\bigr],
\]
where $p$ runs over products of mixed actions of
the others at $w$ and $w'$ is the next live state. Then $Tv_j\le v_j$: let $\pi$ be a profile of the others from $w$
with first product $p$; let $j$ play a label that maximizes the expression in $(Tv_j)(w)$ at $p$ and then, after each
first row and next live state $w'$, a strategy with eventual payoff at least $v_j(w')-\iota$ against the continuation
of $\pi$; this gives at least $(Tv_j)(w)-\iota$, and $\pi$ and $\iota>0$ are arbitrary.

\begin{lemma}[attribution]\label{fc:lem-attr}
Let $\sigma\in\Sh$, let $H\ge1$, let $A$ be a set of live public histories of length $H$, and let
$p=\Pp_\sigma(\tau>H,\ h_H\in A)$. There is a map $c:A\to I$ such that for every player $i$ and every strategy
$\sigma'_i$ of $i$,
\[
 \Pp_{\sigma'_i,\sigma_{-i}}\bigl(\tau>H,\ h_H\in A,\ c(h_H)\ne i\bigr)\le|I|\sqrt p .
\]
\end{lemma}

\begin{proof}
This follows from the lemma on deterministic attribution of \hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}), which gives a map of
this kind with the constant $(|I|-1)\sqrt p$ (so with $0$ if $p=0$); its proof follows \hyperlink{cite.alon2024}{Alon et~al.} (\hyperlink{cite.alon2024}{2024}). The rule
with one account per player of \hyperlink{cite.atashbar2026deviator}{Atashbar} (\hyperlink{cite.atashbar2026deviator}{2026f}) gives the same constant $(|I|-1)\sqrt p$.
\end{proof}

\begin{lemma}[limits of prescribed products]\label{fc:lem-limit}
Let $\sigma\in\Sh$ and $i$ a player.
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item At every live history $h$, with $w=s(h)$: $B_i(h)\ge v_i(w)$, and for every label $a_i$,
$B_i(h)\ge\E\bigl[X_i\one\{\text{absorbed}\}+B_i(h\,a\,w')\one\{\text{live}\}\bigm|h,a_i,\sigma_{-i}(h)\bigr]$.
\item Under every profile $(\sigma'_i,\sigma_{-i})$ the process $X_i\one\{\tau\le t\}+B_i(h_t)\one\{\tau>t\}$ is a
supermartingale. Under $\sigma$, $Y_i(h_t)$ is a martingale converging to $X_i\one\{\tau<\infty\}$, $B_i\ge Y_i$, and
$B_i(h_t)$ converges almost surely; on plays that are never absorbed its limit $\beta_i$ satisfies $\beta_i\ge0$.
\item For a nonempty set $F$ of live states and $\beta\in[0,\infty)^I$, call $(F,\beta)$ \emph{admissible} if there are
products $\pi_w$, $w\in F$, such that every row $a$ in the support of $\pi_w$ has $e(w,a)=0$ and
$\sum_{w'\in F}P(w'\mid w,a)=1$, and for every player $i$, $w\in F$ and label $a_i$,
\begin{equation}\label{fc:eq-adm}
 \E\bigl[X_i\one\{\text{absorbed}\}+v_i(w')\one\{\text{live}\}\bigm|w,a_i,\pi_{w,-i}\bigr]\le\beta_i .
\end{equation}
For $\Pp_\sigma$-almost every play that is never absorbed, with $F$ the set of live states visited infinitely often and
$\beta=(\beta_i)_i$ the limit in (b), the pair $(F,\beta')$ is admissible for every $\beta'\ge\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The continuation of $\sigma_{-i}$ after $h$ is a profile of the others from $w$, which gives the first inequality.
For the second, let $i$ play $a_i$ and then strategies within $\iota$ of $B_i$ at the finitely many next histories.

(b) The supermartingale property follows from (a) by averaging over the label of $i$, which is drawn independently of the
current labels of the others. $Y_i(h_t)$ is the conditional expectation of $X_i\one\{\tau<\infty\}$ and converges to it
(martingale convergence); $B_i\ge Y_i$ because the honest continuation is one strategy of $i$; $B_i(h_t)$ is a bounded
supermartingale under $\sigma$ and converges; on plays that are never absorbed $Y_i(h_t)\to0$, so $\beta_i\ge0$.

(c) Fix a live state $w$, a row $a$ at $w$, a rational $\lambda>0$ and an outcome $o$ of $a$ with positive probability
(absorption, or a live state). Let $D_t=\{\tau>t,\ w_t=w,\ \sigma(h_t)(a)\ge\lambda\}$ and let $E_t$ be the event that
$D_t$ holds, the row $a$ is played at date $t$ and its outcome is $o$. Then $\Pp_\sigma(E_t\mid h_t)\ge\lambda\,
\Pp(o\mid w,a)\,\one_{D_t}$, so by L\'evy's extension of the Borel--Cantelli lemma, almost surely $E_t$ occurs infinitely
often on the event that $D_t$ occurs infinitely often. If $o$ is absorption, $E_t$ cannot occur on a play that is never
absorbed; if $o$ is a live state $w'$, $E_t$ infinitely often makes $w'$ a state visited infinitely often. There are
countably many such quadruples, so almost surely on the plays that are never absorbed: whenever $\sigma(h_t)(a)\ge
\lambda$ at infinitely many dates with $w_t=w$, we have $e(w,a)=0$ and every live state reached from $(w,a)$ with
positive probability lies in $F$. Fix such a play, and for each $w\in F$ a subsequence of the dates with $w_t=w$ along
which the rows $\sigma_j(h_t)$ converge for every $j$, to $\pi_{w,j}$; put $\pi_w=\bigotimes_j\pi_{w,j}$. A row $a$ in
the support of $\pi_w$ has $\sigma(h_t)(a)\ge\lambda$ along a tail of the subsequence, for a rational $\lambda$ with
$0<\lambda<\pi_w(a)$, so it is not absorbed and its live
outcomes lie in $F$. By (a), at these dates $B_i(h_t)$ is at least the left side of \eqref{fc:eq-adm} with
$\sigma_{-i}(h_t)$ in place of $\pi_{w,-i}$ (with $B_i\ge v_i$ at the next histories); this side is a polynomial in the
rows, and $B_i(h_t)\to\beta_i$, so \eqref{fc:eq-adm} holds with $\beta_i$, hence with every $\beta'_i\ge\beta_i$.
\end{proof}

\begin{lemma}[resting modules]\label{fc:lem-rest}
Let $(F,\beta)$ be admissible and $\xi>0$. There is a finite public controller $\Psi$ with a start mode such that,
started at any $w\in F$ in that mode: (1) if all players follow it, play stays in $F$ and is never absorbed; (2) for
every player $i$, every strategy of $i$ against the others' rows gives $i$ an eventual payoff of at most $\beta_i+\xi$.
\end{lemma}

\begin{proof}
The controller has a mode $k_F$, a mode $k_{\rm free}$ and disjoint copies of the controllers $\Pi_j$ of
Lemma~\ref{fc:lem-punish} with tolerance $\xi$. In $k_F$ at $w\in F$ the rows are the factors of $\pi_w$. After a row
$a$ at $w$ and a live state $w'$: if every label of $a$ lies in the support of the corresponding factor of $\pi_w$, the
mode stays $k_F$; if exactly one player $j$ has a label outside that support, the mode becomes the start mode of $\Pi_j$;
otherwise it becomes $k_{\rm free}$, in which every player plays one fixed label at every state and the mode never changes. Under the controller every
row lies in the product of the supports, which gives (1). For (2), fix a behavioral strategy of $i$ and let $\zeta$ be
the first date at which $i$ plays a label outside the support of its factor; before $\zeta$ every row lies in the
product of the supports, so play is live in $F$ in the mode $k_F$. On $\{\zeta=\infty\}$ play is never absorbed and $i$
receives $0\le\beta_i$. Given $\zeta=t<\infty$, the history up to $t$ and the label $a_i$, the others draw from their
factors, so $i$ is the only player outside its support; if play is absorbed $i$ receives $X_i$, and otherwise $\Pi_i$
starts at the next state $w'$ and holds $i$ to at most $v_i(w')+\xi$. By \eqref{fc:eq-adm} the conditional expected
payoff is at most $\beta_i+\xi$.
\end{proof}

\subsection{Proof of Theorem~\ref{fc:thm}}\label{fc:sec-thm}

By Proposition~\ref{fc:prop-lower}(b) fix $\sigma\in\Sh$ with $R_n(u;\sigma)\le r$ for every $n\ge N$, where
$r=\rho(u;N)$, and let $B_i(h)$, $Y_i(h)$ refer to $\sigma$. Fix $\eta\in(0,1]$; it suffices to construct a finite public
controller with $\sup_{n\ge N}R_n\le r+3\eta$.

\emph{Choices made before the switching date.} Put $\delta=\xi=\eta/8$, so that $3\delta+\xi=\eta/2$, and let $\Xi_\delta$ be
the set of vectors in $[0,\infty)^I$ whose coordinates are multiples $k\delta$ with $0\le k\le\lceil1/\delta\rceil$.
For every player $j$ fix the controller $\Pi_j$ of Lemma~\ref{fc:lem-punish} with tolerance $\xi$; for every admissible
$(F,\beta)$ with $\beta\in\Xi_\delta$ fix products as in Lemma~\ref{fc:lem-limit}(c) and the controller $\Psi_{F,\beta}$ of
Lemma~\ref{fc:lem-rest} with tolerance $\xi$. There are finitely many of these controllers; together they form one finite
public controller $\mathcal W$ with several start modes. Let $Z_{\mathcal W}$ be its set of augmented states and, for a
player $i$, $q_i$ the least positive transition or absorption probability of the decision problem of $i$ against
$\mathcal W$. Put $c_*=\max_i|Z_{\mathcal W}|\,q_i^{-|Z_{\mathcal W}|}$. The number $c_*$ depends on the game and on
$\eta$ only, not on $\sigma$ and not on the date chosen below.

\emph{The controller $\sigma^K$.} For an integer $K\ge N$ let $\sigma^K$ have one mode for each public history of length
less than $K$, with the rows of $\sigma$ there, and the modes of $\mathcal W$. At a live history $h$ of length $K$ let
$\mathcal A(h)$ be the set of admissible $(F,\beta)$ with $\beta\in\Xi_\delta$, $s(h)\in F$ and $\beta_i\le B_i(h)+3\delta$
for every $i$. If $\mathcal A(h)\ne\varnothing$, $\sigma^K$ starts $\Psi_{F,\beta}$ at $s(h)$ for one fixed
$(F,\beta)\in\mathcal A(h)$. Otherwise $h$ belongs to the set $A_K$ of such histories, and $\sigma^K$ starts $\Pi_{c(h)}$
at $s(h)$, where $c$ is the map of Lemma~\ref{fc:lem-attr} for $\sigma$, $H=K$ and $A=A_K$. This is a finite public
controller. Put $p_K=\Pp_\sigma(\tau>K,\ h_K\in A_K)$.

\emph{Step 1: $p_K\to0$ and $\Pp_\sigma(K<\tau<\infty)\to0$ as $K\to\infty$.} The second holds because
$\Pp_\sigma(\tau\le K)\uparrow\Pp_\sigma(\tau<\infty)$. For the first, take a play that is never absorbed and to which
Lemma~\ref{fc:lem-limit}(c) applies, with $F$ and $\beta$. Let $\bar\beta\in\Xi_\delta$ be $\beta$ rounded up coordinatewise
to multiples of $\delta$ (possible since $\beta_i\le1$); $(F,\bar\beta)$ is admissible. For all large $t$ the state at
date $t$ lies in $F$ and $B_i(h_t)\ge\beta_i-\delta\ge\bar\beta_i-2\delta$, so $\mathcal A(h_t)\ne\varnothing$. Hence
$\one\{\tau>K,\ h_K\in A_K\}\le\one\{K<\tau<\infty\}+\one\{\tau=\infty,\ h_K\in A_K\}\to0$ almost surely, and $p_K\to0$
by bounded convergence.

\emph{Step 2: honest play.} For every $i$ and every date $t\ge K$,
\[
 \bigl|\E_{\sigma^K}[X_i\one\{\tau\le t\}]-Y_i(\varnothing)\bigr|\le\Pp_\sigma(K<\tau<\infty)+p_K .
\]
Indeed the rows at histories of length less than $K$ are those of $\sigma$, so the law of play through date $K$ is the
same, and $\E_{\sigma^K}[X_i\one\{\tau\le t\}]=\E_\sigma[X_i\one\{\tau\le K\}]+\E_{\sigma^K}[X_i\one\{K<\tau\le t\}]$.
After a history of length $K$ outside $A_K$, honest play under $\Psi_{F,\beta}$ is never absorbed
(Lemma~\ref{fc:lem-rest}(1)), so the last term is at most $p_K$ in absolute value; and
$|\E_\sigma[X_i\one\{\tau\le K\}]-Y_i(\varnothing)|=|\E_\sigma[X_i\one\{K<\tau<\infty\}]|\le\Pp_\sigma(K<\tau<\infty)$.

\emph{Step 3: eventual payoff of a deviator.} Let $b^K_i$ be the supremum of $\gamma^i(u;\sigma'_i,\sigma^K_{-i})$ over
strategies of $i$. Then
\[
 b^K_i\le B_i(\varnothing)+3\delta+\xi+2|I|\sqrt{p_K}\le Y_i(\varnothing)+r+3\delta+\xi+2|I|\sqrt{p_K}.
\]
Fix a behavioral strategy of $i$. Through date $K$ the law of play is that under $(\sigma'_i,\sigma_{-i})$. For a live
history $h$ of length $K$ let $W(h)$ be the conditional eventual payoff of $i$ after $h$. If $\mathcal A(h)\ne
\varnothing$, Lemma~\ref{fc:lem-rest}(2) gives $W(h)\le\beta_i+\xi\le B_i(h)+3\delta+\xi$. If $h\in A_K$ and $c(h)=i$,
Lemma~\ref{fc:lem-punish} and Lemma~\ref{fc:lem-limit}(a) give $W(h)\le v_i(s(h))+\xi\le B_i(h)+\xi$. If $h\in A_K$ and
$c(h)\ne i$, $W(h)\le1\le B_i(h)+2$. By Lemma~\ref{fc:lem-attr} the last case has probability at most $|I|\sqrt{p_K}$,
and by Lemma~\ref{fc:lem-limit}(b) $\E'[X_i\one\{\tau\le K\}+B_i(h_K)\one\{\tau>K\}]\le B_i(\varnothing)$; this gives the
first inequality. For the second, fix a strategy $\sigma'_i$; for $n\ge N$,
$\gamma^i_n(u;\sigma'_i,\sigma_{-i})-\gamma^i_n(u;\sigma)\le r$, and as $n\to\infty$ both terms converge to the eventual
payoffs by bounded convergence, for every sign of the payoffs; so $B_i(\varnothing)\le Y_i(\varnothing)+r$.

\emph{Step 4: rounds after the switching date.} For every strategy $\sigma'_i$ of $i$ and every date $t\ge K$,
\[
 \E'\bigl[X_i\one\{\tau\le t\}\bigr]\le b^K_i+\Pp'\bigl(\tau>t,\ B^K_i(h_t)<0\bigr),\qquad
 \sum_{t\ge K}\Pp'\bigl(\tau>t,\ B^K_i(h_t)<0\bigr)\le c_*,
\]
where $B^K_i(h)$ is the best eventual payoff of $i$ after $h$ against $\sigma^K_{-i}$ and $\E'$, $\Pp'$ refer to
$(\sigma'_i,\sigma^K_{-i})$. The first inequality follows from Lemma~\ref{fc:lem-limit}(b) applied to $\sigma^K$, as in
the proof of Lemma~\ref{fc:lem-eval}(c). For the second, after date $K$ the others follow $\mathcal W$, so
$B^K_i(h_t)=b_i(z_t)$ for the augmented state $z_t$ of $\mathcal W$, and Lemma~\ref{fc:lem-eval}(b), applied to
$\mathcal W$ conditionally on the history up to date $K$, bounds the expected number of dates $t\ge K$ with
$b_i(z_t)<0$ by $|Z_{\mathcal W}|\,q_i^{-|Z_{\mathcal W}|}\le c_*$.

\emph{Step 5: conclusion.} Choose $K\ge N$ with $2|I|\sqrt{p_K}\le\eta/2$, $\Pp_\sigma(K<\tau<\infty)+p_K\le\eta$ and
$c_*\le\eta K$; this is possible by Step~1, because $c_*$ does not depend on $K$. For $N\le n\le K$ the first $n$ rounds
use only rows at histories of length less than $K$, so $R_n(u;\sigma^K)=R_n(u;\sigma)\le r$. Let $n>K$, let $i$ be a
player and $\sigma'_i$ a strategy of $i$, and write
\begin{align*}
 n\bigl(\gamma^i_n(u;\sigma'_i,\sigma^K_{-i})-\gamma^i_n(u;\sigma^K)\bigr)
 &=\sum_{t<K}\bigl(\E'[X_i\one\{\tau\le t\}]-\E_{\sigma^K}[X_i\one\{\tau\le t\}]\bigr)\\
 &\quad+\sum_{t=K}^{n-1}\bigl(\E'[X_i\one\{\tau\le t\}]-\E_{\sigma^K}[X_i\one\{\tau\le t\}]\bigr).
\end{align*}
The first sum is $K$ times the gain at horizon $K$ of the strategy $\sigma'_i$ against $\sigma$ (the rows agree through
date $K$), hence at most $Kr$ since $K\ge N$. By Steps~3 and~4, the deviator's terms of the second sum add up to at most
$(n-K)(Y_i(\varnothing)+r+\eta)+c_*$; by Step~2 the honest terms add up to at least $(n-K)(Y_i(\varnothing)-\eta)$.
Hence
\[
 R_n(u;\sigma^K)\le\frac{Kr+(n-K)(r+2\eta)+c_*}n\le r+2\eta+\frac{c_*}K\le r+3\eta .
\]
So $\sup_{n\ge N}R_n(u;\sigma^K)\le r+3\eta$, which proves the first statement with $\eta/3$ in place of $\eta$.

\emph{Rational rows.} Let the data be rational and let $\hat\sigma$ be a finite public controller with
$\sup_{n\ge N}R_n(u;\hat\sigma)\le r+\eta/3$. By Lemma~\ref{fc:lem-eval}(d) there is $T\ge N$ with
$\mathrm{cert}_T(\hat\sigma)<r+2\eta/3$, and by Lemma~\ref{fc:lem-eval}(e) rows with rational entries and the same
supports, close enough to those of $\hat\sigma$, keep $\mathrm{cert}_T<r+\eta$; by Lemma~\ref{fc:lem-eval}(d) again the
new controller has $\sup_{n\ge N}R_n\le\mathrm{cert}_T<r+\eta$. \qed

\emph{Why the continuations are fixed first.} The constant $c_*$ bounds the deviator's gain from delaying negative
payoffs after the switching date. If the continuations were chosen after the switching date, as for eventual payoffs in
\hyperlink{cite.atashbar2026finitememory}{Atashbar} (\hyperlink{cite.atashbar2026finitememory}{2026b}), their number and $c_*$ could grow with $K$, and the requirement $c_*\le\eta K$ could
fail; the finite set $\Xi_\delta$ of levels makes $c_*$ independent of $K$.

\subsection{Proof of Corollary~\ref{fc:cor}}\label{fc:sec-cor}

Run two searches alternately. The first goes through all pairs $(H,a)$ with $H\ge N$ and rational $a$ and keeps those
for which $\rho_H(u;N)>a$ is confirmed by quantifier elimination (Proposition~\ref{fc:prop-lower}(c)); each such $a$
satisfies $a<\rho(u;N)$ by Proposition~\ref{fc:prop-lower}(a). The second goes through all finite public controllers with
rational rows (number of modes, update table, rows) and all $T\ge N$, computes $\mathrm{cert}_T$ exactly
(Lemma~\ref{fc:lem-eval}(d)) and keeps its values $v$; each satisfies $\rho(u;N)\le\sup_{n\ge N}R_n\le v$. Stop when a
kept $a$ and a kept $v$ satisfy $v-a<\omega$; return $\ell=a$ and a rational $\bar\ell\in(v,a+\omega)$. By
Proposition~\ref{fc:prop-lower}(b) there are $H$ and a rational $a>\rho(u;N)-\omega/2$ with $\rho_H(u;N)>a$, and by
Theorem~\ref{fc:thm} there are a rational controller and $T$ with $\mathrm{cert}_T<\rho(u;N)+\omega/2$; so the
procedure stops. The other statements follow, the last two with Proposition~\ref{fc:prop-lower}(d). \qed

\end{document}